%% file: paper2.tex
\documentclass[11pt]{article}
\input{preamble}

\input{preamble_part2}

\numberwithin{equation}{section}

\title{The Virasoro Gerbe and Perret Gravity II:\\ Quantum Theory}
\author{Ryan Mickler\\ {\small\href{mailto:ry.mickler@gmail.com}{\texttt{ry.mickler@gmail.com}}}}
\date{30 December 2026}%

\begin{document}
\maketitle

\begin{abstract}
In Paper~I of this series we introduced the Virasoro gerbe of a Seifert fibration, the lifting bundle gerbe constructed from the Virasoro central extension, and computed its holonomy, whose logarithm is the action of Perret gravity, a three-dimensional field theory. This paper asks the question: what topological quantum field theory does the gerbe describe? Starting from a formal reduction of the path integral along the fibres, we define a partition function for Perret gravity, at the admissible central charges, on every closed oriented Seifert fibration $\seif$ over an orientable base with nonzero Euler number. It is a phase times the value of a two-dimensional topological field theory on the base orbifold, with a continuous set of labels and a partially defined trace, in which each exceptional fibre is a local operator with an explicit formula. It depends only on the oriented $3$-manifold and not on the fibration, and at every rational admissible central charge it is a finite sum. Let $\seif$ be a Brieskorn sphere with three exceptional fibres, oriented as the link of a singularity. At the central charges $12\pm6K$, for integers $K\ge3$, the partition function of $\seif$ is $\sqrt2$ times the $\mathrm{SU}(2)$ Witten--Reshetikhin--Turaev invariant of $\pm\seif$ at level $K-2$, plus a constant times a regularized sum of residues of a meromorphic function. The nonzero residues fall into finitely many groups, one for each irreducible flat $\SLC$-connection. Each $\mathrm{SU}(2)$-connection gives a nonzero term, and the groups of the connections that come from classical solutions of Perret gravity have regularized sum zero. The main motivation for many of the calculations is the work of Gukov, Mari\~no and Putrov on resurgence in complex Chern--Simons theory. For their example $\brieskorn(2,3,7)$ we give an explicit formula for the partition function at every rational central charge other than $12$.
\end{abstract}

\tableofcontents

\input{paper2/s1_intro}

\input{paper2/s2_reduction}

\input{paper2/s3_partition_function}

\input{paper2/s4_evaluation}

\input{paper2/s5_tqft}
\input{paper2/s6_states}
\input{paper2/s7_elliptic}
\input{paper2/s8_exceptional}

\input{paper2/s9_borel}

\input{paper2/s10_related}

\appendix
\input{paper2/app_analytic}

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}

%% file: preamble.tex
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype}
\usepackage{booktabs,array,float}
\usepackage{xcolor}
\usepackage{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings,decorations.pathreplacing,calc,positioning}
\usepackage{tikz-cd}%
\usepackage{tcolorbox}
\tcbuselibrary{skins}
\newtcolorbox{keyresult}{enhanced,colback=white,colframe=black!55,boxrule=0.6pt,arc=1pt,left=5pt,right=5pt,top=0pt,bottom=2pt,before skip=10pt,after skip=6pt}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Diff}{\mathrm{Diff}^+(S^1)}
\newcommand{\Vir}{\mathrm{Vir}_c}
\newcommand{\vir}{\mathfrak{vir}_c}

\newcommand{\SL}{\mathrm{SL}(2,\R)}
\newcommand{\PSL}{\mathrm{PSL}(2,\R)}
\newcommand{\borel}{\mathsf B}

\newcommand{\cP}{\mathcal P_c}

\newcommand{\cG}{\mathcal G}

\newcommand{\eulerchar}{\chi}
\newcommand{\eulernumber}{\operatorname{eu}}

\newcommand{\CS}{\mathrm{CS}}
\newcommand{\PerretAction}{\boldsymbol S}

\newcommand{\seif}{X}
\newcommand{\base}{\Sigma}
\newcommand{\frameQ}{Q}
\newcommand{\rotP}{P}
\newcommand{\liftQ}{\hat Q}

\newcommand{\baseund}{|\base|}
\newcommand{\Mgp}[2]{M_{#1,#2}}
\newcommand{\unitT}{T^1}
\newcommand{\Hyp}{\mathbb H^2}
\newcommand{\brieskorn}{\Sigma}

\newcommand{\vtorus}{\mathbb T}

\newcommand{\seifa}{\alpha}
\newcommand{\seifb}{\beta}

\newcommand{\seifD}{D}

\newcommand{\seifsec}{\gamma}
\newcommand{\seiffib}{h}

\newcommand{\conn}{\tilde\kappa}

\newcommand{\proj}{b}

\newcommand{\liftconn}{\hat\kappa}

\newcommand{\curv}{F}
\newcommand{\fields}{\mathfrak F}
\newcommand{\rotpart}{a}

\newcommand{\trivform}{\rho}

\newcommand{\gauge}{\phi}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Gext}{\cG_{\mathrm{ext}}}

\newcommand{\GFc}{\omega_c}
\newcommand{\Bc}{B_c}

\newcommand{\Schw}{S}
\newcommand{\coad}{D}
\newcommand{\casimir}{C}
\newcommand{\monod}{M}
\newcommand{\HN}{H}
\newcommand{\Gcov}{\widetilde{\mathrm{SL}}(2,\R)}
\newcommand{\cgen}{\mathbf c}
\newcommand{\Kir}{\Omega}
\newcommand{\lam}{\lambda}

\newcommand{\hillpot}{T}

\newcommand{\rot}{R}

\newcommand{\transl}{\tau}
\newcommand{\rtil}{r}
\newcommand{\DSmap}{\mathbf{DS}}

\newcommand{\DS}{\mathrm{DS}}
\newcommand{\oper}{J}
\newcommand{\slE}{\mathrm e}
\newcommand{\slF}{\mathrm f}
\newcommand{\slH}{\mathrm h}

\newcommand{\omegaCS}{\omega_{\CS}}
\newcommand{\sltwo}{\mathfrak{sl}_2}
\newcommand{\kbare}{k}

\newcommand{\Conn}{\mathrm{Conn}}
\newcommand{\Flat}{\mathrm{Flat}}
\newcommand{\Map}{\mathrm{Map}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\PhiR}{\Phi_{\mathrm R}}
\newcommand{\fr}{\mathfrak f}
\newcommand{\quadI}{\C_{\mathrm I}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\avg}{\operatorname{avg}}
\newcommand{\Stab}{\operatorname{Stab}}

\DeclareMathOperator{\diag}{diag}

\newcommand{\charge}{c}

\newcommand{\vfX}{X}

\newcommand{\pair}[2]{\langle #1,#2\rangle}

\newcommand{\diffeo}{f}

\newcommand{\projN}[1]{\proj_{#1}}
\newcommand{\projconst}{\bar\proj}

\newcommand{\genus}{g}
\newcommand{\nexc}{n}

\newcommand{\solid}[1]{V_{#1}}

\newcommand{\orbsphere}[1]{S^2(#1)}
\newcommand{\lens}[2]{L(#1,#2)}
\newcommand{\seifL}{L}

\newcommand{\Eucl}[1]{\mathbb E^{#1}}
\newcommand{\Nil}{\mathrm{Nil}}

\newcommand{\betti}[1]{b_1(#1)}

\newcommand{\covd}{\nabla}

\newcommand{\stratrot}[2][]{r_{#2}\if\relax\detokenize{#1}\relax\else(#1)\fi}
\newcommand{\stratn}[1][]{n'\if\relax\detokenize{#1}\relax\else_{#1}\fi}
\newcommand{\stratm}[1][]{m\if\relax\detokenize{#1}\relax\else_{#1}\fi}

\newcommand{\Rep}[3][]{\mathrm{Rep}\if\relax\detokenize{#1}\relax\else_{#1}\fi(#2;#3)}

\newcommand{\omegaT}[1]{\omega_{#1}}

\newcommand{\piece}[2]{Y(#1;#2)}

\newcommand{\vtwist}[1]{\tau_{#1}}
\newcommand{\modS}{\mathsf S}
\newcommand{\modT}{\mathsf T}
\newcommand{\SLZ}{\mathrm{SL}(2,\Z)}
\newcommand{\SLC}{\mathrm{SL}(2,\C)}

\newcommand{\cmpl}[1]{U_{#1}}

\newcommand{\dedekind}[2]{s(#1,#2)}
\newcommand{\saw}[1]{(\!(#1)\!)}

%% file: preamble_part2.tex
\theoremstyle{plain}

\theoremstyle{definition}

\newcommand{\todo}[1]{\ifmmode\text{\normalfont\color{red}[#1]}\else\leavevmode{\normalfont\color{red}[#1]}\fi}

\newcommand{\bseifa}{\boldsymbol\seifa}
\newcommand{\Aflat}[2][\bseifa]{A_{\mathrm{flat}}(#2,#1)}

\newcommand{\khat}{\hat k}

\newcommand{\coup}{\nu}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cE}{\mathcal Z^{\mathrm{ell}}}
\newcommand{\cH}{\mathcal Z^{\mathrm{hyp}}}
\newcommand{\hilb}{\mathscr H}
\newcommand{\hilbvir}{\hilb_{\mathrm{Vir}}}
\newcommand{\hilbeven}{\hilb_{\mathrm{even}}}
\newcommand{\isoU}{\mathcal U}
\newcommand{\hilbcirc}{\hilb_{S^1}}
\newcommand{\isoV}{\mathcal V}
\newcommand{\cR}{\mathcal Z^{\mathrm{exc}}}
\newcommand{\cZtot}{\mathcal Z^{\mathrm{tot}}}
\newcommand{\cO}{\mathcal O}
\newcommand{\cNorm}{\mathcal N}
\newcommand{\Gth}{\Gamma_\theta}

\newcommand{\fp}{\operatorname{f.p.}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\cfr}{c_{\mathrm{fr}}}
\newcommand{\Zcan}{Z_c}
\newcommand{\PI}[1]{\cite[#1]{PaperI}}
\newcommand{\densX}[1]{\mathcal D_{#1}}
\newcommand{\densE}[1]{D_{#1}}
\newcommand{\ksu}{k_{\mathrm{SU}(2)}}
\newcommand{\WRT}[1]{\mathrm{WRT}_{#1}}
\newcommand{\tors}{\operatorname{tors}}
\newcommand{\fibconst}[1]{c_0(#1)}
\newcommand{\cZlit}{\mathcal Z^{\mathrm{hyp},\R}}
\newcommand{\Zfib}{Z_c^{\mathrm{fib}}}
\newcommand{\rhocont}{\rho_{\mathrm{cont}}}
\newcommand{\dphase}[1]{\varphi_{#1}}
\newcommand{\Ocan}[1]{\cO^{\mathrm{can}}_{#1}}
\newcommand{\Vwall}{V_{\mathrm{wall}}}
\newcommand{\borelsum}[2]{\mathcal S^{#1}_{#2}}
\newcommand{\lenspoly}[1]{\Lambda_{#1}}
\newcommand{\Thad}{\mathrm{Th}}
\newcommand{\wper}[2]{w_{#1,#2}}
\newcommand{\orbL}{\mathcal L}
\newcommand{\Dirichlet}[1]{\zeta[#1]}
\newcommand{\modeind}{\operatorname{ind}}
\newcommand{\zetadet}{\zeta_{\det}}

%% file: paper2/s1_intro.tex
\section{Introduction}\label{sec:intro}

This paper and Paper~I \cite{PaperI} are motivated by the following question.
\begin{quote}
\emph{What is the holonomy of the lifting bundle gerbe constructed from the Virasoro central extension, and what topological quantum field theory does it describe?}
\end{quote}
Paper~I treats the holonomy, and this paper treats the quantum field theory. Paper~I formulates Perret gravity on closed oriented Seifert fibrations. The fields are a connection on the fibre frame bundle and a fibrewise projective structure, and the action $\PerretAction$ is the log-holonomy of the Virasoro gerbe at central charge $\charge$. For $\charge\neq0$ Paper~I determines the classical solutions and compares the theory with $\SL$ Chern--Simons theory. This paper defines a partition function $\Zcan(\seif)$ for every closed oriented Seifert fibration $\seif$ over an orientable base with nonzero Euler number $\eulernumber(\seif)$, at the admissible central charges (Definition~\ref{def:admissible}), and evaluates it. Statements of this paper on classical solutions and on the comparison with $\SL$ Chern--Simons theory assume $\charge\neq0$, except for the convention at $\charge=0$ in Section~\ref{sec:decoupling}.

At every admissible rational central charge, $\Zcan(\seif)$ is a finite sum (Theorem~\ref{thm:introA}). It is also a phase times the value of a two-dimensional topological field theory on the base orbifold, with a continuous set of labels and a partially defined trace, in which each exceptional fibre is a local operator with an explicit formula (Theorems~\ref{thm:introB} and~\ref{thm:introC}).

Let $\seif$ be a Brieskorn sphere with three exceptional fibres, oriented as the link of a singularity. At $\charge=12-6K$ and at $\charge=12+6K$, with $K\ge3$ an integer, $\Zcan(\seif)$ is the sum of two terms (Theorem~\ref{thm:introE}). The first is $\sqrt2$ times the $\mathrm{SU}(2)$ Witten--Reshetikhin--Turaev invariant \cite{Witten89,KirbyMelvin} at level $K-2$, of $-\seif$ at $\charge=12-6K$ and of $\seif$ at $\charge=12+6K$. The second is a sum over the irreducible flat $\mathrm{SU}(2)$-connections on $\seif$. The partition function is formed from integrals and residues of one meromorphic function. The poles of this function with nonzero residue lie at points $iN$ with $N$ an integer, and those with $N$ positive form finitely many groups, one for each irreducible flat $\SLC$-connection on $\seif$. At these central charges the regularized sum of the residues of a group is zero exactly when its connection is conjugate to the image of a classical solution of Perret gravity under the Drinfeld--Sokolov map \PI{7.4, 7.12(2)} (Theorem~\ref{thm:introD}).

The main motivation for many of the calculations of this paper was the work of Gukov, Mari\~no and Putrov \cite{GMP} on resurgence in complex Chern--Simons theory. For the Brieskorn sphere $\brieskorn(2,3,7)$, with exceptional fibres of orders $2$, $3$ and $7$, they decompose the $\mathrm{SU}(2)$ invariant into terms of the trivial connection and of the three irreducible flat $\SLC$-connections. The Drinfeld--Sokolov map sends a classical solution of Perret gravity to a flat $\SL$-connection, the \emph{Drinfeld--Sokolov image} of the solution. One of the three connections is conjugate to such an image, and its coefficient is zero. At every rational $\charge>12$ the partition function $\Zcan(\brieskorn(2,3,7))$ is a sum of terms of the same four connections with other coefficients, which at $\charge=12+6K$ do not depend on $K$ (Remark~\ref{rem:gmpcompare}). This is the central example of the paper (Section~\ref{sec:introgmp}).

Two levels are functions of the central charge. The \emph{bare level} is $\kbare=\charge/6$, and the \emph{one-loop level} is $\khat=\kbare-2=(\charge-12)/6$ (Definition~\ref{def:khat}). The level $\ksu=K-2$ of the $\mathrm{SU}(2)$ invariant is a function of the integer $K$ (Definition~\ref{def:ksu}), and $\khat=\mp K$ at $\charge=12\mp6K$. For a nonzero fraction $r/s$ in lowest terms with $s\ge1$, the levels are
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{llll}\toprule
central charge & bare level $\kbare$ & one-loop level $\khat$ & $\mathrm{SU}(2)$ level\\\midrule
$\charge=12-6K$ & $2-K=-\ksu$ & $-K$ & $\ksu=K-2$\\
$\charge=12+6K$ & $2+K=\ksu+4$ & $K$ & $\ksu=K-2$\\
$\charge=12+6r/s$ & $2+r/s$ & $r/s$ & $|r|-2$\\\bottomrule
\end{tabular}
\end{center}
In the last row let $|r|\ge2$. For a Brieskorn sphere $\seif$ with three exceptional fibres, oriented as a link, the $\mathrm{SU}(2)$ invariant of $-\seif$ at level $|r|-2$, divided by that of $S^3$, is a polynomial in $e^{2\pi i/|r|}$ with rational coefficients. The number $e^{-2\pi i/\khat}$ is also a primitive $|r|$-th root of unity, so the value of the polynomial at this number does not depend on the choice of the polynomial. At every admissible $\charge$ the partition function is the sum of its elliptic part and its exceptional part (Definition~\ref{def:Z}). At $\charge=12+6r/s$ the elliptic part is $\Zcan(S^3)$ times this value (Theorem~\ref{thm:rationalc}).

The reduction of the path integral to an integral over one parameter in Section~\ref{sec:reduction} is formal. The partition function is a definition (Definition~\ref{def:Z}). Seven choices enter. Table~\ref{tab:choices} gives for each the requirement that fixes it within a family of alternatives, and what this requirement leaves open. The theorems are statements about the number $\Zcan(\seif)$ of this definition, and we do not derive the definition from the path integral.

\subsection{The label of a fibre and the sectors}\label{sec:introlabels}

The reduction makes the projective structure constant on each fibre. This is possible exactly when its orbit under $\Diff$ contains a constant. Formally, under the assumption of Remark~\ref{rem:typec}, the other orbits contribute only at the points $x=iN$ of the label $x$ defined next. For $\charge\neq0$ the constant is recorded by a label $x$ in the set $\partial\quadI=[0,\infty)\cup i[0,\infty)$ (Definition~\ref{def:spectral}). At the $j$-th exceptional fibre the label is that of the fibre $\{0\}\times S^1$ of an orbifold chart $\tilde\seifD_j\times S^1$, where $\tilde\seifD_j$ is a disc with centre $0$ \PI{A.17(1)}. For $x>0$ the monodromy of the projective structure is hyperbolic, for $x=0$ it is parabolic, and for $x=i\transl$ with $\transl>0$ its lift to the universal cover $\Gcov$ of $\SL$ is the rotation by $\pi\transl$. The labels $\transl$ and $\transl+2$ give the same rotation in $\SL$ and different conjugacy classes in $\Gcov$, and the theory distinguishes them. The action is a real number and not a number modulo $2\pi$, so the central charge is not quantized.

Formally, one integral over the label remains. For a base of genus $\genus$ and exceptional fibres of orders $\seifa_1,\dots,\seifa_\nexc$ the integrand is
\[
\densX\seif(x)\,e^{i\pi x^2/\coup},\qquad\densX\seif(x)=(2\sinh\pi x)^{2-2\genus-\nexc}\prod_{j=1}^\nexc2\sinh\frac{\pi x}{\seifa_j},\qquad\coup=-\frac{12}{\eulernumber(\seif)(\charge-12)},
\]
with the \emph{density} $\densX\seif$ and the \emph{coupling} $\coup$. The poles of the density lie on $i\Z$. The sphere $\brieskorn(2,3,7)$, oriented as a link, has the Euler number $-\frac1{42}$, so $\coup=84/\khat$ with $\khat=(\charge-12)/6$. With $z=\pi x/42$ the integrand is
\[
\frac{2\sinh(6z)\sinh(14z)}{\cosh(21z)}\;e^{i\pi\khat x^2/84}.
\]
It has a nonzero residue at $x=iN$, $N\ge1$, exactly when $N$ is prime to $42$. For these $N$ the square $N^2$ is $1$, $25$ or $121$ modulo $168$, and the points fall into three groups. For $\charge\neq0$ and $\eulernumber(\seif)\neq0$ every classical solution has a winding number, the integer $N\ge1$ for which its fibre projective structure lies in the orbit of the constant $-\frac\charge{24}N^2$ \PI{3.17, 5.11, 5.13}. The label of this projective structure is therefore $x=iN$. The residue at $x=iN$ is not the contribution of the solutions with winding number $N$. On $\brieskorn(2,3,7)$ every classical solution has the winding number $1$ \PI{8.9(1)}, while the residue is nonzero at every $N$ prime to $42$ (Remark~\ref{rem:residuechoice}).

Two numbers are formed from the integrand (Definition~\ref{def:sectors}). The \emph{elliptic sector} $\cE_\seif(\coup)$ is $(-1)^{\genus-1}$ times the finite part of its integral over $\transl>0$, with $x=i\transl$. The \emph{exceptional sector} $\cR_\seif(\coup)$ is the regularized sum of its residues at the points $x=iN$, $N\ge1$. At a real coupling the elliptic sector is a limit in $\coup$, and the exceptional sector is a $\zeta$-regularized sum. A central charge $\charge\neq12$ is \emph{admissible} when both exist (Definition~\ref{def:admissible}). If the density has no poles at the points $x=iN$, as for lens spaces, every $\charge\neq12$ is admissible. If it has such poles, as for $\brieskorn(2,3,7)$, every admissible central charge is rational (Section~\ref{sec:sectors}). The partition function is
\[
\Zcan(\seif)=e^{i\pi\sgn(\eulernumber(\seif))/4}\,\cNorm_\seif\Big(\big(1+i\sgn(\coup)(-1)^{\genus-1}\big)\cE_\seif(\coup)+\pi i\,\cR_\seif(\coup)\Big),
\]
with the constant $\cNorm_\seif$ of Definition~\ref{def:Z}. The \emph{hyperbolic sector} $\cH_\seif(\coup)$ is half the integral over a line $\operatorname{Im}x=\delta$ with $0<\delta<1$. Turning this line to the imaginary axis crosses the poles $x=iN$ and gives $\cH_\seif=i\sgn(\coup)(-1)^{\genus-1}\cE_\seif+\pi i\,\cR_\seif$ (Theorem~\ref{thm:rotation}, Proposition~\ref{prop:twodefinitions}). The bracket is therefore the sum of the elliptic and the hyperbolic sector. For complex $\coup$ the Gaussian of the hyperbolic sector decays when $\operatorname{Im}\coup<0$, and that of the elliptic sector decays when $\operatorname{Im}\coup>0$. At an admissible real coupling $\coup$ the hyperbolic sector is the limit of its values at $\coup-i\eta$ and the elliptic sector the limit of its values at $\coup+i\eta$, as $\eta\downarrow0$ (Proposition~\ref{prop:twodefinitions}). Figure~\ref{fig:sectors} shows the three sectors on $\partial\quadI$.

\begin{figure}[htb]\centering
\input{paper2/figs/fig_sectors}
\caption{The three sectors on the set of labels $\partial\quadI$, the boundary of the first quadrant $\quadI$. The integrals and the residues are those of $\densX\seif(x)\,e^{i\pi x^2/\coup}$. For $\charge\neq0$ the fibre projective structure of a classical solution with winding number $N\ge1$ has the label $x=iN$ \PI{5.11, 5.13}. The elliptic sector contains in addition the sign $(-1)^{\genus-1}$, with $\genus$ the genus of the base. For a base of genus at least two the density has a pole at $x=0$, and the hyperbolic sector is half the integral over a line $\operatorname{Im}x=\delta$, $0<\delta<1$.}
\label{fig:sectors}
\end{figure}

The partition function depends only on the oriented $3$-manifold $\seif$ and not on the fibration (Theorem~\ref{thm:fibind}), and $\Zcan(-\seif)$ is the complex conjugate of $\Zcan(\seif)$ (Proposition~\ref{prop:orientation}).

\subsection{Finite sums}\label{sec:introfinite}

\begin{mainthm}[The partition function as a finite sum]\label{thm:introA}
Let $\seif$ be a closed oriented Seifert fibration over an orientable base with $\eulernumber(\seif)\neq0$, and let $\charge$ be rational and admissible for $\seif$. Then the elliptic sector $\cE_\seif(\coup)$ and the exceptional sector $\cR_\seif(\coup)$ are the finite sums of Theorem~\ref{thm:finitesum}. The first is formed from the Fourier coefficients of the density on the imaginary axis, and the second from its Laurent coefficients at the points $x=iN$ in one period of $N$. In both, the other factors are roots of unity, values of Bernoulli polynomials at rational numbers, and explicit constants.
\end{mainthm}
\begin{proof}
This is Theorem~\ref{thm:finitesum}.
\end{proof}

For a Brieskorn sphere with three exceptional fibres and $\sum_j1/\seifa_j<1$ the two sums are
\[
\cE_\seif(\coup)=\sqrt{\coup/i}\;\sum_{n=1}^{P}w_\seif(n)\,e^{i\pi\coup n^2/4\seifL^2}\Big(\frac12-\frac nP\Big),\qquad
\cR_\seif(\coup)=\sum_{N=1}^{P}\rho(N)\Big(\frac12-\frac NP\Big),
\]
with $\seifL=\seifa_1\seifa_2\seifa_3$. The numbers $w_\seif(n)\in\{0,\pm\frac12\}$ are the Fourier coefficients in $-\densX\seif(i\transl)=\sum_{n\in\Z}w_\seif(n)\,e^{i\pi n\transl/\seifL}$, where the left side is the finite part at the poles (Proposition~\ref{prop:fourier}). The number $\rho(N)$ is the residue of the integrand at $x=iN$, and $P$ is a common period of the summands without the factors in brackets.

For a Seifert fibred homology sphere every rational $\charge\neq12$ is admissible (Corollary~\ref{cor:admissiblecoprime}). For the circle bundle of Euler number $p\neq0$ over a surface of genus $\genus\ge2$, a rational $\charge\neq12$ is admissible if and only if $p(\charge-12)/12$ is a ratio of two odd integers (Proposition~\ref{prop:adm}). With the one-loop level $\khat=(\charge-12)/6$, the value on the three-sphere is $\Zcan(S^3)=2|\khat|^{-1/2}\sin(\pi/|\khat|)$ at every $\charge\neq12$ (Corollary~\ref{cor:lens}). For the unit tangent bundle of a surface of genus two, $Z_{18}(\unitT\base_2)=\frac14(\sqrt2-1)$ (Section~\ref{sec:checkpoint1}).

\subsection{A two-dimensional theory on the base}\label{sec:introtqft}

A Seifert fibration is given by the genus $\genus$ of its base and by pairs of coprime integers $(\seifa_j,\seifb_j)$ with $\seifa_j\ge1$. The pairs with $\seifa_j\ge2$ describe the exceptional fibres, and $\seifa_j$ is the order of the fibre. The Euler number is $\eulernumber(\seif)=-\sum_j\seifb_j/\seifa_j$ \PI{A.14}, so a pair $(1,\seifb_j)$ contributes $-\seifb_j$. Let $\dedekind{\seifb}{\seifa}$ be the Dedekind sum and $\cfr=3\kbare/\khat=3+6/\khat$ the framing central charge (Definition~\ref{def:Z}).

\begin{mainthm}[The operator of an exceptional fibre]\label{thm:introB}
Let $\charge\neq12$ and $\khat=(\charge-12)/6$, and for every coprime pair $(\seifa,\seifb)$ with $\seifa\ge1$ put
\[
\Ocan{(\seifa,\seifb)}(x)=\seifa^{-1/2}\,e^{\frac{i\pi}{2\khat}\left(\frac\seifb\seifa-12\dedekind{\seifb}{\seifa}\right)}\,\frac{\sinh(\pi x/\seifa)}{\sinh\pi x}\,e^{i\pi\seifb\khat x^2/2\seifa}.
\]
\begin{enumerate}
\item For a Seifert fibration $\seif$ with the pairs $(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)$ and $\eulernumber(\seif)\neq0$, the integrand with its constant is
\[
\cNorm_\seif\,\densX\seif(x)\,e^{i\pi x^2/\coup}=e^{i\pi\sgn(\eulernumber(\seif))\,\cfr/4}\;2^{\genus-1}|\khat|^\genus\,(2\sinh\pi x)^{2-2\genus}\,\prod_{j=1}^\nexc\Ocan{(\seifa_j,\seifb_j)}(x).
\]
\item Let $\khat<0$, and let $U\in\SLZ$ have the first column $(\seifb,\seifa)$. Let $\rhocont$ be the representation of $\mathrm{PSL}(2,\Z)$ of Proposition~\ref{prop:mcgrep} on functions of the label $\transl$, extended to odd tempered distributions, and let the vacuum $|0\rangle$ be the odd Dirac mass at $\transl=-1/\khat$ (Proposition~\ref{prop:vacuum}). On the half-axis $x=i\transl$ the function $2\sin(\pi\transl)\,\Ocan{(\seifa,\seifb)}(i\transl)$ is a constant multiple of $\rhocont(U)|0\rangle$.
\item Let $\charge=12-6K$ with $K\ge2$, so that $\khat=-K$, let $U$ be as in (2), and let $\rho_{\ksu}$ be the representation of $\SLZ$ for $\mathrm{SU}(2)$ at level $\ksu=K-2$, with the generator $\modS$ and the basis labels $n\in\{1,\dots,K-1\}$ of Definition~\ref{def:ksu}. Jeffrey's formula \cite[Props.~2.7, 2.8]{Jeffrey} for $\rho_{\ksu}(U)_{n1}/\rho_{\ksu}(\modS)_{1n}$ is a sum over $t$ modulo $\seifa$. There is a constant, independent of $n$, such that $\Ocan{(\seifa,\seifb)}(in/K)$ is this constant times the term $t=0$.
\end{enumerate}
\end{mainthm}
\begin{proof}
(1) is Theorem~\ref{prop:canop}(5). (2) and (3) are Theorem~\ref{prop:canop}(1), (3) and~(4), which also give the constants.
\end{proof}
The operators $\rhocont(\modT)$ and $\rhocont(\modS)$ are the multiplication by a Gaussian and a sine transform (Proposition~\ref{prop:mcgrep}).

Cutting $\seif$ along vertical tori over embedded circles in the base gives Seifert pieces. For each pair $(\seifa_j,\seifb_j)$ of $\seif$ choose a matrix $\cmpl{j}\in\SLZ$ with the first column $(\seifb_j,\seifa_j)$, and let $\Zcan^U(\seif)$ be the partition function in the framing given by $U=(\cmpl{1},\dots,\cmpl{\nexc})$ (Definition~\ref{def:Zframed}). It differs from $\Zcan(\seif)$ by an explicit phase (Theorem~\ref{prop:canop}(2)).

\begin{mainthm}[Gluing]\label{thm:introC}
Let $\charge$ be admissible for $\seif$, and let $Y_1,\dots,Y_r$ be the pieces of $\seif$ cut along the vertical tori over finitely many disjoint embedded circles in the base that avoid the points of all pairs of $\seif$, those of order $1$ included. Then
\[
\Zcan^U(\seif)=e^{i\pi\sgn(\eulernumber(\seif))/4}\,\big\langle\psi_{Y_1}\cdots\psi_{Y_r}\big\rangle.
\]
Here the vector $\psi_Y$ of a piece $Y$ over a surface $\base'$ is a function on $\partial\quadI$, which can have poles on the imaginary half-axis. It is the product of a constant, the operators of the pairs of $Y$ in the framing $U$, and the power of $2\sinh\pi x$ on the real half-axis and of $2\sin\pi\transl$ on the imaginary half-axis whose exponent is the Euler characteristic $\eulerchar(\base')$ (Definition~\ref{def:piecevector}). The spectral trace $\langle\cdot\rangle$ is $|\khat|$ times the sum of the finite parts of the integrals over the two half-axes, each taken as the limit along the vertical line through $\coup$, from the side on which its Gaussian decays (Definition~\ref{def:spectraltrace}).
\end{mainthm}
\begin{proof}
This is Theorem~\ref{thm:gluing}, with the discs about the points of the pairs chosen disjoint from the circles.
\end{proof}

The trace is the same for every number of circles. In this sense $\Zcan(\seif)$ is a phase times the value of a two-dimensional topological field theory on the base orbifold. By this we mean a commutative algebra of functions of the label $x\in\partial\quadI$ with a trace that is defined on some of its elements (Definition~\ref{rem:frobenius}). Each piece of $\seif$ over a part of the base gives an element of the algebra, gluing is multiplication, and the Seifert data are local operators. The two-dimensional theory has no space of states on a circle, and we do not claim a three-dimensional topological field theory. On a fixed fibration the rotation angle of the connection over a circle that separates the base is a real number (Remark~\ref{rem:fixedfibration}). Formally, the canonical quantization then gives a Hilbert space for the circle, which is not part of the two-dimensional theory. When the Casimir is replaced by its one-loop value, this is the space of the square-integrable functions on $\partial\quadI$ for the measure $|\khat|\,|dx|$ (Proposition~\ref{prop:circlestates}). The vectors $\psi_Y$ do not lie in it, and the trace is not its inner product. The gluing law is weaker than that of a three-dimensional theory, since its tori are unions of fibres and are glued with the fibres matched (Section~\ref{sec:tqftproved}).

The torus has a Hilbert space with the unitary representation $\rhocont$ (Proposition~\ref{prop:mcgrep}). The operator of $\modS$ is defined there and is not derived from the reduction of Section~\ref{sec:reduction}. Apart from lens spaces at $\khat<0$, no theorem of this paper expresses the trace through this Hilbert space (Section~\ref{sec:tqftproved}). To a label on the imaginary half-axis belong a lowest-weight and a highest-weight module of the $\SL$ current algebra at level $\kbare=\charge/6$. Let $\khat<0$. The sum of the meromorphic continuations of their characters is a function of the modulus $\sigma$ of the torus and of the variable $z$ dual to the eigenvalue of the zero mode $J^3_0$ of the Cartan current. As functions of the label $\transl$ these sums transform under $(\sigma,z)\mapsto(\sigma+1,z)$ by the operator $\rhocont(\modT)$, and under $(\sigma,z)\mapsto(-1/\sigma,z/\sigma)$ by the integral operator $\rhocont(\modS)$ times $e^{-i\pi\kbare z^2/2\sigma}$ (Propositions~\ref{prop:statescharacters} and~\ref{prop:characters}).

For $\charge>1$ and $\charge\neq12$ the Hilbert space of the torus is unitarily isomorphic to a space of superpositions of characters of unitary Virasoro modules. The label at which the one-loop Casimir $\khat x^2/4$ has the value $E>0$ corresponds to the Verma module of central charge $\charge$ and lowest weight $E+(\charge-1)/24$, and $\rhocont(\modT)$ corresponds to $e^{-i\pi/6}$ times the translation $\sigma\mapsto\sigma+1$ (Theorem~\ref{thm:torusvirasoro}). The inner product on the superpositions is that of the states on a circle when each character is multiplied by the Dedekind function $\eta(\sigma)$ (Section~\ref{sec:torusvirasoro}). This factor is a choice and is not derived from the path integral. No nonzero bounded operator from the Hilbert space of the torus to the space of superpositions intertwines $\rhocont(\modT)$ and $\rhocont(\modS)$ with the substitutions $\sigma\mapsto\sigma+1$ and $\sigma\mapsto-1/\sigma$, even after multiplication by constants of modulus $1$ (Theorem~\ref{thm:nointertwiner}). For $\charge>1$ the irreducible unitary modules with lowest weight in $\frac\charge{24}+\Z$ define D-branes of the gerbe, for the fields whose parallel transport around each boundary circle is conjugate to a rotation (Definition~\ref{def:gerbemodule}, Proposition~\ref{prop:unitarymodules}), as the representations of the centrally extended loop group do for the lifting gerbe of a loop group \cite[\S5.4]{Mickler2018}.

\subsection{Classical solutions and flat \texorpdfstring{$\mathrm{SU}(2)$}{SU(2)}-connections}\label{sec:introbrieskorn}

Let $\seif=\brieskorn(\seifa_1,\seifa_2,\seifa_3)$ be a Brieskorn sphere with pairwise coprime $\seifa_j\ge2$, oriented as a link. The points $x=iN$ at which the integrand has a nonzero residue fall into finitely many groups, one for each irreducible flat $\SLC$-connection on $\seif$ modulo gauge transformations (Definition~\ref{def:residuegroup}, Proposition~\ref{prop:residueflat}). Two points $iN$ and $iN'$ belong to the same group when $N'\equiv\pm N\pmod{2\seifa_j}$ for $j=1,2,3$, with a sign that may depend on $j$. The connection of the group has the holonomy $(-1)^NI$ along the regular fibre and a holonomy with the eigenvalues $e^{\pm i\pi N/\seifa_j}$ along the $j$-th exceptional fibre. Each of these connections is conjugate either into $\mathrm{SU}(2)$ or into $\SL$. In the second case it is the Drinfeld--Sokolov image of a classical solution, modulo conjugation by $\diag(1,-1)$ \PI{8.7}. The Drinfeld--Sokolov images of the classical solutions are the same connections at every $\charge\neq0$. At $\charge=0$ the phrase ``Drinfeld--Sokolov image of a classical solution'' means one of these connections (Section~\ref{sec:decoupling}).

\begin{mainthm}[Classical solutions at integer level]\label{thm:introD}
Let $\seif=\brieskorn(\seifa_1,\seifa_2,\seifa_3)$, oriented as a link, let $\khat=(\charge-12)/6$ be a nonzero integer, and consider the residues of $\densX\seif(x)\,e^{i\pi x^2/\coup}$ at the points $x=iN$, $N\ge1$.
\begin{enumerate}
\item The residues in the group of the Drinfeld--Sokolov image of a classical solution (Definition~\ref{def:residuegroup}, Proposition~\ref{prop:residueflat}) have regularized sum zero (Definition~\ref{def:zeta}).
\item The residues in the group of an irreducible flat $\mathrm{SU}(2)$-connection have as their regularized sum $2$ or $-2$ times the residue at any one point of the group. In particular the sum is not zero.
\end{enumerate}
\end{mainthm}
\begin{proof}
This is Theorem~\ref{thm:decoupling} with Proposition~\ref{prop:residueflat}(1). At integer $\khat$ the Gaussian has the same value at all points of a group, and the residues of the density at two points of a group agree or differ by a sign (Lemma~\ref{lem:crtgroup}(1)).
\end{proof}

For $\brieskorn(2,3,7)$ the fibre operators give the resurgence data that Gukov, Mari\~no and Putrov \cite[\S3.5]{GMP} found for the $\mathrm{SU}(2)$ Chern--Simons partition function. The product of $(2\sinh\pi x)^2$ and the operators of the three exceptional fibres is a constant times a Gaussian times the density of $\brieskorn(2,3,7)$ in Section~\ref{sec:introlabels}. This density is the function that governs the Borel transform of the perturbative expansion around the trivial connection. The Gaussian at the pole $x=iN$ is $e^{2\pi i\khat S}$ with $S=-N^2/168$, which modulo $1$ is the Chern--Simons invariant of the connection of the group. Gukov, Mari\~no and Putrov call this number the instanton action of the pole. In the variable $z=\pi x/42$ the residues agree with those of their \S3.5 (Proposition~\ref{prop:gmp237}(2)). The coefficient of the term of a flat connection in their decomposition is its transseries parameter. It is $1$ for the two irreducible flat $\mathrm{SU}(2)$-connections and $0$ for the flat $\SL$-connection (Proposition~\ref{prop:gmp237}). The latter is the Drinfeld--Sokolov image of the \emph{Fuchsian solution}, the classical solution given by the hyperbolic structure of the base, which for $\brieskorn(2,3,7)$ is the only classical solution modulo gauge transformations \PI{8.9(1)}.

For the next theorem, let $\WRT{K-2}$ be the $\mathrm{SU}(2)$ invariant at level $K-2$ in the normalization of Definition~\ref{def:compactlevels}, with $\WRT{-1}=0$ and $\WRT{0}=1$ by convention, and let the rational number $\dphase\seif$ be the Dedekind phase of Definition~\ref{def:phiX}. For an irreducible flat $\mathrm{SU}(2)$-connection $\alpha$ on $\seif$ let $\tors(\alpha)$ be its Reidemeister torsion in the adjoint representation, $\CS(\alpha)$ its Chern--Simons invariant modulo $1$, and $\epsilon_\alpha\in\{1,-1\}$ the sign of the real number $\pi i$ times the regularized sum of the residues of the density in the group of $\alpha$ (Section~\ref{sec:brieskornfinite}).

\begin{mainthm}[Brieskorn spheres at $\charge=12\mp6K$]\label{thm:introE}
Let $\seif=\brieskorn(\seifa_1,\seifa_2,\seifa_3)$, oriented as a link, and let $K$ be a positive integer. Then
\begin{align*}
\Zcan(\seif)&=\sqrt2\,\WRT{K-2}(-\seif)-e^{i\pi\dphase\seif/2K}\sum_\alpha\epsilon_\alpha\,\tfrac12\tors(\alpha)^{1/2}e^{-2\pi iK\,\CS(\alpha)}&&(\charge=12-6K),\\
\Zcan(\seif)&=\sqrt2\,\WRT{K-2}(\seif)-e^{-i\pi\dphase\seif/2K}\sum_\alpha\epsilon_\alpha\,\tfrac12\tors(\alpha)^{1/2}e^{2\pi iK\,\CS(\alpha)}&&(\charge=12+6K),
\end{align*}
where $\alpha$ runs over the irreducible flat $\mathrm{SU}(2)$-connections on $\seif$ modulo gauge transformations. The first term is the elliptic part of $\Zcan(\seif)$ (Definition~\ref{def:Z}), and the second is the exceptional part.
\end{mainthm}
\begin{proof}
This is Theorem~\ref{thm:brieskornfinite}.
\end{proof}

The requirements listed in Table~\ref{tab:choices} do not determine the coefficient of the second term. If $t\,i\,\cR_\seif(\coup)$ with a real number $t$ is added to the sum of the elliptic and the hyperbolic sector, these requirements remain satisfied, and the second term is multiplied by $1+t/\pi$ at both central charges. Definition~\ref{def:sectors} uses $t=0$. For $t\neq0$ a real point mass at each pole $x=iN$ is added to the finite part. The modulus of $\cNorm_\seif$ is given by one formula for all fibrations, which is chosen by comparison with the $\mathrm{SU}(2)$ invariants at the compact levels $\charge=12-6K$, $K\ge3$ (Remark~\ref{rem:normalization}).

At a general rational $\charge\neq12$ the two parts of $\Zcan(\seif)$ are given by explicit factors and coefficients that depend on two roots of unity. The elliptic part is $\Zcan(S^3)$ times the Witten--Reshetikhin--Turaev invariant of $-\seif$ at $e^{-2\pi i/\khat}$, normalized to $1$ on $S^3$ (Theorem~\ref{thm:rationalc}). The exceptional part is a sum over the irreducible flat $\SLC$-connections, and its coefficients depend on $e^{2\pi i\khat}$. When $\khat$ is not an integer, the terms of the classical solutions need not vanish (Proposition~\ref{prop:excrational}).

Theorem~\ref{thm:introD} does not extend unchanged to four exceptional fibres or to other Seifert fibrations. With four exceptional fibres one group can contain classical solutions together with $\mathrm{SU}(2)$-connections (Remark~\ref{rem:fourrational}). Example~\ref{ex:torsion5}(5) is a Seifert fibration with $|H_1(\seif)|=5$ for which the analogue of Theorem~\ref{thm:introD} fails.

\subsection{The central example: \texorpdfstring{$\brieskorn(2,3,7)$}{Sigma(2,3,7)}}\label{sec:introgmp}

The central example of this paper is $\brieskorn(2,3,7)$, oriented as a link, which Gukov, Mari\~no and Putrov treat in \cite[\S3.5]{GMP}. Let $\charge\neq12$ be rational, let $\khat=(\charge-12)/6$ be the one-loop level, and let $J_{\brieskorn(2,3,7)}$ be the Witten--Reshetikhin--Turaev invariant, normalized to $1$ on $S^3$, as a function on the roots of unity. Then
\begin{align*}
\Zcan(\brieskorn(2,3,7))={}&\frac{2\sin(\pi/|\khat|)}{\sqrt{|\khat|}}\,J_{\brieskorn(2,3,7)}(e^{2\pi i/\khat})
-\sqrt{\tfrac27}\;e^{\frac{83\pi i}{84\khat}}\Big(\sin\tfrac\pi7\,e^{-\frac{\pi i\khat}{84}}\,B_{(1,1,1)}(\tilde q)\\
&+\sin\tfrac{2\pi}7\,e^{-\frac{25\pi i\khat}{84}}\big(1+B_{(1,1,2)}(\tilde q)\big)+\sin\tfrac{3\pi}7\,e^{-\frac{121\pi i\khat}{84}}\big(1+B_{(1,1,3)}(\tilde q)\big)\Big),
\end{align*}
where $J_{\brieskorn(2,3,7)}$ and the functions $B_\ell$ of the root of unity $\tilde q=e^{2\pi i\khat}$ are explicit finite sums (Proposition~\ref{prop:explicit237}). The index $\ell=(\ell_1,\ell_2,\ell_3)$ is the minimal triple of a group of residues, the group of the integer $N_\ell=42\big(1-\frac{\ell_1}2-\frac{\ell_2}3-\frac{\ell_3}7\big)$ (Definition~\ref{def:labels}). For $(1,1,1)$, $(1,1,2)$ and $(1,1,3)$ this integer is $1$, $-5$ and $-11$, and its squares $1$, $25$ and $121$ are in the exponents. The summand $1$ in $1+B_\ell$ is present exactly when $\frac{\ell_1}2+\frac{\ell_2}3+\frac{\ell_3}7>1$. The number $\frac{83}{84}$ is $-\frac12$ times the Dedekind phase $-\frac{83}{42}$ of $\brieskorn(2,3,7)$ (Definition~\ref{def:phiX}). The number $J_{\brieskorn(2,3,7)}(e^{2\pi i/\khat})$ is the value at $e^{-2\pi i/\khat}$ of the invariant of $-\brieskorn(2,3,7)$ in the same normalization, as in Theorem~\ref{thm:rationalc}. The three terms in the bracket belong to the flat $\SL$-connection, which is the Drinfeld--Sokolov image of the Fuchsian solution, and to the two irreducible flat $\mathrm{SU}(2)$-connections. The coefficients $B_{(1,1,1)}$, $1+B_{(1,1,2)}$ and $1+B_{(1,1,3)}$ are $0$, $1$, $1$ at integer $\khat$ and $-2$, $1$, $-1$ at half-integer $\khat$. The same proposition gives the partition function of $\brieskorn(2,3,5)$.

Let $\charge=12+6K$ with $K\ge2$, so that $\khat=K$. The first summand of the formula is then $\sqrt2$ times the $\mathrm{SU}(2)$ invariant of $\brieskorn(2,3,7)$ at level $K-2$. Gukov, Mari\~no and Putrov decompose this invariant into a term of the trivial connection and one term for each of the three irreducible connections. The coefficient of a term, its transseries parameter, is $1$ for the trivial connection and for the two $\mathrm{SU}(2)$-connections, and $0$ for the $\SL$-connection. In $\Zcan(\brieskorn(2,3,7))/\sqrt2$ the parameter of the trivial connection is again $1$ and that of the $\SL$-connection is $0$, while each of the two $\mathrm{SU}(2)$-connections has the parameter $\frac{1+i}2$ (Remark~\ref{rem:gmpcompare}). The value $\frac{1+i}2$ belongs to the choice of the finite part described after Theorem~\ref{thm:introE}.

\subsection{Borel sums and theta functions}\label{sec:introborel}

Let $\seif$ be a Seifert fibred homology sphere with at least three exceptional fibres, oriented as a link, and let $\charge\neq12$ be rational. For $\operatorname{Im}\coup<0$ the substitution $u=x^2$ writes the hyperbolic sector as the Laplace integral $\int_0^\infty B_\seif(u)\,e^{i\pi u/\coup}\,du$ of the function $B_\seif(u)=\densX\seif(u^{1/2})/2u^{1/2}$, which is the Borel transform of its asymptotic expansion as $\coup\to0$. The poles of $B_\seif$ lie at points $u=-N^2$ with $N\ge1$ an integer. For $\operatorname{Im}\coup>0$ the two lateral Borel sums $\borelsum{-}{\seif}$ and $\borelsum{+}{\seif}$ are the Laplace integrals along the rays $\arg u=\pi-0$ and $\arg u=\pi+0$ on the two sides of these poles, with $u^{1/2}$ continued from $u>0$ through the upper half-plane. At the coupling $\coup$ of $\charge$, which is real, they are the limits of the values at $\coup+i\eta$ as $\eta\downarrow0$. Their average, the median, is $-i$ times the elliptic sector, and $\borelsum{-}{\seif}-\borelsum{+}{\seif}$ is $2\pi i$ times the exceptional sector. The hyperbolic sector is $\borelsum{-}{\seif}$ at $\khat>0$ and $-\borelsum{+}{\seif}$ at $\khat<0$ (Theorem~\ref{thm:borelseifert}).

For a circle bundle over a surface of genus $\genus\ge2$, at an admissible coupling $\coup>0$, the three sectors are, with constant factors, the integrals of one differential form along the three sides of the ideal triangle in the upper half-plane with the vertices $\coup$, $0$ and $i\infty$. The form is $\theta_3(w)\,dw$, with $\theta_3(w)=\sum_{n\in\Z}e^{i\pi wn^2}$, times a finite sum of half-integral powers of $w-\coup$ (Theorem~\ref{thm:triangle}). Let $\tilde{\mathfrak Z}^{\mathrm{ell}}(z;\coup)$ and $\tilde{\mathfrak Z}^{\mathrm{exc}}(z;\coup)$ be the generating functions of the elliptic and of the exceptional sectors over the genera $\genus\ge2$, in the normalization of Theorem~\ref{thm:genus}(5), with $z$ the generating variable. For admissible $\coup>0$, as an identity of power series in $z$,
\[
\tilde{\mathfrak Z}^{\mathrm{exc}}(z;\coup)=(i\coup)^{-1/2}e^{-i\pi z^2/\coup}\,\tilde{\mathfrak Z}^{\mathrm{ell}}(z/\coup;-1/\coup).
\]
The factor is that of a Jacobi form of weight $\frac12$ and index $\frac12$ under $(z,\coup)\mapsto(z/\coup,-1/\coup)$. The identity relates two different functions, and it is proved only at admissible $\coup$. We state no law under translations of $z$. For $\coup<0$, with the principal branch of $(i\coup)^{-1/2}$, the right side has the opposite sign.

\subsection{Relation to other work}\label{sec:introrelated}

The theory of this paper is not $\SL$ Chern--Simons theory. The exponentials of the two actions agree under the Drinfeld--Sokolov map \PI{7.17}, but the fields and the gauge groups differ, and Chern--Simons theory identifies the labels $\transl$ and $\transl+2$. The theory of this paper is also not the Virasoro TQFT of Collier, Eberhardt and Zhang \cite{CollierEberhardtZhang}. For $\khat>0$ and the Liouville coupling $b_{\mathrm L}=\khat^{-1/2}$ the central charge $1+6(b_{\mathrm L}+b_{\mathrm L}^{-1})^2$ of that theory is invariant under $\khat\mapsto1/\khat$, and the partition function $\Zcan$ at $\charge=12+6\khat$ is not. We make no statement about three-dimensional Einstein gravity. Section~\ref{sec:threetheories} contains the comparisons.

For Seifert fibred homology spheres the density is the integrand of Lawrence and Rozansky \cite[(4.8)]{LawrenceRozansky}, and, for at least three exceptional fibres, the admissibility of every rational $\charge\neq12$ is equivalent to the first statement of a proposition of Andersen, Han, Li, Mistegård, Sauzin and Sun \cite[Prop.~4.6]{AndersenHLMSS}. Theorem~\ref{thm:introA} holds for every fibration with nonzero Euler number and every admissible rational $\charge$.

At $\charge=12-6K$, where $\khat=-K$, and at $x=in/K$, with $K\ge2$ and $1\le n\le K-1$, the operator of Theorem~\ref{thm:introB} is a constant times one term of Jeffrey's formula \cite{Jeffrey}. It differs only in its phase from one term of an operator of Closset, Kim and Willett \cite{ClossetKimWillett} (Remark~\ref{rem:ckw}). This paper adds its form in the canonical framing and its relation to the vacuum vector for $\khat<0$. The genus enters Theorem~\ref{thm:introC} as in two-dimensional Yang--Mills theory \cite{Witten2dYM}, where one trace is also used for every number of cuts. The characters on the torus are, at generic spin, those of Petropoulos \cite{Petropoulos} and of Kato and Satoh \cite{KatoSatoh} for the $\SL$ Wess--Zumino--Witten model.

In Theorem~\ref{thm:introD}, the criterion for a nonzero sum is due to Hikami \cite[(4.10) in the proof of Prop.~5]{HikamiBrieskorn}, who also states that the triples of integers $(\ell_1,\ell_2,\ell_3)$ with $0<\ell_j<\seifa_j$ that label the groups, four for each group (text after Definition~\ref{def:labels}), and satisfy the criterion correspond to the irreducible flat $\mathrm{SU}(2)$-connections \cite[text after Thm.~6]{HikamiBrieskorn}. For all Seifert fibred homology spheres, Andersen, Han, Li, Mistegård, Sauzin and Sun \cite[(5.45), Prop.~5.6, Cor.~B.18]{AndersenHLMSS} proved, as a step of their proof of Witten's asymptotic expansion conjecture, that the terms whose indices do not belong to irreducible flat $\mathrm{SU}(2)$-connections vanish (Remark~\ref{rem:decouplinglit}). That the connections with sum zero are conjugate into $\SL$ follows from Kitano and Yamaguchi \cite[Thm.~1.1]{KitanoYamaguchi}. For $\brieskorn(2,3,7)$, Gukov, Mari\~no and Putrov \cite{GMP} showed that the residues of the flat $\SL$-connection sum to zero. For all Brieskorn spheres with three exceptional fibres, Cheng, Chun, Ferrari, Gukov and Harrison \cite[\S4.3]{CCFGH} predicted that the Chern--Simons invariants for which the sum of the residues is not zero are those of the irreducible flat $\mathrm{SU}(2)$-connections. The prediction is a statement on Chern--Simons invariants, while Hikami's criterion and Theorem~\ref{thm:introD} are statements on each connection, also when two connections have the same invariant (Remark~\ref{rem:decouplinglit}). This paper gives one proof for all orders $(\seifa_1,\seifa_2,\seifa_3)$, and it identifies the groups with sum zero with the classical solutions of Perret gravity.

For $K\ge3$ both terms of Theorem~\ref{thm:introE} are formed from data of $\mathrm{SU}(2)$ Chern--Simons theory, and the analytic results used for them are results on that theory. The formula for the first term is proved from Jeffrey's formula. Lawrence and Zagier \cite{LZ}, Hikami \cite{HikamiBrieskorn}, and Andersen, Han, Li, Mistegård, Sauzin and Sun \cite{AndersenHLMSS} proved the corresponding identities earlier (Remark~\ref{rem:brieskorncontent}). The torsion in the second term is that of Freed \cite{Freed92} and Rozansky \cite{Rozansky95}. This paper adds that the two terms are the elliptic and the exceptional part of one partition function, with the constants of Definition~\ref{def:Z}. At rational $\charge$, $\Zcan(\seif)$ consists of the terms of a decomposition that Putrov and Singh \cite[Thm.~1]{PutrovSingh} prove as an asymptotic expansion, for $\khat=r/s$ with $r\ge3$ odd and $s\equiv1\pmod4$ (Remark~\ref{rem:putrovsingh}). The relation of the Borel sums to the results of Gukov, Mari\~no and Putrov \cite{GMP} and of Andersen and Mistegård \cite{AndersenMistegard} is in Remark~\ref{rem:borelseifert}.

The statement of Section~\ref{sec:introborel} on the median is a theorem of Andersen and Mistegård \cite[Thm.~3]{AndersenMistegard} (Remark~\ref{rem:borelseifert}). The transformation law at genus two (Theorem~\ref{thm:g2}) is known from Rolen and Schneider \cite{RolenSchneider} and from Han, Li, Sauzin and Sun \cite{HanLiSauzinSun} (Remark~\ref{rem:g2qmf}). This paper adds the triangle for every Seifert fibration with nonzero Euler number and every admissible rational $\coup>0$. The three sectors are, with constant factors, the integrals of one form along the three sides of the triangle, where an explicit finite sum is first subtracted from the elliptic and from the hyperbolic sector (Theorem~\ref{thm:striangle}). This paper also adds the transformation law at every genus $\genus\ge2$ with its generating function (Corollary~\ref{cor:smatrix}, Theorem~\ref{thm:genus}).

\subsection{Conventions and organization}\label{sec:introconventions}

The conventions for orientations, Seifert invariants and framings are those of Paper~I. Results of Paper~I are cited by number, and Theorems~\ref{thm:introA} to~\ref{thm:introE} are those of this paper. A fraction $r/s$ in lowest terms is a value of the one-loop level $\khat$ in some statements and a value of the coupling $\coup$ in others, and each statement says which.

Section~\ref{sec:reduction} contains the formal reduction and the choices. Section~\ref{sec:Z} defines the partition function, and Section~\ref{sec:evaluation} evaluates it. Section~\ref{sec:tqft} treats the two-dimensional theory on the base, and Section~\ref{sec:states} the states on the torus and their relation to modules of the current algebra and the Virasoro algebra. Sections~\ref{sec:elliptic} and~\ref{sec:exceptional} compare the elliptic and the exceptional part with $\mathrm{SU}(2)$ Chern--Simons theory and with the classical solutions, and Section~\ref{sec:gmpexample} contains the central example. Section~\ref{sec:borel} treats Borel sums and modularity. Section~\ref{sec:related} compares the theory with other work and lists open problems. Sections~\ref{sec:checkpoint1}, \ref{sec:checkpoint2}, \ref{sec:checkpoint3} and~\ref{sec:checkpoint4} compute examples.

\subsection{Acknowledgements \& AI usage}

The approach of this paper and of Paper~I comes from Chapter~2 of the author's doctoral thesis \cite{MicklerThesis}. That chapter is published as \cite{Mickler2018}. The thesis was written at Northeastern University under the supervision of Chris Beasley. The aim of the project is the lifting gerbe for the group $LG\rtimes\Diff$, where $LG$ is the loop group of a compact Lie group $G$. This gerbe extends the gerbe for $LG\rtimes S^1$ in the thesis, and it should couple Chern--Simons theory with group $G$ to Perret gravity. Paper~I and this paper treat the case of $\Diff$ alone, and a follow-up paper will treat the whole group. For the quantum theory, the author expected a two-dimensional topological field theory on the base of the Seifert fibration, with a local operator for each exceptional fibre, and directed the AI to look for it. The outcome is Theorems~\ref{thm:introB} and~\ref{thm:introC}.

The author is grateful to Michael Murray for introducing him to bundle gerbes, and to Mathai Varghese, Chris Beasley, Pedram Hekmati, David Roberts and Ray Vozzo for many helpful conversations about gerbes and topological field theories.

The present text was written from August 2026 on. It is primarily AI-generated, under the direction of the author. The quantization was guided by the author, but it is largely a product of Claude Opus~5.5 and~5.6 (Anthropic), which also wrote most of the text and of the proofs. Claude Opus~4.8 and~5 were used at earlier stages of the project. Claude Fable~5.1 and~5.2 (Anthropic) and GPT-6.3 Astra (OpenAI) were used to review drafts. The author has checked Theorem~\ref{thm:introC}. The author understands Theorems~\ref{thm:introA}, \ref{thm:introB}, \ref{thm:introD} and~\ref{thm:introE} in part, and has not checked them completely. The other results have been checked by AI systems only.

%% file: paper2/figs/fig_sectors.tex
\begin{tikzpicture}[>=Stealth,font=\small]
\def\d{1.25}%
\fill[gray!10] (0,0) rectangle (5.2,4.4);
\node[gray!55!black] at (4.6,3.9) {$\quadI$};
\draw[line width=2pt,blue!65!black] (0,0)--(5.2,0);
\draw[line width=2pt,red!65!black] (0,0)--(0,4.4);
\draw[->] (5.2,0)--(5.8,0) node[right] {$\operatorname{Re}x$};
\draw[->] (0,4.4)--(0,5.0) node[above] {$\operatorname{Im}x=\transl$};
\foreach \N in {1,2,3}{
  \fill[white,draw=black,line width=0.8pt] (0,\d*\N) circle (3.2pt);
  \node[right=5pt] at (0,\d*\N) {$x=\ifnum\N=1 i\else\N i\fi$};
}
\fill (0,0) circle (1.8pt);
\node[below left=1pt] at (0,0) {$0$};
\node[align=center,blue!65!black,anchor=north] at (2.9,-0.25)
  {hyperbolic sector $\cH_\seif$:\\ integral over $x>0$};
\node[align=center,red!65!black,anchor=east] at (-0.55,0.62)
  {elliptic sector $\cE_\seif$:\\ finite part of the integral over $x=i\transl$};
\node[align=center,anchor=east] at (-0.55,2.5)
  {exceptional sector $\cR_\seif$:\\ regularized sum of the residues\\ at $x=iN$, $N\ge1$};
\end{tikzpicture}

%% file: paper2/s2_reduction.tex
\section{Reduction along the fibres}\label{sec:reduction}

This section reduces the path integral of the Virasoro gerbe over a Seifert fibration $\seif$ to a single integral over the spectral parameter, in four steps, and it lists the choices that enter. The reduction is formal and assumes $\charge\neq0$. Section~\ref{sec:Z} defines $\Zcan(\seif)$, also at $\charge=0$, where the reduction does not apply.

We use the notation of \cite{PaperI}. A field $(\conn,\proj)\in\fields$ consists of a connection $\conn$ on the frame bundle $\frameQ$ of the fibres and a fibrewise projective structure $\proj$ \PI{4.13(1)}, whose value in a frame lies in the space $\cP$ of projective structures on $S^1$ \PI{3.7(1)}. The gauge group is $\Aut(\frameQ)$, the action is $\PerretAction$ \PI{4.13(3)}, and $\lam=\charge/12$. For $N\ge1$, $\HN_N$ is the stabilizer in $\Diff$ of the constant $\projN{N}=-\frac\lam2N^2$ \PI{3.17}. The Drinfeld--Sokolov map $\DSmap$ sends fields to $\SL$-connections on $\seif$ \PI{7.4}. Rotation frames are the frames of a fixed reduction of $\frameQ$ to the group of the rotations $\rot_u(\theta)=\theta+u$, and $\avg_\theta$ is the average over $\theta$ \PI{4.7}.

\subsection{The weight}\label{sec:weight}

This subsection fixes the weight of the path integral, the levels $\kbare$ and $\khat$ as functions of the central charge, and the $\mathrm{SU}(2)$ level as a function of an integer $K$. The weight of the path integral is $e^{i\PerretAction/\hbar}$. The action is a real number, not a number modulo $2\pi$, and it is invariant under the whole group $\Aut(\frameQ)$ \PI{4.13(3)}, so there is no quantization condition on $\charge$.

\begin{proposition}[Scaling]\label{prop:scaling}
Let $\PerretAction_\charge$ be the action at central charge $\charge\neq0$ and $\lam=\charge/12$. The map $\proj\mapsto\proj/\lam=-2\hillpot_\proj$, with $\hillpot_\proj$ the Hill potential \PI{3.7(4)}, from $\cP$ to the level-one functionals at $\charge=12$ is $\Diff$-equivariant, and $\PerretAction_\charge(\conn,\proj)=\lam\,\PerretAction_{12}(\conn,\proj/\lam)$. As a function of $\conn$ and $\proj/\lam$, the weight $e^{i\PerretAction_\charge/\hbar}$ depends on $\charge$ and $\hbar$ only through $\charge/\hbar$.
\end{proposition}
\begin{proof}
By the Schwarzian law \PI{3.7(2)(d)}, $(\proj\cdot\diffeo)/\lam=\diffeo^*(\proj/\lam)-\Schw(\diffeo)$ for $\diffeo\in\Diff$ with the Schwarzian derivative $\Schw(\diffeo)$, which is the Schwarzian law at $\charge=12$, where $\lam=1$. So $\proj\mapsto\proj/\lam$ is $\Diff$-equivariant, and it maps the fields at $\charge$ to the fields at $\charge=12$, compatibly with the gauge actions. By \PI{4.15}, $\PerretAction_\charge(\conn,\proj)=\int_\base\big(\pair{\proj}{\curv}+\frac12\GFc(\conn\wedge\conn)\big)$, where the curvature $\curv$ does not depend on $\charge$ and the Gelfand--Fuks cocycle at $\charge$ is $\lam$ times that at $\charge=12$ \PI{3.5(1)}. Hence $\PerretAction_\charge(\conn,\proj)=\lam\,\PerretAction_{12}(\conn,\proj/\lam)$, and $e^{i\PerretAction_\charge/\hbar}=e^{i(\charge/12\hbar)\PerretAction_{12}(\conn,\proj/\lam)}$.
\end{proof}

In the rest of the paper $\hbar=1$.

\begin{definition}[The one-loop level]\label{def:khat}
The \emph{bare level} is $\kbare=2\lam=\charge/6$, the level of Witten's weight $e^{i\PerretAction}=\exp\big(\frac{i\kbare}{4\pi}\CS\circ\DSmap\big)$ \PI{7.17}. In Sections~\ref{sec:reduction} and~\ref{sec:Z}, $\CS(A)=\int_\seif\Tr\big(A\wedge dA+\frac23A\wedge A\wedge A\big)$ \PI{7.1(2)}. The invariant $\CS(\alpha)$ of Theorem~\ref{thm:introE} is this number divided by $8\pi^2$, modulo $1$. The \emph{one-loop level} is $\khat=\kbare-2=(\charge-12)/6$.
\end{definition}

\begin{definition}[The $\mathrm{SU}(2)$ level]\label{def:ksu}
Throughout, $K$ is a positive integer and $\ksu:=K-2$. For $K\ge3$, $\ksu$ is a level of $\mathrm{SU}(2)$ Chern--Simons theory, and $K=\ksu+2$ is this level with the one-loop shift $+2$ of $\mathrm{SU}(2)$. The level $\ksu$ is not a function of $\charge$ and it is not the bare level $\kbare=\charge/6$. The table gives the bare level and the one-loop level at the two central charges with $|\khat|=K$.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{lll}\toprule
central charge & bare level $\kbare=\charge/6$ & one-loop level $\khat=\kbare-2$\\\midrule
$\charge=12-6K$ & $-\ksu$ & $-K$\\
$\charge=12+6K$ & $\ksu+4$ & $K$\\\bottomrule
\end{tabular}
\end{center}
The \emph{compact levels} are the central charges $\charge=12-6K=-6\ksu$ with $K\ge3$. For $K\ge2$ let $\rho_{\ksu}$ be the representation of $\SLZ$ on the conformal blocks of the torus for $\mathrm{SU}(2)$ at level $\ksu$. Its basis is labelled by the dimensions $n\in\{1,\dots,K-1\}$ of the irreducible representations of $\mathrm{SU}(2)$ that occur at this level, and
\[
\rho_{\ksu}(\modS)_{nn'}=\Big(\frac2K\Big)^{1/2}\sin\frac{\pi nn'}K,\qquad\rho_{\ksu}(\modT)_{nn'}=\delta_{nn'}T_n,\qquad T_n=e^{i\pi n^2/2K}e^{-i\pi/4}
\]
\cite[(1.7)]{FreedGompf}. Here $\modT=\big(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\big)$ and $\modS=\big(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\big)$ are the generators of $\SLZ$ of \PI{A.58(1)}, and $n$, $n'$ run from $1$ to $K-1$. The formula for $T_n$ defines $T_n$ for every integer $n$, and $T_{n+2K}=T_n$.
\end{definition}

\begin{remark}[Orientation]\label{rem:orientationformal}
Since $\PerretAction$ changes sign with the orientation of $\seif$, the formal integral $\int_{\fields/\Aut(\frameQ)}e^{i\PerretAction}$ is complex conjugated by orientation reversal. The partition function of Definition~\ref{def:Z} has the same property (Proposition~\ref{prop:orientation}).
\end{remark}

\begin{remark}[The quantum theories]\label{rem:quantumtheories}
Under $\DSmap$ the weight $e^{i\PerretAction}$ is that of $\SL$ Chern--Simons theory at the level $\kbare$ (Definition~\ref{def:khat}). The path integral of this paper is over $\fields/\Aut(\frameQ)$. That of Chern--Simons theory is over $\Conn(\seif)/\Map(\seif,\SL)$ or $\Conn(\seif)/\Gext$, where $\Conn(\seif)$ is the space of $\sltwo$-valued $1$-forms on $\seif$ and $\Gext$ is generated by $\Map(\seif,\SL)$ and the vertical diffeomorphisms \PI{7.1}. The measures are defined by different gauge groups, so relations between the partition functions are not formal consequences of $\DSmap$. Those used in this paper are proved where they are stated. The number $\khat=\kbare-2$ is the denominator in the Sugawara construction for the $\sltwo$ current algebra at level $\kbare$ \cite[(63)]{MaldacenaOoguri}.
\end{remark}

\subsection{The reduction in four steps}\label{sec:steps}

This subsection defines the label $x$ of a fibre and reduces the path integral, formally, to one integral over $x$ (Remark~\ref{rem:steps}). Distinct constants lie in distinct orbits of $\Diff$ \PI{3.2(1)}. If the orbit of a fibre projective structure contains a constant, this constant is therefore gauge invariant. It is $\frac\lam2x^2$ for exactly one $x\in\partial\quadI$, the label of the fibre. The orbits that contain no constant are described in \PI{3.2(4)}. The lifted monodromy gives the geometric meaning of $x$. For $x>0$ the monodromy is hyperbolic with trace $2\cosh\pi x$, for $x=0$ it is parabolic with trace $2$, and for $x=i\transl$ with $\transl>0$ the lifted monodromy is the translation $\rtil_{\pi\transl}$ \PI{3.2(2), (3), 3.22(2)}. The label $\transl$ is not periodic: the values $\transl$ and $\transl+2$ give the same rotation in $\SL$ and different conjugacy classes in the universal cover $\Gcov$.

\begin{definition}[Spectral parameter]\label{def:spectral}
Let $\proj\in\cP$ lie in the orbit of a constant \PI{3.18(2)}. Its \emph{spectral parameter}, or \emph{label}, is $x=(2\casimir(\proj)/\lam)^{1/2}$, with the principal branch, where the Casimir $\casimir(\proj)$ is the constant in the orbit \PI{3.20}. It is a point of $\partial\quadI=[0,\infty)\cup i[0,\infty)$, the boundary of the first quadrant $\quadI$ \PI{Fig.~1}. The \emph{exceptional points} are $x=iN$, $N\ge1$, where $\proj$ lies in the orbit of $\projN{N}$ and the stabilizer is conjugate to $\HN_N$. The \emph{one-loop Casimir} is $\hat\casimir=\frac\khat4x^2$, the Casimir $\casimir=\frac\lam2x^2$ with $\lam$ replaced by $\lam-1=\khat/2$.
\end{definition}

\begin{remark}[The reduction]\label{rem:steps}
The path integral over $(\conn,\proj)$ modulo $\Aut(\frameQ)$ reduces formally to one integral in four steps.
\begin{enumerate}
\item \emph{Gauge fixing.} Make $\proj$ constant on each fibre, $\proj=\projconst(z)$ for $z$ in the base. Over $z$ this is possible exactly when the orbit of $\proj(z)$ contains a constant \PI{3.2}. The constant has the spectral parameter $x$ of Definition~\ref{def:spectral}. For $\eulernumber(\seif)\neq0$ and under the hypothesis of Remark~\ref{rem:typec}, the fields for which this is not possible over some $z$ contribute only at the exceptional points.
\item \emph{Ghosts.} The gauge fixing has the Faddeev--Popov determinant $\det'\coad_{\projconst}$ on the fibre modes $n\neq0$, with $\coad_\proj$ the coadjoint operator. For $x\notin i\N$ the gauge transformations that remain are the rotations of the fibres. The constant ones are given the range $0\le u<P(x)$ of the angle $u$, with the measure $du$ and the period $P(x)=4\pi/|x|$ of Definition~\ref{def:killing}. This is a choice (first row of Table~\ref{tab:choices}). The integral is divided by the volume of this range, so the integrand has the factor $1/P$. At the exceptional points $x=iN$ the stabilizer is $\HN_N$ and the determinant vanishes on the modes $n=\pm N$. There the reduction gives no value, and the finite parts at these points in Definition~\ref{def:sectors} are a choice (last row of Table~\ref{tab:choices}). The computation excludes $x=0$ and the exceptional points, and from here on $\charge\neq12$.
\item \emph{The connection.} Write $\conn=\rotpart\,\partial_\theta+\conn^\perp$, with $\rotpart$ the rotation part and $\conn^\perp$ the transverse part.

\emph{The rotation part} enters the action only through $\int_\base\projconst\,d\rotpart$ \PI{4.15, 3.5(2)(c)}. The rotations by an angle $u$ that is a real function on the base change $\rotpart$ by the exact form $-du$ \PI{4.9(3)}. Formally, with a metric on the base, their volume cancels the integral over the exact part of $\rotpart$, the integral over the coexact part imposes $d\projconst=0$, and the harmonic part gives the $2\genus$ rotation angles below. So $\projconst$ is one constant on $\seif$. The flux $-2\pi\eulernumber(\seif)$ of $\rotpart$ gives the factor $e^{-2\pi i\eulernumber(\seif)\projconst}$ of $e^{i\PerretAction}$ \PI{4.16(2)}. For a rotation part that, in the product coordinates of the presentation of $\seif$, vanishes off discs about the points of all pairs, those of order $1$ included, the flux $2\pi\seifb_j/\seifa_j$ through the disc of the pair $(\seifa_j,\seifb_j)$ \PI{A.21(2)} gives the factor $e^{i\pi\seifb_j\kbare x^2/2\seifa_j}$. The one-loop phase below replaces $\kbare$ by $\khat$, and the result is the Gaussian of the operator of this pair (Definition~\ref{def:fibreop}).

\emph{The transverse part} is Gaussian, with the Kirillov form of $\projconst$, and its determinant combines with the ghosts. On the mode $e^{in\theta}$ the eigenvalue of $\coad_{\projconst}$ is proportional to $n(n^2-\transl^2)$, $x=i\transl$, and only the modes $n\neq0$ occur. We regularize the three factors $n$, $n+\transl$ and $n-\transl$ separately. This is a choice (Remark~\ref{rem:scheme}, third row of Table~\ref{tab:choices}). With this choice the one-loop factor, the determinant of the ghosts and of the transverse part, is $|\det|\,e^{i\pi\eta/2}$ of Proposition~\ref{prop:spectral} without the two numbers $\transl$ and $-\transl$ of the mode $n=0$, which that proposition denotes by $m=0$. Its modulus is a constant depending on $\genus$ and the $\seifa_j$, times $|\sinh\pi x/\pi x|^{2-2\genus}$ from the base, times the absolute value of the ratio $\sinh(\pi x/\seifa_j)/\sinh\pi x$ of Weyl denominators for each fibre. This formula for the modulus holds for every $\transl\notin\N$, since $\sum_{k\in\Z}|\seifa k+\transl|^{-s}$ has the period $\seifa$ in $\transl$. Its phase replaces $\casimir$ by $\hat\casimir$ (Remark~\ref{rem:oneloop}), and the signs that occur when $x$ passes a point $iN$ belong to this phase (Proposition~\ref{prop:spectral}(4)). For $x>0$ the modulus and the phase are the continuations, with $\transl=-ix$, of the expressions for $0<\transl<1$.

\emph{The $2\genus$ rotation angles} of the connection around the generating circles of the base remain. The gauge group identifies angles that differ by a multiple of $2\pi$ (Proposition~\ref{prop:windings}(1), (4)). We use the range $P(x)$ in place of $2\pi$, and the integral over each angle gives one factor $P$. This is the choice in the second row of Table~\ref{tab:choices}, made so that the handle operator has the $\mathrm{SU}(2)$ values at the compact levels.
\item \emph{The result.} One integral over $\projconst\in\R$ remains, equivalently over $x\in\partial\quadI$ with $\projconst=\frac\lam2x^2$. The powers of $|x|$ in the determinant, in $1/P$, in the $2\genus$ factors $P$ and in $d\projconst=\lam x\,dx$ are $2\genus-2$, $1$, $-2\genus$ and $1$, and their sum is $0$. The integrand is proportional to the Weyl density (Proposition~\ref{prop:haar}(1)), times the $\genus$-th power of the handle operator of Table~\ref{tab:ops}, times the fibre operators (Definition~\ref{def:fibreop}), whose Gaussians multiply to $e^{-2\pi i\eulernumber(\seif)\hat\casimir}$. For $\eulernumber(\seif)\neq0$ and $\charge\neq12$ this integral is, on the real half-axis, a constant times
\[
\int_0^\infty\densX\seif(x)\,e^{i\pi x^2/\coup}\,dx,\qquad\coup=-\frac2{\eulernumber(\seif)\,\khat},
\]
with the density $\densX\seif$ of Definition~\ref{def:sectors}. The constant of proportionality is one of the choices of Table~\ref{tab:choices}. On the imaginary half-axis the integral is a constant times that of $\densX\seif(i\transl)\,e^{-i\pi\transl^2/\coup}$ over $\transl>0$. The density can have poles there, and for $\genus\ge2$ it has one at $x=0$. The reduction does not say how to integrate over them. This is fixed in Definition~\ref{def:sectors}.
\end{enumerate}
\end{remark}

\begin{remark}[The orbits without a constant representative]\label{rem:typec}
Let $\charge\neq0$ and $\eulernumber(\seif)\neq0$. Suppose that the integral over the component of the connection along the stabilizer of $\proj$ makes the conjugacy class of the lifted fibre monodromy locally constant on the base wherever that class is elliptic or hyperbolic. By \PI{7.10}, the orbit of the fibre projective structure over some point of the base contains a constant. Then every field that contributes is of one of two kinds. In the first case the fibre projective structures over all points of the base lie in one orbit, which contains a constant and is not the orbit of any $\projN{N}$. In the second case there is an $N\ge1$ such that the fibre projective structure over each point of the base lies in the orbit of $\projN{N}$ or in one of the two parabolic orbits of translation number $N$, and over some point it lies in the orbit of $\projN{N}$. The orbits without a constant representative therefore enter only at the exceptional points, where the reduction gives no value (Remark~\ref{rem:steps}(2)). Where the orbit has a constant representative, the hypothesis is the statement that the rotation part, which enters the action through $\int_\base\casimir\,d\rotpart$ \PI{4.15, 3.5(2)(c)}, forces $d\casimir=0$. For a hyperbolic class of nonzero translation number there is no constant representative, and the hypothesis is a separate assumption. Like the rest of the reduction it is formal. For $\eulernumber(\seif)=0$, \PI{7.10} does not apply (Remark~\ref{rem:euzero}).
\end{remark}

\subsection{Phase spaces of a circle and of a vertical torus}\label{sec:phasespaces}

Formally, on a fixed fibration the label $x$ has a continuous spectrum. This subsection gives the reason. Remark~\ref{rem:steps}(3) and Sections~\ref{sec:measure}, \ref{sec:states} and~\ref{sec:threetheories} use it. In step (3) the integral over the rotation part of the connection leaves one constant $\projconst$ on $\seif$. Which values of $\projconst$ occur is a question about a circle in the base. Over the circle, the rotation angle $\Theta$ of the connection and the constant $\projconst$ are conjugate coordinates (Proposition~\ref{prop:reducedphase}(2)), so formally the spectrum of $\projconst$ is continuous if $\Theta$ is a real number, and discrete if $\Theta$ is an angle modulo $2\pi$. The gauge transformations that shift $\Theta$ by $2\pi$ wind around the rotation group along the circle, and if the circle separates the base they do not extend to $\seif$ (Proposition~\ref{prop:windings}(4)). Over a circle that separates the base, $\Theta$ is therefore a real number on a fixed fibration. Over a circle that does not separate the base, the transformations that extend to $\seif$ act on the states of its two sides by inverse factors and do not restrict the spectrum. In both cases the spectrum of $\projconst$ is continuous (Remark~\ref{rem:fixedfibration}).

Let $\gamma$ be an embedded circle in the base that avoids the cone points, with coordinate $s\in\R/\ell_\gamma\Z$, and $\vtorus_\gamma$ the vertical torus over it.

\begin{definition}[Phase space of a circle]\label{def:circlephase}
The \emph{phase space} of $\gamma$ is the space $\fields_\gamma$ of the pairs of the pullback $\conn_\gamma$ of a connection to $\gamma$ and the restriction of $\proj$ to $\vtorus_\gamma$, with the $2$-form $\omegaT{\gamma}=\oint_\gamma\langle\delta\proj\wedge\delta\conn_\gamma\rangle$ \PI{7.23(1)}. The \emph{constraint} is $\partial_\gamma\proj-\coad_\proj\conn_\gamma=0$, the $\gamma$-component of $\nabla\proj=0$ \PI{5.1}, and the gauge group is $\Aut(\frameQ|_\gamma)$. The \emph{reduced phase space} $\fields^{\mathrm{red}}_\gamma$ is the solution set of the constraint modulo the gauge group.
\end{definition}

\begin{proposition}[The reduced phase space]\label{prop:reducedphase}
\leavevmode
\begin{enumerate}
\item $\fields^{\mathrm{red}}_\gamma=\{(h,\projconst)\in\Diff\times\cP:\ \projconst\cdot h=\projconst\}/\Diff$, with $\diffeo$ acting by $(h,\projconst)\mapsto(\diffeo^{-1}h\diffeo,\projconst\cdot\diffeo)$. Here $h$ is the parallel transport of $\conn_\gamma$ around $\gamma$ in a frame at a base point, the inverse of the holonomy in the convention of \PI{5.3(1)}, and $\projconst$ is the value of $\proj$ in this frame. In this proposition $\projconst$ is any element of $\cP$ and need not be constant.
\item On the \emph{rotation stratum}, where the orbit of $\projconst$ contains a constant not among the $\projN{N}$, $\fields^{\mathrm{red}}_\gamma$ is the cylinder of pairs $(\Theta,\casimir)\in\R/2\pi\Z\times(\R\setminus\{\projN{N}\})$, with $h=\rot_\Theta$ and with the symplectic form $\omega=d\Theta\wedge d\casimir$. For any real lift of $\Theta$ the point $(\Theta,\casimir)$ has the representative $\conn_\gamma=-\frac\Theta{\ell_\gamma}\partial_\theta\,ds$, $\proj=\casimir$.
\item Over the orbit of $\projN{N}$ the stabilizer is $\HN_N$, and the pairs $(h,\projconst)$ with $\projconst$ in this orbit, modulo $\Diff$, correspond to the conjugacy classes of $\HN_N$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Since $\Diff$ is connected, $\frameQ|_\gamma$ is trivial. Fix a frame $q_0$ over $\gamma(0)$ and let $q(s)$ be its parallel transport along $\gamma$. Then $q(\ell_\gamma)=q_0\circ h$ for a unique $h\in\Diff$, the parallel transport around $\gamma$ in the frame $q_0$. In the frames $q(s)$ the connection form vanishes along $\gamma$, so by \PI{5.1} the constraint says that the value of $\proj$ in $q(s)$ is constant, equal to its value $\projconst$ in $q_0$. The value of $\proj$ in the frame $q_0\circ h$ is $\projconst\cdot h$ \PI{4.3}, so the constraint forces $\projconst\cdot h=\projconst$. Conversely, every pair $(h,\projconst)$ with $\projconst\cdot h=\projconst$ arises: since $\Diff$ is connected, some connection on $\frameQ|_\gamma$ has parallel transport $h$, and the section of value $\projconst$ in the frames $q(s)$ closes up. Two solutions with the same pair differ by the gauge transformation that maps one field of parallel frames to the other. Replacing $q_0$ by $q_0\circ\diffeo$ replaces $q(s)$ by $q(s)\circ\diffeo$ and $(h,\projconst)$ by $(\diffeo^{-1}h\diffeo,\projconst\cdot\diffeo)$, and by \PI{4.1(2)} a gauge transformation changes the pair computed in $q_0$ in this way.

(2) Let the orbit of $\projconst$ contain the constant $\casimir\notin\{\projN{N}\}$, which is unique \PI{3.2(1)}. By (1) we may take $\projconst=\casimir$. Then $h\in\Stab(\casimir)$, which is the rotation group \PI{3.22(4)}, so $h=\rot_\Theta$, and the remaining freedom is a rotation $\diffeo$, which fixes $h$ since the rotation group is abelian. So the stratum is the cylinder. In a rotation frame the horizontal lift of $\partial_s$ for $\conn_\gamma=-\frac\Theta{\ell_\gamma}\partial_\theta\,ds$ is $\partial_s+\frac\Theta{\ell_\gamma}\partial_\theta$ \PI{4.2(3)}, whose flow over $[0,\ell_\gamma]$ is $\theta\mapsto\theta+\Theta$; so $h=\rot_\Theta$. The constant $\casimir$ satisfies the constraint, since $\coad_\casimir$ kills constant vector fields \PI{3.7(3)}. On these representatives $\delta\proj_\gamma=\delta\casimir$ and $\delta\conn_\gamma=-\frac{\delta\Theta}{\ell_\gamma}\partial_\theta\,ds$, and the pairing of two constants is their product \PI{3.3}. These representatives satisfy the constraint and meet each gauge orbit of the stratum once, for $\Theta\in\R/2\pi\Z$, so the form induced by $\omegaT{\gamma}$ \PI{7.23(1)}, formally by symplectic reduction, is its restriction to them. With $s$ increasing along $\gamma$ this restriction is
\[
\omegaT{\gamma}(\delta_1,\delta_2)=\oint_\gamma\Big(-\frac{\delta_1\casimir\,\delta_2\Theta}{\ell_\gamma}+\frac{\delta_2\casimir\,\delta_1\Theta}{\ell_\gamma}\Big)ds=(d\Theta\wedge d\casimir)(\delta_1,\delta_2).
\]

(3) For $\projconst=\projN{N}$, $h$ lies in $\Stab(\projN{N})=\HN_N$ \PI{3.17}, and the remaining freedom is $\diffeo\in\HN_N$, acting on $h$ by conjugation.
\end{proof}

\begin{proposition}[Winding transformations]\label{prop:windings}
Let $n\in\Z$, let $\varphi=2\pi s/\ell_\gamma\in\R/2\pi\Z$, the angle along $\gamma$, and let $\rot_{n\varphi}$ be the rotation $\rot_u$ of \PI{4.7(2)} with $u=n\varphi$: the gauge transformation of $\frameQ$ over $\gamma$, or over $\gamma\times[t_0,t_1]$, that winds $n$ times around the rotation group.
\begin{enumerate}
\item $\rot_{n\varphi}$ maps the representative of $\Theta\in\R$ in Proposition~\ref{prop:reducedphase}(2) to that of $\Theta+2\pi n$, and it leaves the integrand of \PI{4.15} pointwise invariant.
\item On $\gamma\times[t_0,t_1]$, oriented by $dt\wedge d\varphi$, the Lagrangian of the Poisson sigma model \PI{4.18} changes under $\rot_{n\varphi}$ by $n\,d\avg_\theta(\proj)\wedge d\varphi$. For $\proj=\casimir(t)$ constant in rotation frames, its integral changes by the boundary term $2\pi n\,[\casimir]_{t_0}^{t_1}$.
\item Every gauge transformation of $\frameQ$ over $\gamma\times[t_0,t_1]$ in the winding-$n$ component is uniquely $\rot_{n\varphi}\circ\diffeo_0$ with $\diffeo_0$ in the identity component, and the integral over $\gamma\times[t_0,t_1]$ of the integrand of \PI{4.15} takes the same value at $(\rot_{n\varphi}\circ\diffeo_0)\cdot(\conn,\proj)$ as at $\diffeo_0\cdot(\conn,\proj)$.
\item If $\gamma$ separates the base, no automorphism of $\frameQ$ winds along $\gamma$. Applying $\rot_{n\varphi}$ on one side reglues $\seif$ along $\vtorus_\gamma$ by a vertical Dehn twist $\modT^{\pm n}$, the sign depending on the side. Regluing by $\modT^m$, $m\in\Z$, from the coordinates of the side of which $\gamma$ is the oriented boundary to those of the other side, changes $\eulernumber(\seif)$ to $\eulernumber(\seif)-m$ \PI{A.57(3)}. If $\gamma$ does not separate the base, automorphisms of $\frameQ$ winding along $\gamma$ exist \PI{4.10(4)}, and after cutting along $\gamma$ they act on the two boundary circles at once and oppositely.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Since $\rot_{n\varphi}\circ q=q\circ\rot_u$ for rotation frames $q$ \PI{4.7(2)}, the data of $\rot_{n\varphi}\cdot(\conn,\proj)$ in $q$ are those of $(\conn,\proj)$ in the frame $q\circ\rot_{-u}$ \PI{4.1(2)}, that is, after the change of rotation frame $\theta=\theta'-u$. By \PI{4.9(3)} this changes the rotation part to $\rotpart-du=\rotpart-n\,d\varphi$, and it does not change a constant $\proj$. The representative $\conn_\gamma=-\frac\Theta{\ell_\gamma}\partial_\theta\,ds=-\frac\Theta{2\pi}\partial_\theta\,d\varphi$ therefore goes to that of $\Theta+2\pi n$. The integrand of \PI{4.15} is computed in rotation frames and does not depend on the rotation frame \PI{4.15}, so it is pointwise invariant.

(2) The Lagrangian is the integrand of \PI{4.15} minus $d\pair{\proj}{\conn}$, and under $\theta=\theta'-u$ the $1$-form $\pair{\proj}{\conn}$ changes by $-\avg_\theta(\proj)\,du$ \PI{4.18}. With (1), the Lagrangian changes by $d\big(\avg_\theta(\proj)\,du\big)=n\,d\avg_\theta(\proj)\wedge d\varphi$. For $\proj=\casimir(t)$ this is $n\,\partial_t\casimir\,dt\wedge d\varphi$, whose integral over $\gamma\times[t_0,t_1]$ is $2\pi n\,[\casimir]_{t_0}^{t_1}$.

(3) By \PI{4.10(2)}, whose proof is fibrewise and so applies over $\gamma\times[t_0,t_1]$, the components of the gauge group over $\gamma\times[t_0,t_1]$ are those of the maps to the rotation group, labelled by the winding $n\in\Z$, and $\rot_{n\varphi}$ lies in the component of winding $n$. So a gauge transformation $\gauge$ of winding $n$ is $\rot_{n\varphi}\circ\diffeo_0$ with $\diffeo_0=\rot_{n\varphi}^{-1}\circ\gauge$ in the identity component, and this $\diffeo_0$ is unique. The action is a left action, so $(\rot_{n\varphi}\circ\diffeo_0)\cdot(\conn,\proj)=\rot_{n\varphi}\cdot\big(\diffeo_0\cdot(\conn,\proj)\big)$, and (1) gives the equality of the integrals.

(4) By \PI{4.10(4)}, $\pi_0\Aut(\frameQ)=H^1(\baseund;\Z)$, and the winding of an automorphism along $\gamma$ is the pairing of its class with $[\gamma]$. If $\gamma$ separates the base, $[\gamma]=0$. In the coordinates $(\varphi,\theta)$ of \PI{A.57}, $\rot_{n\varphi}$ is $(\varphi,\theta)\mapsto(\varphi,\theta+n\varphi)$, the vertical Dehn twist $\vtwist{n}$. Applying it on one side changes the identification of the two sides along $\vtorus_\gamma$ by $\vtwist{n}$ or by its inverse, according to the side, and \PI{A.57(3)} gives the Euler number. If $\gamma$ does not separate the base, $[\gamma]$ is primitive, so some class in $H^1(\baseund;\Z)$ pairs with it to $n$, and an automorphism with this class can be chosen to be $\rot_{n\varphi}$ over $\gamma$. After cutting along $\gamma$ it is $\rot_{n\varphi}$ on both boundary circles, in the same angle $\varphi$, while the two circles have opposite boundary orientations.
\end{proof}

\begin{remark}[The theory on a fixed fibration]\label{rem:fixedfibration}
By Proposition~\ref{prop:windings}(2), $\rot_{n\varphi}$ acts, formally, on states in the $\casimir$-polarization as multiplication by $U_n=e^{2\pi in\casimir}$. By Proposition~\ref{prop:windings}(4), the periodicity $\Theta\sim\Theta+2\pi$ is a property of the cylinder $\gamma\times\R$, not of the circle states of a fixed Seifert fibration. The theory imposes only the Gauss law of the identity component: $\Theta\in\R$, and the spectrum of $\casimir$ is continuous. Across a non-separating circle the automorphisms of $\frameQ$ act by $U_n\otimes U_n^{-1}$, which is $1$ where the labels on the two sides agree, so they impose no condition on $\casimir$. The formal canonical quantization of the cover $\Theta\in\R$ of the rotation stratum is in Section~\ref{sec:dbranes}, and Proposition~\ref{prop:circlestates} describes the Hilbert space when $\casimir$ is replaced by the one-loop Casimir $\hat\casimir$.
\end{remark}

In $\SL$ Chern--Simons theory there are other identifications. The map $\DSmap_\gamma$ sends the pairs $(\Theta,\projconst)$ to flat connections on the torus $\vtorus_\gamma$. For $x=i\transl$ with $\transl\notin\N$ their holonomies around $\gamma$ and around the fibre lie in one compact Cartan subgroup, and Chern--Simons theory identifies the rotation angle of each modulo $2\pi$. The pairs of angles then form a torus without the two circles on which the fibre holonomy is $\pm I$, and its volume for the symplectic form is finite. The theory of this paper makes neither identification, and its label $\transl$ is continuous.

\begin{proposition}[The rotation stratum under $\DSmap$]\label{prop:toruscartan}
Consider the cover $\Theta\in\R$ of the rotation stratum. With $\hillpot=-\projconst/2\lam$ and $\oper_\hillpot$ the fibre oper \PI{3.10}, $\DSmap_\gamma\big(-\frac\Theta{\ell_\gamma}\partial_\theta\,ds,\projconst\big)=\oper_\hillpot\big(d\theta-\frac\Theta{\ell_\gamma}ds\big)$, whose holonomies around $\gamma$ and around the fibre commute.
\begin{enumerate}
\item On the elliptic ray $\projconst=-\frac\lam2\transl^2$, $\transl\notin\N$, both holonomies \PI{7.1(1)} lie in the compact Cartan subgroup $\{\exp(t\oper_\hillpot)\}$, with rotation angles $-\transl\Theta/2$ around $\gamma$ and $\pi\transl$ around the fibre, where $\exp(\frac{2t}\transl\oper_\hillpot)$ has the angle $t$. Then $\omega=d\Theta\wedge d\casimir=-\frac\kbare\pi\,d(\transl\Theta/2)\wedge d(\pi\transl)$, and on this sector $\omega$ is the pullback by $\DSmap_\gamma$ of the Chern--Simons form $\omegaCS$ at the level $\kbare$.
\item The winding $\rot_\varphi$ of Proposition~\ref{prop:windings}, $\Theta\mapsto\Theta+2\pi$, subtracts the angle around the fibre from the angle around $\gamma$: it is the vertical Dehn twist of $\vtorus_\gamma$, which in Chern--Simons theory is a diffeomorphism, not a gauge transformation.
\item Chern--Simons theory identifies the angle around $\gamma$ modulo $2\pi$, that is $\Theta\sim\Theta+4\pi/\transl$, by the periodic gauge transformations $\exp\big(\frac{4\pi n}{\transl\ell_\gamma}s\,\oper_\hillpot\big)$, $n\in\Z$, and the angle around the fibre modulo $2\pi$, that is $(\Theta,\transl)\sim\big(\transl\Theta/(\transl+2),\transl+2\big)$. The theory of this paper, with $\Theta\in\R$ (Remark~\ref{rem:fixedfibration}), makes neither identification. For $x\ge0$ the one-parameter subgroup $\{\exp(t\oper_\hillpot)\}$ is non-compact, and there are no such identifications.
\end{enumerate}
\end{proposition}
\begin{proof}
By \PI{7.5(2)}, $\DSmap(\conn,\proj)=\oper_\hillpot\,d\theta+\DS_\hillpot(\conn_i)\,dx^i$ in rotation frames. For the representative of Proposition~\ref{prop:reducedphase}(2), $\hillpot$ is constant and $\DS_\hillpot$ of the constant vector field $-\Theta/\ell_\gamma$ is $-\frac\Theta{\ell_\gamma}\oper_\hillpot$ \PI{3.10(3)}, which gives the formula. It is a closed $1$-form with values in the line $\R\oper_\hillpot$, so it is flat and its holonomies lie in $\{\exp(t\oper_\hillpot)\}$ and commute. The holonomy is the inverse of the parallel transport \PI{7.1(1)}, so for a form $a$ with values in an abelian subalgebra it is $\exp\oint a$. Around the fibre this is $\exp(2\pi\oper_\hillpot)$, and around $\gamma$ it is $\exp(-\Theta\oper_\hillpot)$.

(1) On the elliptic ray $\hillpot=\transl^2/4$, and $\oper_\hillpot=\hillpot\slE-\slF$, with $\slE,\slF,\slH$ the standard basis of $\sltwo$, gives $\oper_\hillpot^2=-\frac{\transl^2}4I$. So $J=\frac2\transl\oper_\hillpot$ has $J^2=-I$, $\{\exp(tJ)\}$ is a compact Cartan subgroup, and the two holonomies are $\exp(\pi\transl J)$ and $\exp(-\frac{\transl\Theta}2J)$. With $d\casimir=-\lam\transl\,d\transl$ and $\kbare=2\lam$, $d\Theta\wedge d\casimir=-\lam\transl\,d\Theta\wedge d\transl=-\frac\kbare\pi\,d(\transl\Theta/2)\wedge d(\pi\transl)$. By \PI{7.24(1)}, $\DSmap_\gamma^*\omegaCS=\omegaT{\gamma}$ at the level $\kbare$, and $\omegaT{\gamma}$ restricts to $\omega$ (Proposition~\ref{prop:reducedphase}(2)).

(2) By Proposition~\ref{prop:windings}(1) and (4), $\rot_\varphi$ maps $\Theta$ to $\Theta+2\pi$, which changes the angle around $\gamma$ by $-\pi\transl$, and on $\vtorus_\gamma$ it is the vertical Dehn twist $\vtwist{1}$. The matrix that accompanies a vertical diffeomorphism in \PI{7.15(2)} is $I$ for a rotation \PI{7.15(1)}. So by \PI{7.15(2)}, whose formula is local and so holds on $\vtorus_\gamma$, and \PI{4.1(2)}, $\rot_\varphi$ acts on $\DSmap(\conn,\proj)$ by the pullback along $\vtwist{-1}$, a diffeomorphism of $\vtorus_\gamma$. For $\transl\notin\Z$ the new pair of angles is not congruent modulo $2\pi$ to the old one, nor to its negative, so the two connections are not gauge equivalent.

(3) Let $r=\frac{4\pi n}{\transl\ell_\gamma}$ with $n\in\Z$, and $g=\exp(rs\,\oper_\hillpot)$. It is periodic in $s$, since $\exp(r\ell_\gamma\oper_\hillpot)=\exp(2\pi nJ)=I$. By \PI{7.1(3)}, $g$ adds $r\,\oper_\hillpot\,ds$ to the connection, which replaces $\Theta$ by $\Theta-r\ell_\gamma=\Theta-4\pi n/\transl$. The gauge transformation $\exp(m\theta J)$, $m\in\Z$, adds $mJ\,d\theta$, which changes the angle around the fibre to $\pi(\transl+2m)$ and keeps the angle around $\gamma$. For $\transl'=\transl+2m>0$, the constant gauge transformation $g=\operatorname{diag}(d,d^{-1})$ with $d^2=\transl/\transl'$, acting by $X\mapsto g^{-1}Xg$ \PI{7.1(3)}, maps $\frac2\transl\oper_{\transl^2/4}$ to $\frac2{\transl'}\oper_{\transl'^2/4}$, so the result is gauge equivalent to the image of $(\Theta',\transl')$ with $\transl'\Theta'=\transl\Theta$; $m=1$ gives the stated identification. In the theory of this paper, with $\Theta\in\R$, $\casimir=-\frac\lam2\transl^2$ is constant on gauge orbits \PI{3.20}, and only gauge transformations of nonzero winding change $\Theta$ (Proposition~\ref{prop:windings}(1), (3)), so neither identification is made. On the hyperbolic ray $\oper_\hillpot^2=-\hillpot I$ with $-\hillpot>0$, and at $x=0$, $\oper_\hillpot=-\slF$, so $\exp(t\oper_\hillpot)\neq I$ for $t\neq0$ and no such gauge transformations are periodic. The identity component does not change $\Theta\in\R$, since it changes the lift of $h$ to the universal cover of $\Diff$ by a conjugation, and $\Theta/2\pi$ is the translation number of this lift.
\end{proof}

\begin{remark}[Drinfeld--Sokolov reduction on a vertical torus]\label{rem:torusreduction}
By \PI{7.24(1)}, $\DSmap_\gamma^*\omegaCS=\omega_\gamma$ off shell, for the form $\omegaCS$ at the level $\kbare=\charge/6$. The group $\Map(\vtorus_\gamma,\borel_0)$, with $\borel_0$ the identity component of the upper triangular subgroup of $\SL$, acts freely on the connections over $\vtorus_\gamma$ whose $\slF$-component is negative on $\partial_\theta$, by the proof of \PI{7.7(1)}, which is pointwise. Its moment map is given by the $\slH$- and $\slF$-components of the curvature, and the image of $\DSmap_\gamma$ is a global slice of its zero level. So $(\fields_\gamma,\omega_\gamma)$ is, formally, the symplectic reduction of the Chern--Simons data on $\vtorus_\gamma$ by $\Map(\vtorus_\gamma,\borel_0)$: Drinfeld--Sokolov reduction along the fibres. On reduced spaces $\DSmap_\gamma$ induces a local symplectomorphism from the cover $\Theta\in\R$ of the elliptic ray to $\Flat(\vtorus_\gamma)/\Map(\vtorus_\gamma,\SL)$. It is not injective, and it sends the windings to vertical Dehn twists.
\end{remark}

\subsection{The measure and the one loop}\label{sec:measure}

Two lengths enter the integral over $\projconst$: the volume of the stabilizer of $\proj$, by which the integral is divided, and the range of the rotation angles of the connection around the $2\genus$ generating circles of the base. The gerbe has no invariant form in which to measure them, since for $\charge\neq0$ the Virasoro algebra has no nonzero continuous invariant symmetric bilinear form \PI{3.6}. They are measured in $\sltwo$ instead, with the trace form and the map $\DSmap$. This is a choice, and the first two rows of Table~\ref{tab:choices} say what tests it. For the generating circles one period $P(x)$ of the stabilizer (Definition~\ref{def:killing}) is used as the range. With this range the Liouville measure of $d\Theta\wedge d\hat\casimir/2\pi$, with $\hat\casimir$ the one-loop Casimir, is $|\khat|\,|dx|$ (Proposition~\ref{prop:haar}(2)), the measure in the spectral trace of Definition~\ref{def:spectraltrace}. The range does not identify $\Theta$ with $\Theta+P(x)$.

\begin{definition}[Killing normalization]\label{def:killing}
Let $\projconst$ be a constant whose spectral parameter $x$ is nonzero and not an exceptional point. Its stabilizer in $\Diff$ is the rotation group $\{\rot_u\}$ of the fibre \PI{3.3, 3.22(4)}. The Drinfeld--Sokolov lift $\DS_\hillpot$, $\hillpot=-\projconst/2\lam$, sends the generator $\partial_\theta$ of this group to the fibre oper $\oper_\hillpot$ \PI{3.10(3)}, of length $|\Tr\oper_\hillpot^2|^{1/2}=|x|/\sqrt2$ for the trace form $\Tr$. The \emph{Killing normalization} gives $\rot_u$ the length $|u|\,|x|/\sqrt2$. The \emph{period} $P(x)=4\pi/|x|$ is the angle $u>0$ for which this length is $2\sqrt2\,\pi$, the length of the subgroup $\mathrm{SO}(2)=\{\exp(s(\slE-\slF))\}$ of $\SL$. It is a normalization (Table~\ref{tab:choices}) and not the least period $2\pi$ of $u\mapsto\rot_u$. The group $\{\rot_u:0\le u<2\pi\}$ itself has the length $\sqrt2\,\pi|x|$. Dividing by this length corresponds to $a=-1$ in Proposition~\ref{prop:period}, which is excluded there. The holonomies $\Theta$ of Proposition~\ref{prop:reducedphase}(2) around circles in the base are measured with the same period.
\end{definition}

\begin{proposition}[Haar measure and Weyl density]\label{prop:haar}
\leavevmode
\begin{enumerate}
\item Give the Cartan subgroups of $\SL$ the Haar measures of the trace form, and give an element $h$ of a Cartan subgroup, with eigenvalues $e^{\pm u}$, the Weyl density $|e^u-e^{-u}|^2dh$. For the fibre monodromy $\monod$ of the constant with spectral parameter $x>0$, and of the constant with spectral parameter $x=i\transl$, $\transl>0$, $\transl\notin\N$, the Weyl densities are $\sqrt2\,\pi(2\sinh\pi x)^2dx$ and $\sqrt2\,\pi(2\sin\pi\transl)^2d\transl$. In the trace $t=\operatorname{tr}\monod$ both are $\sqrt2\,|t^2-4|^{1/2}|dt|$, which is continuous across the parabolic point $t=2$.
\item Let $\khat\neq0$. In the Killing normalization, on both half-axes of $\partial\quadI$, away from $0$ and the exceptional points, the Liouville measure of $d\Theta\wedge d\hat\casimir/2\pi$ over one period $\Theta\in[0,P(x))$ is $|\khat|\,|dx|$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) By \PI{3.2(2), (3)}, $\monod$ has trace $2\cosh\pi x>2$, hence eigenvalues $e^{\pm\pi x}$, for $x>0$, and eigenvalues $e^{\pm i\pi\transl}$ for $x=i\transl$. So it is conjugate to $\exp(\pi x\slH)$ or to a rotation $\exp(\pm\pi\transl(\slE-\slF))$. The trace form gives $|\Tr\slH^2|^{1/2}=|\Tr(\slE-\slF)^2|^{1/2}=\sqrt2$, so $dh=\sqrt2\,\pi\,dx$ and $dh=\sqrt2\,\pi\,d\transl$, while $|e^u-e^{-u}|^2$ is $(2\sinh\pi x)^2$ and $(2\sin\pi\transl)^2$. For $t=2\cosh\pi x$, $|dt|=2\pi\sinh(\pi x)\,dx$ and $|t^2-4|^{1/2}=2\sinh\pi x$. For $t=2\cos\pi\transl$, $|dt|=2\pi|\sin\pi\transl|\,d\transl$ and $|t^2-4|^{1/2}=2|\sin\pi\transl|$. In both cases $\sqrt2\,|t^2-4|^{1/2}|dt|$ is the density above, and it vanishes at $t=2$.

(2) By Definition~\ref{def:spectral}, $\hat\casimir=\frac\khat4x^2$, so $|d\hat\casimir|=\frac{|\khat|}2|x|\,|dx|$ on both half-axes. With $P(x)=4\pi/|x|$ (Definition~\ref{def:killing}), the Liouville measure is $P(x)\,|d\hat\casimir|/2\pi=|\khat|\,|dx|$.
\end{proof}

\begin{remark}[The Weyl density of one fibre]\label{rem:densitystates}
Formally, the flat measure on the fibre component of an $\sltwo$-connection over one fibre, modulo the identity component of the loop group of the fibre, pushes forward along the lifted monodromy to a measure on the conjugacy classes of $\Gcov$. On the classes labelled by $x\in\partial\quadI$ its density, with the Cartan subgroups normalized by the trace form, is the Weyl density of Proposition~\ref{prop:haar}(1), which is $\sqrt2\,\pi(2\sinh\pi x)^2dx$ on the real half-axis and $\sqrt2\,\pi(2\sin\pi\transl)^2d\transl$ on the imaginary half-axis.
\end{remark}

\begin{remark}[One loop]\label{rem:oneloop}
Regularize the fibre-mode determinant eigenvalue by eigenvalue with Hurwitz $\zeta$-functions. On the circle bundle $\Mgp{\genus}{p}=\seif(\genus;(1,-p))$ of Euler number $p$ over a surface of genus $\genus$, for $0<\transl<1$ on the imaginary half-axis, the $\eta$-invariant is $\eta=-2p\transl^2+\frac p2$ (Proposition~\ref{prop:spectral}(3)), and the phase $e^{i\pi\eta/2}=e^{-i\pi p\transl^2}e^{i\pi p/4}$ combines with $e^{i\PerretAction}=e^{i\pi p\lam\transl^2}$ \PI{4.16(2)} to $e^{i\pi p\khat\transl^2/2}e^{i\pi p/4}$: the one-loop correction replaces $\lam$ by $\lam-1$, the level $\kbare$ by $\khat$ (Definition~\ref{def:khat}), and contributes the phase $e^{i\pi p/4}$. The sign of the exponent in $e^{i\pi\eta/2}$ is part of the third row of Table~\ref{tab:choices}. Across $\transl=N$ the phase is multiplied by $e^{2\pi ipN}=1$.
\end{remark}

To pass to Atiyah's canonical $2$-framing \PI{A.65(1)} we multiply the one-loop integrand by the \emph{framing factor}
\[
\exp\Big(\frac{i\pi\cfr'}{12}\Big(3\sgn(\eulernumber(\seif))-\eulernumber(\seif)-12\sum_j\dedekind{\seifb_j}{\seifa_j}\Big)\Big),
\]
where $\dedekind{\seifb}{\seifa}$ is the Dedekind sum \PI{A.62(1)} and $\cfr'$ is a real number, the \emph{framing coefficient}. For completions $\cmpl{j}$ of the pairs, with lower right entries $d_j$, the canonical $2$-framing exceeds the induced one by $3\sgn(\eulernumber(\seif))+\sum_j\PhiR(\cmpl{j})$ units, with $\PhiR$ the Rademacher function \PI{A.62(2), A.65(1)}. This integer is the number in the inner bracket plus $\sum_jd_j/\seifa_j$. The sum $\sum_jd_j/\seifa_j$ depends on the completions and is omitted, so this step is formal. In Definition~\ref{def:Z} the framing coefficient is $\cfr=3\kbare/(\kbare-2)$.

\begin{remark}[The one-loop scheme]\label{rem:scheme}
On $\Mgp{\genus}{p}$, for $0<\transl<1$, the regularization factor by factor gives $-\eta=2p(\transl^2-\frac14)$ (Proposition~\ref{prop:spectral}(3)). If instead each product $n(n^2-\transl^2)$ is regularized as one eigenvalue, $-\eta$ is the value at $s=0$ of $2p\sum_{n\ge1}n\,|n(n^2-\transl^2)|^{-s}$, which is $2p\big(\frac{\transl^2}3-\frac1{12}\big)$. The second regularization gives $\lam\to\lam-\frac13$ and the phase $e^{i\pi p/12}$ on $\Mgp{\genus}{p}$. The two schemes differ by a multiplicative anomaly. They are the cases $\mu=1$ and $\mu=\frac13$ of the scheme with $\lam\to\lam-\mu$ and the phase $e^{i\pi\mu(\eulernumber(\seif)+12\sum_j\dedekind{\seifb_j}{\seifa_j})/4}$, which is $e^{i\pi\mu p/4}$ on $\Mgp{\genus}{p}$. By Proposition~\ref{prop:schemes}, for $\lam$ with $\sin\big(\pi/(2(\lam-\mu))\big)\neq0$, fibration independence on $S^3$ requires the framing coefficient $3\mu+3/(\lam-\mu)$. As a function of $\lam$ this has the Sugawara form $3\lam/(\lam-1)=3\kbare/(\kbare-2)$ in the bare level only for $\mu=1$, where it is $\cfr$. With the phase $e^{i\pi\sgn(\eulernumber(\seif))/4}$ of Definition~\ref{def:Z}, fibration independence on $S^3$ also requires $\mu\in1+\frac43\Z$, which excludes $\mu=\frac13$.
\end{remark}

\subsection{The local factors}\label{sec:localfactors}

The ghosts and the transverse part of the connection contribute a determinant over the fibre modes $e^{im\theta}$. For each $m$ the modes are sections of an orbifold line bundle over the base. The two contributions cancel except for a power of the eigenvalue, whose exponent is the index of this bundle. The index is $1-\genus$ plus one integer for each pair $(\seifa_j,\seifb_j)$. The determinant is therefore a product of one factor for the genus and one factor for each pair, and this is why an exceptional fibre acts on functions of $x$ as multiplication by a function, the operator $\cO_U$ of Definition~\ref{def:fibreop}. The identification of this determinant with that of Proposition~\ref{prop:spectral} is formal (Remark~\ref{rem:spectralformal}).

\begin{proposition}[The spectral computation]\label{prop:spectral}
Let $\seif=\seif(\genus;(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc))$, with the pairs of order $1$ listed among the $(\seifa_j,\seifb_j)$, put $\modeind(m)=1-\genus+\sum_j\lfloor m\seifb_j/\seifa_j\rfloor$ for $m\in\Z$, and let $\transl>0$, $\transl\notin\N$. Consider the numbers $m$, $m+\transl$ and $m-\transl$, $m\in\Z$, the number $0$ of the first family omitted, each with the exponent $\modeind(m)$, an integer that can be negative. In the abelianized setting of Blau and Thompson \cite[\S5]{BlauThompson13}, times $2\pi$, they correspond to the fibre modes of the Cartan component and of the two root components of the transverse fields at the elliptic class of translation number $\transl$ (Remark~\ref{rem:spectralformal}). With Hurwitz $\zeta$-regularization eigenvalue by eigenvalue, $|\det|=e^{-\zetadet'(0)}$ and $\eta=\eta(0)$, where $\zetadet(s)$ and $\eta(s)$ are the continuations from $\operatorname{Re}s>2$ of the sums of $\modeind(m)|E|^{-s}$ and of $\modeind(m)\sgn(E)|E|^{-s}$ over these numbers $E$.
\begin{enumerate}
\item $\modeind(m)$ is the index $\chi(\base,\orbL^m)$, where $\orbL$ is the orbifold line bundle over the base with first Chern number $\sum_j\seifb_j/\seifa_j=-\eulernumber(\seif)$ and isotropy weights $\seifb_j\bmod\seifa_j$.
\item For $0<\transl<1$,
\[
|\det|=(2\pi)^{1-\genus}|2\sin\pi\transl|^{2-2\genus-\nexc}\prod_j\seifa_j^{-1/2}|2\sin(\pi\transl/\seifa_j)|.
\]
\item For $0<\transl<1$, $\eta=-2\eulernumber(\seif)\transl^2+\frac12\big(\eulernumber(\seif)+12\sum_j\dedekind{\seifb_j}{\seifa_j}\big)$.
\item For $N\ge1$, crossing $\transl=N$ multiplies $e^{i\pi\eta/2}$ by $(-1)^{\#\{j:\,\seifa_j\nmid N\}}$: the limit of $e^{i\pi\eta/2}$ as $\transl\downarrow N$ is this sign times its limit as $\transl\uparrow N$.
\end{enumerate}
\end{proposition}
\begin{proof}
Since $\gcd(\seifa_j,\seifb_j)=1$, $m\seifb_j/\seifa_j\in\Z$ exactly when $\seifa_j\mid m$. With $\lfloor y\rfloor+\lfloor-y\rfloor=-1$ for $y\notin\Z$, $\lfloor y\rfloor-\lfloor-y\rfloor=2y-2\saw{y}$ for all $y$, the sawtooth function $\saw{\cdot}$ of \PI{A.62(1)}, and $\sum_j\seifb_j/\seifa_j=-\eulernumber(\seif)$ \PI{A.14},
\begin{align*}
\modeind(m)+\modeind(-m)&=2-2\genus-\nexc+\#\{j:\seifa_j\mid m\},\\
\modeind(m)-\modeind(-m)&=-2\eulernumber(\seif)\,m-2\textstyle\sum_j\saw{m\seifb_j/\seifa_j}.
\end{align*}
For $\operatorname{Re}s>2$, pairing $m$ with $-m$ in the first family and substituting $m\mapsto-m$ in the third gives
\begin{align*}
\zetadet(s)&=\sum_{m\ge1}\big(\modeind(m)+\modeind(-m)\big)m^{-s}+\sum_{m\in\Z}\big(\modeind(m)+\modeind(-m)\big)|m+\transl|^{-s},\\
\eta(s)&=\sum_{m\ge1}\big(\modeind(m)-\modeind(-m)\big)m^{-s}+\sum_{m\in\Z}\big(\modeind(m)-\modeind(-m)\big)\sgn(m+\transl)|m+\transl|^{-s}.
\end{align*}

(1) By \cite[(3.4), (3.5)]{BlauThompson13}, $c_1(\orbL^m)=m\sum_j\seifb_j/\seifa_j$ is $\deg(\orbL^m)+\sum_jb_j/\seifa_j$, with $0\le b_j<\seifa_j$ and $b_j\equiv m\seifb_j\pmod{\seifa_j}$, the pairs of order $1$ contributing only to the degree. So $\deg(\orbL^m)=\sum_j\lfloor m\seifb_j/\seifa_j\rfloor$, and the Riemann--Roch--Kawasaki theorem \cite[(5.12)]{BlauThompson13} gives $\chi(\base,\orbL^m)=\deg(\orbL^m)+1-\genus=\modeind(m)$.

(2) Let $0<\transl<1$. For the Hurwitz zeta function, $\zeta(0,a)=\frac12-a$ and $\partial_s\zeta(0,a)=\log\Gamma(a)-\frac12\log2\pi$, and for the Riemann zeta function $\zeta(0)=-\frac12$, $\zeta'(0)=-\frac12\log2\pi$. For $\seifa\ge1$, $\sum_{k\in\Z}|\seifa k+\transl|^{-s}=\seifa^{-s}\big(\zeta(s,\transl/\seifa)+\zeta(s,1-\transl/\seifa)\big)$ vanishes at $s=0$, and minus its derivative there is $\log\big(2\pi/\Gamma(\transl/\seifa)\Gamma(1-\transl/\seifa)\big)=\log(2\sin(\pi\transl/\seifa))$. Minus the derivative of $\sum_{k\ge1}(\seifa k)^{-s}=\seifa^{-s}\zeta(s)$ at $s=0$ is $\frac12\log2\pi-\frac12\log\seifa$. With the formula for $\modeind(m)+\modeind(-m)$,
\[
-\zetadet'(0)=(2-2\genus-\nexc)\big(\tfrac12\log2\pi+\log(2\sin\pi\transl)\big)+\sum_j\big(\tfrac12\log2\pi-\tfrac12\log\seifa_j+\log(2\sin(\pi\transl/\seifa_j))\big),
\]
which is (2).

(3) Let $0<\transl<1$. The linear part $-2\eulernumber(\seif)m$ of $\modeind(m)-\modeind(-m)$ contributes $-2\eulernumber(\seif)$ times $\zeta(-1)=-\frac1{12}$ and times the value at $s=0$ of
\[
\sum_{m\ge0}m(m+\transl)^{-s}+\sum_{m\ge1}m(m-\transl)^{-s}=\zeta(s-1,\transl)-\transl\,\zeta(s,\transl)+\zeta(s-1,1-\transl)+\transl\,\zeta(s,1-\transl),
\]
which, with $\zeta(-1,a)=-\frac12B_2(a)$ and $B_2(1-\transl)=B_2(\transl)=\transl^2-\transl+\frac16$, is $-B_2(\transl)+2\transl^2-\transl=\transl^2-\frac16$. So it contributes $-2\eulernumber(\seif)\transl^2+\frac12\eulernumber(\seif)$. Let $\phi(m)=\saw{m\seifb/\seifa}$ for a pair $(\seifa,\seifb)$, an odd function of period $\seifa$ and mean $0$, with $\phi(0)=0$. In the first sum it gives $\zeta_0[\phi]=-\sum_{r=1}^{\seifa}\phi(r)B_1(r/\seifa)=-\dedekind{\seifb}{\seifa}$ (Definition~\ref{def:zeta}, \PI{A.62(1)}), since $B_1(r/\seifa)=\saw{r/\seifa}$ for $0<r<\seifa$. Since $\phi$ is odd, it gives in the second sum
\[
\sum_{m\ge0}\phi(m)(m+\transl)^{-s}+\sum_{m\ge1}\phi(m)(m-\transl)^{-s}=\seifa^{-s}\sum_{r=0}^{\seifa-1}\phi(r)\,\zeta\big(s,\tfrac{r+\transl}\seifa\big)+\seifa^{-s}\sum_{r=1}^{\seifa}\phi(r)\,\zeta\big(s,\tfrac{r-\transl}\seifa\big),
\]
whose value at $s=0$ is, since $\phi$ has mean $0$, $-\frac1\seifa\big(\sum_{r=0}^{\seifa-1}r\phi(r)+\sum_{r=1}^\seifa r\phi(r)\big)=-2\sum_{r=1}^{\seifa-1}\frac r\seifa\phi(r)=-2\,\dedekind{\seifb}{\seifa}$, using $\frac r\seifa=\saw{\frac r\seifa}+\frac12$ and $\sum_{r=1}^{\seifa-1}\phi(r)=0$. With the coefficient $-2$, each pair contributes $6\,\dedekind{\seifb_j}{\seifa_j}$, which gives (3).

(4) Let $N\ge1$. Near $\transl=N$ only the numbers $\transl-N$ and $N-\transl$, from $m=-N$ in the second family and $m=N$ in the third, change sign, and they contribute $\big(\modeind(-N)-\modeind(N)\big)\sgn(\transl-N)|\transl-N|^{-s}$ to $\eta(s)$. The rest of $\eta(s)$, grouped by classes as in (3), is a finite combination of $\zeta(s,a)$ and $\zeta(s-1,a)$, with coefficients polynomial in $\transl$ and parameters $a>0$ depending continuously on $\transl$ near $N$, so its value at $s=0$ is continuous there. So $\eta$ increases by $2\big(\modeind(-N)-\modeind(N)\big)=4\eulernumber(\seif)N+4\sum_j\saw{N\seifb_j/\seifa_j}$ as $\transl$ increases through $N$. Since $e^{2\pi i\saw{y}}=-e^{2\pi iy}$ for $y\notin\Z$ and $e^{2\pi i\saw{y}}=1=e^{2\pi iy}$ for $y\in\Z$, and $\sum_j\seifb_j/\seifa_j=-\eulernumber(\seif)$, $e^{i\pi\eta/2}$ is multiplied by $e^{2\pi i\eulernumber(\seif)N}\prod_je^{2\pi i\saw{N\seifb_j/\seifa_j}}=(-1)^{\#\{j:\seifa_j\nmid N\}}$.
\end{proof}
From (2) come the factors $\seifa_j^{-1/2}$ and the ratios $\sinh(\pi x/\seifa_j)/\sinh\pi x$ of Definition~\ref{def:fibreop}, and the contribution $-\seifb_j/\seifa_j$ of the pair to $\eulernumber(\seif)$ gives the Gaussian, from the classical action and the first term of (3). From (3) come the phases $e^{-i\pi(\seifb_j/\seifa_j-12\dedekind{\seifb_j}{\seifa_j})/4}$. In the framing factor of Section~\ref{sec:measure} with the coefficient $\cfr$, the pair $(\seifa_j,\seifb_j)$ has the factor $e^{i\pi\cfr(\seifb_j/\seifa_j-12\dedekind{\seifb_j}{\seifa_j})/12}$. Since $\cfr/12=\frac14+\frac1{2\khat}$, it changes these phases to the phases $e^{\frac{i\pi}{2\khat}(\seifb_j/\seifa_j-12\dedekind{\seifb_j}{\seifa_j})}$ of $\Ocan{(\seifa_j,\seifb_j)}$ (Theorem~\ref{prop:canop}(1)).

\begin{remark}[The formal steps]\label{rem:spectralformal}
The derivation of the fibre operators has two formal steps. The first identifies the one-loop factor of the path integral with the determinant and the $\eta$-invariant of Proposition~\ref{prop:spectral}, without the numbers $\transl$ and $-\transl$ at $m=0$ (Remark~\ref{rem:steps}(3)). These two have the same exponent $1-\genus$, so omitting them does not change $\eta$. For $x>0$, where the numbers of the root components are not real, the determinant and the phase are the continuations of the expressions in (2) and (3) from $0<\transl<1$, with $\transl=-ix$. The second step is the multiplication by the framing factor of Section~\ref{sec:measure}, which changes the phases of (3) to those of $\Ocan{(\seifa_j,\seifb_j)}$. In Blau and Thompson's computation, for $0<\transl<1$, the eigenvalues of the root components are $2\pi(m\pm\transl)$, and the multiplicities enter through the exponents $\chi(\base,\orbL^m)+\chi(\base,\orbL^{-m})=\modeind(m)+\modeind(-m)$ of \cite[(5.13), (5.14)]{BlauThompson13}, as in $\zetadet(s)$ in the proof of Proposition~\ref{prop:spectral}. Their $\eta$-invariant \cite[(5.15)]{BlauThompson13} is the sum of a part that contains the degrees of the root bundles \cite[(5.16)]{BlauThompson13} and a part that does not \cite[(5.17)]{BlauThompson13}. The second part is minus the second sum in the formula for $\eta(s)$ in the proof of Proposition~\ref{prop:spectral}. For $\khat<0$, Theorem~\ref{prop:canop}(3) determines $\cO_U$ independently of this derivation. At the compact levels, Theorem~\ref{prop:canop}(4) identifies its values at $x=in/K$ with the terms $t=0$ of Jeffrey's formula (Remark~\ref{rem:onekernel}).
\end{remark}

\begin{table}[htb]\centering\small
\renewcommand{\arraystretch}{1.35}\setlength{\tabcolsep}{4pt}
\begin{tabular}{llll}\toprule
operator & geometry & function of $x$ & at $\khat=-K$, $x=in/K$\\\midrule
$\cO_p$ & degree-$p$ twist & $e^{-i\pi p\khat x^2/2}e^{i\pi p/4}$ & $T_n^{-p}$\\
$\cO_U$ & exceptional fibre & $\fibconst{U}\frac{\sinh(\pi x/\seifa)}{\sinh\pi x}e^{i\pi\seifb\khat x^2/2\seifa}$ & the term $t=0$ of $\rho_{\ksu}(U)_{n1}/\rho_{\ksu}(\modS)_{1n}$\\
$2|\khat|w^{-2}$ & handle & $2|\khat|(2\sinh\pi x)^{-2}$, $x>0$ &$\rho_{\ksu}(\modS)_{1n}^{-2}$\\
$W_m$ & fibre Wilson loop & $\sinh(m\pi x)/\sinh\pi x$ & $\rho_{\ksu}(\modS)_{mn}/\rho_{\ksu}(\modS)_{1n}$\\\bottomrule
\end{tabular}
\caption{The local operators on the base. The operators $\cO_U$, $\cO_p$ and the constant $\fibconst{U}$ are those of Definition~\ref{def:fibreop} and Proposition~\ref{prop:degreeop}. The handle operator is the factor by which the vector of a piece changes when the genus of its base increases by one, with $w$ as in Definition~\ref{def:piecevector}. On the imaginary half-axis it is $2|\khat|(2\sin\pi\transl)^{-2}$. $W_m$ is the trace of the fibre holonomy of $\DSmap(\conn,\proj)$ in the irreducible $m$-dimensional representation, and $W_mW_{m'}=\sum W_{m''}$ over $m''=|m-m'|+1,|m-m'|+3,\dots,m+m'-1$. The last column has the values at the points $x=in/K$, $1\le n\le K-1$, of the imaginary half-axis when $\khat=-K$ with $K\ge2$, and $t$ is the summation index of Theorem~\ref{prop:canop}(4). They are expressed by the modular matrices of $\mathrm{SU}(2)$ at level $\ksu=K-2$ (Definition~\ref{def:ksu}), and the last entry is for $1\le m\le K-1$.}
\label{tab:ops}
\end{table}

\begin{remark}[Motivation: the Drinfeld--Sokolov slice]\label{rem:abbv}
On the image of $\DSmap$ the integrand of the Chern--Simons functional in \PI{7.3(2)} is affine in the Hill potential, by \PI{7.5(2)}. This suggests a localization of $\SL$ Chern--Simons theory onto the slice, of Atiyah--Bott--Berline--Vergne type, with fixed locus the connections that preserve $\proj$. We do not derive the reduction from it.
\end{remark}

\subsection{The choices}\label{sec:choices}

The formal integral does not determine $\Zcan$. Seven choices enter. Table~\ref{tab:choices} gives for each the requirement that fixes it within a family of alternatives, and what this requirement leaves open.

\begin{table}[!htbp]\centering\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{p{0.27\textwidth}p{0.42\textwidth}p{0.22\textwidth}}\toprule
choice & fixed by & left open\\\midrule
the period $P(x)=4\pi/|x|$ in the integral over the stabilizer (Definition~\ref{def:killing}) & fibration independence on $S^3$: among the periods $P\propto|x|^{-a}$ with $a>-2$ only $a=1$ passes, apart from $a\in4\Z$, where the value on $S^3$ is $0$ (Proposition~\ref{prop:period}) & a constant factor of $P$\\
the same period for the rotation angles around the $2\genus$ generating circles of the base & the compact levels (Definition~\ref{def:ksu}): the handle operator at $x=in/K$, $1\le n\le K-1$, is $\rho_{\ksu}(\modS)_{1n}^{-2}$ (Table~\ref{tab:ops}) & the handle operator at the other labels\\
the one-loop scheme $\lam\to\lam-\mu$ with $\mu=1$ (Remark~\ref{rem:scheme}) & fibration independence on $S^3$ at every $\charge$, which requires $\mu\in1+\frac43\Z$ and, at every $\charge$ with $\sin\big(\pi/(2(\lam-\mu))\big)\neq0$, the framing coefficient $3\mu+3/(\lam-\mu)$, and the Sugawara form $3\lam/(\lam-1)$ of this coefficient (Proposition~\ref{prop:schemes}) & nothing within this family\\
the modulus of $\cNorm_\seif$ & the compact levels $\khat=-K$, $K\ge3$ (Remark~\ref{rem:normalization}), and $Z_{24-\charge}(\seif)=\overline{\Zcan(\seif)}$ for the levels $\khat=K$ & the power of $|\khat|$ at the other levels\\
the phase $e^{i\pi\sgn(\eulernumber(\seif))/4}$ & at genus $0$, fibration independence on lens spaces, $\Zcan(-\seif)=\overline{\Zcan(\seif)}$, and $\Zcan(S^3)>0$ for $|\khat|>1$. At higher genus, Proposition~\ref{prop:signs} & nothing among the phases that depend only on $\sgn\eulernumber(\seif)$\\
the weight $1$ of the elliptic integral relative to the hyperbolic one & fibration independence on $S^3$, and $\Zcan(S^3)>0$ for $|\khat|>1$ at both signs of $\khat$, among real weights and phases that depend only on $\sgn\eulernumber(\seif)$ (Remark~\ref{rem:coefficientlocal}) & the weight, if the phase may also depend on $\sgn\khat$\\
the values at real coupling: the finite parts at the points $x=iN$, and each sector as the limit along the vertical line through $\coup$, from the side on which its Gaussian decays &for a base of orbifold Euler characteristic $\eulerchar^{\mathrm{orb}}<0$ the hyperbolic sector is half the integral over $\R+i\delta$ at the real coupling itself, which converges for small $\delta>0$. For all $\seif$, $\Zcan(-\seif)=\overline{\Zcan(\seif)}$ & a real multiple of $i\cR_\seif$ added to the sum of the elliptic and the hyperbolic sector (text after Theorem~\ref{thm:introE}), and further terms at double poles\\\bottomrule
\end{tabular}
\caption{The choices in the definition of $\Zcan$, each with the requirement that fixes it within the family of alternatives named there, and what this requirement leaves open.}
\label{tab:choices}
\end{table}

The relation of the residues to $\mathrm{SU}(2)$ data (Remark~\ref{rem:residuechoice}) is not used in the definition.

%% file: paper2/s3_partition_function.tex
\section{The partition function}\label{sec:Z}

This section defines the partition function $\Zcan(\seif)$ of a closed Seifert fibration $\seif=\seif(\genus;(\seifa_1,\seifb_1),\allowbreak\dots,\allowbreak(\seifa_\nexc,\seifb_\nexc))$ over an orientable base, in the conventions of \PI{A.13}, with $\eulernumber(\seif)=-\sum_j\seifb_j/\seifa_j\neq0$ \PI{A.14} and $\seifL=\prod_j\seifa_j$. Each pair has $\seifa_j\ge1$ and $\gcd(\seifa_j,\seifb_j)=1$, and $\nexc$ is the number of all pairs, those of order $1$ included. When a homology sphere $\brieskorn(\seifa_1,\dots,\seifa_\nexc)$ is presented by the pairs of its exceptional fibres alone, $\nexc$ is the number of exceptional fibres. A presentation with a further pair of order $1$, as in Definition~\ref{def:residuegroup}, has one pair more. The section defines the fibre operators, the three sectors and the admissible central charges, relates the sectors by the rotation identity, and then defines $\Zcan(\seif)$. The formal reduction behind the definition is Section~\ref{sec:reduction}, and the evaluation is Section~\ref{sec:evaluation}.

\subsection{Regularized sums and fibre operators}\label{sec:operators}

This subsection defines the regularized sums and the operator $\cO_U$ of an exceptional fibre. Two kinds of sums occur at real coupling: sums over the exceptional points $x=iN$ and sums over the Fourier modes of the density. At rational coupling their terms are, for all but finitely many values of the summation index, finite sums of powers of the index times periodic functions, and in general the sums diverge. With a Gaussian regularization the sum of $n^q\chi(n)$ has a finite limit exactly when the periodic function $\chi$ has mean zero, and the limit is then the value given by the Hurwitz zeta function (Lemma~\ref{lem:abel}).

\begin{definition}[$\zeta$-regularized sums]\label{def:zeta}
Let $\chi$ be a function on $\Z$ of period $P$, with mean $\bar\chi=\frac1P\sum_{m=1}^P\chi(m)$, and let $q\in\Z_{\ge0}$. Put
\[
\zeta_q[\chi]=\sum_{m=1}^P\chi(m)\,P^q\Big(-\frac{B_{q+1}(m/P)}{q+1}\Big),
\]
the value at $v=-q$ of the meromorphic continuation of
\[
\sum_{n\ge1}\chi(n)n^{-v}=P^{-v}\sum_{m=1}^P\chi(m)\zeta(v,m/P),
\]
with $B_{q+1}$ the Bernoulli polynomial and $\zeta(v,x)$ the Hurwitz zeta function. For $\phi(n)=\sum_qa_qn^q\chi_q(n)$, a finite sum with constants $a_q$ and each $\chi_q$ periodic, put $\sum^\zeta_{n\ge1}\phi(n)=\sum_qa_q\zeta_q[\chi_q]$. The values of $\phi$ determine each product $a_q\chi_q$, so this number depends only on $\phi$.
\end{definition}

\begin{lemma}[Gaussian--Abel limits]\label{lem:abel}
Let $\chi$, $\bar\chi$, $q$ and $\zeta_q[\chi]$ be as in Definition~\ref{def:zeta}, and let $0\le\vartheta_0<\frac\pi2$. Powers of $\varepsilon$ are principal branches. As $\varepsilon\to0$ with $|\arg\varepsilon|\le\vartheta_0$,
\[
\sum_{n\ge1}n^q\chi(n)e^{-\varepsilon n^2}=\frac{\bar\chi}2\,\Gamma\big(\tfrac{q+1}2\big)\,\varepsilon^{-(q+1)/2}+\zeta_q[\chi]+O(|\varepsilon|).
\]
The same holds with $e^{-\varepsilon n}$ in place of $e^{-\varepsilon n^2}$ when $\bar\chi=0$.
\end{lemma}
\begin{proof}
For $\operatorname{Re}v>1$ put $\Dirichlet{\chi}(v)=\sum_{n\ge1}\chi(n)n^{-v}=P^{-v}\sum_{m=1}^P\chi(m)\zeta(v,m/P)$. By the properties of the Hurwitz zeta function, $\Dirichlet{\chi}$ continues to a meromorphic function on $\C$ with at most a simple pole at $v=1$, of residue $\bar\chi$, and it grows at most polynomially in $|\operatorname{Im}v|$ on vertical strips away from $v=1$. By Definition~\ref{def:zeta}, $\Dirichlet{\chi}(-q)=\zeta_q[\chi]$. For $|\arg y|<\frac\pi2$ and $u_0>0$, $e^{-y}=\frac1{2\pi i}\int_{\operatorname{Re}u=u_0}\Gamma(u)\,y^{-u}\,du$. Take $y=\varepsilon n^2$ and $u_0>\frac{q+1}2$. The sum and the integral may then be exchanged, and
\[
\sum_{n\ge1}n^q\chi(n)e^{-\varepsilon n^2}=\frac1{2\pi i}\int_{\operatorname{Re}u=u_0}\Gamma(u)\,\varepsilon^{-u}\Dirichlet{\chi}(2u-q)\,du.
\]
On the strip $-\frac32\le\operatorname{Re}u\le u_0$, away from the poles, Stirling's formula and $|\arg\varepsilon|\le\vartheta_0$ give $|\Gamma(u)\varepsilon^{-u}\Dirichlet{\chi}(2u-q)|\le C|\varepsilon|^{-\operatorname{Re}u}(1+|\operatorname{Im}u|)^Ae^{-(\pi/2-\vartheta_0)|\operatorname{Im}u|}$ for constants $A$ and $C$. So the contour may be moved to $\operatorname{Re}u=-\frac32$, where the integral is $O(|\varepsilon|^{3/2})$. The poles crossed are $u=\frac{q+1}2$, with residue $\frac{\bar\chi}2\Gamma\big(\frac{q+1}2\big)\varepsilon^{-(q+1)/2}$, then $u=0$, with residue $\Dirichlet{\chi}(-q)=\zeta_q[\chi]$, and $u=-1$, with residue $-\varepsilon \Dirichlet{\chi}(-q-2)$. This proves the first statement. With $e^{-\varepsilon n}$ the integrand is $\Gamma(u)\varepsilon^{-u}\Dirichlet{\chi}(u-q)$, with $u_0>q+1$. Its pole at $u=q+1$ has residue $\bar\chi\,\Gamma(q+1)\varepsilon^{-q-1}$, which is zero when $\bar\chi=0$, and the poles at $u=0$ and $u=-1$ give $\zeta_q[\chi]$ and $-\varepsilon \Dirichlet{\chi}(-q-1)$.
\end{proof}
For one periodic function $\chi$, the criterion that the limit exists if and only if $\bar\chi=0$, and its value, are in Han, Li, Sauzin and Sun \cite[Thm.~2]{HanLiSauzinSun} and in Andersen, Han, Li, Mistegård, Sauzin and Sun \cite[(3.8), (3.11), (3.14)]{AndersenHLMSS}.

\begin{definition}[Exceptional-fibre operator]\label{def:fibreop}
Let $\charge\neq12$, let $\seifa\ge1$ and $\gcd(\seifa,\seifb)=1$, and let $U=\big(\begin{smallmatrix}\seifb&u\\\seifa&d\end{smallmatrix}\big)\in\SLZ$ be a completion of $(\seifa,\seifb)$ \PI{A.58(2)}. Its columns are classes in the first homology of the boundary torus of the solid torus over a disc $\seifD$ about the point of the pair $(\seifa,\seifb)$ in the base, written in the basis $(\seiffib,\seifsec)$, with $\seiffib$ the class of a regular fibre and $\seifsec$ the class of the section over $\partial\seifD$, oriented as the boundary of $\seifD$. With $\PhiR$ the Rademacher function, $\PhiR(U)=(\seifb+d)/\seifa-12\dedekind{d}{\seifa}$ \PI{A.62(2)}, put
\[
\fibconst{U}=\seifa^{-1/2}\,e^{-\frac{i\pi}4\PhiR(U)}\,e^{-\frac{i\pi d}{2\khat\seifa}},\qquad\cO_U(x)=\fibconst{U}\,\frac{\sinh(\pi x/\seifa)}{\sinh\pi x}\,e^{\frac{i\pi\seifb\khat}{2\seifa}x^2}.
\]
\end{definition}

The second column of $U$ is a framing of the core of the solid torus \PI{A.58(2)}, and $\cO_U$ depends on it only through the constant $\fibconst{U}$. In Definition~\ref{def:Z} the constants are those of the canonical framing, which do not depend on the completion (Theorem~\ref{prop:canop}(1), (2)). For the order $\seifa=1$ the ratio of hyperbolic sines is $1$, and $\cO_U$ is a constant times a Gaussian.

\begin{proposition}[The degree operator]\label{prop:degreeop}
Let $\charge\neq12$, with $\modT$ and $\modS$ as in Definition~\ref{def:ksu}.
\begin{enumerate}
\item For the pair $(1,-p)$ and its completion $\modT^{-p}\modS$,
\[
\cO_{\modT^{-p}\modS}(x)=e^{-i\pi p\khat x^2/2}\,e^{i\pi p/4},
\]
the \emph{degree operator} $\cO_p$. For all $p,q\in\Z$ and every completion $U$, $\cO_p\cO_q=\cO_{p+q}$ and $\cO_{\modT U}=\cO_U\,\cO_{-1}$.
\item Regluing the solid torus over a disc about a regular point by $\modT^{-p}$ adds the pair $(1,-p)$ to the Seifert invariants, and the new fibration $\seif'$ has $\eulernumber(\seif')=\eulernumber(\seif)+p$ \PI{A.57(4)}.
\item At $\charge=12-6K$ with $K\ge2$, where $\khat=-K$, and at $x=in/K$ with $1\le n\le K-1$, $\cO_p(x)=T_n^{-p}$, with $T_n$ the entries of the modular $T$-matrix of $\mathrm{SU}(2)$ at level $\ksu$ (Definition~\ref{def:ksu}).
\end{enumerate}
\end{proposition}
\begin{proof}
(1) The matrix $\modT^{-p}\modS=\big(\begin{smallmatrix}-p&-1\\1&0\end{smallmatrix}\big)$ is a completion of $(1,-p)$ with $d=0$, and $\PhiR(\modT^{-p}\modS)=-p$ \PI{A.63(4)}. So $\fibconst{\modT^{-p}\modS}=e^{i\pi p/4}$, and Definition~\ref{def:fibreop} with $\seifa=1$ and $\seifb=-p$ gives the formula. The exponents add, so $\cO_p\cO_q=\cO_{p+q}$. If $U$ completes $(\seifa,\seifb)$, then $\modT U$ completes $(\seifa,\seifb+\seifa)$ and has the same lower right entry $d$, and $\PhiR(\modT U)=\PhiR(U)+1$ \PI{A.63(4)}. Hence $\fibconst{\modT U}=e^{-i\pi/4}\fibconst{U}$, and the Gaussian of $\cO_{\modT U}$ is that of $\cO_U$ times $e^{i\pi\khat x^2/2}$. So $\cO_{\modT U}=\cO_U\,e^{i\pi\khat x^2/2}e^{-i\pi/4}=\cO_U\,\cO_{-1}$.

(2) The vertical Dehn twist of degree $-p$ acts on the homology of the boundary torus by $\modT^{-p}$ \PI{A.57(1)}. Regluing by it adds the pair $(1,-p)$ \PI{A.57(4)}, and the Euler number becomes $\eulernumber(\seif)+p$ \PI{A.57(3)}.

(3) At $\khat=-K$ and $x=in/K$, the exponent $-i\pi p\khat x^2/2$ is $-i\pi pn^2/2K$. So $\cO_p(in/K)=\big(e^{i\pi n^2/2K}e^{-i\pi/4}\big)^{-p}=T_n^{-p}$.
\end{proof}

\subsection{Sectors and admissible central charges}\label{sec:sectors}

The integral over $\partial\quadI$ of Remark~\ref{rem:steps}(4) is the sum of an integral over the hyperbolic fibre monodromies, $x>0$, and an integral over the elliptic ones, $x=i\transl$. The Gaussian $e^{i\pi x^2/\coup}$ decays on the first half-axis for $\operatorname{Im}\coup<0$ and on the second for $\operatorname{Im}\coup>0$, while the coupling of the theory is real. Each integral is therefore defined on its own side of the real axis of the $\coup$-plane, and its value at a real coupling is a limit. On the second half-axis the density can have poles at the exceptional points $x=iN$, and the residues there form a third sector. For $\genus\ge2$ the density also has a pole at $x=0$, the common endpoint of the two half-axes, and Definition~\ref{def:sectors} therefore uses the line $\R+i\delta$ for the first integral and a finite part for the second.

\begin{definition}[Sectors]\label{def:sectors}
For $\eulernumber(\seif)\neq0$ and $\charge\neq12$, the \emph{coupling} of $\seif$ at central charge $\charge$ is
\[
\coup_{\seif,\charge}=-\frac2{\eulernumber(\seif)\,\khat}=-\frac{12}{\eulernumber(\seif)\,(\charge-12)}.
\]
Put $d_\seif=\nexc+2\genus-2$, and define the \emph{density} $\densX\seif$ and the \emph{density on the imaginary axis} $\densE\seif$ by
\[
\densX\seif(x)=(2\sinh\pi x)^{-d_\seif}\prod_{j=1}^\nexc2\sinh(\pi x/\seifa_j),\qquad\densE\seif(\transl)=(2\sin\pi\transl)^{-d_\seif}\prod_{j=1}^\nexc2\sin(\pi\transl/\seifa_j),
\]
so that $\densX\seif(i\transl)=(-1)^{\genus-1}\densE\seif(\transl)$. The square roots $\sqrt{\coup/i}$ and $\sqrt{i\coup}$ in later formulas are the principal ones. For $\operatorname{Im}\coup<0$ the \emph{hyperbolic sector} is
\[
\cH_\seif(\coup)=\tfrac12\int_{\R+i\delta}\densX\seif(x)\,e^{i\pi x^2/\coup}\,dx,\qquad0<\delta<1.
\]
At real $\coup\neq0$ it is the limit from $\operatorname{Im}\coup<0$, and for $\operatorname{Re}\coup>0$, $\operatorname{Im}\coup>0$ it is the continuation across the positive real axis. For $\operatorname{Im}\coup>0$ the \emph{elliptic} and \emph{exceptional sectors} are
\[
\cE_\seif(\coup)=\tfrac12\,\fp\!\int_\R\densE\seif(\transl)\,e^{-i\pi\transl^2/\coup}\,d\transl,\qquad\cR_\seif(\coup)=\sum_{N\ge1}\Res_{x=iN}\densX\seif(x)\,e^{i\pi x^2/\coup},
\]
where $\fp\!\int_\R$ is the average of the integrals over $\R+i0$ and $\R-i0$, the finite part at the poles $\transl\in\Z$. Since $\densE\seif$ is even, $\cE_\seif(\coup)$ is the Hadamard finite part of the integral of $\densE\seif(\transl)\,e^{-i\pi\transl^2/\coup}$ over $[0,\infty)$. At real $\coup$ these two sectors are the Abel limit of $\cE_\seif$, that is, the limit of $\cE_\seif(\coup+i\eta)$ as $\eta\downarrow0$, and the $\zeta$-regularized sum (Definition~\ref{def:zeta}) of the residues, when these exist. The \emph{sector sum} is $\cZtot_\seif=\cH_\seif+\cE_\seif$ on $\operatorname{Re}\coup>0$, $\operatorname{Im}\coup>0$.
\end{definition}

\begin{definition}[Admissible central charges]\label{def:admissible}
A central charge $\charge\neq12$ is \emph{admissible} for $\seif$ if the Abel limit defining $\cE_\seif(\coup)$ and the $\zeta$-regularized sum defining $\cR_\seif(\coup)$ exist at $\coup=\coup_{\seif,\charge}$. A real coupling $\coup\neq0$ at which they exist is also called admissible for $\seif$.
\end{definition}

When the density has no poles, as for lens spaces, every $\charge\neq12$ is admissible. When it has poles, the elliptic sector at complex coupling is a theta-type series whose coefficients are, for large $n$, finite sums of powers of $n$ times periodic functions. An admissible coupling is then rational, because at an irrational coupling the residues are not finite sums of powers of $N$ times periodic functions, and Definition~\ref{def:zeta} does not apply (proof of Theorem~\ref{thm:rotation}). A rational coupling $\coup$ is admissible if and only if the products of the periodic functions in the coefficients of the elliptic sector with $e^{i\pi\coup n^2/4\seifL^2}$ have mean zero over a period (Proposition~\ref{prop:fourier}(4)). For genus at most one and pairwise coprime orders these means vanish at every rational coupling (Corollary~\ref{cor:admissiblecoprime}). For circle bundles of genus at least two they give a condition on parities.

\begin{proposition}[Admissibility for circle bundles]\label{prop:adm}
Let $\Mgp{\genus}{p}=\seif(\genus;(1,-p))$ be the circle bundle of Euler number $p$ over a surface of genus $\genus$. Let $\genus\ge2$, $p\neq0$, and let $\charge\neq12$ be rational. Then $\charge$ is admissible for $\Mgp{\genus}{p}$ if and only if $p(\charge-12)/12$ is a ratio of two odd integers. Equivalently, the coupling $\coup=-2/(p\khat)$, written as $r/s$ in lowest terms, has $rs$ odd. The rationals $r/s$ with $rs$ odd form the orbit $\Gth\cdot1$ of the theta group $\Gth=\langle\coup\mapsto\coup+2,\ \coup\mapsto-1/\coup\rangle$, and the orbit $\Gth\cdot\infty$ consists of $\infty$ and the rationals with $rs$ even. At a rational $\coup\neq0$ with $rs$ even the elliptic sector $\cE_{\Mgp{\genus}{p}}(\coup+i\eta)$ grows like $\eta^{1-\genus}$ as $\eta\downarrow0$.
\end{proposition}
\begin{proof}
Write $\cE=\cE_{\Mgp{\genus}{p}}$. Since $1/\coup=-p\khat/2=-p(\charge-12)/12$, the coupling $r/s$ has $rs$ odd exactly when $p(\charge-12)/12$ is a ratio of two odd integers. For $\seif=\Mgp{\genus}{p}$, $d_\seif=2\genus-1$, so $\densE\seif(\transl)=(2\sin\pi\transl)^{2-2\genus}$ and $\densX\seif(x)=(2\sinh\pi x)^{2-2\genus}$. At $z=e^{2\pi i\transl}$ with $|z|<1$,
\[
\sum_{n\ge1}\binom{n+\genus-2}{2\genus-3}z^n=z^{\genus-1}(1-z)^{2-2\genus}=(-1)^{\genus-1}(2\sin\pi\transl)^{2-2\genus},
\]
and the middle expression is invariant under $z\mapsto1/z$. Averaging the boundary values from $\transl\pm i0$ gives $\fp(2\sin\pi\transl)^{2-2\genus}=(-1)^{\genus-1}\sum_{n\ge1}\binom{n+\genus-2}{2\genus-3}\cos2\pi n\transl$, a series that converges as a tempered distribution. The density is even and its Laurent expansion at $\transl=0$ has only even powers, so the finite-part integral over $[0,\infty)$ is half that over $\R$. With $\int_\R e^{2\pi in\transl}e^{-i\pi\transl^2/\coup}d\transl=\sqrt{\coup/i}\,e^{i\pi\coup n^2}$, this gives, for $\operatorname{Im}\coup>0$,
\[
\cE(\coup)=\frac{(-1)^{\genus-1}}2\sqrt{\coup/i}\,\sum_{n\ge1}\binom{n+\genus-2}{2\genus-3}e^{i\pi\coup n^2}.
\]
Write $\binom{n+\genus-2}{2\genus-3}=\sum_qe_qn^q$, with $e_{2\genus-3}=1/(2\genus-3)!$, and let $\chi_\beta(n)=e^{i\pi\beta n^2}$. At $\coup=r/s+i\eta$, $e^{i\pi\coup n^2}=\chi_{r/s}(n)e^{-\pi\eta n^2}$. By Lemma~\ref{lem:abel}, the limit $\eta\downarrow0$ exists if the mean $\bar\chi_{r/s}$ of $\chi_{r/s}$ over a period vanishes. If $\bar\chi_{r/s}\neq0$, the term $q=2\genus-3$ grows like a nonzero multiple of $\eta^{1-\genus}$, since $\sqrt{\coup/i}\to\sqrt{r/is}\neq0$, and the other terms are $O(\eta^{3/2-\genus})$, so the limit does not exist. Since $(2\sinh\pi x)^{2-2\genus}$ is invariant under $x\mapsto x+i$, the residue at $x=iN$ is $e^{-i\pi N^2/\coup}$ times a polynomial in $N$ and $1/\coup$ (Proposition~\ref{prop:residues}), and its $\zeta$-regularized sum is defined at every rational $\coup$. So $\coup=r/s$ is admissible if and only if $\bar\chi_{r/s}=0$.

The function $\chi_{r/s}$ has period $2s$, and the substitution $n=m+l$ gives
\[
\Big|\sum_{n\bmod2s}\chi_{r/s}(n)\Big|^2=\sum_{l\bmod2s}e^{i\pi rl^2/s}\sum_{m\bmod2s}e^{2\pi irml/s}=2s\big(1+(-1)^{rs}\big),
\]
since the inner sum is $2s$ for $l\equiv0$ and $l\equiv s\pmod{2s}$ and zero otherwise. The mean therefore vanishes if $rs$ is odd and has modulus $s^{-1/2}$ if $rs$ is even. Finally, the parity of $rs$ is invariant under $\coup\mapsto\coup+2$ and $\coup\mapsto-1/\coup$. Translating $r/s$ by a multiple of $2$ to $|r|\le s$, and then inverting if $0<|r|<s$, lowers the denominator. So every rational is equivalent under $\Gth$ to $1$, to $-1=1-2$, or to $0=-1/\infty$.
\end{proof}

For these circle bundles every interval of central charges contains admissible and non-admissible rational values, since the ratios of two odd integers are dense in $\R$ and so are the other rationals.

\begin{example}[Some admissible central charges]\label{ex:admissible}
\leavevmode
\begin{enumerate}
\item For the unit tangent bundle $\unitT\base_2=\Mgp{2}{-2}$, $\coup=1/\khat=6/(\charge-12)$, and $\charge$ is admissible exactly when $\khat$ is a ratio of two odd integers, that is, at $\charge=12+6s/r$ with $r$ and $s$ odd. At integer $\charge$ this means $\charge\equiv2\pmod4$: $\charge=14,18,22,30$, with $\khat=\frac13,1,\frac53,3$, are admissible, and $\charge=15,21,24$, with $\khat=\frac12,\frac32,2$, are not. Let $\Zfib$ be the partition function in the fibration framing, which differs from $\Zcan$ by an explicit phase (Definition~\ref{def:Zframed}, Section~\ref{sec:circlebundles}). At $\charge=18$, $\Zfib(\unitT\base_2)=e^{-i\pi/4}(1-\sqrt2)/4$. At $\charge=24$ the mean of $e^{i\pi n^2/2}$ over its period is $\frac12(1+i)\neq0$, and the elliptic sector diverges.
\item For the spin bundle $\Mgp{2}{-1}$, a fibrewise double cover of $\unitT\base_2$, $\coup=2/\khat$, and $\charge$ is admissible exactly when $\khat/2$ is a ratio of two odd integers, that is, at $\charge=12+12s/r$ with $r$ and $s$ odd. At integer $\charge$ this means $\charge\equiv0\pmod8$, among them $\charge=16,24,32,48$. At $\charge=24$, $\khat=2$ and $\Zfib(\Mgp{2}{-1})=1-\sqrt2$. No integer central charge is admissible for both $\unitT\base_2$ and $\Mgp{2}{-1}$.
\item Let $\genus\ge2$. At the compact level $\charge=12-6K$ the coupling is $\coup=2/(pK)$, and $\charge$ is admissible for $\Mgp{\genus}{p}$ exactly when $pK\equiv2\pmod4$. This is the condition for the wall term of Proposition~\ref{prop:compact} to vanish. For $\unitT\base_2$ it holds when $K$ is odd, and for the spin bundle when $K\equiv2\pmod4$. Corollary~\ref{cor:compactadmissible} extends this to every Seifert fibration with pairwise coprime orders.
\item For $\brieskorn(2,3,7)$, $\coup=84/\khat$, and every rational $\charge\neq12$ is admissible (Corollary~\ref{cor:admissiblecoprime}).
\end{enumerate}
\end{example}

\subsection{The rotation identity}\label{sec:rotation}

The function $\densX\seif(x)\,e^{i\pi x^2/\coup}$ is meromorphic in $x$, and the hyperbolic and the elliptic sector are constant multiples of its integral along the line $\R+i\delta$ and of the finite part of its integral along the imaginary axis. Rotating one line into the other crosses the poles $x=iN$, so the three sectors satisfy one linear relation.

\begin{theorem}[Rotation identity]\label{thm:rotation}
At complex coupling $\operatorname{Re}\coup>0$, $\operatorname{Im}\coup>0$, with $\cH_\seif$ continued from $\operatorname{Im}\coup<0$ across the positive real axis,
\[
\cH_\seif=i(-1)^{\genus-1}\cE_\seif+\pi i\,\cR_\seif.
\]
The same holds at real admissible $\coup>0$, with $\cR_\seif$ the $\zeta$-regularized sum.
\end{theorem}
\begin{proof}
Put $f(x)=\densX\seif(x)\,e^{i\pi x^2/\coup}$. Since $\nexc-d_\seif=2-2\genus$ is even, $\densX\seif$ and $\densE\seif$ are even functions. The poles of $\densX\seif$ lie on $i\Z$ and those of $\densE\seif$ on $\Z$. There is a constant $B$ with $|\densX\seif(x)|\le Be^{B|x|}$ on the circles $|x|=m+\frac12$, $m\in\Z_{\ge0}$. Hence $f$ decays like a Gaussian along these circles on every closed sector $\vartheta_1\le\arg x\le\vartheta_2$ on which $\operatorname{Im}(e^{2i\arg x}/\coup)>0$, and on the opposite sector.

\emph{The continuation of $\cH_\seif$.} Let $0<\delta<1$. For $\operatorname{Re}\coup>0$ the Gaussian decays along the line $e^{i\pi/4}\R+i\delta$. For $\operatorname{Re}\coup>0>\operatorname{Im}\coup$ it also decays on the sectors $0\le\arg(x-i\delta)\le\frac\pi4$ and $\pi\le\arg(x-i\delta)\le\frac{5\pi}4$, which contain no poles. By Cauchy's theorem
\[
\cH_\seif(\coup)=\tfrac12\int_{e^{i\pi/4}\R+i\delta}f(x)\,dx,
\]
first for $\operatorname{Re}\coup>0>\operatorname{Im}\coup$, and then on all of $\operatorname{Re}\coup>0$, since the right-hand side is holomorphic there.

\emph{The elliptic sector as a line integral.} Let $\operatorname{Im}\coup>0$ and $\gamma>0$. Since $\densE\seif$ is even, the finite-part integral over $[0,\infty)$ is half the finite-part integral over $\R$. At $\transl=0$ this uses that the Laurent expansion of $\densE\seif$ has only even powers, for which the finite part of $\int_0^a$ is half that of $\int_{-a}^a$. The finite-part integral over $\R$ is the average of the integrals over $\R+i\gamma$ and $\R-i\gamma$, and the substitution $\transl\mapsto-\transl$ exchanges these two integrals. Hence $\cE_\seif(\coup)=\frac12\int_{\R+i\gamma}\densE\seif(\transl)\,e^{-i\pi\transl^2/\coup}\,d\transl$. With $x=i\transl$ and $\densX\seif(i\transl)=(-1)^{\genus-1}\densE\seif(\transl)$ this reads
\[
i(-1)^{\genus-1}\cE_\seif(\coup)=\tfrac12\int_{-\gamma+i\R}f(x)\,dx,
\]
with the line $-\gamma+i\R$ oriented upwards.

\emph{The residues.} Let $\operatorname{Re}\coup>0$ and $\operatorname{Im}\coup>0$, and take $0<\gamma<\delta<1$. At $\arg x=\frac\pi4$ and $\arg x=\frac\pi2$, $\operatorname{Im}(e^{2i\arg x}/\coup)$ is $\operatorname{Re}\coup/|\coup|^2>0$ and $\operatorname{Im}\coup/|\coup|^2>0$. Since this condition is open, $f$ decays on a closed sector containing $\frac\pi4\le\arg x\le\frac\pi2$ in its interior, and on the opposite sector. The lines $e^{i\pi/4}\R+i\delta$ and $-\gamma+i\R$ meet at $x_0=-\gamma+i(\delta-\gamma)$. Above $x_0$ they bound a region that contains the poles $iN$, $N\ge1$, and below $x_0$ a region that contains no poles. The arcs of the circle $|x|=m+\frac12$ inside these regions lie in those closed sectors for large $m$, since their arguments differ from $[\frac\pi4,\frac\pi2]$ and $[\frac{5\pi}4,\frac{3\pi}2]$ by $O(1/m)$. The residue theorem on the parts of the two regions inside the circle gives, as $m\to\infty$,
\[
\int_{e^{i\pi/4}\R+i\delta}f(x)\,dx-\int_{-\gamma+i\R}f(x)\,dx=2\pi i\sum_{N\ge1}\Res_{x=iN}f=2\pi i\,\cR_\seif(\coup).
\]
With the two previous displays, this is the identity at complex coupling.

\emph{The residues as power sums.} Let $a_k(N)$ be the coefficient of $(x-iN)^k$ in the Laurent expansion of $\densX\seif$ at $x=iN$. Since $\seifL/\seifa_j\in\Z$, $\densX\seif$ is invariant under $x\mapsto x+2i\seifL$, so $a_k$ has period $2\seifL$ in $N$. Since $\densX\seif$ is even, $a_k(-N)=(-1)^ka_k(N)$. The pole at $iN$ has order at most $d_\seif$, since only the factor $(2\sinh\pi x)^{-d_\seif}$ has poles. With $e^{i\pi(iN+t)^2/\coup}=e^{-i\pi N^2/\coup}\exp\big((-2\pi Nt+i\pi t^2)/\coup\big)$,
\begin{equation}\label{eq:residueexpansion}
\Res_{x=iN}f=e^{-i\pi N^2/\coup}\sum_{j=0}^{d_\seif-1}a_{-1-j}(N)\sum_{l=0}^{\lfloor j/2\rfloor}\frac{(-2\pi N/\coup)^{j-2l}\,(i\pi/\coup)^l}{(j-2l)!\,l!}.
\end{equation}

\emph{Real coupling.} Let $\coup_0>0$ be admissible, and let $\coup=\coup_0+i\eta$ with $\eta\downarrow0$. Then $\cH_\seif(\coup)\to\cH_\seif(\coup_0)$, and $\cE_\seif(\coup)$ converges by admissibility, so $\cR_\seif(\coup)$ converges. If $\densX\seif$ has no poles at the points $iN$, then $\cR_\seif=0$ and there is nothing more to prove. Otherwise $\coup_0$ is rational. Indeed, on a class $N_0+M\Z$, with $M$ a multiple of $2\seifL$, on which $\densX\seif$ has a pole, the residue at $\coup_0$ is $e^{-i\pi N^2/\coup_0}$ times a nonzero polynomial in $N$, by~\eqref{eq:residueexpansion}, whose leading term comes from the leading Laurent coefficient. The $\zeta$-regularized sum of Definition~\ref{def:zeta} is defined for finite sums of powers of $N$ times periodic functions of $N$. If the residue sequence were of this form, then, after replacing $M$ by a common multiple of the periods, $e^{-i\pi N^2/\coup_0}$ would agree on the class with a rational function of $N$ of modulus one, and so it would converge along the class. For irrational $\coup_0$ it does not converge, since the ratio of its values at consecutive points of the class is multiplied at each step by $e^{-2\pi iM^2/\coup_0}\neq1$ and therefore does not tend to $1$. Put $\chi'_{\coup_0}(N)=e^{-i\pi N^2/\coup_0}$ and $\varepsilon=i\pi(1/\coup-1/\coup_0)$, so that $\arg\varepsilon\to0$. By~\eqref{eq:residueexpansion}, $\cR_\seif(\coup)$ is the finite sum over $0\le2l\le j<d_\seif$ of
\[
\frac{(-2\pi)^{j-2l}(i\pi)^l}{(j-2l)!\,l!}\,\coup^{\,l-j}\sum_{N\ge1}N^{j-2l}\,a_{-1-j}(N)\,\chi'_{\coup_0}(N)\,e^{-\varepsilon N^2}.
\]
Let $\mu_j$ be the mean of $a_{-1-j}\chi'_{\coup_0}$ over a period. Since $a_{-1-j}(-N)=(-1)^{j+1}a_{-1-j}(N)$ and $\chi'_{\coup_0}$ is even, $\mu_j=0$ for even $j$. Suppose that $\mu_j\neq0$ for some odd $j$, and let $J$ be the largest such $j$. By Lemma~\ref{lem:abel}, the term with $(j,l)=(J,0)$ is $\frac12\Gamma\big(\frac{J+1}2\big)\frac{(-2\pi)^J}{J!}\coup_0^{-J}\mu_J\,\varepsilon^{-(J+1)/2}+O(|\varepsilon|^{-(J-1)/2})$, and every other term is $O(|\varepsilon|^{-(J-1)/2})$. This contradicts the convergence of $\cR_\seif(\coup)$. Hence every $\mu_j$ vanishes, and by Lemma~\ref{lem:abel} $\cR_\seif(\coup)$ tends to the $\zeta$-regularized sum of the residues.

The sign of $\coup_0$ was used only to obtain the convergence of $\cR_\seif(\coup_0+i\eta)$. The rationality argument uses only Definitions~\ref{def:zeta} and~\ref{def:admissible} and~\eqref{eq:residueexpansion}. So if $\densX\seif$ has poles at points $iN$, every admissible coupling of either sign is rational. For rational $\coup_0$ of either sign, $\varepsilon=\pi\eta/\coup\coup_0$ has $\operatorname{Re}\varepsilon>0$ and $\arg\varepsilon\to0$, and the argument with the means $\mu_j$ applies. It shows that whenever $\cR_\seif(\coup_0+i\eta)$ converges as $\eta\downarrow0$, its limit is the $\zeta$-regularized sum.
\end{proof}

\begin{lemma}[Reflection of the coupling]\label{lem:mirror}
The sectors satisfy
\begin{equation}\label{eq:mirror}
\begin{gathered}
\cH_\seif(-\bar\coup)=\overline{\cH_\seif(\coup)}\quad(\operatorname{Im}\coup<0),\\
\cE_\seif(-\bar\coup)=\overline{\cE_\seif(\coup)},\qquad\cR_\seif(-\bar\coup)=-\overline{\cR_\seif(\coup)}\quad(\operatorname{Im}\coup>0).
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
The densities are even and real on the real axis, so $\densX\seif(-\bar x)=\overline{\densX\seif(x)}$ and $\densE\seif(-\bar\transl)=\overline{\densE\seif(\transl)}$. Substituting $x\mapsto-\bar x$ in the integrals and residues of Definition~\ref{def:sectors} gives the three relations. The sign of the last one comes from the residue: if $f$ is meromorphic near $iN$, the residue of $x\mapsto\overline{f(-\bar x)}$ at $iN$ is minus the conjugate of the residue of $f$.
\end{proof}

\begin{corollary}[The reduced sector sum]\label{cor:reduced}
The sector sum continues to $\operatorname{Im}\coup>0$, where
\[
\cZtot_\seif=\big(1+i(-1)^{\genus-1}\big)\cE_\seif+\pi i\,\cR_\seif.
\]
The same formula holds at real admissible $\coup$, with $\cZtot_\seif$, $\cE_\seif$ and $\cR_\seif$ the limits of their values at $\coup+i\eta$ as $\eta\downarrow0$.
\end{corollary}
\begin{proof}
On $\operatorname{Re}\coup>0$, $\operatorname{Im}\coup>0$, Theorem~\ref{thm:rotation} gives $\cH_\seif+\cE_\seif=\big(1+i(-1)^{\genus-1}\big)\cE_\seif+\pi i\,\cR_\seif$. The right-hand side is holomorphic on $\operatorname{Im}\coup>0$, where the integral defining $\cE_\seif$ and the sum defining $\cR_\seif$ converge, so it is the continuation of the sector sum. At a real admissible $\coup$ the limit of $\cE_\seif$ from $\operatorname{Im}\coup>0$ exists by Definition~\ref{def:admissible}. If $\densX\seif$ has no poles at the points $iN$, then $\cR_\seif=0$. Otherwise $\coup$ is rational (proof of Theorem~\ref{thm:rotation}), and the limit of $\cR_\seif$ exists and is the $\zeta$-regularized sum, by the last step of that proof for $\coup>0$ and by Corollary~\ref{cor:admissibility} for either sign.
\end{proof}

An $\HN_N$-solution is a classical solution with the winding number $N$ \PI{5.11}. For $\charge\neq0$ and $\eulernumber(\seif)\neq0$, the fibre projective structure of every classical solution lies in the orbit of one of the constants $\projN{N}$ \PI{5.13}, that is, at the exceptional point $x=iN$. For $\charge\neq12$ and $\coup=\coup_{\seif,\charge}$ the value of the Gaussian $e^{i\pi x^2/\coup}$ at $x=iN$ is the exponential of $i$ times the number given by the formula for the action of these solutions, with the level $\khat$ in place of $\kbare$. This holds for every $N\ge1$, also when $\seif$ has no classical solution with this $N$.

\begin{proposition}[Residues and the $\HN_N$-solutions]\label{prop:residues}
Let $N\ge1$.
\begin{enumerate}
\item At $x=iN$ the function $\densX\seif$ has a pole of order $d_\seif-\#\{j:\seifa_j\mid N\}$ if this number is positive, and is holomorphic otherwise. The mean of $d_\seif-\#\{j:\seifa_j\mid N\}$ over a period $2\seifL$ in $N$ is $-\eulerchar^{\mathrm{orb}}$, the negative of the orbifold Euler characteristic of the base. For $\Mgp{\genus}{p}$ this number is $2\genus-2$ at every $N$.
\item The residue is
\[
\Res_{x=iN}\densX\seif(x)\,e^{i\pi x^2/\coup}=e^{-i\pi N^2/\coup}\,P_N(1/\coup),
\]
with $P_N$ a polynomial whose coefficients are polynomials in $N$ with $2\seifL$-periodic coefficients.
\item Put $\hat\PerretAction_*(N)=-2\pi\eulernumber(\seif)\hat\casimir(iN)$, with $\hat\casimir$ the one-loop Casimir (Definition~\ref{def:spectral}). For $\charge\neq0$ this is the one-loop on-shell action of the $\HN_N$-solutions, that is, their action $\PerretAction_*(N)$ \PI{5.15(1)} with $\kbare$ replaced by $\khat$. For $\charge\neq0,12$, with their Chern--Simons value $\CS=2\pi^2\eulernumber(\seif)N^2$ \PI{7.25(2)}, the value of the Gaussian $e^{i\pi x^2/\coup}$ at $x=iN$ and $\coup=\coup_{\seif,\charge}$ is
\[
e^{-i\pi N^2/\coup_{\seif,\charge}}=e^{i\hat\PerretAction_*(N)}=e^{i\khat\,\CS/4\pi}=e^{-i\pi\eulernumber(\seif)N^2}\,e^{i\PerretAction_*(N)}.
\]
The third expression is Witten's weight at the level $\khat$. For $\Mgp{\genus}{p}$ the factor $e^{-i\pi\eulernumber(\seif)N^2}$ is $(-1)^{pN}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) At $x=iN$ the factor $\sinh\pi x$ has a simple zero, the factor $\sinh(\pi x/\seifa_j)$ has a simple zero if $\seifa_j\mid N$, and the other factors are holomorphic and nonzero. This gives the order. Over a period the mean of $\#\{j:\seifa_j\mid N\}$ is $\sum_j1/\seifa_j$, and $d_\seif-\sum_j1/\seifa_j=-\eulerchar^{\mathrm{orb}}$. For $\Mgp{\genus}{p}$, $d_\seif=2\genus-1$, and the order $\seifa=1$ divides every $N$.

(2) This is~\eqref{eq:residueexpansion}, whose coefficients $a_{-1-j}(N)$ have period $2\seifL$.

(3) By Definition~\ref{def:spectral}, $\hat\casimir(iN)=-\khat N^2/4$, so $\hat\PerretAction_*(N)=\frac\pi2\eulernumber(\seif)\khat N^2$. This is $-\pi N^2/\coup_{\seif,\charge}$ by Definition~\ref{def:sectors}, and it is $\khat\CS/4\pi$ for $\CS=2\pi^2\eulernumber(\seif)N^2$. By \PI{5.15(1)}, $\PerretAction_*(N)=\frac\pi2\eulernumber(\seif)\kbare N^2$ with $\kbare=\charge/6=\khat+2$ (Definition~\ref{def:khat}), so $\hat\PerretAction_*(N)=\PerretAction_*(N)-\pi\eulernumber(\seif)N^2$. For $\Mgp{\genus}{p}$, $e^{-i\pi pN^2}=(-1)^{pN}$.
\end{proof}

\begin{remark}[How the residues enter]\label{rem:residuechoice}
The coefficient $P_N$ of a residue is not the contribution of the stratum of the $\HN_N$-solutions, although the value of the Gaussian at $x=iN$ is the exponential of $i$ times the one-loop on-shell action of these solutions (Proposition~\ref{prop:residues}(3)). For a circle bundle $\Mgp{\genus}{p}$ with $\genus\ge2$ and $p\neq0$, $P_N$ is a nonzero polynomial for every $N\ge1$ (Theorem~\ref{thm:closed}), while for $\charge\neq0$ there are no $\HN_N$-solutions on $\Mgp{\genus}{p}$ when $N|p|>2\genus-2$ \PI{5.17(3)}. In several cases the residues are expressed by data of $\mathrm{SU}(2)$, the compact real form of $\SLC$. For circle bundles with $\genus\ge2$ and $Np$ odd, the residue at $x=iN$ is a constant times one term of a $\zeta$-regularized sum. That sum plus an explicit polynomial is an integral over the compact moduli space of stable bundles of rank two with fixed determinant of degree one (Proposition~\ref{prop:thaddeus}, Remark~\ref{rem:thaddeusreading}). For Brieskorn spheres with three exceptional fibres the residues fall into residue groups, one for each irreducible flat $\SLC$-connection (Definition~\ref{def:residuegroup}, Proposition~\ref{prop:residueflat}). At nonzero integer $\khat$ the regularized sum over a residue group is zero unless its connection is conjugate into $\mathrm{SU}(2)$, and then its term has the modulus of the one-loop term of $\mathrm{SU}(2)$ Chern--Simons theory (Theorem~\ref{thm:decoupling}, Corollary~\ref{cor:torsion}). For four exceptional fibres see Proposition~\ref{prop:fourfibres}(3). At other rational $\khat$ the residue groups of the classical solutions can contribute (Propositions~\ref{prop:excrational} and~\ref{prop:fourrational}).
\end{remark}

\subsection{The definition}\label{sec:definition}

At an admissible real coupling $\coup$ the hyperbolic and the elliptic sector are each given their limit along the vertical line through $\coup$, from the side on which the Gaussian of the sector decays. By the rotation identity the sum of the two limits is a combination of the elliptic and the exceptional sector, in which the coefficient of the elliptic sector depends on the sign of the coupling (Proposition~\ref{prop:twodefinitions}). The partition function is this combination, multiplied by a normalization and a phase. It is a definition, motivated by Section~\ref{sec:reduction} and not derived from the path integral.

\begin{definition}[The partition function]\label{def:Z}
Let $\seif=\seif(\genus;(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc))$, the pairs of order $1$ included, with $\eulernumber(\seif)\neq0$, and let $\charge$ be admissible for $\seif$, with the bare level $\kbare=\charge/6$ and the one-loop level $\khat=(\charge-12)/6$. The \emph{partition function} of $\seif$ is
\[
\Zcan(\seif)=e^{i\pi\sgn(\eulernumber(\seif))/4}\,\cNorm_\seif\Big(\big(1+i\sgn(\coup)(-1)^{\genus-1}\big)\cE_\seif(\coup)+\pi i\,\cR_\seif(\coup)\Big),\qquad\coup=\coup_{\seif,\charge},
\]
with the sectors at the real coupling $\coup$ as in Definition~\ref{def:sectors}, and
\[
\cNorm_\seif=e^{\frac{i\pi}4\sgn(\eulernumber(\seif))\,\cfr}\;2^{\genus-1}|\khat|^\genus\prod_{j=1}^\nexc\left(\seifa_j^{-1/2}\,e^{\frac{i\pi}{2\khat}\left(\frac{\seifb_j}{\seifa_j}-12\dedekind{\seifb_j}{\seifa_j}\right)}\right),
\]
where $\cfr=3\kbare/\khat$ is the framing central charge and $\dedekind{\seifb}{\seifa}$ the Dedekind sum \PI{A.62(1)}. The formula defines $\cNorm_\seif$ at every $\charge\neq12$. The two terms are the \emph{elliptic part} $e^{i\pi\sgn(\eulernumber(\seif))/4}\big(1+i\sgn(\coup)(-1)^{\genus-1}\big)\cNorm_\seif\cE_\seif(\coup)$ and the \emph{exceptional part} $e^{i\pi\sgn(\eulernumber(\seif))/4}\cNorm_\seif\,\pi i\,\cR_\seif(\coup)$ of $\Zcan(\seif)$. At a rational admissible $\charge$ both sectors are finite sums (Theorem~\ref{thm:finitesum}), and Proposition~\ref{prop:fourier}(4) decides whether a rational $\charge$ is admissible.
\end{definition}
Here $\dedekind{\seifb}{\seifa}=\sum_{r=1}^{\seifa-1}\saw{\frac r\seifa}\saw{\frac{\seifb r}\seifa}$, with $\saw{y}=y-\lfloor y\rfloor-\frac12$ for $y\notin\Z$ and $\saw{y}=0$ for $y\in\Z$. For example, oriented as links, $\brieskorn(2,3,5)=\seif(0;(2,-1),(3,1),(5,1))$ and $\brieskorn(2,3,7)=\seif(0;(2,1),(3,-1),(7,-1))$. That $\Zcan(\seif)$ does not depend on the presentation of $\seif$ is the first step of the proof of Theorem~\ref{thm:fibind}.

\begin{remark}[The case $\eulernumber(\seif)=0$]\label{rem:euzero}
The partition function is not defined when $\eulernumber(\seif)=0$. For a Seifert fibration over an orientable base of genus $\genus$ this happens exactly when $\betti{\seif}=2\genus+1$ \PI{A.30(4)}, that is, for the geometries $S^2\times\R$, $\Eucl{3}$ and $\Hyp\times\R$ \cite[Thm.~5.3(ii)]{Scott}, as for $\base_\genus\times S^1$, $T^3$ and $S^2\times S^1$. The coupling is then infinite. The statements \PI{5.13} and \PI{7.10} assume a nonzero Euler number, and their conclusions fail on $\base_\genus\times S^1$ by \PI{8.1(1)}. When $\eulernumber(\seif)\neq0$ the geometry is $S^3$, $\Nil$ or $\Gcov$, and every Seifert fibration of a rational homology sphere over an orientable base is in the scope of Definition~\ref{def:Z}.
\end{remark}

\begin{proposition}[The two continuations]\label{prop:twodefinitions}
Let $\cZlit_\seif$ be the value of the hyperbolic sector at real coupling, the limit of $\cH_\seif$ from $\operatorname{Im}\coup<0$. At every admissible $\charge$,
\[
\Zcan(\seif)=e^{i\pi\sgn(\eulernumber(\seif))/4}\,\cNorm_\seif\big(\cE_\seif+\cZlit_\seif\big)(\coup_{\seif,\charge}).
\]
For admissible $\coup>0$, $\cZtot_\seif=\cZlit_\seif+\cE_\seif$. For admissible $\coup<0$, $\cZtot_\seif-\big(\cZlit_\seif+\cE_\seif\big)=2i(-1)^{\genus-1}\cE_\seif$.
\end{proposition}
\begin{proof}
Let $\coup>0$ be admissible. The function $\cH_\seif$ is holomorphic on $\operatorname{Re}\coup>0$ (proof of Theorem~\ref{thm:rotation}), so its continuation from $\operatorname{Im}\coup<0$ takes the value $\cZlit_\seif(\coup)$ at $\coup$, and $\cZtot_\seif(\coup)=\cZlit_\seif(\coup)+\cE_\seif(\coup)$. Let $\coup_0<0$ be admissible. By~\eqref{eq:mirror}, the Abel limits of $\cE_\seif$ at $\coup_0$ and at $-\coup_0$ exist together, and at real coupling the residue sequence at $-\coup_0$ is minus the complex conjugate of that at $\coup_0$, so their $\zeta$-regularized sums exist together. Hence $-\coup_0$ is admissible. Also by~\eqref{eq:mirror}, $\cZlit_\seif(\coup_0)=\lim_{\eta\downarrow0}\overline{\cH_\seif(-\coup_0-i\eta)}=\overline{\cH_\seif(-\coup_0)}$. By Theorem~\ref{thm:rotation} at $-\coup_0$, and by~\eqref{eq:mirror} for the limits from $\operatorname{Im}\coup>0$,
\[
\cZlit_\seif(\coup_0)=\overline{i(-1)^{\genus-1}\cE_\seif(-\coup_0)+\pi i\,\cR_\seif(-\coup_0)}=-i(-1)^{\genus-1}\cE_\seif(\coup_0)+\pi i\,\cR_\seif(\coup_0).
\]
With Corollary~\ref{cor:reduced}, $\cZtot_\seif(\coup_0)-\big(\cZlit_\seif+\cE_\seif\big)(\coup_0)=2i(-1)^{\genus-1}\cE_\seif(\coup_0)$. The two cases together say that $\cE_\seif+\cZlit_\seif=\big(1+i\sgn(\coup)(-1)^{\genus-1}\big)\cE_\seif+\pi i\,\cR_\seif$ at every admissible $\coup$, which with Definition~\ref{def:Z} is the first statement.
\end{proof}

\begin{remark}[Other continuations]\label{rem:continuations}
Each of three other combinations of the sectors fails a property that $\Zcan$ has. On a lens space the sum $\cNorm_\seif\cZtot_\seif$, continued to negative coupling through $\operatorname{Im}\coup>0$, is $e^{-i\pi/4}\Zcan(\seif)$ for $\charge<12$ and $\sgn(\eulernumber(\seif))\,e^{-3i\pi/4}\Zcan(\seif)$ for $\charge>12$. By Theorem~\ref{thm:fibind} it is therefore fibration independent on lens spaces only for $\charge<12$. For every $\seif$ its value on $-\seif$ differs from the complex conjugate of its value on $\seif$ by $2i(-1)^{\genus-1}\,\overline{\cNorm_\seif\cE_\seif}$, which vanishes only where $\cE_\seif$ does. By Proposition~\ref{prop:twodefinitions} the sum $\cNorm_\seif(\cE_\seif+\cZlit_\seif)$ without the phase is $e^{-i\pi\sgn(\eulernumber(\seif))/4}\Zcan(\seif)$, and its product with $e^{-i\pi\sgn(\eulernumber(\seif))/4}$ is $e^{-i\pi\sgn(\eulernumber(\seif))/2}\Zcan(\seif)$. Both factors depend on the sign of $\eulernumber(\seif)$, and $S^3$ has fibrations with both signs. So both sums fail fibration independence on both sides of $\charge=12$. The phase $e^{i\pi\sgn(\eulernumber(\seif))/4}$ of Definition~\ref{def:Z} is the same at every genus. Fibration independence on lens spaces fixes the ratio $i$ of the phases at $\eulernumber(\seif)>0$ and $\eulernumber(\seif)<0$. Since $\Zcan(-\seif)=\overline{\Zcan(\seif)}$ and the phase has modulus one, a sign remains, and it is chosen so that $\Zcan(S^3)=2|\khat|^{-1/2}\sin(\pi/|\khat|)$ (Corollary~\ref{cor:lens}). At higher genus these properties and the gluing theorem (Theorem~\ref{thm:gluing}) leave a factor $(-1)^\genus$ free on each side of $\charge=12$, since it can be included in the handle operator. The condition that the vector of a piece with the opposite orientation is the complex conjugate vector fixes this factor (Proposition~\ref{prop:signs}(3)). With $w=2\sinh\pi x$ for $x>0$ and $w=2\sin\pi\transl$ at $x=i\transl$, the handle operator is then $2|\khat|w^{-2}$. At the compact levels its value at $x=in/K$, $1\le n\le K-1$, is $\rho_{\ksu}(\modS)_{1n}^{-2}$ (Table~\ref{tab:ops}).
\end{remark}

The weight $e^{i\PerretAction}$ is complex conjugated by reversing the orientation of $\seif$ (Remark~\ref{rem:orientationformal}), and also by $\charge\mapsto-\charge$ at fixed $\proj/\lam$ (Proposition~\ref{prop:scaling}). For $\Zcan$ the second symmetry is not $\kbare\mapsto-\kbare$ but $\khat\mapsto-\khat$, that is, $\charge\mapsto24-\charge$ (Proposition~\ref{prop:orientation}).

\begin{proposition}[Orientation reversal and reflection of the central charge]\label{prop:orientation}
Let $\eulernumber(\seif)\neq0$, and let $\charge$ be admissible for $\seif$. Then $\charge$ is admissible for $-\seif$, $24-\charge$ is admissible for $\seif$, and
\[
\Zcan(-\seif)=\overline{\Zcan(\seif)},\qquad Z_{24-\charge}(\seif)=\overline{\Zcan(\seif)}.
\]
\end{proposition}
\begin{proof}
By \PI{A.16(1)}, $-\seif=\seif(\genus;(\seifa_1,-\seifb_1),\dots,(\seifa_\nexc,-\seifb_\nexc))$ and $\eulernumber(-\seif)=-\eulernumber(\seif)$. So $-\seif$ has the same densities as $\seif$, and $\coup_{-\seif,\charge}=-\coup_{\seif,\charge}$. As in the proof of Proposition~\ref{prop:twodefinitions}, a real coupling $\coup$ is admissible if and only if $-\coup$ is. This proves the first statement. Since $\dedekind{-\seifb}{\seifa}=-\dedekind{\seifb}{\seifa}$ \PI{A.63(2)} and $\khat$ and $\cfr$ are real, $\cNorm_{-\seif}=\overline{\cNorm_\seif}$. The phase $e^{i\pi\sgn(\eulernumber)/4}$ and the coefficient $1+i\sgn(\coup)(-1)^{\genus-1}$ are conjugated by the change of sign, and by~\eqref{eq:mirror} $\cE_\seif(-\coup)=\overline{\cE_\seif(\coup)}$ and $\pi i\,\cR_\seif(-\coup)=\overline{\pi i\,\cR_\seif(\coup)}$. Definition~\ref{def:Z} gives $\Zcan(-\seif)=\overline{\Zcan(\seif)}$.

The map $\charge\mapsto24-\charge$ changes the signs of $\khat$ and of $\coup_{\seif,\charge}$, so $24-\charge$ is admissible for $\seif$, and the sectors and the coefficient $1+i\sgn(\coup)(-1)^{\genus-1}$ are conjugated as above. The Dedekind phases of $\cNorm_\seif$ are conjugated and $|\khat|^\genus$ is unchanged. Since $\cfr+1=4+6/\khat$, the product of the phase $e^{i\pi\sgn(\eulernumber(\seif))/4}$ with $e^{i\pi\sgn(\eulernumber(\seif))\cfr/4}$ is $-e^{3\pi i\sgn(\eulernumber(\seif))/2\khat}$, which is also conjugated.
\end{proof}

%% file: paper2/s4_evaluation.tex
\section{Evaluation}\label{sec:evaluation}

At a rational admissible central charge the two sectors that define $\Zcan(\seif)$ are finite sums (Theorem~\ref{thm:finitesum}). The elliptic sector is computed from the Fourier expansion of the density on the imaginary half-axis. Its coefficients for $n>0$ are the sum of an odd quasi-polynomial and a finitely supported function (Proposition~\ref{prop:fourier}). The exceptional sector is computed from the Laurent expansions of the density at the exceptional points. For circle bundles the sums are explicit.

As in Section~\ref{sec:Z}, $\seif$ is a closed Seifert fibration over an orientable base of genus $\genus$ with the pairs $(\seifa_j,\seifb_j)$ and $\eulernumber(\seif)\neq0$, and $\seifL=\prod_j\seifa_j$. The integer $d_\seif$ and the densities $\densX\seif$ and $\densE\seif$ are those of Definition~\ref{def:sectors}, and $\eulerchar^{\mathrm{orb}}=2-2\genus-\sum_j(1-1/\seifa_j)$ is the orbifold Euler characteristic of the base. In this section $n$ denotes an integer variable, except in Corollary~\ref{cor:admissiblecoprime}, where $\nexc$ is the number of pairs.

\subsection{Fourier coefficients and the finite sum}\label{sec:finitesum}

At a rational admissible coupling the elliptic and the exceptional sector are finite sums (Theorem~\ref{thm:finitesum}). For genus at most one and pairwise coprime orders every rational $\charge\neq12$ is admissible (Corollary~\ref{cor:admissiblecoprime}).

\begin{proposition}[Fourier coefficients]\label{prop:fourier}
Let $w_\seif(n)$, $n\in\Z$, be the Fourier coefficients of the finite part of $\densE\seif$, that is, of the average of the boundary values $\densE\seif(\transl+i0)$ and $\densE\seif(\transl-i0)$, so that this distribution is $\sum_{n\in\Z}w_\seif(n)\,e^{i\pi n\transl/\seifL}$.
\begin{enumerate}
\item $w_\seif$ is even. There are unique functions $\wper{\seif}{q}$ of period $2\seifL$ and a unique even, finitely supported function $c_\seif$ on $\Z$ with $c_\seif(0)=w_\seif(0)$ such that $w_\seif(n)=\sum_{q=0}^{d_\seif-1}\wper{\seif}{q}(n)\,n^q+c_\seif(n)$ for $n>0$.
\item (Parity law.) $\wper{\seif}{q}$ has parity $(-1)^{q+1}$. The quasi-polynomial $Q(n)=\sum_q\wper{\seif}{q}(n)n^q$ is therefore odd, and $w_\seif(n)=\sgn(n)Q(n)+c_\seif(n)$ for every $n\in\Z$.
\item $c_\seif\neq0$ if and only if $\eulerchar^{\mathrm{orb}}\ge0$, and $c_\seif(n)\neq0$ only for $|n|\le\seifL\eulerchar^{\mathrm{orb}}$ with $n\equiv\seifL\eulerchar^{\mathrm{orb}}\pmod2$. If $\eulerchar^{\mathrm{orb}}>0$, then $\genus=0$ and $c_\seif(\pm\seifL\eulerchar^{\mathrm{orb}})=-1$.
\item For $\operatorname{Im}\coup>0$, $\cE_\seif(\coup)=\frac12\sqrt{\coup/i}\,\sum_{n\in\Z}w_\seif(n)\,e^{i\pi\coup n^2/4\seifL^2}$. A rational coupling $\coup\neq0$ is admissible for $\seif$ if and only if the mean of $\wper{\seif}{q}\,\chi_{\coup/4\seifL^2}$ over a period vanishes for every $q$, where $\chi_\beta(n)=e^{i\pi\beta n^2}$.
\end{enumerate}
\end{proposition}
\begin{proof}
Write $\eulerchar=\eulerchar^{\mathrm{orb}}$ and $u=e^{i\pi\transl/\seifL}$, and put
\[
R(u)=\frac{\prod_j\big(u^{\seifL/\seifa_j}-u^{-\seifL/\seifa_j}\big)}{\big(u^\seifL-u^{-\seifL}\big)^{d_\seif}}=u^{-\seifL\eulerchar}\,\frac{\prod_j\big(u^{2\seifL/\seifa_j}-1\big)}{\big(u^{2\seifL}-1\big)^{d_\seif}}.
\]
Then $\densE\seif(\transl)=(-1)^{\genus-1}R(u)$ and $\densX\seif(x)=R(e^{\pi x/\seifL})$. The function $R$ satisfies $R(1/u)=R(u)$ and $R(-u)=(-1)^{\seifL\eulerchar}R(u)$, its poles in $\C\setminus\{0\}$ lie at the $2\seifL$-th roots of unity and have order at most $d_\seif$, and $R(u)=u^{-\seifL\eulerchar}(1+O(u))$ at $u=0$. Its partial fraction decomposition is
\[
R(u)=T(u)+\sum_{\zeta^{2\seifL}=1}\ \sum_{m=1}^{d_\seif}A_{\zeta,m}\,(1-u/\zeta)^{-m},
\]
with $T$ a Laurent polynomial and constants $A_{\zeta,m}$. Let $b_m(n)=\binom{n+m-1}{m-1}$, a polynomial in $n$ of degree $m-1$ that vanishes at $n=-1,\dots,1-m$. The expansion of $(1-u/\zeta)^{-m}$ at $u=0$ is $\sum_{n\ge0}b_m(n)\zeta^{-n}u^n$, and its expansion at $u=\infty$ is $-\sum_{n<0}b_m(n)\zeta^{-n}u^n$. Both expansions are in the proof of Lemma~\ref{lem:popoviciu}. Put $Q_0(n)=\sum_{\zeta,m}A_{\zeta,m}b_m(n)\zeta^{-n}$, a quasi-polynomial of period $2\seifL$ and degree at most $d_\seif-1$, and let $t(n)$ be the coefficient of $u^n$ in $T$. The boundary values $\densE\seif(\transl+i0)$ and $\densE\seif(\transl-i0)$ are the sums, as distributions, of the expansions of $(-1)^{\genus-1}R$ at $u=0$ and at $u=\infty$, and the finite part is their average. Hence
\[
w_\seif(n)=(-1)^{\genus-1}\Big(t(n)+\tfrac12\,\sgn_+(n)\,Q_0(n)\Big),
\]
with $\sgn_+(n)=1$ for $n\ge0$ and $\sgn_+(n)=-1$ for $n<0$. Since $R(1/u)=R(u)$, $w_\seif$ is even. Since $t(n)=0$ for large $|n|$, it follows that $Q_0(-n)=-Q_0(n)$ for large $n$, and hence for all $n$, because a quasi-polynomial is determined by its values at large $n$. In particular $Q_0(0)=0$ and $\sgn_+(n)Q_0(n)=\sgn(n)Q_0(n)$. This proves (1) and (2), with $Q=\frac12(-1)^{\genus-1}Q_0$ and $c_\seif(n)=(-1)^{\genus-1}t(n)$, since the decomposition $Q(n)=\sum_q\wper{\seif}{q}(n)n^q$ with periodic $\wper{\seif}{q}$ is unique.

For (3), note that $R-T$ is holomorphic at $u=0$ and vanishes at $u=\infty$. Therefore the terms of $T$ with negative exponents are the principal part of $R$ at $u=0$, and the other terms of $T$ are the terms with nonnegative exponents of the expansion of $R$ at $u=\infty$, where $R(u)=u^{\seifL\eulerchar}(1+O(1/u))$. Hence $T=0$ if $\eulerchar<0$, and $T=1$ if $\eulerchar=0$. If $\eulerchar>0$, the exponents of $T$ lie in $[-\seifL\eulerchar,\seifL\eulerchar]$, and the coefficients of $u^{\pm\seifL\eulerchar}$ are $1$. Since $\eulerchar\le2-2\genus$, $\genus=0$ in this case, and $c_\seif(\pm\seifL\eulerchar)=-1$. By the uniqueness of the decomposition, $T(-u)=(-1)^{\seifL\eulerchar}T(u)$, so $t(n)=0$ unless $n\equiv\seifL\eulerchar\pmod2$.

For (4), let $\operatorname{Im}\coup>0$. By Definition~\ref{def:sectors}, $\cE_\seif(\coup)$ is half the integral of the finite-part distribution $\densE\seif$ against the Schwartz function $e^{-i\pi\transl^2/\coup}$. Its Fourier series converges as a tempered distribution, and $\int_\R e^{i\pi n\transl/\seifL}e^{-i\pi\transl^2/\coup}\,d\transl=\sqrt{\coup/i}\,e^{i\pi\coup n^2/4\seifL^2}$, which gives the series. Let $\coup_0$ be rational and put $\coup=\coup_0+i\eta$ with $\eta\downarrow0$. Then $e^{i\pi\coup n^2/4\seifL^2}=\chi_{\coup_0/4\seifL^2}(n)\,e^{-\varepsilon n^2}$ with $\varepsilon=\pi\eta/4\seifL^2$, and $\chi_{\coup_0/4\seifL^2}$ is periodic. If all the means vanish, Lemma~\ref{lem:abel} gives the limit. If some mean is nonzero, let $q$ be the largest index with a nonzero mean. By Lemma~\ref{lem:abel} the term of $\wper{\seif}{q}$ grows like a nonzero multiple of $\varepsilon^{-(q+1)/2}$, and the other terms are $O(\varepsilon^{-q/2})$, so the limit does not exist. At rational $\coup_0$ the $\zeta$-regularized residue sum of Definition~\ref{def:zeta} is always defined, by~\eqref{eq:residueexpansion}, so admissibility is the existence of this limit.
\end{proof}

By Proposition~\ref{prop:fourier}(2) and~(4), for $\operatorname{Im}\coup>0$ every elliptic sector is $\frac12\sqrt{\coup/i}$ times the sum of a series $\sum_{n\in\Z}\sgn(n)\,Q(n)\,e^{i\pi\coup n^2/4\seifL^2}$ and of a finite sum. The series is a \emph{false theta series}, that is, a theta series with the additional signs $\sgn(n)$.

\begin{example}[Fourier coefficients]\label{ex:fourier}
\leavevmode
\begin{enumerate}
\item For $\Mgp{\genus}{p}$, $\seifL=1$. For $\genus\ge2$, $w(\pm2m)=\frac12(-1)^{\genus-1}\binom{m+\genus-2}{2\genus-3}$ for $m\ge1$, and all other coefficients are zero. For $\genus=1$, $\densE{}=1$ and $w=\delta_0$. For $\genus=0$, $\densE{}(\transl)=4\sin^2\pi\transl$, so $w(0)=2$ and $w(\pm2)=-1$.
\item For Brieskorn spheres with three exceptional fibres the poles of $\densE\seif$ are simple and the eight exponents $\pm\seifL/\seifa_1\pm\seifL/\seifa_2\pm\seifL/\seifa_3$ of the numerator are distinct modulo $2\seifL$, so $w_\seif(n)=\frac12\sgn(n)\chi(n)+c_\seif(n)$ with $\chi$ an odd periodic function with values in $\{0,\pm1\}$. By Corollary~\ref{cor:admissiblecoprime} every rational coupling $\coup\neq0$ is admissible.
\item For lens spaces $\eulerchar^{\mathrm{orb}}>0$ and $\densE\seif$ has no poles, so $\densE\seif$ is a trigonometric polynomial, $\cR_\seif=0$ and $c_\seif=w_\seif$.
\end{enumerate}
\end{example}

\begin{proposition}[The residues determine the principal parts of the density]\label{prop:stokeskernel}
The function $\densX\seif$ is periodic under $x\mapsto x+2i\seifL$. The residues of $\densX\seif e^{i\pi x^2/\coup}$ at the points $x=iN$, $N\ge1$, as functions of $\coup$, determine the principal parts of $\densX\seif$ at all the points $iN$, $N\in\Z$. Let $\mathrm{ML}$ be the limit, as $M\to\infty$, of the sum of these principal parts over the points $iN$ with $|N|\le M$. Then, with $c_\seif$ as in Proposition~\ref{prop:fourier}(1),
\[
\densX\seif-\mathrm{ML}=(-1)^{\genus-1}\sum_{|n|\le\seifL\eulerchar^{\mathrm{orb}}}c_\seif(n)\,e^{\pi nx/\seifL}.
\]
\end{proposition}
\begin{proof}
Since $\seifL/\seifa_j\in\Z$, every factor of $\densX\seif$ is invariant under $x\mapsto x+2i\seifL$. By~\eqref{eq:residueexpansion}, the residue at $iN$ is $e^{-i\pi N^2/\coup}\sum_ja_{-1-j}(N)h_j(N,1/\coup)$, where $h_j(N,y)=\sum_{l\le j/2}(-2\pi Ny)^{j-2l}(i\pi y)^l/(j-2l)!\,l!$ is a polynomial in $y$ of degree $j$ with leading coefficient $(-2\pi N)^j/j!$. For $N\neq0$ the coefficients $a_{-1-j}(N)$ are therefore determined by the residue as a function of $\coup$, from the largest $j$ down. By periodicity and evenness they determine the principal parts at all the $iN$, $N\in\Z$.

In the notation of the proof of Proposition~\ref{prop:fourier}, $\densX\seif(x)=T(e^{\pi x/\seifL})+\Phi(x)$ with $\Phi(x)=\sum_{\zeta,m}A_{\zeta,m}(1-e^{\pi x/\seifL}/\zeta)^{-m}$. Since $(1-u^{-1}\zeta^{-1})^{-m}-1$ vanishes at $u=\infty$ and has its only pole at $u=\zeta^{-1}$, the Laurent polynomial in the decomposition of $R(1/u)$ of the same form is $T(1/u)+\sum_{\zeta,m}A_{\zeta,m}$. As $R(1/u)=R(u)$, its constant term $t(0)+\sum_{\zeta,m}A_{\zeta,m}$ equals $t(0)$, so $\sum_{\zeta,m}A_{\zeta,m}=0$. Hence $\Phi(x)\to0$ as $\operatorname{Re}x\to\pm\infty$, uniformly in $\operatorname{Im}x$. Grouping the poles $iN$ with $|N|\le M$ by their class modulo $2\seifL$ changes the symmetric partial sums by at most $4\seifL$ terms of size $O(1/M)$. Since the symmetric sum of $(y-2i\seifL t)^{-1}$ over $t\in\Z$ is $\frac\pi{2\seifL}\coth\frac{\pi y}{2\seifL}$, the symmetric sum of the principal parts converges to
\[
\mathrm{ML}(x)=\sum_{N_0=0}^{2\seifL-1}\ \sum_{k=1}^{d_\seif}a_{-k}(N_0)\,\frac{(-1)^{k-1}}{(k-1)!}\,\frac{d^{k-1}}{dx^{k-1}}\Big(\frac\pi{2\seifL}\coth\frac{\pi(x-iN_0)}{2\seifL}\Big).
\]
As $\operatorname{Re}x\to\pm\infty$, $\mathrm{ML}(x)\to\pm\frac\pi{2\seifL}\sum_{N_0}a_{-1}(N_0)$, uniformly in $\operatorname{Im}x$, and this is $0$ because $a_{-1}$ is odd. Thus $\Phi-\mathrm{ML}$ is entire and invariant under $x\mapsto x+2i\seifL$, so it is a holomorphic function of $u=e^{\pi x/\seifL}\in\C^\times$, and it tends to $0$ at $u=0$ and at $u=\infty$. Hence $\Phi=\mathrm{ML}$, and $\densX\seif-\mathrm{ML}=T(e^{\pi x/\seifL})=(-1)^{\genus-1}\sum_nc_\seif(n)e^{\pi nx/\seifL}$ by the proof of Proposition~\ref{prop:fourier}.
\end{proof}

If $\eulerchar^{\mathrm{orb}}<0$ the finite sum in Proposition~\ref{prop:stokeskernel} is zero (Proposition~\ref{prop:fourier}(3)). The residues at the exceptional points, as functions of the coupling, then determine the density, and with it the hyperbolic and the elliptic sector.

\begin{keyresult}
\begin{theorem}[The partition function as a finite sum; Theorem~A]\label{thm:finitesum}
Let $\eulernumber(\seif)\neq0$, let $\charge$ be rational and admissible for $\seif$, and put $\coup=\coup_{\seif,\charge}$. Let $w_\seif$, $\wper{\seif}{q}$, $c_\seif$ and $\chi_\beta(n)=e^{i\pi\beta n^2}$ be as in Proposition~\ref{prop:fourier}, let $a_k(N)$ be the coefficient of $(x-iN)^k$ in the Laurent expansion of $\densX\seif$ at $x=iN$, and put $\chi'_\coup(N)=e^{-i\pi N^2/\coup}$. The functions $\wper{\seif}{q}$, $a_k$, $\chi_{\coup/4\seifL^2}$ and $\chi'_\coup$ are periodic, and with the finite sums $\zeta_q$ of Definition~\ref{def:zeta},
\begin{gather*}
\cE_\seif(\coup)=\tfrac12\sqrt{\coup/i}\,\Big(w_\seif(0)+2\sum_{q=0}^{d_\seif-1}\zeta_q[\wper{\seif}{q}\chi_{\coup/4\seifL^2}]+2\sum_{n\ge1}c_\seif(n)\,\chi_{\coup/4\seifL^2}(n)\Big),\\
\cR_\seif(\coup)=\sum_{j=0}^{d_\seif-1}\sum_{l=0}^{\lfloor j/2\rfloor}\frac{(-2\pi/\coup)^{j-2l}\,(i\pi/\coup)^l}{(j-2l)!\,l!}\,\zeta_{j-2l}[a_{-1-j}\chi'_\coup].
\end{gather*}
For $\coup=r/s$ in lowest terms with $s>0$, the products to which $\zeta_q$ is applied in the first formula have the period $4\seifL^2s$, and those in the second have the period $2\seifL|r|$. The numbers $\zeta_q$ do not depend on the period that is used.
\end{theorem}
\end{keyresult}
\begin{proof}
Since $\coup$ is rational, $\chi_{\coup/4\seifL^2}$ and $\chi'_\coup$ are periodic. So is $\wper{\seif}{q}$, of period $2\seifL$ (Proposition~\ref{prop:fourier}(1)), and so is $a_k$, of period $2\seifL$ (proof of Theorem~\ref{thm:rotation}). The formula for $\cE_\seif$ follows from Proposition~\ref{prop:fourier}(4): at $\coup+i\eta$ the series is $\frac12\sqrt{(\coup+i\eta)/i}$ times $w_\seif(0)+2\sum_{n\ge1}w_\seif(n)\chi_{\coup/4\seifL^2}(n)e^{-\varepsilon n^2}$, with $\varepsilon=\pi\eta/4\seifL^2$, and by Proposition~\ref{prop:fourier}(1) and Lemma~\ref{lem:abel} its limit is the stated finite sum, the means being zero by admissibility. For $\cR_\seif$, the residue at $x=iN$ is~\eqref{eq:residueexpansion}, a sum of terms $N^{j-2l}a_{-1-j}(N)\chi'_\coup(N)$, each a power of $N$ times a periodic function, and Definition~\ref{def:zeta} gives its $\zeta$-regularized sum over $N\ge1$.
\end{proof}
For Seifert fibred homology spheres with three exceptional fibres, finite sums of this kind at rational level are in Chung \cite[(2.16)--(2.18)]{Chung19}. Kucharski \cite[(3.6)]{Kucharski} gives the limits at rational numbers of the false theta functions that occur for Seifert fibrations with three exceptional fibres.

\begin{corollary}[Admissibility and the residue sum]\label{cor:admissibility}
Let $\coup\neq0$ be rational. The limits of $\cE_\seif(\coup+i\eta)$ and $\cR_\seif(\coup+i\eta)$ as $\eta\downarrow0$ exist together, and $\coup$ is admissible for $\seif$ if and only if they exist. In that case the limit of $\cR_\seif(\coup+i\eta)$ is the $\zeta$-regularized sum of the residues.
\end{corollary}
\begin{proof}
Let $\coup>0$. On $\operatorname{Re}\coup>0$, $\operatorname{Im}\coup>0$, Theorem~\ref{thm:rotation} gives $i(-1)^{\genus-1}\cE_\seif+\pi i\,\cR_\seif=\cH_\seif$, and $\cH_\seif$ is holomorphic at $\coup$, so one limit exists exactly when the other does. By~\eqref{eq:mirror} the same follows for $\coup<0$. At rational $\coup$ the $\zeta$-regularized sum is always defined, so by Definition~\ref{def:admissible} $\coup$ is admissible exactly when the limit of $\cE_\seif(\coup+i\eta)$ exists. The last step of the proof of Theorem~\ref{thm:rotation} uses only the convergence of $\cR_\seif(\coup+i\eta)$, for either sign of $\coup$, and shows that its limit is the $\zeta$-regularized sum.
\end{proof}

A rational coupling $\coup$ is admissible if the coefficients of the negative powers of $x-iN$ in the Laurent expansions of the density at the points $x=iN$, times $e^{-i\pi N^2/\coup}$, have mean zero over a period in $N$. For genus at most one and pairwise coprime orders this follows from a symmetry. These coefficients are sums of constants times products of $(-1)^{Nd_\seif}$ and of one factor $\sin(\pi N/\seifa_j)$ or $\cos(\pi N/\seifa_j)$ for each $j$. Let $\seifa_m$ be an odd order, and write the period as the product of its largest divisor formed from the primes dividing $\seifa_m$ and a complementary divisor. Replace $N$ by the index that is congruent to $-N$ modulo the first divisor and to $N$ modulo the second. This does not change $N^2$ modulo the period, so it does not change the exponential. It changes the sign of $\sin(\pi N/\seifa_m)$ and no other factor. The products without a factor $\sin(\pi N/\seifa_m)$ with $\seifa_m$ odd do not contribute to the means, by parity and by the order of the pole.

\begin{corollary}[Genus at most one]\label{cor:admissiblecoprime}
Let $\genus\le1$, let the orders $\seifa_1,\dots,\seifa_\nexc$ be pairwise coprime, and let $\eulernumber(\seif)\neq0$. Then every rational coupling $\coup\neq0$ and every rational $\charge\neq12$ is admissible for $\seif$. In particular this holds for every Seifert fibred integral homology sphere.
\end{corollary}
\begin{proof}
Let $\coup=r/s\neq0$ be rational. By the last step of the proof of Theorem~\ref{thm:rotation} and Lemma~\ref{lem:abel}, $\cR_\seif(\coup+i\eta)$ converges as $\eta\downarrow0$ if the mean of $a_{-1-\ell}\chi'_\coup$ over a period vanishes for every $\ell\ge0$, and then $\coup$ is admissible by Corollary~\ref{cor:admissibility}. For even $\ell$ the mean vanishes by parity, as shown there. Let $\ell$ be odd. Since $\sinh\pi(iN+t)=(-1)^N\sinh\pi t$ and $\sinh(\pi(iN+t)/\seifa)=i\sin(\pi N/\seifa)\cosh(\pi t/\seifa)+\cos(\pi N/\seifa)\sinh(\pi t/\seifa)$,
\[
\densX\seif(iN+t)=(-1)^{Nd_\seif}\sum_Si^{|S|}\prod_{j\in S}\sin\frac{\pi N}{\seifa_j}\prod_{j\notin S}\cos\frac{\pi N}{\seifa_j}\,F_S(t),
\]
where $S$ runs over the subsets of $\{1,\dots,\nexc\}$ and
\[
F_S(t)=(2\sinh\pi t)^{-d_\seif}\prod_{j\in S}2\cosh(\pi t/\seifa_j)\prod_{j\notin S}2\sinh(\pi t/\seifa_j).
\]
The function $F_S$ has parity $(-1)^{|S|}$ and a pole of order at most $2\genus-2+|S|$ at $t=0$. The coefficient of $t^{-1-\ell}$ in $F_S$ is therefore zero unless $|S|$ is even and $2\genus-2+|S|\ge2$. Since $\genus\le1$, such an $S$ has at least two elements, and it contains an index $m$ with $\seifa_m$ odd, since at most one order is even. If $\seifa_m=1$ the term of $S$ vanishes. Otherwise let $P=\operatorname{lcm}(2\seifL,2|r|)$, a period of $a_k$ and of $\chi'_\coup$, let $P_m$ be the largest divisor of $P$ whose prime factors divide $\seifa_m$, and let $\iota_m$ be the involution of $\Z/P$ with $\iota_m(N)\equiv-N\pmod{P_m}$ and $\iota_m(N)\equiv N\pmod{P/P_m}$. Then $\iota_m(N)^2\equiv N^2\pmod P$, so $\iota_m$ preserves $\chi'_\coup$. Since $\seifa_m$ is odd and coprime to the other orders, $\iota_m(N)\equiv-N\pmod{2\seifa_m}$, and $\iota_m(N)\equiv N$ modulo $2$ and modulo $2\seifa_j$ for $j\neq m$. Thus $\iota_m$ changes the sign of $\sin(\pi N/\seifa_m)$ and preserves the other factors of the term of $S$, including $(-1)^{Nd_\seif}$. Hence the mean of that term times $\chi'_\coup$ vanishes, and so does the mean of $a_{-1-\ell}\chi'_\coup$. This proves the statement for rational couplings. For rational $\charge\neq12$ the coupling $\coup_{\seif,\charge}=-2/\eulernumber(\seif)\khat$ is rational and nonzero. A Seifert fibred integral homology sphere has $\genus=0$, pairwise coprime orders and $\eulernumber(\seif)=\pm1/\seifL\neq0$ \PI{A.31(1)}.
\end{proof}

\begin{remark}[Comparison and sharpness]\label{rem:admcoprime}
For Seifert fibred homology spheres with at least three exceptional fibres, Corollary~\ref{cor:admissiblecoprime} is equivalent, by Proposition~\ref{prop:fourier}(4), to the first statement of Proposition~4.6 of Andersen, Han, Li, Mistegård, Sauzin and Sun \cite{AndersenHLMSS}. Their periodic functions $\chi_j$ \cite[Prop.~4.3, (4.15)]{AndersenHLMSS} are $2\wper{\seif}{j}$ if the number of exceptional fibres is odd and $-2\wper{\seif}{j}$ if it is even, and their $\alpha$ is $\coup/2\seifL$. Neither hypothesis of Corollary~\ref{cor:admissiblecoprime}, $\genus\le1$ or pairwise coprime orders, can be dropped. For $\seif=\seif(0;(2,1),(2,1),(2,1),(2,1))$, with $\eulernumber(\seif)=-2$, the density $\densE\seif(\transl)=\tan^2(\pi\transl/2)$ has the Fourier coefficient $2(-1)^{m-1}m$ at $e^{\pm i\pi m\transl}$ for $m\ge1$. At $\charge=18$, where $\coup=1$, the mean of $(-1)^{m-1}e^{i\pi m^2/4}$ over $m$ modulo $4$ is $\frac12e^{i\pi/4}$, so $\charge=18$ is not admissible (Proposition~\ref{prop:fourier}(4)). For circle bundles of genus at least two the couplings $\coup=r/s$ with $rs$ even are not admissible (Proposition~\ref{prop:adm}).
\end{remark}

\subsection{Circle bundles}\label{sec:circlebundles}

For circle bundles the sectors are explicit finite sums (Theorem~\ref{thm:closed}). On the three-sphere $\Zcan(S^3)=2|\khat|^{-1/2}\sin(\pi/|\khat|)$ (Corollary~\ref{cor:lens}). A circle bundle $\Mgp{\genus}{p}=\seif(\genus;(1,-p))$ has no exceptional fibres. The integrand of its hyperbolic and of its elliptic sector is a constant times the product of the Weyl density (Proposition~\ref{prop:haar}(1)), the $\genus$-th power of the handle operator (Table~\ref{tab:ops}) and the degree operator $\cO_p$ (Proposition~\ref{prop:degreeop}(1)). Here $\eulernumber(\Mgp{\genus}{p})=p$, and for $p\neq0$ the coupling is $\coup=-2/(p\khat)$. The sectors depend only on $\genus$ and $\coup$. We write $\cE_\genus$, $\cR_\genus$, $\cH_\genus$ and $\cZtot_\genus$ for them. For $\genus\le1$ the densities have no poles, and for $\genus\ge2$ they have a pole of order $2\genus-2$ at every exceptional point.

\begin{proposition}[The sectors in genus $0$ and $1$]\label{prop:lowgenus}
The exceptional sectors vanish, and with the principal branches
\[
\cH_0=\sqrt{i\coup}\,(e^{i\pi\coup}-1),\qquad\cE_0=\sqrt{\coup/i}\,(1-e^{i\pi\coup}),\qquad\cH_1=\tfrac12\sqrt{i\coup},\qquad\cE_1=\tfrac12\sqrt{\coup/i}.
\]
In particular $(1+i\sgn(\coup))\cE_1=\sqrt{|\coup|/2}$. The partition function in the fibration framing (Definition~\ref{def:Zframed}), which differs from $\Zcan$ by a phase, is $\Zfib(\Mgp{1}{p})=|\khat|\,e^{i\pi(p+\sgn(p))/4}\sqrt{|\coup|/2}$, of modulus $|\khat|^{1/2}|p|^{-1/2}$.
\end{proposition}
\begin{proof}
For $\genus=0$ the densities are $(2\sinh\pi x)^2=e^{2\pi x}+e^{-2\pi x}-2$ and $4\sin^2\pi\transl=2-e^{2\pi i\transl}-e^{-2\pi i\transl}$, and for $\genus=1$ both are $1$. They have no poles, so the exceptional sectors vanish, the finite parts are ordinary integrals, and the contours may be moved to $\R$. For $m\in\Z$,
\begin{align*}
\int_\R e^{2\pi mx}e^{i\pi x^2/\coup}\,dx&=\sqrt{i\coup}\,e^{i\pi\coup m^2}\qquad(\operatorname{Im}\coup<0),\\
\int_\R e^{2\pi im\transl}e^{-i\pi\transl^2/\coup}\,d\transl&=\sqrt{\coup/i}\,e^{i\pi\coup m^2}\qquad(\operatorname{Im}\coup>0),
\end{align*}
with the principal branches, since $\operatorname{Re}(i\coup)>0$ in the first integral and $\operatorname{Re}(\coup/i)>0$ in the second. Let $\seif=\Mgp{\genus}{p}$ with $\genus\le1$ and $p\neq0$. The densities have no poles, so by Definition~\ref{def:sectors} the hyperbolic sector is $\frac12\int_\R\densX\seif(x)\,e^{i\pi x^2/\coup}\,dx$ and the elliptic sector is $\frac12\int_\R\densE\seif(\transl)\,e^{-i\pi\transl^2/\coup}\,d\transl$. With the expansions of the densities above, these are combinations of the two integrals just computed. This gives the four formulas. The elliptic sectors extend continuously to the real axis, so every $\charge\neq12$ is admissible for $\Mgp{0}{p}$ and $\Mgp{1}{p}$. Under the continuation of $\cH$ across $\operatorname{Re}\coup>0$, $i\coup$ stays in the upper half-plane, so the principal branch of $\sqrt{i\coup}$ continues. At real $\coup$, the limit from $\operatorname{Im}\coup>0$ is $\sqrt{\coup/i}=|\coup|^{1/2}e^{-i\pi\sgn(\coup)/4}$, and so $(1+i\sgn(\coup))\cE_1=\sqrt{|\coup|/2}$. By Definition~\ref{def:Zframed}, with $\fibconst{\modT^{-p}\modS}=e^{i\pi p/4}$ (proof of Proposition~\ref{prop:degreeop}) and $\sgn(\eulernumber)=\sgn(p)$,
\begin{equation}\label{eq:Zfib}
\Zfib(\Mgp{\genus}{p})=e^{i\pi(p+\sgn(p))/4}\,2^{\genus-1}|\khat|^\genus\Big(\big(1+i\sgn(\coup)(-1)^{\genus-1}\big)\cE_\genus(\coup)+\pi i\,\cR_\genus(\coup)\Big).
\end{equation}
At $\genus=1$ this is $|\khat|e^{i\pi(p+\sgn(p))/4}\sqrt{|\coup|/2}$, and $|\coup|=2/|p\khat|$ gives the modulus.
\end{proof}

By Definition~\ref{def:Z} and~\eqref{eq:Zfib}, the partition function in the canonical framing is $\Zcan(\Mgp{\genus}{p})=e^{i\pi(3\sgn(p)-p)(\frac14+\frac1{2\khat})}\,\Zfib(\Mgp{\genus}{p})$. For $\unitT\base_2=\Mgp{2}{-2}$ at $\charge=18$ the factor is $e^{-3\pi i/4}$.

\begin{corollary}[Lens spaces and $S^3$]\label{cor:lens}
For every $p\neq0$, in the fibration framing (Definition~\ref{def:Zframed}),
\[
\Zfib(\Mgp{0}{p})=-\sgn(\coup)\sqrt{2|\coup|}\;e^{i\pi(\coup/2+p/4+\sgn(p)/4)}\,\sin\frac{\pi\coup}2.
\]
In the canonical framing both fibrations $\Mgp{0}{\pm1}$ of $S^3$ give $\Zcan(S^3)=2|\khat|^{-1/2}\sin(\pi/|\khat|)$ at every $\charge\neq12$. It vanishes exactly at $\charge=12\pm6/m$, $m\in\Z_{\ge1}$, and at $\charge=12-6K$ with $K\ge2$ it is $\sqrt2\,\WRT{\ksu}(S^3)$, where $\WRT{\ksu}(S^3)=\rho_{\ksu}(\modS)_{11}$ is the $\mathrm{SU}(2)$ invariant at level $\ksu=K-2$ in the canonical framing, an entry of the $\modS$-matrix of $\mathrm{SU}(2)$ at this level (Definition~\ref{def:compactlevels}).
\end{corollary}
\begin{proof}
Every $\charge\neq12$ is admissible (proof of Proposition~\ref{prop:lowgenus}). By~\eqref{eq:Zfib} and Proposition~\ref{prop:lowgenus}, $\Zfib(\Mgp{0}{p})=\frac12e^{i\pi(p+\sgn(p))/4}(1-i\sgn(\coup))\sqrt{\coup/i}\,(1-e^{i\pi\coup})$. At real $\coup$, $(1-i\sgn(\coup))\sqrt{\coup/i}=-i\sgn(\coup)\sqrt{2|\coup|}$, and $1-e^{i\pi\coup}=-2ie^{i\pi\coup/2}\sin\frac{\pi\coup}2$, which gives the formula. The partition functions in the two framings differ only in the constant in front of the sectors. The constant $\cNorm_{\Mgp{0}{p}}$ of Definition~\ref{def:Z} contains $e^{i\pi\sgn(p)\cfr/4}$ and, since $\dedekind{-p}{1}=0$, the factor $e^{-i\pi p/2\khat}$ of the pair $(1,-p)$. In $\Zfib$ the factor $\fibconst{\modT^{-p}\modS}=e^{i\pi p/4}$ is in place of both. With $\cfr=3\kbare/\khat=3+6/\khat$,
\[
\Zcan(\Mgp{0}{p})=e^{i\pi(3\sgn(p)-p)(\frac14+\frac1{2\khat})}\,\Zfib(\Mgp{0}{p}).
\]
For $p=\pm1$, $3\sgn(p)-p=2p$ and $\coup/2=-p/\khat$, so the phases combine to $e^{i\pi p}=-1$, and $\Zcan(\Mgp{0}{p})=\sgn(\coup)\sqrt{2|\coup|}\sin\frac{\pi\coup}2$. With $\sgn(\coup)=-p\sgn(\khat)$, $\sqrt{2|\coup|}=2|\khat|^{-1/2}$ and $\sin\frac{\pi\coup}2=-p\sin\frac\pi\khat$, this is $2|\khat|^{-1/2}\sgn(\khat)\sin\frac\pi\khat=2|\khat|^{-1/2}\sin\frac\pi{|\khat|}$ for both signs of $p$. It vanishes exactly when $1/|\khat|\in\Z_{\ge1}$, that is, at $\charge-12=6\khat=\pm6/m$. At $\khat=-K$ it is $2K^{-1/2}\sin\frac\pi K=\sqrt2\,\rho_{\ksu}(\modS)_{11}$, which is $\sqrt2\,\WRT{\ksu}(S^3)$ by the normalization of Section~\ref{sec:normalization}.
\end{proof}

\begin{theorem}[Closed form for circle bundles]\label{thm:closed}
Let $\genus\ge2$ and let $\coup$ be admissible for $\Mgp{\genus}{p}$. Put $\chi_\coup(n)=e^{i\pi\coup n^2}$ and $\chi'_\coup(N)=e^{-i\pi N^2/\coup}$. Let $e_0,\dots,e_{2\genus-3}$ be the numbers with $\sum_{q=0}^{2\genus-3}e_qn^q=\binom{n+\genus-2}{2\genus-3}$. Write $[v^m]f$ for the coefficient of $v^m$ in the expansion of $f(v)$ at $v=0$, and put $\sigma_j=[v^{2j}](\pi v/\sinh\pi v)^{2\genus-2}$ and $m_j=2\genus-3-2j$. For $N\ge1$ the residue of $(2\sinh\pi x)^{2-2\genus}e^{i\pi x^2/\coup}$ at $x=iN$ is $e^{-i\pi N^2/\coup}P_N(1/\coup)$ with
\[
P_N(y)=(2\pi)^{2-2\genus}\sum_{j=0}^{\genus-2}\sigma_j\sum_{l=0}^{\lfloor m_j/2\rfloor}\frac{(-2\pi Ny)^{m_j-2l}\,(i\pi y)^l}{(m_j-2l)!\,l!},
\]
and the sectors are the finite Bernoulli--Gauss sums
\begin{gather*}
\cE_\genus=\frac{(-1)^{\genus-1}}2\sqrt{\coup/i}\,\sum_qe_q\,\zeta_q[\chi_\coup],\\
\cR_\genus=(2\pi)^{2-2\genus}\sum_{j=0}^{\genus-2}\sigma_j\sum_{l=0}^{\lfloor m_j/2\rfloor}\frac{(-2\pi/\coup)^{m_j-2l}(i\pi/\coup)^l}{(m_j-2l)!\,l!}\,\zeta_{m_j-2l}[\chi'_\coup].
\end{gather*}
\end{theorem}
\begin{proof}
The density $(2\sinh\pi x)^{2-2\genus}$ has poles, so an admissible $\coup$ is rational (proof of Theorem~\ref{thm:rotation}). Since $\sinh\pi(iN+t)=(-1)^N\sinh\pi t$ and $2-2\genus$ is even,
\[
(2\sinh\pi(iN+t))^{2-2\genus}=(2\pi t)^{2-2\genus}\Big(\frac{\pi t}{\sinh\pi t}\Big)^{2\genus-2}=(2\pi)^{2-2\genus}\sum_{j\ge0}\sigma_jt^{2j+2-2\genus}.
\]
So $a_{-1-m}(N)=(2\pi)^{2-2\genus}\sigma_j$ if $m=m_j$ for some $0\le j\le\genus-2$, and $a_{-1-m}(N)=0$ for the other $m\ge0$, independently of $N$. Then~\eqref{eq:residueexpansion} is the formula for $P_N$, and Theorem~\ref{thm:finitesum}, in which $\zeta_q[a\chi'_\coup]=a\,\zeta_q[\chi'_\coup]$ for constant $a$, gives $\cR_\genus$. For $\cE_\genus$, the series of the proof of Proposition~\ref{prop:adm} is $\frac{(-1)^{\genus-1}}2\sqrt{(\coup+i\eta)/i}\,\sum_qe_q\sum_{n\ge1}n^q\chi_\coup(n)e^{-\varepsilon n^2}$ at $\coup+i\eta$, with $\varepsilon=\pi\eta$. Lemma~\ref{lem:abel} gives the limit of the sums, the means being zero by admissibility, and $\sqrt{(\coup+i\eta)/i}$ tends to $\sqrt{\coup/i}$. For a circle bundle only the even modes $n=2m$ of Proposition~\ref{prop:fourier} occur, and $\chi_{\coup/4}(2m)=\chi_\coup(m)$, so this agrees with Theorem~\ref{thm:finitesum}.
\end{proof}

\begin{corollary}[Arithmetic]\label{cor:arith}
Let $\genus\ge2$. For admissible $\coup=r/s$, $\cZtot_\genus(\coup)\in\bigoplus_{l=0}^{\genus-2}\pi^{-l}K_{\mathrm{cyc}}$ for a cyclotomic field $K_{\mathrm{cyc}}$. In particular $\cZtot_2$ is algebraic: with $\mathcal G_P(\ell)=\sum_{m=1}^{2P}e^{i\pi\ell m^2/P}B_2(m/2P)$, for $r,s>0$ coprime with $rs$ odd,
\[
\cZtot_2(r/s)=\frac i2\Big(s\,\mathcal G_r(-s)-\sqrt{2rs}\,\mathcal G_s(r)\Big).
\]
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:reduced}, $\cZtot_\genus=(1+i(-1)^{\genus-1})\cE_\genus+\pi i\,\cR_\genus$ at every admissible $\coup$. Let $K_{\mathrm{cyc}}$ be a cyclotomic field that contains $e^{i\pi/4}$, $\sqrt{|r/s|}$ and the values of $\chi_\coup$ and $\chi'_\coup$; it exists because the square root of a rational number lies in a cyclotomic field, by the quadratic Gauss sums. Every $\zeta_q[\chi_\coup]$ and $\zeta_q[\chi'_\coup]$ lies in $K_{\mathrm{cyc}}$, since the Bernoulli polynomials have rational coefficients, and so does $\sqrt{\coup/i}$. By Theorem~\ref{thm:closed}, $\cE_\genus\in K_{\mathrm{cyc}}$. In $\cR_\genus$, $\sigma_j\in\pi^{2j}\Q$, and the term $(j,l)$ is $\pi^{2-2\genus+2j+(m_j-2l)+l}=\pi^{-1-l}$ times an element of $K_{\mathrm{cyc}}$. With the factor $\pi i$ and $0\le l\le\lfloor m_0/2\rfloor=\genus-2$, this proves the first statement. For $\genus=2$, $\binom n1=n$, so $e_1=1$ is the only coefficient, and $j=l=0$, $\sigma_0=1$, $m_0=1$. With $\coup=r/s$, $\chi_\coup$ has period $2s$ and $\chi'_\coup$ period $2r$, and Definition~\ref{def:zeta} gives $\zeta_1[\chi_\coup]=-s\,\mathcal G_s(r)$ and $\zeta_1[\chi'_\coup]=-r\,\mathcal G_r(-s)$. So $\cE_2=-\frac12\sqrt{r/is}\,(-s\,\mathcal G_s(r))=\frac12\sqrt{rs}\,e^{-i\pi/4}\mathcal G_s(r)$ and $\cR_2=(2\pi)^{-2}(-2\pi s/r)(-r\,\mathcal G_r(-s))=\frac s{2\pi}\mathcal G_r(-s)$. Since $(1-i)e^{-i\pi/4}=-i\sqrt2$, $\cZtot_2=-\frac i2\sqrt{2rs}\,\mathcal G_s(r)+\frac{is}2\mathcal G_r(-s)$.
\end{proof}

\begin{proposition}[Hyperbolic and exceptional parts]\label{prop:split}
At admissible $\coup>0$,
\[
\cZtot_\genus=\big(1-i(-1)^{\genus-1}\big)\cH_\genus-(-1)^{\genus-1}\pi\,\cR_\genus.
\]
At every real $\coup>0$ the first term on the right is finite. At a rational $\coup_0>0$ that is not admissible, $\cZtot_\genus(\coup_0+i\eta)$ and $\cR_\genus(\coup_0+i\eta)$ have no limit as $\eta\downarrow0$, while $\cH_\genus(\coup_0+i\eta)$ has one.
\end{proposition}
\begin{proof}
On $\operatorname{Re}\coup>0$, $\operatorname{Im}\coup>0$, Theorem~\ref{thm:rotation} gives $\cE_\genus=-i(-1)^{\genus-1}\cH_\genus-(-1)^{\genus-1}\pi\,\cR_\genus$, so $\cH_\genus+\cE_\genus=\big(1-i(-1)^{\genus-1}\big)\cH_\genus-(-1)^{\genus-1}\pi\,\cR_\genus$. Since $\cH_\genus$ is holomorphic on $\operatorname{Re}\coup>0$ (proof of Theorem~\ref{thm:rotation}), it has a finite value at every real $\coup>0$, and as $\eta\downarrow0$ the left side at $\coup+i\eta$ converges exactly when $\cR_\genus(\coup+i\eta)$ does. At rational $\coup>0$ this happens exactly when $\coup$ is admissible (Corollary~\ref{cor:admissibility}). At admissible $\coup>0$ the left side is $\cZtot_\genus$ by Proposition~\ref{prop:twodefinitions}, and $\cR_\genus$ is the $\zeta$-regularized sum by Theorem~\ref{thm:rotation}.
\end{proof}

In the rest of this subsection, $Z^{\mathrm{exc}}_\charge(\Mgp{\genus}{p}):=e^{i\pi\sgn(p)/4}\,2^{\genus-1}|\khat|^\genus e^{i\pi p/4}\,\pi i\,\cR_\genus(\coup)$ is the exceptional part of $\Zfib(\Mgp{\genus}{p})$. Its \emph{term} $N$, for $N\ge1$, is the summand that contains the residue at $x=iN$.

\begin{proposition}[Degree in the level]\label{prop:growth}
Fix $\genus\ge2$ and $p\neq0$, and let $\coup=r/s$ run over the admissible couplings of one sign with $r$ fixed and $s$ in a fixed class modulo $2r$, so that $\chi'_\coup$ is fixed. Then the exceptional part $Z^{\mathrm{exc}}_\charge(\Mgp{\genus}{p})$ in the fibration framing is a polynomial in $\khat$ of degree at most $3\genus-3$, and the coefficient of $(\khat/2)^{3\genus-3}$ is
\[
i(\sgn\khat)^\genus\,e^{i\pi(p+\sgn(p))/4}\,\frac{2^{2\genus-2}p^{2\genus-3}}{(2\genus-3)!}\,\zeta_{2\genus-3}[\chi'_\coup].
\]
\end{proposition}
\begin{proof}
Here $1/\coup=s/r=-p\khat/2$, and $\chi'_\coup(N)=e^{-i\pi sN^2/r}$ depends only on $r$ and on $s$ modulo $2r$. By Theorem~\ref{thm:closed}, $\cR_\genus$ is then a polynomial in $1/\coup$, hence in $\khat$, whose term $(j,l)$ has degree $m_j-l\le m_0=2\genus-3$, with equality only for $j=l=0$. With the factor $2^{\genus-1}|\khat|^\genus=2^{\genus-1}(\sgn\khat)^\genus\khat^\genus$, in which $\sgn\khat=-\sgn(p\coup)$ is constant, the degree is at most $3\genus-3$. The term $j=l=0$ is $(2\pi)^{2-2\genus}(-2\pi/\coup)^{2\genus-3}\zeta_{2\genus-3}[\chi'_\coup]/(2\genus-3)!$, and $-2\pi/\coup=\pi p\khat$. So the top coefficient of $Z^{\mathrm{exc}}_\charge(\Mgp{\genus}{p})$ in $\khat$ is
\begin{multline*}
e^{i\pi(p+\sgn(p))/4}\,2^{\genus-1}(\sgn\khat)^\genus\,\pi i\,(2\pi)^{2-2\genus}\pi^{2\genus-3}\frac{p^{2\genus-3}}{(2\genus-3)!}\,\zeta_{2\genus-3}[\chi'_\coup]\\
=i(\sgn\khat)^\genus e^{i\pi(p+\sgn(p))/4}\,\frac{2^{1-\genus}p^{2\genus-3}}{(2\genus-3)!}\,\zeta_{2\genus-3}[\chi'_\coup],
\end{multline*}
and $\khat^{3\genus-3}=2^{3\genus-3}(\khat/2)^{3\genus-3}$.
\end{proof}

\begin{proposition}[Nonvanishing]\label{prop:nonvanishing}
Let $\genus\ge2$ and let $\coup$ be admissible for $\Mgp{\genus}{p}$. Then $\zeta_{2\genus-3}[\chi'_\coup]\neq0$ and $\cE_\genus(\coup)\neq0$. In particular the polynomial of Proposition~\ref{prop:growth} has degree $3\genus-3$.
\end{proposition}
\begin{proof}
Let $a$ and $b>0$ be odd and coprime, and let $\chi(m)=e^{i\pi am^2/b}$, a function of period $2b$. For $k\in\Z$ let $h(k)=\sum_{m\bmod2b}\chi(m)e^{i\pi km/b}$. Replacing $m$ by $m+b$ gives $h(k)=-(-1)^kh(k)$, so $h(k)=0$ for even $k$. Since $\chi$ is even, $h(-k)=h(k)$. For odd $k$,
\[
|h(k)|^2=\sum_{d\bmod2b}e^{i\pi(ad^2+kd)/b}\sum_{m\bmod2b}e^{2\pi iamd/b}=2b\,(1+e^{i\pi(ab+k)})=4b.
\]
For odd $q\ge1$, the Fourier series $B_{q+1}(x)=-(q+1)!\,(2\pi i)^{-q-1}\sum_{k\neq0}k^{-q-1}e^{2\pi ikx}$ on $[0,1]$ and Definition~\ref{def:zeta} give
\[
\zeta_q[\chi]=\frac{2\,(2b)^q\,q!}{(2\pi i)^{q+1}}\sum_{\substack{k\ge1\\k\text{ odd}}}\frac{h(k)}{k^{q+1}}.
\]
If $C(k)$, for odd $k\ge1$, are numbers with $C(1)>0$ and $0\le C(k)\le C(1)/k^2$, then, since $\sum_{k\text{ odd}}k^{-2}=\pi^2/8$ over $k\ge1$,
\[
\Big|\sum_{\substack{k\ge1\\k\text{ odd}}}h(k)\,C(k)\Big|\ge2\sqrt b\,C(1)\Big(2-\frac{\pi^2}8\Big)>0.
\]
An admissible $\coup$ is rational (proof of Theorem~\ref{thm:rotation}), so $\coup=r/s$ with $r$ and $s>0$ odd and coprime (Proposition~\ref{prop:adm}). For the first claim let $\chi=\chi'_\coup$, that is $b=|r|$ and $a=-\sgn(r)s$, let $q=2\genus-3$, and let $C(k)=k^{-q-1}$. For the second claim let $\chi=\chi_\coup$, that is $a=r$ and $b=s$. In Theorem~\ref{thm:closed}, $\sum_qe_qn^q=\frac n{(2\genus-3)!}\prod_{j=1}^{\genus-2}(n^2-j^2)$, so $e_q=0$ for even $q$ and $(-1)^{\genus-2-l}e_{2l+1}>0$ for $0\le l\le\genus-2$. Since $(2\pi i)^{2l+2}=(-1)^{l+1}(2\pi)^{2l+2}$, for each $k$ the coefficients of $h(k)$ from the different $q=2l+1$ have the same sign, and
\[
\sum_qe_q\,\zeta_q[\chi_\coup]=2(-1)^{\genus-1}\sum_{\substack{k\ge1\\k\text{ odd}}}h(k)\,C(k),\qquad C(k)=\sum_{l=0}^{\genus-2}|e_{2l+1}|\,\frac{(2s)^{2l+1}(2l+1)!}{(2\pi)^{2l+2}\,k^{2l+2}},
\]
with $0<C(k)\le C(1)/k^2$.
\end{proof}

\begin{proposition}[The family $\coup=1/s$]\label{prop:poly}
Let $\genus\ge2$ and let $\coup=1/s$ with $s$ odd, that is $-p\khat/2=s$. Then $\chi'_\coup(n)=(-1)^n$, and in the fibration framing
\[
Z^{\mathrm{exc}}_\charge(\Mgp{\genus}{p})=i(\sgn\khat)^\genus\,e^{i\pi(p+\sgn(p))/4}\sum_{\ell=1}^{2\genus-3}d_{\genus,\ell}\,(-p)^\ell\,(\khat/2)^{\ell+\genus},\qquad d_{\genus,\ell}\in\Q[i,1/\pi].
\]
The first cases are $d_{2,1}=1$, $(d_{3,3},d_{3,2},d_{3,1})=(-\frac13,\frac i\pi,-\frac23)$ and
\[
(d_{4,5},\dots,d_{4,1})=\Big(\frac2{15},-\frac i{3\pi},\frac13-\frac1{2\pi^2},-\frac i\pi,\frac8{15}\Big).
\]
The extreme coefficients are
\[
d_{\genus,2\genus-3}=[v^{2\genus-3}]\tanh v,\qquad d_{\genus,1}=[v^{2\genus-4}](v/\sinh v)^{2\genus-2}=(-1)^\genus\frac{(2\genus-4)!!}{(2\genus-3)!!}.
\]
\end{proposition}
\begin{proof}
Since $s$ is odd, $\chi'_\coup(n)=e^{-i\pi sn^2}=(-1)^n$. Put $u=\khat/2$, so that $1/\coup=-pu$, $(-2\pi/\coup)^{m-2l}=(2\pi pu)^{m-2l}$ and $(i\pi/\coup)^l=(-i\pi pu)^l$. By Theorem~\ref{thm:closed}, the term $(j,l)$ of $\cR_\genus$ is a multiple of $(pu)^{m_j-l}$, and $Z^{\mathrm{exc}}_\charge(\Mgp{\genus}{p})=e^{i\pi(p+\sgn(p))/4}(\sgn\khat)^\genus2^{2\genus-1}u^\genus\,\pi i\,\cR_\genus$. Collecting the terms with $m_j-l=\ell$ gives the stated form with
\[
d_{\genus,\ell}=\pi\,2^{2\genus-1}(-1)^\ell\sum_{m_j-l=\ell}(2\pi)^{2-2\genus+m_j-2l}\,\sigma_j\,(-i\pi)^l\,\frac{\zeta_{m_j-2l}[(-1)^n]}{(m_j-2l)!\,l!}.
\]
Since $\sigma_j\in\pi^{2j}\Q$, the term $(j,l)$ lies in $\pi^{-l}\Q[i]$. As $m_j$ is odd and $0\le l\le m_j/2$, the index $\ell=m_j-l$ runs over $1\le\ell\le2\genus-3$. Definition~\ref{def:zeta} gives $\zeta_q[(-1)^n]=\frac{2^q}{q+1}\big(B_{q+1}(\frac12)-B_{q+1}(1)\big)=(2^{q+1}-1)\zeta(-q)$, so $\zeta_1[(-1)^n]=-\frac14$ and $\zeta_{2\genus-3}[(-1)^n]=-(2^{2\genus-2}-1)B_{2\genus-2}/(2\genus-2)$, with $B_j=B_j(0)$ the Bernoulli numbers.

The term $\ell=2\genus-3$ is $j=l=0$, with $\sigma_0=1$, and gives $d_{\genus,2\genus-3}=2^{2\genus-2}(2^{2\genus-2}-1)B_{2\genus-2}/(2\genus-2)!$, the coefficient of $v^{2\genus-3}$ in $\tanh v=\sum_{k\ge1}2^{2k}(2^{2k}-1)B_{2k}v^{2k-1}/(2k)!$. The term $\ell=1$ is $j=\genus-2$, $l=0$, $m_{\genus-2}=1$, and gives $d_{\genus,1}=\pi^{4-2\genus}\sigma_{\genus-2}=[v^{2\genus-4}](v/\sinh v)^{2\genus-2}$. This coefficient is $\Res_{v=0}v\,(\sinh v)^{2-2\genus}\,dv$, and the substitution $w=\sinh v$ makes it the coefficient of $w^{2\genus-3}$ in $\operatorname{arsinh}(w)/\sqrt{1+w^2}=\sum_{n\ge0}a_nw^{2n+1}$. This function $F$ satisfies $(1+w^2)F'+wF=1$, so $a_0=1$ and $(2n+1)a_n=-2n\,a_{n-1}$, and $a_{\genus-2}=(-1)^\genus(2\genus-4)!!/(2\genus-3)!!$. The remaining $d_{\genus,\ell}$ listed are the formula above evaluated at $\genus=3,4$.
\end{proof}

The bound $3\genus-3$ of Proposition~\ref{prop:growth} is the complex dimension of the moduli space of stable rank-two bundles on $\base_\genus$ with fixed determinant of odd degree. Integrals over this space of $\exp(s\alpha+t\beta)$, with $\alpha\in H^2$ and $\beta\in H^4$, times a characteristic class are polynomials in $s$ and $t$. When $s$ and $t$ are multiples of $\khat$, the degree of these polynomials in $\khat$ is at most $3\genus-3$. Thaddeus' formula \cite[(30)]{Thaddeus} gives the integrals of the monomials $\alpha^m\beta^n$. With it, the integral of $\exp(s\alpha+t\beta)$ times the $\hat A$-class is a $\zeta$-regularized sum of residues of the same form as those of the density, plus an explicit polynomial (Proposition~\ref{prop:thaddeus}(2)).

\begin{definition}[Thaddeus' terms]\label{def:thaddeusterm}
For integers $\genus\ge2$ and $e$ and for $s,t\in\C$ put
\[
\Thad_\genus(e;s,t)=(-1)^\genus\,2^{2\genus-1}s^\genus\,\Res_{u=0}\Big[(2\sinh\tfrac u2)^{2-2\genus}\exp(seu+tu^2)\Big].
\]
Here, in Proposition~\ref{prop:thaddeus} and in Remark~\ref{rem:thaddeusreading}, $s$ and $t$ are the variables of $\Thad_\genus$, and $s$ is not the denominator of $\coup$.
\end{definition}

\begin{proposition}[Thaddeus summands]\label{prop:thaddeus}
Let $\genus\ge2$ and $p\neq0$, let $\charge$ be admissible for $\Mgp{\genus}{p}$, and let $N\ge1$.
\begin{enumerate}
\item In the fibration framing, the term $N$ of $Z^{\mathrm{exc}}_\charge(\Mgp{\genus}{p})$ is
\[
\tfrac i2(\sgn\khat)^\genus\,\Thad_\genus\big(-Np;-\tfrac\khat2,-\tfrac{ip\khat}{8\pi}\big)\,e^{-i\pi N^2/\coup}\,e^{i\pi(p+\sgn(p))/4}.
\]
\item Let $\mathrm{SU}_{\base_\genus}(2,1)$ be the moduli space of stable rank-two bundles on $\base_\genus$ with fixed determinant of degree $1$, with Newstead's generators $\alpha\in H^2$ and $\beta\in H^4$, and let $\hat A$ be the $\hat A$-class of its tangent bundle. Then, as polynomials in $s$ and $t$,
\[
\int_{\mathrm{SU}_{\base_\genus}(2,1)}\exp(s\alpha+t\beta)\,\hat A=\sum^\zeta_{e>0\text{ odd}}\Thad_\genus(e;s,t)+\mathcal B_\genus(s,t),
\]
where $\Thad_\genus(e;s,t)$ is a polynomial in $e$, the sum is that of Definition~\ref{def:zeta} with $\chi$ the indicator function of the odd integers, and
\[
\mathcal B_\genus(s,t)=(-1)^{\genus-1}2^{2\genus-2}s^{\genus-1}\Res_{u=0}\Big[u^{-1}(2\sinh\tfrac u2)^{2-2\genus}\exp(tu^2)\Big].
\]
\end{enumerate}
\end{proposition}
\begin{proof}[Proof of (1)]
The term $N$ of $Z^{\mathrm{exc}}_\charge(\Mgp{\genus}{p})$ is
\[
e^{i\pi(p+\sgn(p))/4}2^{\genus-1}|\khat|^\genus\,\pi i\Res_{x=iN}(2\sinh\pi x)^{2-2\genus}e^{i\pi x^2/\coup}.
\] Put $x=iN+u/2\pi$, so that $\Res_{x=iN}=\frac1{2\pi}\Res_{u=0}$. Then $(2\sinh\pi x)^{2-2\genus}=(2\sinh\frac u2)^{2-2\genus}$, and with $1/\coup=-p\khat/2$,
\[
e^{i\pi x^2/\coup}=e^{-i\pi N^2/\coup}\,e^{-Nu/\coup}\,e^{iu^2/4\pi\coup}=e^{-i\pi N^2/\coup}\exp(seu+tu^2),\qquad s=-\tfrac\khat2,\ e=-Np,\ t=-\tfrac{ip\khat}{8\pi}.
\]
By Definition~\ref{def:thaddeusterm}, the residue $\Res_{u=0}(2\sinh\frac u2)^{2-2\genus}\exp(seu+tu^2)$ is $(-1)^\genus2^{1-2\genus}s^{-\genus}\Thad_\genus(e;s,t)$, and $s^{-\genus}=2^\genus(-\khat)^{-\genus}$. The powers of $2$ cancel, and $|\khat|^\genus(-\khat)^{-\genus}=(-\sgn\khat)^\genus$. So the term $N$ is
\[
\tfrac i2(\sgn\khat)^\genus\,\Thad_\genus(-Np;s,t)\,e^{-i\pi N^2/\coup}\,e^{i\pi(p+\sgn(p))/4}.\qedhere
\]
\end{proof}
\begin{proof}[Proof of (2)]
Write $\mathcal N=\mathrm{SU}_{\base_\genus}(2,1)$. In Newstead's generators, $c_1(\mathcal N)=2\alpha$ and the total Pontryagin class of $\mathcal N$ is $(1+\beta)^{2\genus-2}$ \cite[\S5]{Thaddeus}, so $2\genus-2$ of the Pontryagin roots of $\mathcal N$ are $\beta$, the others vanish, and $\hat A=A(\beta)$ with $A(u^2)=\big(\frac{u/2}{\sinh(u/2)}\big)^{2\genus-2}$. Let $A_n(t)$ be the coefficient of $u^{2n}$ in $\exp(tu^2)A(u^2)$. For $m+2n=3\genus-3$ and $q=m-\genus+1$,
\[
(\alpha^m\beta^n)[\mathcal N]=(-1)^\genus\frac{m!}{q!}\,2^{2\genus-2}(2^q-2)B_q,
\]
where the right side is $0$ for $q<0$; this is \cite[(30)]{Thaddeus} with exponent $0$ on the third generator. Thaddeus' (29) prints the sign $(-1)^{\genus-1}$; the display before (29), from which (29) is solved, gives $(-1)^\genus$, as (30) does. The generating function of the Bernoulli polynomials at $\frac12$ is
\[
\frac y{\sinh y}=\sum_{k\ge0}B_k(\tfrac12)\frac{(2y)^k}{k!}=\sum_{k\ge0}(2-2^k)B_k\frac{y^k}{k!},
\]
since $B_k(\frac12)=(2^{1-k}-1)B_k$. So $(\alpha^m\beta^n)[\mathcal N]=(-1)^{\genus-1}2^{2\genus-2}m!\,[y^q]\frac y{\sinh y}$, and
\begin{align*}
\int_{\mathcal N}\exp(s\alpha+t\beta)\,\hat A&=\sum_nA_n(t)\frac{s^m}{m!}(\alpha^m\beta^n)[\mathcal N]\\
&=(-1)^{\genus-1}2^{2\genus-2}\sum_nA_n(t)\,s^{3\genus-3-2n}\,[y^{2\genus-2-2n}]\frac y{\sinh y}.
\end{align*}
Put $F(u)=(2\sinh\frac u2)^{2-2\genus}\exp(tu^2)$, so that $F(u)=u^{2-2\genus}\sum_nA_n(t)u^{2n}$. Since $1/\sinh su$ is $(su)^{-1}$ times $y/\sinh y$ at $y=su$, the right side is
\[
(-1)^{\genus-1}2^{2\genus-2}s^\genus\Res_{u=0}\frac{F(u)}{\sinh su}.
\]
By Definition~\ref{def:zeta} with $P=2$, $\sum^\zeta_{e>0\text{ odd}}e^k=-2^kB_{k+1}(\frac12)/(k+1)$, so the generating function above gives
\[
\sum_{k\ge0}\frac{y^k}{k!}\sum^\zeta_{e>0\text{ odd}}e^k=-\frac1{2y}\Big(\frac y{\sinh y}-1\Big)=\frac1{2y}-\frac1{2\sinh y}.
\]
Since $\Res_{u=0}[F(u)\exp(seu)]$ is a polynomial in $e$, this gives
\[
\sum^\zeta_{e>0\text{ odd}}\Res_{u=0}\big[F(u)\exp(seu)\big]=\Res_{u=0}\Big[F(u)\Big(\frac1{2su}-\frac1{2\sinh su}\Big)\Big].
\]
So $1/\sinh su$ in the residue is $1/su$ minus twice the $\zeta$-regularized sum of the $\exp(seu)$. The term $1/su$ gives $\mathcal B_\genus(s,t)$, and the other gives $\sum^\zeta_{e>0\text{ odd}}\Thad_\genus(e;s,t)$ by Definition~\ref{def:thaddeusterm}.
\end{proof}

\begin{remark}[The compact real form for circle bundles]\label{rem:thaddeusreading}
By Proposition~\ref{prop:thaddeus}(1), the term $N$ of $Z^{\mathrm{exc}}_\charge(\Mgp{\genus}{p})$ is $\Thad_\genus(-Np;s,t)$ at $s=-\khat/2$ and $t=-ip\khat/8\pi$, times $\frac i2(\sgn\khat)^\genus e^{i\pi(p+\sgn(p))/4}$ and the value $e^{-i\pi N^2/\coup}$ of the Gaussian at $x=iN$. Since $(2\sinh\frac u2)^{2-2\genus}\exp(tu^2)$ is even in $u$, $\Thad_\genus$ is odd in $e$, and $\Thad_\genus(-Np;s,t)=-\sgn(Np)\,\Thad_\genus(|Np|;s,t)$. For odd $Np$, $\Thad_\genus(|Np|;s,t)$ is the term $e=|Np|$ of the $\zeta$-regularized sum in Proposition~\ref{prop:thaddeus}(2), which is the integral of $\exp(s\alpha+t\beta)\,\hat A$ over the compact moduli space $\mathrm{SU}_{\base_\genus}(2,1)$ minus $\mathcal B_\genus(s,t)$.
\end{remark}

\subsection{Values for the running examples}\label{sec:checkpoint1}

The running examples are nine of the Seifert fibrations of \PI{\S8}, all with nonzero Euler number. On $S^3$, $\Mgp{1}{-1}$ and $\brieskorn(2,3,5)$ there are no classical solutions \PI{8.6}, and the strata and actions of the other six are in \PI{Table~2}. Each fibration is oriented here so that $\eulernumber(\seif)<0$. By Proposition~\ref{prop:orientation}, $\Zcan(-\seif)$ and $Z_{24-\charge}(\seif)$ are both the complex conjugate of $\Zcan(\seif)$, so the values at $\charge>12$ determine those at $\charge<12$ and those of $-\seif$. Table~\ref{tab:couplings} lists the couplings, the admissible central charges and the poles of the densities, and Table~\ref{tab:Zvalues} gives $\Zcan(\seif)$ at every admissible rational $\charge>12$.

\begin{table}[htb]\centering\small
\renewcommand{\arraystretch}{1.3}\setlength{\tabcolsep}{4pt}
\begin{tabular}{lllll}\toprule
$\seif$ & $\eulernumber(\seif)$ & $\coup_{\seif,\charge}$ & admissible & poles of $\densX\seif$ at $x=iN$, $N\ge1$\\\midrule
$S^3=\Mgp{0}{-1}$ & $-1$ & $2/\khat$ & every $\khat$ & none\\
$\Mgp{1}{-1}$ & $-1$ & $2/\khat$ & every $\khat$ & none\\
$\brieskorn(2,3,5)$ & $-\frac1{30}$ & $60/\khat$ & every $\khat$ & simple if no order divides $N$\\
$\unitT\base_2=\Mgp{2}{-2}$ & $-2$ & $1/\khat$ & $\khat=s/r$ & double at every $N$\\
$\Mgp{2}{-1}$ & $-1$ & $2/\khat$ & $\khat=2s/r$ & double at every $N$\\
$\Mgp{3}{-1}$ & $-1$ & $2/\khat$ & $\khat=2s/r$ & of order four at every $N$\\
$\brieskorn(2,3,7)$ & $-\frac1{42}$ & $84/\khat$ & every $\khat$ & simple if no order divides $N$\\
$\brieskorn(2,3,5,7)$ & $-\frac1{210}$ & $420/\khat$ & every $\khat$ & double if no order divides $N$, simple if exactly one does\\
$\brieskorn(2,5,7,9)$ & $-\frac1{630}$ & $1260/\khat$ & every $\khat$ & double if no order divides $N$, simple if exactly one does\\\bottomrule
\end{tabular}
\caption{The running examples with $\eulernumber(\seif)<0$: the coupling (Definition~\ref{def:sectors}), the admissible values among the nonzero rational $\khat=(\charge-12)/6$, where $r$ and $s$ denote odd integers (Proposition~\ref{prop:adm}, Corollary~\ref{cor:admissiblecoprime}), and the poles of the density (Proposition~\ref{prop:residues}). In the cases not listed the density is holomorphic at $x=iN$.}
\label{tab:couplings}
\end{table}

For a circle bundle $\Mgp{\genus}{p}$ with $p\neq0$ the phases in Definition~\ref{def:Z} combine into one. Since $\dedekind{-p}{1}=0$ and $\cfr=3+6/\khat$, at every admissible $\charge$
\begin{equation}\label{eq:Zcircle}
\Zcan(\Mgp{\genus}{p})=-2^{\genus-1}|\khat|^\genus\,e^{i\pi(3\sgn(p)-p)/2\khat}\Big(\big(1+i\sgn(\coup)(-1)^{\genus-1}\big)\cE_\genus(\coup)+\pi i\,\cR_\genus(\coup)\Big),\qquad\coup=-\frac2{p\khat}.
\end{equation}

\begin{example}[Genus zero and one]\label{ex:genus01}
Let $p\neq0$ and $\charge\neq12$. By~\eqref{eq:Zcircle} and Proposition~\ref{prop:lowgenus},
\begin{gather*}
\Zcan(\Mgp{0}{p})=2|p\khat|^{-1/2}\sin\Big(\frac\pi{|p\khat|}\Big)\,e^{-i\pi(|p|-1)(|p|-2)/2p\khat},\\
\Zcan(\Mgp{1}{p})=-|\khat/p|^{1/2}\,e^{i\pi(3\sgn(p)-p)/2\khat}.
\end{gather*}
For $p=\pm1$ the first is $\Zcan(S^3)$ (Corollary~\ref{cor:lens}). For $p=\pm2$ it is $\Zcan(\R P^3)=2|2\khat|^{-1/2}\sin(\pi/2|\khat|)$, which is real. The fibrations $\Mgp{0}{2}=\unitT S^2$ and $\Mgp{0}{-2}=-\Mgp{0}{2}$ of $\R P^3$ therefore have the same value, and $\R P^3$ has an orientation-reversing diffeomorphism.
\end{example}

\begin{example}[Genus two and three]\label{ex:genus23}
At $\coup>0$ the expression in parentheses in~\eqref{eq:Zcircle} is the sector sum $\cZtot_\genus(\coup)$ (Corollary~\ref{cor:reduced}). Table~\ref{tab:values} gives its exact values at four couplings, from Corollary~\ref{cor:arith} at genus two and from Theorem~\ref{thm:closed} at genus three.
\begin{enumerate}
\item On the unit tangent bundle $\unitT\base_2$ the coupling is $1/\khat$. At $\charge=12+6s/r$, with $r,s>0$ odd and coprime and $\mathcal G$ as in Corollary~\ref{cor:arith},
\[
\Zcan(\unitT\base_2)=-i\,\frac{s^2}{r^2}\,e^{-i\pi r/2s}\Big(s\,\mathcal G_r(-s)-\sqrt{2rs}\,\mathcal G_s(r)\Big).
\]
At $\charge=18$ this is $\frac14(\sqrt2-1)$, and at $\charge=30$ it is $-18\,e^{-i\pi/6}\big(\frac18\sqrt2+\frac i{24}(9-4\sqrt6)\big)$.
\item On the spin bundle $\Mgp{2}{-1}$ the coupling is $2/\khat$, and $Z_{2\charge-12}(\Mgp{2}{-1})=4\Zcan(\unitT\base_2)$ at every $\charge$ admissible for $\unitT\base_2$. At $\charge=18$ this gives $Z_{24}(\Mgp{2}{-1})=\sqrt2-1$.
\item On $\Mgp{3}{-1}$ the coupling is also $2/\khat$. Put $\mathcal G^{(4)}_P(\ell)=\sum_{m=1}^{2P}e^{i\pi\ell m^2/P}B_4(m/2P)$. For odd coprime $r,s>0$, Theorem~\ref{thm:closed} gives
\[
\cZtot_3(r/s)=\frac{\sqrt{2rs}}{12}\Big(\mathcal G_s(r)-2s^2\,\mathcal G^{(4)}_s(r)\Big)+\frac{is^3}6\,\mathcal G^{(4)}_r(-s)-\Big(\frac{s^2}{8\pi r}+\frac{is}{12}\Big)\mathcal G_r(-s),
\]
and by~\eqref{eq:Zcircle}, $\Zcan(\Mgp{3}{-1})=-32\,\frac{s^3}{r^3}\,e^{-i\pi r/2s}\,\cZtot_3(r/s)$ at $\charge=12+12s/r$. At $\charge=24$ this is $1+i\big(\sqrt2-\frac1\pi\big)$. This number is transcendental, while the partition functions of the circle bundles of genus two at the admissible rational $\charge$ are algebraic, by~\eqref{eq:Zcircle} and Corollary~\ref{cor:arith}.
\end{enumerate}
\end{example}

\begin{table}[htb]\centering\small
\renewcommand{\arraystretch}{1.6}
\begin{tabular}{cll}\toprule
$\coup$ & $\cZtot_2(\coup)$ & $\cZtot_3(\coup)$\\\midrule
$1$ & $\frac i8(1-\sqrt2)$ & $\frac1{32}\big(\sqrt2-\frac1\pi-i\big)$\\
$\frac13$ & $\frac{\sqrt2}8+\frac i{24}(9-4\sqrt6)$ & $\frac{\sqrt6}6-\frac9{32\pi}+\frac i{32}(5\sqrt2-11)$\\
$3$ & $\frac{\sqrt3}{24}+\frac i{24}(4-3\sqrt6)$ & $\frac1{2592}\big(81\sqrt6-31\sqrt3-\frac{36}\pi\big)+\frac i{2592}\big(\frac{9\sqrt3}\pi-112\big)$\\
$\frac15$ & $\frac1{10}\sqrt{25-5\sqrt5}+\frac i{40}\big(25-\sqrt{10}\,(6+\sqrt5)\big)$ & $\frac{11\sqrt2}{32}+\frac{7\sqrt{10}}{20}-\frac{25}{32\pi}+i\big(\frac3{10}\sqrt{25-5\sqrt5}-\frac{45}{32}\big)$\\\bottomrule
\end{tabular}
\caption{Exact values of the sector sums of circle bundles of genus two and three. The coupling is $1/\khat$ on $\unitT\base_2$ and $2/\khat$ on $\Mgp{2}{-1}$ and $\Mgp{3}{-1}$.}
\label{tab:values}
\end{table}

\begin{example}[The elliptic sectors of $\brieskorn(2,3,7)$ and $\brieskorn(2,3,5)$]\label{ex:threefibres}
\leavevmode
\begin{enumerate}
\item On $\brieskorn(2,3,7)$, $\eulerchar^{\mathrm{orb}}=-\frac1{42}$ and $w_\seif(n)=\frac12\chi(n)$ for $n\ge1$. The function $\chi$ has period $84$, with the value $-1$ at $n\equiv1,41,55,71$, the value $1$ at $n\equiv13,29,43,83$, and the value $0$ in the other classes.
\item On $\brieskorn(2,3,5)$, $\eulerchar^{\mathrm{orb}}=\frac1{30}$, and by Proposition~\ref{prop:fourier}(3) $c_\seif$ is not zero, with $c_\seif(\pm1)=-1$. For $n\ge1$, $w_\seif(n)=\frac12\chi(n)+c_\seif(n)$, and $w_\seif(1)=-\frac12$. Here $\chi$ has period $60$, with the value $1$ at $n\equiv1,11,19,29$, the value $-1$ at $n\equiv31,41,49,59$, and the value $0$ in the other classes.
\item At $\charge=18$ the coupling is $2\seifL$, with $\seifL=42$ and $\seifL=30$. If $\chi(n)\neq0$, then $n^2\equiv1\pmod{4\seifL}$, so $e^{i\pi\coup n^2/4\seifL^2}=e^{i\pi/2\seifL}$ is the same for all these $n$. Theorem~\ref{thm:finitesum} gives
\[
\cE_\seif(2\seifL)=\tfrac12\sqrt{2\seifL/i}\;e^{i\pi/2\seifL}\big(\zeta_0[\chi]+2c_\seif(1)\big),\qquad\zeta_0[\chi]=-\frac1{2\seifL}\sum_{m=1}^{2\seifL}m\,\chi(m).
\]
For $\brieskorn(2,3,7)$, $\zeta_0[\chi]=0$ and $c_\seif(1)=0$. For $\brieskorn(2,3,5)$, $\zeta_0[\chi]=2$ and $c_\seif(1)=-1$. Both elliptic sectors vanish, and at $\charge=18$ the partition functions are the exceptional parts.

For $\brieskorn(2,3,7)$ the residue of the integrand at $x=iN$ is $r(N)\,e^{-i\pi N^2/84}$ with
\[
r(N)=-\frac{4i}\pi(-1)^N\sin\frac{\pi N}2\sin\frac{\pi N}3\sin\frac{\pi N}7,
\]
which is zero unless $N$ is prime to $42$. The $24$ classes of these $N$ modulo $84$ form three groups. On each group the exponential is constant and $r(N)$ changes only its sign.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{cllcc}\toprule
$N$ & classes $N'$ with & classes $N'$ with & $\pi i\,r(N)$ & sum of\\[-1ex]
& $r(N')=r(N)$ & $r(N')=-r(N)$ & & the signs\\\midrule
$1$ & $1,41,55,71$ & $13,29,43,83$ & $-2\sqrt3\sin\frac\pi7$ & $0$\\
$5$ & $5,19,23,37$ & $47,61,65,79$ & $2\sqrt3\sin\frac{2\pi}7$ & $2$\\
$11$ & $11,17,25,31$ & $53,59,67,73$ & $2\sqrt3\sin\frac{3\pi}7$ & $2$\\\bottomrule
\end{tabular}
\end{center}
The last column is the regularized sum of the signs over all $N'\ge1$ in the group (Definition~\ref{def:zeta}). Hence
\[
\pi i\,\cR_\seif(84)=4\sqrt3\Big(\sin\tfrac{2\pi}7\,e^{-25\pi i/84}+\sin\tfrac{3\pi}7\,e^{-121\pi i/84}\Big).
\]
At $\charge=18$ the constant $e^{-i\pi/4}\cNorm_\seif$ of Definition~\ref{def:Z} is $-\frac1{2\sqrt{42}}\,e^{83\pi i/84}$, and the product is
\[
Z_{18}(\brieskorn(2,3,7))=-\sqrt{\tfrac27}\,\Big(\sin\tfrac{2\pi}7\,e^{29\pi i/42}+\sin\tfrac{3\pi}7\,e^{-19\pi i/42}\Big).
\]
For $\brieskorn(2,3,5)$ the value is (Proposition~\ref{prop:explicit237})
\[
Z_{18}(\brieskorn(2,3,5))=\sqrt{\tfrac25}\,\Big(\sin\tfrac{2\pi}5\,e^{\pi i/6}-\sin\tfrac\pi5\,e^{-\pi i/30}\Big).
\]
\end{enumerate}
\end{example}

\begin{table}[htb]\centering\small
\renewcommand{\arraystretch}{1.6}\setlength{\tabcolsep}{4pt}
\begin{tabular}{llll}\toprule
$\seif$ & $\khat$ & $\Zcan(\seif)$ & \\\midrule
$S^3=\Mgp{0}{-1}$ & every $\khat$ & $2\,\khat^{-1/2}\sin(\pi/\khat)$ & Corollary~\ref{cor:lens}\\
$\Mgp{1}{-1}$ & every $\khat$ & $-\khat^{1/2}\,e^{-i\pi/\khat}$ & Example~\ref{ex:genus01}\\
$\unitT\base_2$ & $s/r$ & $-i\,\frac{s^2}{r^2}\,e^{-i\pi r/2s}\big(s\,\mathcal G_r(-s)-\sqrt{2rs}\,\mathcal G_s(r)\big)$ & Example~\ref{ex:genus23}(1)\\
$\Mgp{2}{-1}$ & $2s/r$ & $-4i\,\frac{s^2}{r^2}\,e^{-i\pi r/2s}\big(s\,\mathcal G_r(-s)-\sqrt{2rs}\,\mathcal G_s(r)\big)$ & Example~\ref{ex:genus23}(2)\\
$\Mgp{3}{-1}$ & $2s/r$ & $-32\,\frac{s^3}{r^3}\,e^{-i\pi r/2s}\,\cZtot_3(r/s)$ & Example~\ref{ex:genus23}(3)\\
$\brieskorn(2,3,5)$ & every $\khat$ & $\Zcan(S^3)\,J_\seif(e^{2\pi i/\khat})+{}$exceptional part & Proposition~\ref{prop:explicit237}(2)\\
$\brieskorn(2,3,7)$ & every $\khat$ & $\Zcan(S^3)\,J_\seif(e^{2\pi i/\khat})+{}$exceptional part & Proposition~\ref{prop:explicit237}(1)\\
$\brieskorn(2,3,5,7)$ & every $\khat$ & $\Zcan(S^3)\,J_\seif(e^{2\pi i/\khat})+{}$exceptional part & Example~\ref{ex:split4}(1)\\
$\brieskorn(2,5,7,9)$ & every $\khat$ & $\Zcan(S^3)\,J_\seif(e^{2\pi i/\khat})+{}$exceptional part & Example~\ref{ex:split4}(1)\\\bottomrule
\end{tabular}
\caption{The partition function $\Zcan(\seif)$ of the running examples (Definition~\ref{def:Z}) at rational $\charge>12$, where $\khat=(\charge-12)/6>0$. The second column gives the admissible $\khat$, with $r$ and $s$ coprime positive odd integers in rows three to five. Here $\mathcal G$ is the sum of Corollary~\ref{cor:arith}, $\cZtot_3$ is the sector sum of Example~\ref{ex:genus23}(3), and $J_\seif$ is the Witten--Reshetikhin--Turaev invariant normalized to $1$ on $S^3$, as a function on the roots of unity (Theorem~\ref{thm:rationalc}). The summand with $J_\seif$ is the elliptic part (Proposition~\ref{prop:ellipticmore}, Remark~\ref{rem:rationalc}). The exceptional parts are finite sums, stated at the place in the last column, and Proposition~\ref{prop:explicit237}(4) evaluates the coefficients in those of $\brieskorn(2,3,5)$ and $\brieskorn(2,3,7)$.}
\label{tab:Zvalues}
\end{table}

%% file: paper2/s5_tqft.tex
\section{The two-dimensional TQFT on the base}\label{sec:tqft}

This section proves the properties of a topological field theory on which the description of $\Zcan$ in Section~\ref{sec:introtqft} rests. They are gluing along vertical tori (Theorem~\ref{thm:gluing}), Dehn filling (Corollary~\ref{cor:dehn}), a unitary representation of the mapping class group of the torus on its Hilbert space (Proposition~\ref{prop:mcgrep}), and, for $\khat<0$, the vectors of solid tori as images of a vacuum (Proposition~\ref{prop:vacuum}). Throughout, $\charge\neq12$, and $\khat=(\charge-12)/6$ is the one-loop level (Definition~\ref{def:khat}). In Sections~\ref{sec:pieces} to~\ref{sec:canonicalframing}, $\seif=\seif(\genus;(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc))$ is a closed Seifert fibration over an orientable base of genus $\genus$, as in Section~\ref{sec:Z}.

\subsection{Pieces, the spectral trace and gluing}\label{sec:pieces}

The integrand of Remark~\ref{rem:steps}(4) is a product of local factors. The exponent $2-2\genus$ of the Weyl denominator $2\sinh\pi x$ is the Euler characteristic of the underlying surface of the base, which is additive under cutting along circles, and each pair $(\seifa_j,\seifb_j)$ contributes one fibre operator. A piece of $\seif$ over a part of the base therefore has a factor of its own, a function on $\partial\quadI$, and the integrand is the product of the factors of the pieces. The sign of $\eulernumber(\seif)$ is not a sum of local terms. It enters the phase $e^{i\pi\sgn(\eulernumber(\seif))/4}$ and, in the canonical framing, the constant $\cNorm_\seif$. In the framing given by completions of the pairs (Definition~\ref{def:Zframed}) the constant is $|\khat|$, from the measure, times a product of local constants.

\begin{definition}[The framed partition function]\label{def:Zframed}
Let $\eulernumber(\seif)\neq0$ and let $\charge$ be admissible for $\seif$. For each pair $(\seifa_j,\seifb_j)$ of the presentation of $\seif$ let $\cmpl{j}=\begin{pmatrix}\seifb_j&u_j\\\seifa_j&d_j\end{pmatrix}$ be a completion \PI{A.58(2)}, and write $U=(\cmpl{1},\dots,\cmpl{\nexc})$. The partition function of $\seif$ in the framing $U$ is
\[
\Zcan^U(\seif)=e^{i\pi\sgn(\eulernumber(\seif))/4}\,\cNorm_\seif(U)\Big(\big(1+i\sgn(\coup)(-1)^{\genus-1}\big)\cE_\seif+\pi i\,\cR_\seif\Big)(\coup_{\seif,\charge}),
\]
with the sectors and the coupling $\coup=\coup_{\seif,\charge}$ of Definition~\ref{def:sectors}, and $\cNorm_\seif(U)=2^{\genus-1}|\khat|^\genus\prod_{j=1}^\nexc\fibconst{\cmpl{j}}$ with the constants $\fibconst{\cmpl{j}}$ of Definition~\ref{def:fibreop}. The formula for $\cNorm_\seif(U)$ defines it at every $\charge\neq12$.

For $\Mgp{\genus}{p}=\seif(\genus;(1,-p))$ with $p\neq0$, the framing given by the completion $\modT^{-p}\modS$ of $(1,-p)$ \PI{A.58(4)} is the \emph{fibration framing}, and $\Zfib(\Mgp{\genus}{p})$ is the partition function in this framing.
\end{definition}

\begin{definition}[The vector of a piece]\label{def:piecevector}
Let $\base'$ be a compact oriented surface, possibly with boundary, and let $Y=\piece{\base'}{(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$ be the Seifert piece over it \PI{A.55(1)}, with completions $\cmpl{j}$ of its pairs. The \emph{vector} of $Y$ is the function, defined on $\partial\quadI$ away from its poles,
\[
\psi_Y=(2|\khat|)^{-\eulerchar(\base')/2}\,w^{\eulerchar(\base')}\prod_{j=1}^\nexc\cO_{\cmpl{j}},
\]
where $w(x)=2\sinh\pi x$ on the real half-axis and $w(i\transl)=2\sin\pi\transl$ on the imaginary half-axis.
\end{definition}

On each half-axis $w^2$ is the Weyl density of Proposition~\ref{prop:haar}(1) divided by $\sqrt2\,\pi$. The continuation of $2\sinh\pi x$ to $x=i\transl$ is $i\,w(i\transl)$. In a fibre operator the factors $i$ of the two hyperbolic sines cancel, so its value at $x=i\transl$ is the continuation from the real half-axis.

\begin{definition}[Spectral trace]\label{def:spectraltrace}
Let $F$ be a product of vectors of pieces and of fibre operators, and suppose that the sum $\eulerchar$ of the Euler characteristics of the surfaces $\base'$ of these pieces is even. Suppose also that the sum $\sum_j\seifb_j/\seifa_j$ over all pairs that occur in $F$ is not zero. The Gaussians of the fibre operators in $F$ then multiply to $e^{i\pi x^2/\coup}$ with $1/\coup=\frac\khat2\sum_j\seifb_j/\seifa_j$. On the real half-axis $F$ extends to an even meromorphic function $F^{\mathrm{an}}$ on $\C$ with poles only on $i\Z$, and $F(i\transl)=(-1)^{\eulerchar/2}F^{\mathrm{an}}(i\transl)$. The \emph{spectral trace} of $F$ is
\[
\langle F\rangle=|\khat|\Big(\fp\!\int_0^\infty F(x)\,dx+\fp\!\int_0^\infty F(i\transl)\,d\transl\Big).
\]
Here $\fp\!\int_0^\infty$ is the Hadamard finite part at the endpoint $0$ and at the poles on the half-axis. The first integral is the limit of its values at $\coup-i\eta$ and the second the limit of its values at $\coup+i\eta$, as $\eta\downarrow0$. At these couplings, with $\eta>0$, the Gaussian of each integral decays along its half-axis. In these limits only the coupling $\coup$ in the Gaussian varies, and the other factors of $F$ are fixed. The trace is defined when both limits exist. The pairing of two vectors is $\langle\phi|\psi\rangle=\langle\phi\psi\rangle$.
\end{definition}

As in Theorem~\ref{thm:rotation}, the integral over the real half-axis can be rotated to the imaginary one. The result is a multiple of the integral over the imaginary half-axis plus a sum of residues, and the multiple depends on the sign of the coupling.

\begin{lemma}[The rotated form of the trace]\label{lem:rotatedtrace}
Let $F$, $\eulerchar$ and $\coup$ be as in Definition~\ref{def:spectraltrace}, and put $s_F=(-1)^{\eulerchar/2}$. Suppose that the limit of the second integral of that definition from $\operatorname{Im}\coup>0$ and the $\zeta$-regularized sum of the residues of $F^{\mathrm{an}}$ at the points $iN$, $N\ge1$, exist. If $\coup>0$,
\[
\langle F\rangle=|\khat|\Big(\big(1+is_F\big)\,\fp\!\int_0^\infty F(i\transl)\,d\transl+\pi i\sum^\zeta_{N\ge1}\Res_{x=iN}F^{\mathrm{an}}(x)\Big),
\]
and if $\coup<0$ the same holds with $1-is_F$ in place of $1+is_F$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:spectraltrace}, $F^{\mathrm{an}}(x)=C\,G(x)\,e^{i\pi x^2/\coup}$, with $C$ a constant and $G$ a product of powers of $2\sinh\pi x$ and of factors $\sinh(\pi x/\seifa)/\sinh\pi x$. So $G$ is even, since the total Euler characteristic is even, meromorphic, real on the real axis, with poles only on $i\Z$ of bounded order, invariant under $x\mapsto x+2iM$ with $M$ the least common multiple of the orders, and $|G(x)|\le Be^{B|x|}$ on the circles $|x|=m+\frac12$. These are the properties of $\densX\seif$ used in the proofs of Theorem~\ref{thm:rotation} and Lemma~\ref{lem:mirror}, with $M$ in place of $\seifL$. In those proofs the function $\transl\mapsto F(i\transl)$ takes the place of $\densE\seif(\transl)e^{-i\pi\transl^2/\coup}$, and $F^{\mathrm{an}}(i\transl)=s_FF(i\transl)$ takes the place of $\densX\seif(i\transl)=(-1)^{\genus-1}\densE\seif(\transl)$. The first integral of Definition~\ref{def:spectraltrace} is the boundary value from $\operatorname{Im}\coup<0$ of $\frac12\int_{\R+i\delta}F^{\mathrm{an}}(x)\,dx$, since $G$ is even. Those proofs then give the statement, as in the proof of Proposition~\ref{prop:twodefinitions}, with $s_F$ in place of $(-1)^{\genus-1}$.
\end{proof}

Cutting the base along disjoint circles cuts $\seif$ along the vertical tori over them, and $\seif$ is recovered by gluing these tori with their fibres and sections matched \PI{A.56}. For any number of circles, one integral over $\partial\quadI$ remains, because the constant $\projconst$ is the same over the whole of the connected base (Remark~\ref{rem:steps}(3)).

\begin{keyresult}
\begin{theorem}[Gluing; Theorem~C]\label{thm:gluing}
Let $\charge$ be admissible for $\seif$. Let $\gamma_1,\dots,\gamma_m$, $m\ge0$, be disjoint embedded circles in the base minus the discs of all pairs, those of order $1$ included, and let $Y_1,\dots,Y_r$ be the pieces of $\seif$ cut along the vertical tori over them \PI{A.55, A.56}, each with the pairs $(\seifa_j,\seifb_j)$ of the discs it contains and their completions $\cmpl{j}$. Then
\[
\Zcan^U(\seif)=e^{i\pi\sgn(\eulernumber(\seif))/4}\,\big\langle\psi_{Y_1}\cdots\psi_{Y_r}\big\rangle.
\]
In particular $\Zcan^U(\seif)=e^{i\pi\sgn(\eulernumber(\seif))/4}\langle\psi_{Y_1}|\psi_{Y_2}\rangle$ for one circle that separates the base, and $\Zcan^U(\seif)=e^{i\pi\sgn(\eulernumber(\seif))/4}\langle\psi_{Y_1}\rangle$ for one circle that does not.
\end{theorem}
\end{keyresult}
\begin{proof}
The Euler characteristics of the pieces sum to $2-2\genus$, so the constants of Definition~\ref{def:piecevector} multiply to $(2|\khat|)^{\genus-1}$, and $|\khat|(2|\khat|)^{\genus-1}\prod_j\fibconst{\cmpl{j}}=\cNorm_\seif(U)$. The Gaussians of the fibre operators multiply to $e^{i\pi x^2/\coup_{\seif,\charge}}$, since $\sum_j\seifb_j\khat/2\seifa_j=-\eulernumber(\seif)\khat/2=1/\coup_{\seif,\charge}$. The ratios of hyperbolic sines in the fibre operators combine with $w^{2-2\genus}$ to $\densX\seif$ on the real half-axis and to $\densE\seif$ on the imaginary half-axis. So $|\khat|\,\psi_{Y_1}\cdots\psi_{Y_r}$ is $\cNorm_\seif(U)\densX\seif(x)e^{i\pi x^2/\coup_{\seif,\charge}}$ on the real half-axis and $\cNorm_\seif(U)\densE\seif(\transl)e^{-i\pi\transl^2/\coup_{\seif,\charge}}$ on the imaginary half-axis. Since $\densX\seif$ is even, the finite-part integral over $[0,\infty)$ is $\frac12\int_{\R+i\delta}$, and Definition~\ref{def:spectraltrace} gives $\langle\psi_{Y_1}\cdots\psi_{Y_r}\rangle=\cNorm_\seif(U)\big(\cZlit_\seif+\cE_\seif\big)(\coup_{\seif,\charge})$. By Proposition~\ref{prop:twodefinitions}, $\cZlit_\seif+\cE_\seif=\big(1+i\sgn(\coup)(-1)^{\genus-1}\big)\cE_\seif+\pi i\,\cR_\seif$ at every admissible coupling, and Definition~\ref{def:Zframed} gives the statement.
\end{proof}

\begin{remark}[Sections and framing]\label{rem:sections}
Over the circles $\gamma_i$ the pieces have the sections given by the presentation of $\seif$ \PI{A.56}. Another section over one of them differs by a vertical Dehn twist $\modT^t$, $t\in\Z$, which adds the pairs $(1,t)$ and $(1,-t)$ on the two sides and multiplies their vectors by $\cO_{-t}$ and $\cO_t$, leaving the product unchanged. Theorem~\ref{thm:gluing} is for $\Zcan^U$. The canonical framing multiplies it by $e^{-2\pi i\fr(\seif;U)\cfr/24}$ with $\fr(\seif;U)=-3\sgn\eulernumber(\seif)-\sum_j\PhiR(\cmpl{j})$ (Theorem~\ref{prop:canop}(2)). The terms $\PhiR(\cmpl{j})$ are local and are absorbed into the canonical operators of Theorem~\ref{prop:canop}(1). The term $-3\sgn\eulernumber(\seif)$ is global. With the phase of Definition~\ref{def:Z}, $\Zcan(\seif)$ is $e^{i\pi\sgn(\eulernumber(\seif))(\cfr+1)/4}$ times the spectral trace of the product of the vectors of the pieces, with $\Ocan{(\seifa_j,\seifb_j)}$ in place of $\cO_{\cmpl{j}}$.
\end{remark}

\begin{definition}[The two-dimensional theory]\label{rem:frobenius}
By a \emph{two-dimensional topological field theory with a continuous set of labels} we mean in this paper a commutative algebra of functions on $\partial\quadI$ without the points $iN$, $N\ge0$, together with a partially defined trace. Here the algebra is generated by the vectors of the pieces under the pointwise product, and the trace is that of Definition~\ref{def:spectraltrace}. The theory gives a vector for every piece and a number for every closed Seifert fibration for which the trace is defined, and it does not give a space of states for a circle.
\end{definition}

The pieces without pairs over a disc, an annulus and a pair of pants have the vectors $\psi_{D^2}=(2|\khat|)^{-1/2}w$, $1$ and $(2|\khat|)^{1/2}w^{-1}$. The piece $\base_{\genus,1}\times S^1$, with $\base_{\genus,1}$ a surface of genus $\genus$ with one boundary circle, has the vector $(2|\khat|)^{\genus-1/2}w^{1-2\genus}$. A pair with the completion $U$ contributes the factor $\cO_U$. The genus enters only through the handle operator $2|\khat|w^{-2}$. For a product $f$ of fibre operators for which the trace is defined, the correlator on the sphere is
\[
\langle\psi_{D^2}\psi_{D^2}f\rangle=\tfrac12\,\fp\!\int_0^\infty(2\sinh\pi x)^2f(x)\,dx+\tfrac12\,\fp\!\int_0^\infty(2\sin\pi\transl)^2f(i\transl)\,d\transl,
\]
with the integrals read as in Definition~\ref{def:spectraltrace}, and with half the Weyl densities of Proposition~\ref{prop:haar}(1), divided by $\sqrt2\,\pi$, on both half-axes.

Theorem~\ref{thm:gluing} uses one trace for any number of cuts, as two-dimensional Yang--Mills theory does \cite[\S2.4, (2.66)--(2.68)]{Witten2dYM}. For the abelian Chern--Simons theories of Narain ensemble averages, which have finitely many labels, Kaneda and Yamazaki \cite[(3.11)]{KanedaYamazaki} obtain the partition function of a Seifert manifold by contracting the vector of the surface with the vectors of solid tori. The trace of Theorem~\ref{thm:gluing} is not a composition of pairings through a space of states on each torus, and with the continuous label such a composition along a circle that does not separate the base would give $\delta(0)$.

The gluing theorem does not determine the normalization. The theorem also holds for $(-1)^\genus\Zcan^U$, when constants of modulus one are included in the phase, the trace and the vectors, and the values at genus $0$ do not detect this sign (Proposition~\ref{prop:signs}(3)).

\begin{proposition}[The signs of the normalization]\label{prop:signs}
Let $\charge\neq12$.
\begin{enumerate}
\item On both half-axes the measure in Definition~\ref{def:spectraltrace} is $|\khat|\,|dx|$. For $\charge\neq0$ it is the Liouville measure of Proposition~\ref{prop:haar}(2).
\item Let $Y=\piece{\base'}{(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$ be a piece with the completions $\cmpl{j}=\begin{pmatrix}\seifb_j&u_j\\\seifa_j&d_j\end{pmatrix}$, and let $-Y=\piece{\base'}{(\seifa_1,-\seifb_1),\dots,(\seifa_\nexc,-\seifb_\nexc)}$ be the piece with the opposite orientation, with the completions $\begin{pmatrix}-\seifb_j&u_j\\\seifa_j&-d_j\end{pmatrix}$. Then $\psi_{-Y}=\overline{\psi_Y}$ on both half-axes.
\item Fix a sign of $\khat$. Let $\epsilon_1,\epsilon_2\in\{1,-1\}$ and $z\in\C$ with $|z|=1$ be constants, the same for all $\seif$, all pieces and all $\charge$ with this sign of $\khat$. Multiply the phase $e^{i\pi\sgn(\eulernumber(\seif))/4}$ by $\epsilon_1$, the spectral trace by $\epsilon_2$, and every vector $\psi_Y$ by $z^{\eulerchar(\base')}$.
\begin{enumerate}
\item Theorem~\ref{thm:gluing} then holds with $\epsilon_1\epsilon_2z^{2-2\genus}\Zcan^U(\seif)$ in place of $\Zcan^U(\seif)$, where $\Zcan^U(\seif)$ is that of Definition~\ref{def:Zframed} and $\genus$ is the genus of the base of $\seif$.
\item Suppose that the new vectors satisfy (2), and that the new value on $S^3$ in the canonical framing, $\epsilon_1\epsilon_2z^2\Zcan(S^3)$, is positive for $|\khat|>1$. Then $z^2=1$, and $\epsilon_1\epsilon_2z^{2-2\genus}=1$ for every $\genus$.
\item If the new trace also satisfies (1), then $\epsilon_1=\epsilon_2=1$.
\end{enumerate}
\end{enumerate}
\end{proposition}
\begin{proof}
(1) The measure is part of Definition~\ref{def:spectraltrace}, and Proposition~\ref{prop:haar}(2) is the second statement.

(2) The surface and the sections over its boundary are the same and the fibres are reversed, as in the proof of \PI{A.16(1)}. The completion of $(\seifa_j,-\seifb_j)$ has determinant $1$ and lower right entry $-d_j$, and its Rademacher function is $-\PhiR(\cmpl{j})$ \PI{A.63(2), (6)}, so by Definition~\ref{def:fibreop} its constant is $\overline{\fibconst{\cmpl{j}}}$. On both half-axes $x^2$, $w$ and $\sinh(\pi x/\seifa_j)/\sinh\pi x$ are real, so the fibre operators are complex conjugated, and $(2|\khat|)^{-\eulerchar(\base')/2}$ is real.

(3) The Euler characteristics of the pieces sum to $2-2\genus$, which gives (a). The piece over a disc with no Seifert pairs is equal to its image under orientation reversal, and its vector $(2|\khat|)^{-1/2}w$ is real and not zero. So (2) for $z\psi_{D^2}$ gives $z=\bar z$, and $z^2=1$. By Theorem~\ref{prop:canop}(2) the value on $S^3$ in the canonical framing is multiplied by the same factor $\epsilon_1\epsilon_2z^2=\epsilon_1\epsilon_2$. By Corollary~\ref{cor:lens} this value was $2|\khat|^{-1/2}\sin(\pi/|\khat|)$, which is positive for $|\khat|>1$, so $\epsilon_1\epsilon_2=1$. Finally, (1) for the new trace gives $\epsilon_2=1$.
\end{proof}

\begin{remark}[Locality of the coefficients]\label{rem:coefficientlocal}
The function $w$ is $2\sinh\pi x$ on the real half-axis and $2\sin\pi\transl$ at $x=i\transl$. The continuation of $2\sinh\pi x$ to $x=i\transl$ is $2i\sin\pi\transl$. For a piece over a surface $\base'$ in Theorem~\ref{thm:gluing} the value of $w^{\eulerchar(\base')}$ at $x=i\transl$ is therefore $(-i)^{\eulerchar(\base')}$ times the continuation from the real half-axis. The product of these factors over the pieces is $(-i)^{\eulerchar(\base_\genus)}=(-1)^{\genus-1}$, the sign in Corollary~\ref{cor:reduced}. The sign is therefore a product of local factors. Continuing the vectors from the real half-axis to the imaginary one, in place of $w(i\transl)=2\sin\pi\transl$, gives another local choice, for which the integral over the imaginary half-axis has the opposite sign at even genus. Definition~\ref{def:piecevector} is the choice for which the imaginary half-axis has the measure $(2\sin\pi\transl)^2d\transl$, the Weyl density of Proposition~\ref{prop:haar}(1) divided by $\sqrt2\,\pi$. The phase $e^{i\pi\sgn(\eulernumber)/4}$ stands outside the trace and is the same at every genus (Remark~\ref{rem:continuations}).

The weight of $\cE_\seif$ relative to $\cZlit_\seif$ is fixed by $S^3$. In the sum of Proposition~\ref{prop:twodefinitions} replace $\cE_\seif$ by $a\,\cE_\seif$ with a real number $a$, and let the phase be a constant $c_+$ or $c_-$ of modulus one according to the sign of $\eulernumber(\seif)$. On a lens space $\cR_\seif=0$, and the sum is $(a-i\sgn\coup)\,\cE_\seif$ with $\sgn\coup=-\sgn\eulernumber(\seif)\sgn\khat$. The sphere $S^3$ has fibrations with both signs of $\eulernumber$. Let $\coup_+$ and $\coup_-$ be the couplings of two of them, with $\eulernumber>0$ and $\eulernumber<0$. For $a=1$ and $c_\pm=e^{\pm i\pi/4}$ the two values agree (Theorem~\ref{thm:fibind}). Where $\Zcan(S^3)\neq0$, they therefore agree for other $a$ and $c_\pm$ if and only if
\[
\frac{c_+(a-i\sgn\coup_+)}{e^{i\pi/4}(1-i\sgn\coup_+)}=\frac{c_-(a-i\sgn\coup_-)}{e^{-i\pi/4}(1-i\sgn\coup_-)}.
\]
For $\khat>0$ this is $c_+(a+i)=-c_-(a-i)$, and for $\khat<0$ it is $c_+(a-i)=c_-(a+i)$. The two equations hold together only for $a=1$ and $a=-1$. For $a=-1$ the values on $S^3$ at $\khat$ and $-\khat$ have a negative quotient. The condition $\Zcan(S^3)>0$ for $|\khat|>1$ therefore gives $a=1$.
\end{remark}

\subsection{The torus}\label{sec:torus}

The square-integrable functions of the label on one half-axis form a Hilbert space with a unitary representation $\rhocont$ of $\mathrm{PSL}(2,\Z)$ (Proposition~\ref{prop:mcgrep}). For $\khat<0$ the vectors of solid tori are images of one distribution, the vacuum (Proposition~\ref{prop:vacuum}).

The vector of a piece with one boundary circle $\gamma$ is a function of the label $x$ of the vertical torus $\vtorus_\gamma$. The mapping class group of this torus is generated by the vertical Dehn twist $\modT$ and by $\modS$. The twist preserves the fibre class. It multiplies the vector of a solid torus by the degree operator $\cO_{-1}$ (Proposition~\ref{prop:degreeop}(1)). When two pieces are glued along $\vtorus_\gamma$, a change of section by $\modT$ multiplies their vectors by $\cO_{-1}$ and $\cO_1$ (Remark~\ref{rem:sections}). The transformation $\modS$ maps the fibre class to a section class. It does not preserve the fibration, and the reduction of Section~\ref{sec:reduction} gives no operator for it. At the compact levels $\modS$ acts on the conformal blocks of the torus for $\mathrm{SU}(2)$ at level $\ksu$ by the matrix of sines $\rho_{\ksu}(\modS)$ (Definition~\ref{def:ksu}). The operator $\rhocont(\modS)$ of Proposition~\ref{prop:mcgrep} is an integral operator on functions of the continuous label. At the compact levels $\khat=-K$ the values of its kernel at the labels $\transl=n/K$, $1\le n\le K-1$, relative to the density $|\khat|\,d\transl$, are the entries of this matrix (Proposition~\ref{prop:statescharacters}(2)).

\begin{definition}[The Hilbert space of the torus]\label{def:hilbertspace}
Let $\ell>0$ be the label of the imaginary half-axis, $\transl$, if $\khat<0$, and of the real half-axis, $x$, if $\khat>0$: the half-axis on which the one-loop Casimir $\hat\casimir$ (Definition~\ref{def:spectral}) is nonnegative. The Hilbert space of the torus is $\hilb=L^2\big((0,\infty),|\khat|\,d\ell\big)$, with $\langle\phi,\psi\rangle_\hilb=|\khat|\int_0^\infty\overline{\phi(\ell)}\psi(\ell)\,d\ell$.
\end{definition}

The two half-axes are the rays $\hat\casimir\ge0$ and $\hat\casimir\le0$ of the line of the one-loop Casimir, and $\hilb$ is the space of square-integrable functions on the ray $\hat\casimir\ge0$, for the measure $|\khat|\,|dx|$ of Proposition~\ref{prop:signs}(1). The Sugawara weight $\hat\casimir+1/4\khat$ of Proposition~\ref{prop:statescharacters}(1) is bounded below on the first ray and not on the second.

\begin{proposition}[The continuum representation]\label{prop:mcgrep}
On $\hilb$, with the label $\ell$ of Definition~\ref{def:hilbertspace}, the operators
\begin{align*}
(\rhocont(\modT)\psi)(\ell)&=e^{i\pi|\khat|\ell^2/2}e^{-i\pi/4}\psi(\ell),\\
(\rhocont(\modS)\psi)(\ell)&=(2|\khat|)^{1/2}\int_0^\infty\sin(\pi|\khat|\ell\ell')\,\psi(\ell')\,d\ell'
\end{align*}
satisfy $\rhocont(\modS)^2=1$ and $(\rhocont(\modS)\rhocont(\modT))^3=1$, and define a unitary representation $\rhocont$ of $\mathrm{PSL}(2,\Z)$, with $\modS=\big(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\big)$ and $\modT=\big(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\big)$. For $\khat<0$, where $\ell=\transl$, they are
\begin{align*}
(\rhocont(\modT)\psi)(\transl)&=e^{-i\pi\khat\transl^2/2}e^{-i\pi/4}\psi(\transl),\\
(\rhocont(\modS)\psi)(\transl)&=(-2\khat)^{1/2}\int_0^\infty\sin(-\pi\khat\transl\transl')\,\psi(\transl')\,d\transl'.
\end{align*}
The integrals are limits in $L^2$ of the integrals over $[0,R]$ as $R\to\infty$. For both signs of $\khat$, $\rhocont(\modT)$ is the degree operator $\cO_{-1}$ on the half-axis of the label. Under the rescaling $\ell\mapsto\ell(|\khat|/2)^{1/2}$, with each $\psi$ extended to an odd function, $\rhocont=v_\eta^{-3}\otimes\omega_{\mathrm{odd}}$, where $\omega$ is the Weil representation of the metaplectic group $\mathrm{Mp}(2,\Z)$ on $L^2(\R)$, $\omega_{\mathrm{odd}}$ its restriction to odd functions, and $v_\eta$ the multiplier of the Dedekind $\eta$-function.
\end{proposition}
\begin{proof}
The degree operator is $\cO_{-1}(x)=e^{i\pi\khat x^2/2}e^{-i\pi/4}$ (Proposition~\ref{prop:degreeop}), which is $e^{i\pi|\khat|\ell^2/2}e^{-i\pi/4}$ at $x=\ell$ for $\khat>0$ and at $x=i\ell$ for $\khat<0$. Put $a=(|\khat|/2)^{1/2}$. For $\psi\in\hilb$ let $R\psi$ be the odd function on $\R$ with $(R\psi)(a\ell)=\psi(\ell)$ for $\ell>0$. Then $\int_\R|R\psi|^2=2a\int_0^\infty|\psi|^2$, so $a^{1/2}R$ is a unitary isomorphism of $\hilb$ onto the odd functions in $L^2(\R)$. Let $M$ be the multiplication by $e^{i\pi y^2}$ and $(\mathcal Ff)(y)=\int_\R e^{-2\pi iyy'}f(y')\,dy'$ the Fourier transform. Since $\pi|\khat|\ell^2/2=\pi(a\ell)^2$, $\pi|\khat|\ell\ell'=2\pi(a\ell)(a\ell')$, $(2|\khat|)^{1/2}/a=2$, and $(\mathcal Ff)(y)=-2i\int_0^\infty\sin(2\pi yy')f(y')\,dy'$ for odd $f$,
\[
R\,\rhocont(\modT)R^{-1}=e^{-i\pi/4}M,\qquad R\,\rhocont(\modS)R^{-1}=i\mathcal F\qquad\text{on odd functions.}
\]
Both $M$ and $\mathcal F$ are unitary on $L^2(\R)$ and preserve the odd functions, so $\rhocont(\modT)$ and $\rhocont(\modS)$ are unitary. Since $(\mathcal F^2f)(y)=f(-y)$, $R\,\rhocont(\modS)^2R^{-1}=-\mathcal F^2=1$ on odd functions. For $\operatorname{Im}\sigma>0$ put $\phi_\sigma(y)=y\,e^{i\pi\sigma y^2}$. Then $M\phi_\sigma=\phi_{\sigma+1}$, and differentiating $\int_\R e^{i\pi\sigma y'^2-2\pi iyy'}dy'=(-i\sigma)^{-1/2}e^{-i\pi y^2/\sigma}$ in $y$, with the principal branch, gives $\mathcal F\phi_\sigma=\sigma^{-1}(-i\sigma)^{-1/2}\phi_{-1/\sigma}$. The map $\sigma\mapsto-1/(\sigma+1)$ has order $3$. With $\sigma_0=\sigma$ and $\sigma_{k+1}=-1/(\sigma_k+1)$, so that $\sigma_3=\sigma$,
\[
(\mathcal FM)^3\phi_\sigma=c(\sigma)\,\phi_\sigma,\qquad c(\sigma)=\prod_{k=0}^2(\sigma_k+1)^{-1}\big(-i(\sigma_k+1)\big)^{-1/2}.
\]
Here $\prod_k(\sigma_k+1)=-1$, so $c(\sigma)^2=(-i)^{-3}(-1)^{-1}=i$ and $c$ takes values in $\{\pm e^{i\pi/4}\}$. It is continuous on the upper half-plane, hence constant, and at $\sigma=i$ the three square roots are $2^{1/4}e^{-i\pi/8}$, $2^{-1/4}e^{-i\pi/8}$ and $1$, so $c=-e^{i\pi/4}$. The closed span of the $\phi_\sigma$ contains their derivatives in $\sigma$ at $\sigma=i$, constant multiples of the functions $y^{2k+1}e^{-\pi y^2}$, and so it contains the odd Hermite functions and is dense in the odd functions in $L^2(\R)$. Hence $(\mathcal FM)^3=-e^{i\pi/4}$ on odd functions, and $R\,(\rhocont(\modS)\rhocont(\modT))^3R^{-1}=(ie^{-i\pi/4})^3(\mathcal FM)^3=e^{3i\pi/4}(-e^{i\pi/4})=1$. Since $\modS^2=(\modS\modT)^3=1$ is a presentation of $\mathrm{PSL}(2,\Z)$ \cite[Ch.~VII, \S1.2]{SerreArithmetic}, the two operators define a unitary representation $\rhocont$.

For the last statement, let $\omega$ be the Weil representation, with $\omega(\tilde\modT)=M$ and $\omega(\tilde\modS)=e^{-i\pi/4}\mathcal F$ on the lifts $\tilde\modT=(\modT,1)$ and $\tilde\modS=(\modS,\sigma^{1/2})$ to $\mathrm{Mp}(2,\Z)$. Since $\eta(\sigma+1)=e^{i\pi/12}\eta(\sigma)$ and $\eta(-1/\sigma)=(-i\sigma)^{1/2}\eta(\sigma)=e^{-i\pi/4}\sigma^{1/2}\eta(\sigma)$ \cite{RademacherGrosswald}, $v_\eta(\tilde\modT)=e^{i\pi/12}$ and $v_\eta(\tilde\modS)=e^{-i\pi/4}$. So $v_\eta(\tilde\modT)^{-3}\omega(\tilde\modT)=e^{-i\pi/4}M$ and $v_\eta(\tilde\modS)^{-3}\omega(\tilde\modS)=e^{3i\pi/4}e^{-i\pi/4}\mathcal F=i\mathcal F$, which are $\rhocont(\modT)$ and $\rhocont(\modS)$ under $R$.
\end{proof}

\begin{remark}[The Weil representation]\label{rem:weil}
After the rescaling $\ell\mapsto\ell(|\khat|/2)^{1/2}$, $\rhocont(\modT)$ is $e^{-i\pi/4}$ times the multiplication by $e^{i\pi\ell^2}$ and $\rhocont(\modS)$ is $i$ times the Fourier transform. The representation factors through $\mathrm{PSL}(2,\Z)$ and, after the rescaling, does not depend on $\khat$. The level enters through the vectors of the pieces. The characters of Proposition~\ref{prop:characters} at generic spin are those of Petropoulos \cite[(2.7)]{Petropoulos} and of Kato and Satoh \cite[(2.5), (2.7)]{KatoSatoh} for the $\SL$ Wess--Zumino--Witten model. The laws (1), (2) and (4) of Proposition~\ref{prop:characters} are the odd parts, with respect to the label, of the laws of Petropoulos \cite[(2.8), (2.9)]{Petropoulos} and of Kato and Satoh \cite[(2.10)--(2.12)]{KatoSatoh}.
\end{remark}

\begin{remark}[Vectors and the Hilbert space]\label{rem:hilbertvectors}
For $\khat>0$, let $Y$ be a piece over a connected surface $\base'$ with nonempty boundary. The restriction of $\psi_Y$ to the real half-axis lies in $\hilb$ exactly when $\base'$ is a disc or an annulus and $\eulerchar^{\mathrm{orb}}=\eulerchar(\base')-\sum_j(1-1/\seifa_j)$ is negative. The trefoil exterior is an example. For $\khat<0$ no vector of a piece lies in $\hilb$. The vectors of solid tori are bounded smooth functions on the imaginary half-axis (Definition~\ref{def:piecevector}), and vectors with poles define distributions through the finite part. Theorem~\ref{thm:gluing} pairs all vectors, also those in $\hilb$, by the spectral trace and not by the inner product of $\hilb$.
\end{remark}

For $U=\big(\begin{smallmatrix}\seifb&u\\\seifa&d\end{smallmatrix}\big)\in\SLZ$ let $\solid{U}$ be the solid torus glued by the map with the matrix $U$, as in \PI{A.58(2)} for $\seifa\ge1$. The $\solid{U}$ with $\seifa\ge1$ are the pieces over a disc with one pair. For $\seifa=0$ the meridian is the fibre or its inverse, and $\solid{U}$ is not a piece of a Seifert fibration. In a three-dimensional theory the vector of $\solid{U}$ for $U=1$ would be the vacuum, and the vectors of the other $\solid{U}$ would be the images of the vacuum under the mapping class group. For $\khat<0$ there is a vacuum with this property. It is a Dirac mass at $\transl_0=-1/\khat$, the label at which the Sugawara weight is zero. For $\khat>0$ the weight is zero at $x=i/\khat$, which is not on the half-axis of $\hilb$.

\begin{proposition}[The vacuum and the solid tori]\label{prop:vacuum}
Let $\khat<0$, extend $\rhocont$ to odd tempered distributions, and let $|0\rangle$ be the odd Dirac mass at $\transl_0=-1/\khat$ for the density $-\khat\,d\transl$, that is, the odd distribution $(-\khat)^{-1}(\delta_{\transl_0}-\delta_{-\transl_0})$ on $\R$, for which $-\khat\int_0^\infty|0\rangle\,\phi\,d\transl=\phi(\transl_0)$ for test functions $\phi$ on $(0,\infty)$. Then $\rhocont(\modS)|0\rangle$ is $\psi_{D^2}$ on the imaginary half-axis, $\rhocont(\modT)|0\rangle=e^{-2\pi i\cfr/24}|0\rangle$, and for a completion $U$ of $(\seifa,\seifb)$, $\rhocont(U)|0\rangle$ is the vector $\psi_{\solid{U}}$ of the solid torus with the pair $(\seifa,\seifb)$ on the imaginary half-axis.
\end{proposition}
\begin{proof}
In the notation of the proof of Proposition~\ref{prop:mcgrep}, $M$ and $\mathcal F$ are continuous on tempered distributions, so $\rhocont(\modT)$ and $\rhocont(\modS)$ extend to odd tempered distributions and still define a representation. Let $U=\big(\begin{smallmatrix}\seifb&u\\\seifa&d\end{smallmatrix}\big)\in\mathrm{SL}(2,\Z)$ with $\seifa\neq0$. For $\seifa<0$ put $\fibconst{U}=-\fibconst{-U}$, with $\fibconst{-U}$ the constant of Definition~\ref{def:fibreop}. Since $\PhiR(-U)=\PhiR(U)$ \PI{A.63(4)}, for both signs of $\seifa$
\[
\fibconst{U}=|\seifa|^{-1/2}\sgn(\seifa)\,e^{-i\pi\PhiR(U)/4}e^{-i\pi d/2\khat\seifa}.
\]
Put
\[
v_U(\transl)=2(-2\khat)^{-1/2}\,\fibconst{U}\sin\frac{\pi\transl}\seifa\,e^{-i\pi\seifb\khat\transl^2/2\seifa}.
\]
It is unchanged under $U\mapsto-U$, and for $\seifa\ge1$ it is $\psi_{\solid{U}}(i\transl)$, by Definitions~\ref{def:piecevector} and~\ref{def:fibreop}. For $U=\pm\modT^b$ put $v_U=e^{-2\pi ib\cfr/24}|0\rangle$. We show that $\rhocont(U)|0\rangle=v_U$ for every $U$. This holds for $U=1$. Since $\modS$ and $\modT$ generate $\mathrm{SL}(2,\Z)$, it suffices to show that $\rhocont(A)v_U=v_{AU}$ for $A=\modT^{\pm1}$ and $A=\modS$.

\emph{$A=\modT^{\pm1}$.} If $\seifa\neq0$, then $\modT^{\pm1}U$ has the same $\seifa$ and $d$, the entry $\seifb\pm\seifa$, and $\PhiR(\modT^{\pm1}U)=\PhiR(U)\pm1$ \PI{A.63(4)}. So
\[
v_{\modT^{\pm1}U}=e^{\mp i\pi/4}e^{\mp i\pi\khat\transl^2/2}v_U=\rhocont(\modT^{\pm1})v_U.
\] For $|0\rangle$, $\rhocont(\modT)|0\rangle=e^{-i\pi\khat\transl_0^2/2}e^{-i\pi/4}|0\rangle=e^{-2\pi i\cfr/24}|0\rangle$, since $-\khat\transl_0=1$ and $\cfr/24=\frac18+\frac1{4\khat}$. This is the second statement, and it gives $\rhocont(\modT^{\pm1})v_{\pm\modT^b}=v_{\pm\modT^{b\pm1}}$.

\emph{$A=\modS$ and $\seifb=0$ or $\seifa=0$.} The kernel of $\rhocont(\modS)$ gives
\[
(\rhocont(\modS)|0\rangle)(\transl)=(-2\khat)^{1/2}\,\frac{\sin(-\pi\khat\transl\transl_0)}{-\khat}=2(-2\khat)^{-1/2}\sin\pi\transl.
\]
This is $v_{\modS}$, and it is $\psi_{D^2}$ on the imaginary half-axis, which is the first statement. Since $\PhiR(\modS\modT^b)=b$ \PI{A.63(5)}, $v_{\modS\modT^b}=e^{-i\pi b/4}e^{-i\pi b/2\khat}v_{\modS}=e^{-2\pi ib\cfr/24}\rhocont(\modS)|0\rangle$, which is $\rhocont(\modS)v_{\modT^b}$. If $\seifb=0$, then $\seifa=\pm1$ and $U=\pm\modS\modT^m$ for some $m\in\Z$, and $\rhocont(\modS)v_U=e^{-2\pi im\cfr/24}\rhocont(\modS)^2|0\rangle=v_{\modS U}$, since $\modS U=\mp\modT^m$.

\emph{$A=\modS$ and $\seifa\seifb\neq0$.} Then $\modS U=\big(\begin{smallmatrix}-\seifa&-d\\\seifb&u\end{smallmatrix}\big)$. Put $a=(-\khat/2)^{1/2}$, $\sigma=\seifb/\seifa$ and $r=1/2a\seifa$. Under $R$, $v_U$ is $y\mapsto2(-2\khat)^{-1/2}\fibconst{U}\sin(2\pi ry)\,e^{i\pi\sigma y^2}$. For real $\sigma\neq0$, the Fourier transform of $e^{i\pi\sigma y^2}$ as a tempered distribution is the limit from $\operatorname{Im}\sigma>0$ of the Gaussian formula, $\int_\R e^{i\pi\sigma y'^2-2\pi i\xi y'}dy'=|\sigma|^{-1/2}e^{i\pi\sgn(\sigma)/4}e^{-i\pi\xi^2/\sigma}$. Writing the sine as two exponentials,
\[
i\mathcal F\big[\sin(2\pi ry')e^{i\pi\sigma y'^2}\big](y)=i\,|\sigma|^{-1/2}e^{i\pi\sgn(\sigma)/4}\,e^{-i\pi r^2/\sigma}\,\sin\frac{2\pi ry}\sigma\,e^{-i\pi y^2/\sigma}.
\]
Here $2\pi r/\sigma=\pi/a\seifb$ and $-1/\sigma=-\seifa/\seifb$, so the sine and the Gaussian are those of $v_{\modS U}$ under $R$, and $r^2/\sigma=-1/2\khat\seifa\seifb$. It remains to compare the constants, that is, to show
\[
\fibconst{\modS U}=i\,|\seifa/\seifb|^{1/2}\,e^{i\pi\sgn(\seifa\seifb)/4}\,e^{i\pi/2\khat\seifa\seifb}\,\fibconst{U}.
\]
Since $\seifb d-u\seifa=1$, $u/\seifb-d/\seifa=-1/\seifa\seifb$, which gives the factor $e^{i\pi/2\khat\seifa\seifb}$. Since $\PhiR(\modS)=0$, $\PhiR(\modS U)=\PhiR(U)-3\sgn(\seifa\seifb)$ \PI{A.63(5)}, and $\sgn(\seifa\seifb)e^{3i\pi\sgn(\seifa\seifb)/4}=ie^{i\pi\sgn(\seifa\seifb)/4}$ for both signs.
\end{proof}

\begin{corollary}[Dehn filling]\label{cor:dehn}
Let $Y$ be a piece with one boundary torus and completions $\cmpl{1},\dots,\cmpl{\nexc}$ of its pairs, and let $U$ be a completion of a pair $(\seifa,\seifb)$ with $\seifa\ge1$. Let $Y_U$ be the closed fibration obtained by gluing $\solid{U}$ to $Y$, and put $U'=(\cmpl{1},\dots,\cmpl{\nexc},U)$. If $\eulernumber(Y_U)\neq0$ and $\charge$ is admissible for $Y_U$, then $\Zcan^{U'}(Y_U)=e^{i\pi\sgn(\eulernumber(Y_U))/4}\langle\psi_{\solid{U}}|\psi_Y\rangle$. For $\khat<0$ the vector $\psi_{\solid{U}}$ is $\rhocont(U)|0\rangle$ on the imaginary half-axis. In particular, if $\seif=\seif(0;(\seifa_1,\seifb_1),(\seifa_2,\seifb_2))$ has $\eulernumber(\seif)\neq0$, then $\Zcan^{(\cmpl1,\cmpl2)}(\seif)=e^{i\pi\sgn(\eulernumber(\seif))/4}\langle\psi_{\solid{\cmpl1}}|\psi_{\solid{\cmpl2}}\rangle$ at every $\charge\neq12$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:gluing} for the vertical torus $\partial Y$, and Proposition~\ref{prop:vacuum}. Every $\charge\neq12$ is admissible for a lens space, by the first lines of the proof of Lemma~\ref{lem:lensclosed}.
\end{proof}

\begin{remark}[The inner product and the spectral trace]\label{rem:twopairings}
For two solid tori the product of the vectors is entire, with no residues, and its continuation to the imaginary half-axis is minus its value there. By Lemma~\ref{lem:rotatedtrace}, for $\khat<0$ the phase of Definition~\ref{def:Zframed} and the coefficient combine to $\sqrt2$ for both signs of $\eulernumber$, and
\[
\Zcan^U(\text{lens space})=\sqrt2\,(-\khat)\int_0^\infty\psi_{\solid{\cmpl1}}(i\transl)\,\psi_{\solid{\cmpl2}}(i\transl)\,d\transl,
\]
which is $\sqrt2$ times the value of the bilinear form $-\khat\int_0^\infty\phi\,\psi\,d\transl$ on two images of the vacuum. The integral is the limit of its values at $\coup+i\eta$ as $\eta\downarrow0$, with $\coup$ the coupling of the product of the two vectors (Definition~\ref{def:spectraltrace}). These vectors are not in $\hilb$ (Remark~\ref{rem:hilbertvectors}), so the integral is not a matrix element of the unitary representation $\rhocont$. For a matrix $A\in\SLZ$ put $A'=\diag(1,-1)\,A\,\diag(1,-1)$. The complex conjugate of the operator $\rhocont(A)$ is $\rhocont(A')$. Since $\rhocont$ is unitary, this bilinear form has the same value on $\rhocont(A')\phi$ and $\rhocont(A)\psi$ as on $\phi$ and $\psi$, for $\phi,\psi\in\hilb$ and every $A\in\SLZ$. The spectral trace does not have this invariance on the vectors of solid tori, which are functions on both half-axes (Definition~\ref{def:piecevector}). By Lemma~\ref{lem:rotatedtrace} the spectral trace is the bilinear form multiplied by $1-i\sgn(\coup)$, and $A$ can change the sign of $\coup$. For example, let $\phi=\psi=\rhocont(\modT\modS)|0\rangle$, the vector $\psi_{\solid{U}}$ with $U=\modT\modS$ of each of the two solid tori of $\seif(0;(1,1),(1,1))=\Mgp{0}{-2}$, and let $A=\modS$. In $\mathrm{PSL}(2,\Z)$ we have $A'=\modS$ and $\modS\modT\modS=\modT^{-1}\modS\modT^{-1}$, and $|0\rangle$ is an eigenvector of $\rhocont(\modT)$. So $\rhocont(A')\phi$ and $\rhocont(A)\psi$ are the same multiple of $\rhocont(\modT^{-1}\modS)|0\rangle$, the vector $\psi_{\solid{U}}$ with $U=\modT^{-1}\modS$ of each of the two solid tori of $\seif(0;(1,-1),(1,-1))=\Mgp{0}{2}$. The bilinear form has the value $\frac12|\khat|^{-1/2}e^{-i\pi/4}(1-e^{i\pi/\khat})$ on $\phi$ and $\psi$, and the same value on $\rhocont(A')\phi$ and $\rhocont(A)\psi$. The trace is this value times $1+i$ on $\phi$ and $\psi$, the vectors of the two solid tori of $\Mgp{0}{-2}$, where $\coup=1/\khat<0$. It is this value times $1-i$ on $\rhocont(A')\phi$ and $\rhocont(A)\psi$, which are multiples of the vectors of the two solid tori of $\Mgp{0}{2}$, where $\coup=-1/\khat>0$. The value is not zero for $1/\khat\notin2\Z$. The phase $e^{i\pi\sgn(\eulernumber(\seif))/4}$ of Definition~\ref{def:Zframed} cancels the difference.
\end{remark}

Corollary~\ref{cor:dehn} does not include the filling of $Y$ along the fibre, the case $\seifa=0$, in which the result is in general not a Seifert fibration. For $Y=D^2\times S^1$ the result is $S^3$. For $\khat<0$ the pairing of the distribution $|0\rangle$ with $\psi_{D^2}$, for the density $|\khat|\,d\transl$, is the value of $\psi_{D^2}$ at $i\transl_0$, and
\[
\sqrt2\,\psi_{D^2}(i\transl_0)=2|\khat|^{-1/2}\sin\frac\pi{|\khat|}=\Zcan(S^3),
\]
with the factor $\sqrt2$ of Remark~\ref{rem:twopairings}.

\subsection{The exceptional-fibre operator in the canonical framing}\label{sec:canonicalframing}

The form of the operator $\cO_U$ in Definition~\ref{def:fibreop} comes from the spectral computation of Proposition~\ref{prop:spectral}. Two other computations lead to the same operator: the action of the mapping class group on the vacuum, for $\khat<0$, and, at the compact levels, the term $t=0$ of Jeffrey's formula for the modular representation $\rho_{\ksu}$ of $\mathrm{SU}(2)$ (Definition~\ref{def:ksu}). In the canonical framing the operator depends only on the pair $(\seifa,\seifb)$.

\begin{keyresult}
\begin{theorem}[The exceptional-fibre operator; Theorem~B]\label{prop:canop}
Let $\charge\neq12$, and let $U=\begin{pmatrix}\seifb&u\\\seifa&d\end{pmatrix}$ be a completion of the pair $(\seifa,\seifb)$.
\begin{enumerate}
\item The operator $\Ocan{(\seifa,\seifb)}=e^{2\pi i\PhiR(U)\cfr/24}\,\cO_U$ does not depend on $(u,d)$, and
\[
\Ocan{(\seifa,\seifb)}(x)=\seifa^{-1/2}\,e^{\frac{i\pi}{2\khat}\left(\frac\seifb\seifa-12\dedekind{\seifb}{\seifa}\right)}\,\frac{\sinh(\pi x/\seifa)}{\sinh\pi x}\,e^{i\pi\seifb\khat x^2/2\seifa}.
\]
\item If $\eulernumber(\seif)\neq0$ and $\charge$ is admissible for $\seif$, then for every choice $(\cmpl{j})_j$ of completions of the pairs of $\seif$, $\Zcan(\seif)=e^{-2\pi i\fr(\seif;(\cmpl{j})_j)\cfr/24}\,\Zcan^{(\cmpl{j})_j}(\seif)$, with $\fr(\seif;(\cmpl{j})_j)=-3\sgn\eulernumber(\seif)-\sum_j\PhiR(\cmpl{j})$ the excess of the $2$-framing induced by the completions over Atiyah's \PI{A.65(1)}.
\item For $\khat<0$, $\rhocont(U)|0\rangle$ is the vector of the solid torus $\solid{U}$ on the imaginary half-axis: $(\rhocont(U)|0\rangle)(\transl)=(-2\khat)^{-1/2}\,2\sin(\pi\transl)\,\cO_U(i\transl)$.
\item Let $\charge=12-6K$ with $K\ge2$, so that $\khat=-K$. By Jeffrey's formula \cite[Props.~2.7, 2.8]{Jeffrey}, $\rho_{\ksu}(U)_{n1}/\rho_{\ksu}(\modS)_{1n}=\sum_{t\bmod\seifa}\cO_U\big(i(n/K-2t)\big)$ for $n=1,\dots,K-1$. The term $t=0$ is $\cO_U(in/K)$.
\item If $\eulernumber(\seif)\neq0$ and $\coup=\coup_{\seif,\charge}$, then
\[
\cNorm_\seif\,\densX\seif(x)\,e^{i\pi x^2/\coup}=e^{i\pi\sgn(\eulernumber(\seif))\,\cfr/4}\;2^{\genus-1}|\khat|^\genus\,(2\sinh\pi x)^{2-2\genus}\,\prod_j\Ocan{(\seifa_j,\seifb_j)}(x).
\]
\end{enumerate}
\end{theorem}
\end{keyresult}
\begin{proof}
(1) Since $\cfr/24=\frac18+\frac1{4\khat}$, $e^{2\pi i\PhiR(U)\cfr/24}e^{-i\pi\PhiR(U)/4}=e^{i\pi\PhiR(U)/2\khat}$, and by Definition~\ref{def:fibreop} the constant of $\Ocan{(\seifa,\seifb)}$ is $\seifa^{-1/2}e^{(i\pi/2\khat)(\PhiR(U)-d/\seifa)}$. By \PI{A.63(6)}, $\PhiR(U)=(\seifb+d)/\seifa-12\dedekind{\seifb}{\seifa}$, so $\PhiR(U)-d/\seifa=\seifb/\seifa-12\dedekind{\seifb}{\seifa}$, which does not depend on $(u,d)$.

(2) In this part $U=(\cmpl{j})_j$. By (1), $e^{-2\pi i\fr(\seif;U)\cfr/24}\cNorm_\seif(U)$ is $e^{i\pi\sgn(\eulernumber(\seif))\cfr/4}\,2^{\genus-1}|\khat|^\genus$ times the product of the constants of the $\Ocan{(\seifa_j,\seifb_j)}$, which is $\cNorm_\seif$ of Definition~\ref{def:Z}. Definitions~\ref{def:Z} and~\ref{def:Zframed} differ only in these constants. That $\fr(\seif;U)$ is the excess of the induced $2$-framing over the canonical one is \PI{A.65(1)}.

(3) is Proposition~\ref{prop:vacuum}.

(4) is the case $\ell=1$ of Lemma~\ref{lem:coloredjeffrey}, which writes the quotients $\rho_{\ksu}(U)_{n\ell}/\rho_{\ksu}(\modS)_{1n}$ as sums of values of fibre operators. Its proof uses only Jeffrey's formula.

(5) By (1) and Definition~\ref{def:Z}, $\cNorm_\seif$ is $e^{i\pi\sgn(\eulernumber(\seif))\cfr/4}\,2^{\genus-1}|\khat|^\genus$ times the product of the constants of the operators $\Ocan{(\seifa_j,\seifb_j)}$. By Definition~\ref{def:sectors},
\[
\densX\seif(x)=(2\sinh\pi x)^{2-2\genus}\prod_{j=1}^\nexc\frac{\sinh(\pi x/\seifa_j)}{\sinh\pi x}.
\]
The Gaussians agree, since $1/\coup=-\eulernumber(\seif)\khat/2=\sum_j\seifb_j\khat/2\seifa_j$.
\end{proof}

\begin{remark}[Why there is a framing anomaly]\label{rem:framinganomaly}
The vertical Dehn twist $\modT$ extends over the solid torus whose meridian is the fibre and changes only the framing of its core. In a theory without framing dependence $\rhocont(\modT)|0\rangle$ would be $|0\rangle$. Here it is $e^{-2\pi i\cfr/24}|0\rangle$ (Proposition~\ref{prop:vacuum}). The phase has two sources, $\cfr/24=\frac18+\frac1{4\khat}$: the constant $e^{-i\pi/4}$ of the degree operator $\cO_{-1}$, and minus the one-loop Casimir of the vacuum. In Witten's law \cite[(2.25)]{Witten89} for a compact simple group $G$ at level $l$, a change of the framing multiplies the partition function by an integer power of $e^{2\pi ic_G/24}$. Here $c_G=l\dim G/(l+h^\vee)$, with $h^\vee$ the dual Coxeter number, is the central charge of the current algebra of $G$ at level $l$. For $\SL$ at the bare level $\kbare$ the dimension is $3$ and $-2$ replaces $h^\vee$, which gives $3\kbare/(\kbare-2)=\cfr$ \cite[(65)]{MaldacenaOoguri}. The sign of the power is compared in Remark~\ref{rem:fibrecan}.
\end{remark}

\begin{remark}[The fibering operators of Closset, Kim and Willett]\label{rem:ckw}
In three-dimensional $\mathcal N=2$ supersymmetric Chern--Simons theory with gauge group $\mathrm{SU}(2)$ and no matter fields, the operator of Closset, Kim and Willett \cite[(4.48), (4.53), (4.84), (4.91)--(4.92)]{ClossetKimWillett} of an exceptional fibre with pair $(\seifa,\seifb)$ depends on the $\mathcal N=2$ level and on a variable $v$, and it is a sum over the fractional fluxes $\mathfrak n\in\Z/\seifa$. When the $\mathcal N=2$ level is $\khat$ and $v=ix/2$, its term $\mathfrak n=0$ differs from $\Ocan{(\seifa,\seifb)}$ only in its phase, $e^{i\pi(\seifb/\seifa-12\dedekind{\seifb}{\seifa})/4}$ in place of $e^{i\pi(\seifb/\seifa-12\dedekind{\seifb}{\seifa})/2\khat}$. The normalization $\seifa^{-1/2}$, the ratio of Weyl factors and the Gaussian are the same. At the compact levels the sum over $\mathfrak n$ is a phase that does not depend on the label, times Jeffrey's sum over $t$ in Theorem~\ref{prop:canop}(4). For Chern--Simons theory at integer level, Closset, Furrer, Keyes and Khlaif \cite[(2.95), (2.96)]{ClossetFurrerKeyesKhlaif} find that the supersymmetric operator is the quotient of two entries of the modular matrices, as in that theorem, times a phase that depends on the central charge. Blau, Kaniba Mady, Narain and Thompson \cite[(5.14), (5.24), (5.25)]{BlauKanibaMadyNarainThompson} have for Chern--Simons theory on a general Seifert manifold the factors of the exceptional fibres with a sum over fractional fluxes, and a framing phase with the Dedekind sums $\dedekind{\seifb_j}{\seifa_j}$.
\end{remark}

\begin{remark}[Framing and the fibre operator]\label{rem:fibrecan}
Replacing $U$ by $U\modT$ lowers the induced $2$-framing by one unit \PI{A.65(2)} and multiplies $\cO_U$, hence $\Zcan^U$, by $e^{-2\pi i\cfr/24}$, since $\PhiR(U\modT)=\PhiR(U)+1$. Raising the $2$-framing by one unit therefore multiplies $\Zcan^U$ by $e^{2\pi i\cfr/24}$. This is the framing rule of the theory. By \cite[(1.4)]{FreedGompf}, one unit of $2$-framing multiplies Witten's partition function by $e^{-2\pi i(3\ksu/K)/24}$, where $3\ksu/K$, the central charge of $\mathrm{SU}(2)$ at level $\ksu$, is the value of $\cfr$ at $\khat=-K$. At $\khat=-K$ the two factors are inverse to each other. So the rule is that of Freed and Gompf on $-\seif$. At $\charge=12-6K$ with $K\ge3$, for completions $(\cmpl{j})_j$ of all pairs of $\seif$, the sum $V(\seif;(\cmpl{j})_j)$ defined by the formula of Proposition~\ref{prop:compactseifert}, also when the orders $\seifa_j$ are not pairwise coprime, is the $\mathrm{SU}(2)$ invariant of $-\seif$ in the framing given by the completions \cite[Thm.~8.4]{Hansen}. For $\seifa=1$, $\Ocan{(1,\seifb)}$ is the degree operator $\cO_{-\seifb}$ in the canonical framing, and $\Ocan{(\seifa,\seifb+\seifa)}=\Ocan{(\seifa,\seifb)}\Ocan{(1,1)}$. The Rademacher function and the Dedekind sums are those of \PI{A.62, A.63}.
\end{remark}

\begin{example}[The fibres of $\brieskorn(2,3,7)$]\label{ex:fibrecan237}
Let $\charge\neq12$ be rational. For the fibres $(2,1)$, $(3,-1)$, $(7,-1)$, the Dedekind sums are $0$, $-\frac1{18}$, $-\frac5{14}$, and $\seifb/\seifa-12\dedekind{\seifb}{\seifa}$ is $\frac12$, $\frac13$, $\frac{29}7$. With $\genus=0$, $\eulernumber(\seif)=-\frac1{42}$ and $\coup=84/\khat$, Definition~\ref{def:Z} gives
\[
\Zcan(\brieskorn(2,3,7))=e^{-i\pi/4}\,\frac{e^{-i\pi\cfr/4}}{2\sqrt{42}}\,e^{\frac{209\,i\pi}{84\khat}}\Big(\big(1-i\sgn\khat\big)\cE_\seif(\coup)+\pi i\,\cR_\seif(\coup)\Big).
\]
\end{example}

\subsection{Fibration independence}\label{sec:fibind}

Definition~\ref{def:Z} uses the Seifert fibration of $\seif$. If $\eulernumber(\seif)\neq0$ and $\seif$ is neither $S^3$ nor another lens space, its fibration over an orientable base is unique up to isomorphism \PI{A.34}. An oriented lens space, $S^3$ included, has infinitely many fibrations over orientable bases \PI{A.35(1)}, with different orders, Euler numbers and couplings. That $\Zcan$ has the same value on all of them is not evident from Definition~\ref{def:Z}. It is Theorem~\ref{thm:fibind}, and it tests the constants in the definition.

\begin{lemma}[Lens spaces in closed form]\label{lem:lensclosed}
Let $\seif=\seif(0;(\seifa_1,\seifb_1),(\seifa_2,\seifb_2))$ with $\seifa_1,\seifa_2\ge1$ and $\eulernumber(\seif)\neq0$, let $\varepsilon=\sgn\eulernumber(\seif)$ and $p=|H_1(\seif)|$. Then $\Zcan(\seif)=\sgn(\khat)|\khat|^{-1/2}\lenspoly{\seif}(1/\khat)$ at every $\charge\neq12$, where
\[
\lenspoly{\seif}(z)=-i\varepsilon\,p^{-1/2}\big(e^{i\pi zf_1}-e^{i\pi zf_2}\big),\qquad f_{1,2}=\frac{3\varepsilon}2+\frac12\sum_j\Big(\frac{\seifb_j}{\seifa_j}-12\dedekind{\seifb_j}{\seifa_j}\Big)-\frac{(\seifa_2\mp\seifa_1)^2}{2\eulernumber(\seif)\,\seifa_1^2\seifa_2^2}.
\]
\end{lemma}
\begin{proof}
Here $d_\seif=\nexc+2\genus-2=0$ (Definition~\ref{def:sectors}), so $\densX\seif$ has no poles, $\cR_\seif=0$, and
\[
\densE\seif(\transl)=4\sin\frac{\pi\transl}{\seifa_1}\sin\frac{\pi\transl}{\seifa_2}=2\cos2\pi\xi_1\transl-2\cos2\pi\xi_2\transl,\qquad\xi_{1,2}=\frac{\seifa_2\mp\seifa_1}{2\seifa_1\seifa_2}.
\]
As in the proof of Proposition~\ref{prop:lowgenus}, $\cE_\seif(\coup)=\sqrt{\coup/i}\,\big(e^{i\pi\coup\xi_1^2}-e^{i\pi\coup\xi_2^2}\big)$, which extends continuously to the real axis, so every $\charge\neq12$ is admissible. At real $\coup$, $(1-i\sgn(\coup))\sqrt{\coup/i}=-i\sgn(\coup)\sqrt{2|\coup|}$, and Definition~\ref{def:Z} with $\genus=0$ gives
\[
\Zcan(\seif)=-i\sgn(\coup)\,e^{i\pi\varepsilon/4}\cNorm_\seif\sqrt{2|\coup|}\,\big(e^{i\pi\coup\xi_1^2}-e^{i\pi\coup\xi_2^2}\big).
\]
By \PI{A.30(2)}, $p=|\eulernumber(\seif)|\seifa_1\seifa_2$, and $|\coup|=2/|\eulernumber(\seif)\khat|$, so $\frac12(\seifa_1\seifa_2)^{-1/2}\sqrt{2|\coup|}=p^{-1/2}|\khat|^{-1/2}$. With $\cfr=3+6/\khat$, $e^{i\pi\varepsilon/4}e^{i\pi\varepsilon\cfr/4}=-e^{3i\pi\varepsilon/2\khat}$. Also $\coup\xi_{1,2}^2=-(\seifa_2\mp\seifa_1)^2/2\eulernumber(\seif)\khat\seifa_1^2\seifa_2^2$, and $\sgn(\coup)=-\varepsilon\sgn(\khat)$. Collecting the factors, $\Zcan(\seif)=-i\varepsilon\sgn(\khat)p^{-1/2}|\khat|^{-1/2}\big(e^{i\pi f_1/\khat}-e^{i\pi f_2/\khat}\big)$.
\end{proof}

\begin{theorem}[Fibration independence]\label{thm:fibind}
Let $\seif$ and $\seif'$ be Seifert fibrations over orientable bases with nonzero Euler number, and suppose that their total spaces are the same oriented $3$-manifold. Let $\charge$ be admissible for $\seif$. Then $\charge$ is admissible for $\seif'$, and $\Zcan(\seif)=\Zcan(\seif')$.
\end{theorem}
\begin{proof}
\emph{Presentations.} Isomorphic oriented Seifert fibrations have presentations related by the moves of \PI{A.15(3)}, and Definition~\ref{def:Z} does not change under them: a pair $(1,0)$ contributes the factor $1$ to $\densX\seif$, $\densE\seif$ and $\cNorm_\seif$, the move $\seifb_j\mapsto\seifb_j+t_j\seifa_j$ with $\sum_jt_j=0$ changes neither $\eulernumber(\seif)=-\sum_j\seifb_j/\seifa_j$ nor any $\dedekind{\seifb_j}{\seifa_j}$ \PI{A.63(2)}, and reordering changes nothing. So the coupling, the sectors, the admissible central charges and $\Zcan(\seif)$ depend only on the isomorphism class of the fibration.

\emph{Reduction to lens spaces.} Suppose first that the total space is neither $S^3$ nor another lens space. An orientation-preserving diffeomorphism then maps the fibres of $\seif$ to those of $\seif'$ \PI{A.34}, \cite[Thm.~5.1]{JankinsNeumannLectures}. It preserves the orientations of the base and of the fibres or reverses both. In both cases $\seif$ and $\seif'$ are isomorphic \PI{A.16(2)}, and the theorem follows from the first step.

Now let the total space be a lens space or $S^3$. Its fundamental group is cyclic and surjects onto the orbifold fundamental group of the base of any Seifert fibration of it \PI{A.29(2)}. That group is cyclic for an orientable base only when the base is a sphere with at most two cone points. Indeed, for genus $\genus\ge1$ it surjects onto $\pi_1(\base_\genus)$, which is not cyclic. For genus $0$ with at least three cone points the orbifold is good and each cone generator has its full order. If the orbifold group were cyclic, it would therefore be finite, and the base would be spherical. The groups of these spherical orbifolds are dihedral, $A_4$, $S_4$ and $A_5$, and none of them is cyclic. So $\seif$ and $\seif'$ have presentations with $\genus=0$ and two pairs, to which Lemma~\ref{lem:lensclosed} applies. Every $\charge\neq12$ is admissible for them, and it remains to show that the exponential polynomial $\lenspoly{\seif}$ depends only on the oriented lens space.

\emph{Reduction to one number.} Put $P=\seifa_1\seifb_2+\seifa_2\seifb_1=-\eulernumber(\seif)\seifa_1\seifa_2$, so that $p=|P|$ and $\varepsilon=-\sgn P$. In Lemma~\ref{lem:lensclosed}, $f_2-f_1=2/P=-2\varepsilon/p$, so
\[
\lenspoly{\seif}(z)=-i\varepsilon p^{-1/2}e^{i\pi z(f_1+f_2)/2}\cdot2i\sin\frac{\pi z\varepsilon}p=2p^{-1/2}\,e^{i\pi z(f_1+f_2)/2}\sin\frac{\pi z}p,
\]
and it suffices to show that $f_1+f_2=3\varepsilon-\eulernumber(\seif)-\sum_j\big(12\dedekind{\seifb_j}{\seifa_j}+1/\eulernumber(\seif)\seifa_j^2\big)$ depends only on the oriented manifold $\seif$.

\emph{The identity.} Let $\cmpl{j}=\big(\begin{smallmatrix}\seifb_j&u_j\\\seifa_j&d_j\end{smallmatrix}\big)$ be completions, and put
\[
G=\cmpl{1}^{-1}\diag(1,-1)\,\cmpl{2}\,\diag(1,-1)=\begin{pmatrix}q&*\\-P&\delta\end{pmatrix},\qquad q=\seifb_2d_1+\seifa_2u_1,\quad\delta=\seifa_1u_2+\seifb_1d_2,
\]
an element of $\SLZ$, so that $q\delta\equiv1\pmod P$. We show $f_1+f_2=-12\sgn(P)\,\dedekind{q}{p}$. For $A=\big(\begin{smallmatrix}a&b\\r&d\end{smallmatrix}\big)\in\SLZ$ with $r\neq0$, Definition~\PI{A.62(2)} and $\dedekind{a}{|r|}=\dedekind{d}{|r|}$ \PI{A.63(2)} give $\PhiR(A^{-1})=-\PhiR(A)$ and $\PhiR(\diag(1,-1)\,A\,\diag(1,-1))=-\PhiR(A)$. The lower left entries of $\cmpl{1}^{-1}$, $\diag(1,-1)\,\cmpl{2}\,\diag(1,-1)$ and $G$ are $-\seifa_1$, $-\seifa_2$ and $-P$, so \PI{A.63(5)} gives $\PhiR(G)=-\PhiR(\cmpl{1})-\PhiR(\cmpl{2})+3\sgn P$. By the definition, $\PhiR(G)=-(q+\delta)/P+12\sgn(P)\dedekind{\delta}{p}$, and $\dedekind{\delta}{p}=\dedekind{q}{p}$ since $q\delta\equiv1\pmod p$ \PI{A.63(2)}. With $\PhiR(\cmpl{j})=(\seifb_j+d_j)/\seifa_j-12\dedekind{\seifb_j}{\seifa_j}$ \PI{A.63(6)},
\[
12\sgn(P)\,\dedekind{q}{p}=3\sgn P-\sum_j\frac{\seifb_j}{\seifa_j}+12\sum_j\dedekind{\seifb_j}{\seifa_j}+\frac{q+\delta}P-\sum_j\frac{d_j}{\seifa_j}.
\]
Since $\seifb_jd_j=1+u_j\seifa_j$, $P(d_1/\seifa_1+d_2/\seifa_2)=q+\delta+(\seifa_1^2+\seifa_2^2)/\seifa_1\seifa_2$, so the last two terms are $-(\seifa_1^2+\seifa_2^2)/P\seifa_1\seifa_2=(1/\eulernumber(\seif))\sum_j\seifa_j^{-2}$. With $3\sgn P=-3\varepsilon$ and $-\sum_j\seifb_j/\seifa_j=\eulernumber(\seif)$, the right side is $-(f_1+f_2)$.

\emph{The invariant.} $\seif$ is the union of the solid tori $V_1$ and $V_2$ over the two discs of the base. Let $e_1,e_2$ be the standard basis of $\Z^2$. In the basis $(\seiffib,\seifsec)$ of the first homology of their common boundary, with $\seiffib$ the fibre and $\seifsec$ the section curve oriented as the boundary of the first disc, the meridians of $V_1$ and $V_2$ are $\cmpl{1}e_1$ and $\diag(1,-1)\,\cmpl{2}e_1$ \PI{A.13, A.58}, since the section curve of the second disc is $-\seifsec$. Put $m_1=\cmpl{1}e_1$ and $l_1=\cmpl{1}e_2$. The pair $(m_1,l_1)$ is a meridian--longitude basis of $\partial V_1$, and since $\det\cmpl{1}=1$, its orientation relative to $\partial V_1$ is the same for every fibration \PI{A.58(2)}. Since $\cmpl{1}Ge_1=\diag(1,-1)\,\cmpl{2}e_1$, the meridian of $V_2$ is $q\,m_1-P\,l_1$. A union of two solid tori in which the meridian of the second is $a\,m_1+b\,l_1$, $b\neq0$, is the oriented lens space $\lens{|b|}{\sigma\sgn(b)\,a}$, with a sign $\sigma\in\{\pm1\}$ that is fixed by the convention for $\lens{p}{q}$ and does not depend on the tori \cite[\S4]{JankinsNeumannLectures}. So $\seif$ is $\lens{p}{-\sigma\sgn(P)q}$, and $\sgn(P)\dedekind{q}{p}=-\sigma\,\dedekind{-\sigma\sgn(P)q}{p}$. The oriented lens space determines the residue $-\sigma\sgn(P)q$ modulo $p$, except that it can be replaced by its inverse \PI{A.35(2)}, which has the same Dedekind sum \PI{A.63(2)}. So $\sgn(P)\dedekind{q}{p}$, and with it $f_1+f_2$, $\lenspoly{\seif}$ and $\Zcan(\seif)$, depends only on the oriented lens space.
\end{proof}

\begin{remark}[Earlier formulas for lens spaces]\label{rem:lensearlier}
The proof of Theorem~\ref{thm:fibind} gives
\[
\lenspoly{\seif}(z)=2p^{-1/2}e^{i\pi z(f_1+f_2)/2}\sin(\pi z/p).
\]
At $\charge=12-6K$ with $K\ge2$ an integer, where $1/\khat=-1/K$, the number $\lenspoly{\seif}(-1/K)$ is $-(2K)^{1/2}$ times one part of the formula of Hansen and Takata \cite[Thm.~4.2]{HansenTakata} for the $\mathrm{SU}(2)$ invariant of $-\seif$. This part is the sum over the Weyl group of the terms in which their summation variable in the root lattice modulo $p$ is $0$. For $S^3$ and Chern--Simons theory with complex gauge group, Blau and Thompson \cite[(9.1), (9.2)]{BlauThompson16} find that the value computed from a fibration with two exceptional fibres depends on the fibration only through a phase, which they attribute to the framing. For the partition function of this paper, Theorem~\ref{thm:fibind} says that in the canonical framing the values on all fibrations of an oriented lens space over orientable bases are equal, at every $\charge\neq12$.
\end{remark}

\begin{remark}[The side $\khat>0$]\label{rem:fibindpositive}
The sector sum $\cNorm_\seif\cZtot_\seif$, continued to negative coupling through $\operatorname{Im}\coup>0$, does not contain the phase $e^{i\pi\sgn(\eulernumber(\seif))/4}$ of Definition~\ref{def:Z}. On $\Mgp{0}{\pm1}$ it is $\cNorm_\seif(1-i)\,\cE_\seif$ at both signs of the coupling, while $\Zcan(\seif)=e^{\pm i\pi/4}\cNorm_\seif(1-i\sgn(\coup))\,\cE_\seif$. Under Definition~\ref{def:Z} both fibrations $\Mgp{0}{\pm1}$ of $S^3$ give $\Zcan(S^3)=2|\khat|^{-1/2}\sin(\pi/|\khat|)$ (Corollary~\ref{cor:lens}). The number $e^{\pm i\pi/4}(1-i\sgn(\coup))$ is $\sqrt2$ on both for $\khat<0$, and it is $\pm i\sqrt2$ on $\Mgp{0}{\pm1}$ for $\khat>0$. For $\khat>0$ the two values of the sector sum therefore differ by a sign.
\end{remark}

The period $P(x)=4\pi/|x|$ of Definition~\ref{def:killing} is one of the choices of Table~\ref{tab:choices}. If a constant multiple of $|x|^{-a}$ with $a>-2$ and $a\notin4\Z$ is used in its place, the partition function has the same value on all fibrations of $S^3$ at every $\charge\neq12$ only for $a=1$ (Proposition~\ref{prop:period}).

Let $a>-2$ and $\charge\neq12$, and let $\seif=\seif(0;(\seifa_1,\seifb_1),(\seifa_2,\seifb_2))$ with $\seifa_1,\seifa_2\ge1$ and $\eulernumber(\seif)\neq0$. Let $\Zcan^{(a)}(\seif)$ be the number obtained from $\Zcan(\seif)=e^{i\pi\sgn(\eulernumber(\seif))/4}\cNorm_\seif\big(\cZlit_\seif+\cE_\seif\big)(\coup_{\seif,\charge})$ (Proposition~\ref{prop:twodefinitions}) by inserting the factors $x^{a-1}$ and $\transl^{a-1}$ in the integrals of $\densX\seif(x)e^{i\pi x^2/\coup}$ and $\densE\seif(\transl)e^{-i\pi\transl^2/\coup}$ over $[0,\infty)$. The first integral is taken as its limit from $\operatorname{Im}\coup<0$ and the second as its limit from $\operatorname{Im}\coup>0$. Since $d_\seif=0$ (Definition~\ref{def:sectors}), both densities are entire and even, so for $a=1$ the integrals are $\cZlit_\seif$ and $\cE_\seif$. At genus $0$ the period enters the integrand of Remark~\ref{rem:steps} only through the factor $1/P$, so replacing the Killing period by a constant multiple of $|x|^{-a}$ inserts these factors, times a constant.

\begin{proposition}[The period of the stabilizer]\label{prop:period}
Let $a>-2$ and $\charge\neq12$, and let $\seif=\seif(0;(\seifa_1,\seifb_1),(\seifa_2,\seifb_2))$ with $\seifa_1,\seifa_2\ge1$ and $\eulernumber(\seif)\neq0$.
\begin{enumerate}
\item With $\mathcal Z^{\mathrm{ell},a}_\seif(\coup)$ the limit of $\int_0^\infty\transl^{a-1}\densE\seif(\transl)e^{-i\pi\transl^2/\coup}d\transl$ from $\operatorname{Im}\coup>0$,
\[
\Zcan^{(a)}(\seif)=e^{i\pi\sgn(\eulernumber(\seif))/4}\,\cNorm_\seif\,\big(1-e^{i\pi\sgn(\coup)a/2}\big)\,\mathcal Z^{\mathrm{ell},a}_\seif(\coup),\qquad\coup=\coup_{\seif,\charge}.
\]
If $a\in4\Z$, then $\Zcan^{(a)}(\seif)=0$.
\item Let $a\notin4\Z$. Suppose that there are complex-valued functions $A$ and $B$ of $\khat$ such that, for all $\khat$ in an unbounded set of nonzero real numbers, with $\charge=12+6\khat$, $e^{A\eulerchar(S^2)+B\eulernumber(\seif)}\Zcan^{(a)}(\seif)$ has the same value on the three fibrations $\seif=\seif(0;(1,0),(m,-1))$, $m=1,2,3$, of $S^3$. Then $a=1$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Put $s=i\pi/\coup$ and $\kappa_\pm=\frac1{\seifa_1}\pm\frac1{\seifa_2}$, so that $\densE\seif(\transl)=2\cos\pi\kappa_-\transl-2\cos\pi\kappa_+\transl$. For $\operatorname{Im}\coup>0$, that is, $\operatorname{Re}s>0$, integration of the Taylor series of $\densE\seif$ term by term gives
\begin{equation}\label{eq:Ea}
\int_0^\infty\transl^{a-1}\densE\seif(\transl)e^{-s\transl^2}d\transl=\sum_{n\ge1}\frac{(-1)^n\pi^{2n}}{(2n)!}\big(\kappa_-^{2n}-\kappa_+^{2n}\big)\,\Gamma\big(n+\tfrac a2\big)\,s^{-n-a/2}.
\end{equation}
The series converges locally uniformly in $s\neq0$ on $|\arg s|\le\frac\pi2$, so at real $\coup$ the limit $\mathcal Z^{\mathrm{ell},a}_\seif(\coup)$ is its value at $s=i\pi/\coup$. Since $\densX\seif(x)=2\cosh\pi\kappa_+x-2\cosh\pi\kappa_-x$, the limit from $\operatorname{Im}\coup<0$ of the integral of $x^{a-1}\densX\seif(x)e^{i\pi x^2/\coup}$ is, in the same way, $-\sum_{n\ge1}\frac{\pi^{2n}}{(2n)!}(\kappa_-^{2n}-\kappa_+^{2n})\Gamma(n+\frac a2)\bar s^{\,-n-a/2}$ at real $\coup$, with $\bar s=-i\pi/\coup$. Here $\arg s=\frac\pi2\sgn(\coup)$, so $\bar s^{\,-n-a/2}=(-1)^ne^{i\pi\sgn(\coup)a/2}s^{-n-a/2}$, and the integral is $-e^{i\pi\sgn(\coup)a/2}\mathcal Z^{\mathrm{ell},a}_\seif(\coup)$. The factor $1-e^{i\pi\sgn(\coup)a/2}$ vanishes exactly for $a\in4\Z$.

(2) For $\seif=\seif(0;(1,0),(m,-1))$, $\eulernumber(\seif)=\frac1m$, $|s|=\pi|\khat|/2m$, $|\cNorm_\seif|=\frac12m^{-1/2}$ and $\kappa_-^2-\kappa_+^2=-\frac4m$. The term $n=1$ of~\eqref{eq:Ea} gives, as $|\khat|\to\infty$ with $m$ fixed,
\[
|\Zcan^{(a)}(\seif)|=C_a\,|\khat|^{-1-a/2}\,m^{(a-1)/2}\big(1+O(1/|\khat|)\big),\qquad C_a=\pi^2\big(\tfrac2\pi\big)^{1+a/2}\,\Gamma\big(1+\tfrac a2\big)\,\big|1-e^{i\pi a/2}\big|>0.
\]
Put $b=\operatorname{Re}B$ and $\delta=\frac{a-1}2$. By hypothesis the three numbers $\frac bm+\delta\log m$, $m=1,2,3$, differ from each other by $O(1/|\khat|)$, so $\frac b2-\delta\log2$ and $\frac{2b}3-\delta\log3$ are $O(1/|\khat|)$. Eliminating $b$, $\delta\,(3\log3-4\log2)=O(1/|\khat|)$ on an unbounded set, and $3^3\neq2^4$, so $\delta=0$.
\end{proof}

The factor $e^{A\eulerchar(S^2)+B\eulernumber(\seif)}$ in Proposition~\ref{prop:period}(2) is the freedom in the normalization of the integrand (Remark~\ref{rem:normalization}). For $a=1$ the hypothesis of Proposition~\ref{prop:period}(2) holds with $A=B=0$ at every $\khat\neq0$, by Theorem~\ref{thm:fibind}.

The one-loop scheme $\lam\to\lam-1$, where $\lam=\charge/12$ (Remark~\ref{rem:scheme}), is another of the choices of Table~\ref{tab:choices}. With the phase of Definition~\ref{def:Z}, fibration independence on $S^3$ at every $\charge$ requires $\mu\in1+\frac43\Z$ among the schemes $\lam\to\lam-\mu$ with $\mu$ real (Proposition~\ref{prop:schemes}).

Let $\mu$ and $\cfr'$ be real, let $\khat_\mu=2(\lam-\mu)\neq0$, and let $\seif=\seif(0;(\seifa_1,\seifb_1),(\seifa_2,\seifb_2))$ with $\seifa_1,\seifa_2\ge1$ and $\eulernumber(\seif)\neq0$. Let $\Zcan^{\mu,\cfr'}(\seif)$ be the number given by the formula of Definition~\ref{def:Z} with the coupling $\coup=-2/(\eulernumber(\seif)\khat_\mu)$ in place of $\coup_{\seif,\charge}$ and with the phase of $\cNorm_\seif$ replaced by
\[
e^{i\pi\mu(\dphase\seif+3\sgn(\eulernumber(\seif)))/4}\;e^{-i\pi\cfr'\dphase\seif/12},
\]
where $\dphase\seif$ is the Dedekind phase (Definition~\ref{def:phiX}), the rational number with
\[
\cNorm_\seif/|\cNorm_\seif|=e^{3i\pi\sgn(\eulernumber(\seif))/4}\,e^{-i\pi\dphase\seif/2\khat}\qquad(\khat\neq0).
\]
The number $\Zcan^{\mu,\cfr'}(\seif)$ is defined for every $\khat_\mu\neq0$, since every central charge other than $12$ is admissible for $\seif$ (proof of Lemma~\ref{lem:lensclosed}). Since $\dphase\seif+3\sgn(\eulernumber(\seif))=\eulernumber(\seif)+12\sum_j\dedekind{\seifb_j}{\seifa_j}$, the first factor is the one-loop phase of the scheme $\lam\to\lam-\mu$ of Remark~\ref{rem:scheme}, and at $\mu=1$ it is $e^{i\pi\eta/2}$ for the constant term of $\eta$ in Proposition~\ref{prop:spectral}(3). The second is the framing factor with coefficient $\cfr'$. For $\mu=1$ and $\cfr'=\cfr$ the number $\Zcan^{\mu,\cfr'}(\seif)$ is $\Zcan(\seif)$.

\begin{proposition}[The one-loop schemes]\label{prop:schemes}
Let $\mu$ and $\cfr'$ be real, let $\khat_\mu\neq0$, and let $\seif=\seif(0;(\seifa_1,\seifb_1),(\seifa_2,\seifb_2))$ with $\seifa_1,\seifa_2\ge1$ and $\eulernumber(\seif)\neq0$.
\begin{enumerate}
\item With $\delta=\frac1{12}(\cfr'-3\mu-6/\khat_\mu)$,
\[
\Zcan^{\mu,\cfr'}(\seif)=e^{-i\pi\delta\dphase\seif+3i\pi(\mu-1)\sgn(\eulernumber(\seif))/4}\;Z_{\charge-12(\mu-1)}(\seif).
\]
\item Let $\sin(\pi/\khat_\mu)\neq0$. The numbers $\Zcan^{\mu,\cfr'}(\seif)$ agree on all fibrations $\seif$ of $S^3$ of this form if and only if $\cfr'=3\mu+6/\khat_\mu$ and $\mu\in1+\frac43\Z$. They then agree on all fibrations of this form of every oriented lens space. The first condition is necessary also when the phase $e^{i\pi\sgn(\eulernumber(\seif))/4}$ of Definition~\ref{def:Z} is replaced by any other nonzero function of $\sgn(\eulernumber(\seif))$.
\item As functions of $\lam$, $3\mu+6/\khat_\mu$ and the framing central charge $\cfr=3\lam/(\lam-1)$ are equal only for $\mu=1$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) The one-loop level at the central charge $\charge-12(\mu-1)$ is $\khat_\mu$ (Definition~\ref{def:khat}), so by Definition~\ref{def:phiX} the phase of $\cNorm_\seif$ there is $e^{3i\pi\sgn(\eulernumber(\seif))/4}e^{-i\pi\dphase\seif/2\khat_\mu}$. With $\cfr'=12\delta+3\mu+6/\khat_\mu$, the phase that replaces the phase of $\cNorm_\seif$ in the definition of $\Zcan^{\mu,\cfr'}(\seif)$ is $e^{3i\pi\mu\sgn(\eulernumber(\seif))/4}e^{-i\pi\delta\dphase\seif}e^{-i\pi\dphase\seif/2\khat_\mu}$. The quotient of the two is the factor in (1).

(2) Let $\seif$ be a fibration of $S^3$, so that $|\eulernumber(\seif)|\seifa_1\seifa_2=1$. In the proof of Theorem~\ref{thm:fibind}, $f_1+f_2=0$, since $\dedekind{q}{1}=0$, and $f_1+f_2=-\dphase\seif-\sum_j1/\eulernumber(\seif)\seifa_j^2$. Hence $\dphase\seif=-\sgn(\eulernumber(\seif))R$ with $R=\frac{\seifa_1}{\seifa_2}+\frac{\seifa_2}{\seifa_1}$, and the factor in (1) is $e^{i\pi\sgn(\eulernumber(\seif))(\delta R+3(\mu-1)/4)}$. By Theorem~\ref{thm:fibind} and Corollary~\ref{cor:lens}, $Z_{\charge-12(\mu-1)}(\seif)=2|\khat_\mu|^{-1/2}\sin(\pi/|\khat_\mu|)\neq0$ for all these $\seif$, so the numbers agree if and only if the factors do. The orders $(1,n)$ occur for every $n\ge1$ and both signs of $\eulernumber(\seif)$, in $\seif(0;(1,0),(n,\mp1))$, with $R=n+\frac1n$. Agreement with $n=1$, where $R=2$, at the same sign of $\eulernumber(\seif)$ gives $\delta\,(n-1)^2/n\in2\Z$ for every $n$. For $n=2$ this makes $\delta$ an integer, and then every odd prime $n$ divides $\delta$, so $\delta=0$. This compares fibrations with the same sign of $\eulernumber(\seif)$, so a factor that depends only on this sign does not change it. The two signs of $\eulernumber(\seif)$ then give $e^{3i\pi(\mu-1)/2}=1$, that is, $\mu\in1+\frac43\Z$. Conversely, for $\delta=0$ and $\mu=1+\frac43j$ with $j\in\Z$ the factor in (1) is $(-1)^j$ for every $\seif$, and Theorem~\ref{thm:fibind} gives the agreement on every oriented lens space.

(3) As a function of $\lam$, $3\mu+6/\khat_\mu=3\mu+3/(\lam-\mu)$ has its pole at $\lam=\mu$, and for $\mu=1$ it is $3\lam/(\lam-1)$.
\end{proof}

\subsection{The theory described by the gerbe, and its limits}\label{sec:tqftproved}

Paper~I computes the holonomy of the lifting bundle gerbe, and its logarithm is the action. Section~\ref{sec:reduction} reduces the path integral of this action, formally, to one integral, and Definition~\ref{def:Z} defines the partition function from it. The partition function is a phase times the value of a two-dimensional topological field theory on the base, in the sense of Definition~\ref{rem:frobenius} (Theorem~\ref{thm:gluing}). Its labels are the points of $\partial\quadI$, and its local operators are those of Theorem~\ref{prop:canop}. The partition function $\Zcan(\seif)$ depends only on the oriented $3$-manifold (Theorem~\ref{thm:fibind}).

For lens spaces at $\khat<0$ the framed partition function is $\sqrt2$ times the bilinear form $-\khat\int_0^\infty\phi\,\psi\,d\transl$ of Remark~\ref{rem:twopairings} on two images of the vacuum under the representation on the torus. In the other cases, lens spaces at $\khat>0$ included, no theorem of this paper expresses the trace of the gluing law through the Hilbert space of the torus.

The gluing law is weaker than that of a three-dimensional TQFT. Its tori are unions of fibres, and they are glued with the fibres matched. Its trace is an integral over both half-axes, while the elements of $\hilb$ are functions on one of them, and the vectors of pieces lie in $\hilb$ only in the cases of Remark~\ref{rem:hilbertvectors}.

\subsection{Examples: pieces with one boundary torus}\label{sec:checkpoint2}

Two pieces are treated: $\brieskorn(2,3,7)$ with a regular fibre removed, whose filling gives back the central example, and the exterior of the trefoil, whose fillings include $S^3$, lens spaces and infinitely many integral homology spheres. On the real half-axis the vector of a piece over a disc with the orders $\seifa_1,\dots,\seifa_\nexc$ is a constant times a Gaussian times $(2\sinh\pi x)^{1-\nexc}\prod_j2\sinh(\pi x/\seifa_j)$. The poles of its continuation at the exceptional points have order at most $\nexc-1$.

\begin{example}[$\brieskorn(2,3,7)$ with a regular fibre removed]\label{ex:punctured237}
Let $Y$ be the piece over a disc with the pairs $(2,1)$, $(3,-1)$, $(7,-1)$, and let $U=(\cmpl{1},\cmpl{2},\cmpl{3})$ be completions of these pairs. On the real half-axis the vector of $Y$ is
\[
\psi_Y(x)=(2|\khat|)^{-1/2}\Big(\prod_{j=1}^3\fibconst{\cmpl{j}}\Big)\frac{2\sinh\frac{\pi x}2\,2\sinh\frac{\pi x}3\,2\sinh\frac{\pi x}7}{(2\sinh\pi x)^2}\,e^{i\pi\khat x^2/84}.
\]
\begin{enumerate}
\item At every rational $\charge\neq12$, $\Zcan^U(\brieskorn(2,3,7))=e^{-i\pi/4}\langle\psi_{D^2}|\psi_Y\rangle$ by Theorem~\ref{thm:gluing}.
\item At $x=iN$, $N\ge1$, the continuation of $\psi_Y$ has a double pole if $N$ is prime to $42$, and then $N^2\equiv1$, $25$ or $121\pmod{168}$. It has a simple pole if exactly one of $2$, $3$, $7$ divides $N$, and no pole otherwise. Multiplication by $\psi_{D^2}$ lowers the order of every pole by one.
\item The class $N^2\equiv1$ is $N\equiv\pm1,\pm13\pmod{42}$. On the closed manifold there are $\HN_N$-solutions only for $N=1$, where the Fuchsian solution is the only one \PI{8.9(1)}.
\item For $x>0$, $\psi_Y(x)=(2|\khat|)^{-1/2}\prod_j\fibconst{\cmpl{j}}\,e^{i\pi\khat x^2/84}\sum_{m\ge1}a(m)e^{-\pi mx/42}$ with $a(m)=\lceil(m-42)/84\rceil\chi(m)$, where $\chi$ is the odd function of period $84$ of Example~\ref{ex:threefibres}(1). Since $\chi$ has period $84$, so has the function $a(m)-m\chi(m)/84$. The number $m\chi(m)/84$ is the coefficient of $q^{m^2/168}$ in the theta series $\frac1{84}\sum_{m\ge1}m\chi(m)q^{m^2/168}$, $|q|<1$, of weight $\frac32$.
\end{enumerate}
\end{example}

\begin{example}[The trefoil]\label{ex:trefoil}
The piece $E=\piece{D^2}{(2,1),(3,1)}$ is the exterior of a trefoil. With completions $\cmpl{1}$ and $\cmpl{2}$ of its two pairs, its vector is
\[
\psi_E(x)=(2|\khat|)^{-1/2}\fibconst{\cmpl{1}}\fibconst{\cmpl{2}}\,\frac{2\sinh\frac{\pi x}2\,2\sinh\frac{\pi x}3}{2\sinh\pi x}\,e^{5i\pi\khat x^2/12}
\]
on the real half-axis. The fillings of $E$ by $\solid{U}$, where $U$ is a completion of a pair $(\seifa,\seifb)$ of coprime integers with $\seifa\ge1$, are the fibrations $\seif(0;(2,1),(3,1),(\seifa,\seifb))$. Let $(\seifa,\seifb)\neq(6,-5)$, so that $\eulernumber\neq0$. Then $|H_1|=|5\seifa+6\seifb|$, and at every $\charge$ admissible for the filling the partition function in the framing $(\cmpl{1},\cmpl{2},U)$ is $e^{i\pi\sgn(\eulernumber)/4}\langle\psi_{\solid{U}}|\psi_E\rangle$ (Corollary~\ref{cor:dehn}). For $\seifa=1$ the filling is $S^3$ or a lens space. For $\seifa\ge2$ the base of the filling has three cone points, and the filling is an integral homology sphere if and only if $5\seifa+6\seifb=\pm1$. These homology spheres are $\brieskorn(2,3,6n-1)$ and $-\brieskorn(2,3,6n+1)$ with $n\ge1$. Table~\ref{tab:trefoil} gives $\Zcan$ for the fillings with $\seifa=1$ and for these homology spheres at every rational $\charge\neq12$, in the canonical framing. The filling $(1,-1)$ is $S^3$, with $\Zcan(S^3)=2|\khat|^{-1/2}\sin(\pi/|\khat|)$. The fillings $(1,0)$ and $(1,-2)$ are lens spaces with $|H_1|=5$ and $|H_1|=7$, and their partition functions are
\[
\frac2{\sqrt{5|\khat|}}\,\sin\Big(\frac\pi{5|\khat|}\Big)\,e^{-6\pi i/5\khat}\qquad\text{and}\qquad\frac2{\sqrt{7|\khat|}}\,\sin\Big(\frac\pi{7|\khat|}\Big)\,e^{3\pi i/7\khat}.
\]
\end{example}

\begin{table}[htb]\centering\small
\renewcommand{\arraystretch}{1.6}\setlength{\tabcolsep}{4pt}
\begin{tabular}{llll}\toprule
$(\seifa,\seifb)$ & filling & $\eulernumber$ & $\Zcan$\\\midrule
$(1,\seifb)$ & $S^3$ or lens space, $|H_1|=|h|$ & $-\frac h6$ & $\frac2{\sqrt{|h\khat|}}\,\sin\frac\pi{|h\khat|}\;e^{i\pi(h^2-4h-18|h|+13)/12h\khat}$\\
$(6n-1,1-5n)$ & $\brieskorn(2,3,6n-1)$ & $-\frac1{6(6n-1)}$ & \eqref{eq:Z23p} for $p=6n-1$\\
$(6n+1,-1-5n)$ & $-\brieskorn(2,3,6n+1)$ & $\frac1{6(6n+1)}$ & complex conjugate of~\eqref{eq:Z23p} for $p=6n+1$\\\bottomrule
\end{tabular}
\caption{The partition function $\Zcan$ of the fillings $\seif(0;(2,1),(3,1),(\seifa,\seifb))$ of the trefoil exterior $E$ of Example~\ref{ex:trefoil} that are $S^3$, lens spaces or integral homology spheres, with $h=5+6\seifb$ for $\seifb\in\Z$ in the first row (Lemma~\ref{lem:lensclosed}) and $n\ge1$ in the other two.}
\label{tab:trefoil}
\end{table}

%% file: paper2/s6_states.tex
\section{States on the torus and Virasoro modules}\label{sec:states}

This section relates the states on the boundary torus to modules of the $\SL$ current algebra and of the Virasoro algebra, and it studies boundary conditions for the fields over a base with boundary. Throughout, $\charge\neq12$, $\kbare=\charge/6$ is the bare level and $\khat=\kbare-2$ is the one-loop level (Definition~\ref{def:khat}). Where the coadjoint orbits, the classical phase space or Perret's theory occur, also $\charge\neq0$. For $x\in\partial\quadI$ the \emph{state at $x$} is the point mass at $x$. For $x=i\transl$ with $\transl>0$ it is also called the state with the label $\transl$.

For $\khat<0$ each label of the Hilbert space has a pair of modules of the $\SL$ current algebra at level $\kbare$, freely generated over the Verma modules of the zero modes, and the sum of the meromorphic continuations of their characters transforms under $\rhocont$, for $\modS$ with the additional factor of Proposition~\ref{prop:characters}(2) (Propositions~\ref{prop:statescharacters} and~\ref{prop:characters}). For $\khat>0$ the function that transforms in this way is the continuation of this sum to the labels $\transl=-ix$ with $x>0$, and it is not the character of the principal continuous series with the label $x$. The quantum Drinfeld--Sokolov reduction has Virasoro central charge $\charge+1+6/\khat$, and Proposition~\ref{prop:dsreduction} gives the weight of the class of the extremal vector of the lowest-weight module in the reduction, when this class is not zero.

For $\charge>1$ and $\charge\neq12$ the Hilbert space $\hilb$ of the torus is unitarily isomorphic to a space of superpositions of characters of unitary Virasoro modules of central charge $\charge$, with the inner product of Definition~\ref{def:hilbvir}. The isomorphism maps $\rhocont(\modT)$ to $e^{-i\pi/6}$ times the translation $\sigma\mapsto\sigma+1$ of the characters, and the character of lowest weight $h>(\charge-1)/24$ corresponds to one label (Theorem~\ref{thm:torusvirasoro}). No nonzero bounded operator from $\hilb$ to this space intertwines both $\rhocont(\modT)$ and $\rhocont(\modS)$ with the substitutions $\sigma\mapsto\sigma+1$ and $\sigma\mapsto-1/\sigma$ (Theorem~\ref{thm:nointertwiner}). Unitary Virasoro modules and coadjoint orbits define boundary conditions (Propositions~\ref{prop:unitarymodules} and~\ref{prop:orbitbranes}). Formally, these give states on a boundary circle, and Proposition~\ref{prop:circlestates} describes the Hilbert space of these states.

\subsection{Canonical quantization}\label{sec:canonical}

This subsection compares the states of this paper with two earlier constructions. No proof uses it.

Two earlier constructions relate the states on a circle to Virasoro modules. In the canonical quantization of Perret \cite[\S3, (3.24), (3.25)]{Perret} a state is a functional of the connection over the circle that satisfies the Virasoro Ward identity. On constant connections such a functional is a function of the rotation angle $\Theta$ of the connection (Proposition~\ref{prop:reducedphase}(2)), and formally the character of a module is such a function (Remark~\ref{rem:perretquant}(2)). Witten \cite{Witten88} compares orbits of $\Diff$ with Virasoro modules at large central charge. An orbit that contains a constant is determined by this constant $\projconst$, which is the variable conjugate to $\Theta$.

\begin{remark}[Perret's quantization in these terms]\label{rem:perretquant}
Let $\seif=\base\times S^1$ with $\base$ a disc, and $\gamma=\partial\base$ with the radial coordinate as time, as in Perret's canonical quantization \cite[\S3]{Perret} \PI{4.19}.
\begin{enumerate}
\item Perret's commutator \cite[(3.23)]{Perret}, with the constant $24\pi/\charge$, is the canonical commutation relation of the symplectic form $\omega_\gamma$, and Perret's physical-state condition \cite[(3.24)]{Perret} is the constraint of Definition~\ref{def:circlephase}. The two relations do not determine whether $\Theta$ is a variable in $\R/2\pi\Z$ or in $\R$. The theory on a fixed fibration (Remark~\ref{rem:fixedfibration}) has $\Theta\in\R$.
\item On the rotation stratum, let $\chi_h(\Theta)=\operatorname{tr}e^{i\Theta(L_0-\charge/24)}$, $\operatorname{Im}\Theta>0$, be the character of a lowest-weight module of the Virasoro algebra with central charge $\charge$ and lowest weight $h$. Then $\chi_h(\Theta+2\pi)=e^{2\pi i(h-\charge/24)}\chi_h(\Theta)$. At real $\Theta$ the functions $\chi_h$ are formally states of the theory on a fixed fibration, the \emph{character states}. The winding acts on them by $e^{2\pi i(h-\charge/24)}$, and, with $\casimir$ read as $\hat\casimir$, the lowest weight $h$ lies in the Gauss-law sector $\vartheta=2\pi(h-\charge/24)-\pi/4$ modulo $2\pi$ of Remark~\ref{rem:threelattices}(2). Theorem~\ref{thm:torusvirasoro} uses the relation $\hat\casimir=h-(\charge-1)/24$ in place of $\hat\casimir\in h-\charge/24+\Z$.
\end{enumerate}
\end{remark}

\begin{remark}[Orbits and lowest weights]\label{rem:orbitsweights}
On the orbit of a constant $\projconst$ the classical value of $L_0$ at $\projconst$ is the number $h$ with $h-\charge/24=\projconst$ \cite[(65)]{Witten88}, where the constant $b_0$ is $\projconst/2\pi$. At large central charge Witten relates the orbits of generic constants with $h>0$ to Verma modules and the vacuum orbit, which has $h=0$, to the vacuum module \cite[\S4]{Witten88}. For the orbits of $\projN{N}$ with $N\ge2$, which have $h=(1-N^2)\charge/24$, Witten argues that any quantization would have a null vector at level $N$, and expects that these orbits have no quantization at sufficiently large central charge. We use the relation $h-\charge/24=\projconst$ for all constants and for both signs of $\charge$. The real half-axis is then $h\ge\charge/24$ for $\charge>0$ and $h\le\charge/24$ for $\charge<0$.

Sections~\ref{sec:torusmodules} and~\ref{sec:gerbevirasoro} give two exact forms of this relation, for two Virasoro algebras. In the Sugawara form of Proposition~\ref{prop:statescharacters} the weight of the state of spin $j$ is $h_j=\hat\casimir+1/4\khat$ at central charge $\cfr$, and in the Drinfeld--Sokolov form of Proposition~\ref{prop:dsreduction}, with $h_{\mathrm{DS}}$ the weight and $\charge_{\mathrm{DS}}$ the central charge after the reduction, for the state at $x=i\transl$ the number $h_{\mathrm{DS}}-(\charge_{\mathrm{DS}}-1)/24$ is the value of $\hat\casimir$ at $x=i(\transl-1)$. If a module of weight $h_{\mathrm{DS}}$ is given the label $\transl'\ge0$ at which $\hat\casimir(i\transl')=h_{\mathrm{DS}}-(\charge_{\mathrm{DS}}-1)/24$, then the state at $x=i\transl$ has $\transl'=|\transl-1|$, which differs from $\transl$ unless $\transl=\frac12$ (Remark~\ref{rem:gerbevirasoro}). Theorem~\ref{thm:torusvirasoro} uses a third relation, with central charge $\charge$ and the weight $\hat\casimir+(\charge-1)/24$ at the label with the one-loop Casimir $\hat\casimir$.
\end{remark}

\begin{remark}[Three lattices]\label{rem:threelattices}
On the cover $\Theta\in\R$ of the cylinder of Proposition~\ref{prop:reducedphase}(2) three choices of identification occur.
\begin{enumerate}
\item No identification. Formally, the states of the reduced phase space of a circle are then functions of the spectral parameter, with continuous spectrum (Remark~\ref{rem:fixedfibration}). Their Hilbert space is that of Proposition~\ref{prop:circlestates}, and the states with one label are generalized vectors. The states on a circle are not part of the two-dimensional theory of Definition~\ref{rem:frobenius}.
\item The Virasoro winding $\Theta\sim\Theta+2\pi$, imposed as the Gauss law $\cO_{-1}=e^{i\vartheta}$ with a fixed angle $\vartheta\in\R/2\pi\Z$ and with $\cO_{-1}=e^{2\pi i(\hat\casimir-1/8)}$ the degree operator (Proposition~\ref{prop:degreeop}). It restricts $\hat\casimir$ to $\Z+(\vartheta+\pi/4)/2\pi$, and by Poisson summation it replaces the degree operator $\cO_p$ by $\sum_{m\in\Z}e^{-im\vartheta}\cO_{p-m}$.
\item The Cartan lattice, generated by $\Theta\mapsto\Theta+4\pi/\transl$ and $(\Theta,\transl)\mapsto\big(\transl\Theta/(\transl+2),\transl+2\big)$, of Proposition~\ref{prop:toruscartan}(3). For $\kbare\neq0$, Bohr--Sommerfeld quantization of $\omega=-\kbare\,d(\transl\Theta/2)\wedge d\transl$ with the potential $\kbare\transl\,d(\transl\Theta/2)$ gives $\transl\in\frac1\kbare\Z$ classically, and $\transl\in\frac1\khat\Z$ when $\kbare$ is formally replaced by $\khat$. When $2\khat\in\Z$, the translation $\transl\mapsto\transl+2$ preserves $\frac1\khat\Z$, and finitely many classes remain. At the compact levels $\khat=-K$ these are the $2K$ classes $\transl=n/K$, $n\bmod2K$. The classes modulo the reflection $\transl\mapsto-\transl$, without its fixed points $n=0$ and $n=K$, are the Verlinde weights $\transl=n/K$, $1\le n\le K-1$, of $\mathrm{SU}(2)$. The classes of $n=0$ and $n=K$ consist of integers $\transl$. The integer $0$ is the point $x=0$, which Definition~\ref{def:killing} excludes. The integers $N$ and $-N$ with $N\ge1$ are the exceptional point $x=iN$ and its image under the reflection, and there the reduction of Section~\ref{sec:reduction} gives no value.
\end{enumerate}
\end{remark}

\subsection{States as current-algebra characters}\label{sec:torusmodules}

For $\khat<0$ two modules of the $\SL$ current algebra at level $\kbare$ belong to the label $i\transl$, and the sum of the continuations of their characters transforms under $\rhocont$, for $\modS$ with an additional factor (Propositions~\ref{prop:statescharacters} and~\ref{prop:characters}).

The transformation $\sigma\mapsto\sigma+1$ of the modular parameter multiplies the character of a lowest-weight module of a Virasoro algebra by a phase, which is determined by the lowest weight minus $\frac1{24}$ of the central charge. On the states of the theory $\rhocont(\modT)$ is multiplication by $e^{2\pi i(\hat\casimir-1/8)}$. This phase does not determine the lowest weight and the central charge separately. The level suggests which algebra to compare with: for the $\SL$ current algebra at the bare level $\kbare$, the denominator $\kbare-2$ of the Sugawara construction is the one-loop level $\khat$.

\begin{proposition}[States and representations]\label{prop:statescharacters}
On $\partial\quadI$ define $j$ by $j-\frac12=-i\khat x/2$.
\begin{enumerate}
\item Let
\[
h_j=\hat\casimir+\frac1{4\khat}=-\frac{j(j-1)}{\kbare-2},\qquad\cfr=\frac{3\kbare}{\kbare-2},
\]
with $\hat\casimir=\khat x^2/4$ the one-loop Casimir (Definition~\ref{def:spectral}). These are the conformal weight of the primary states of spin $j$ and the Sugawara central charge of the $\SL$ current algebra at level $\kbare$ \cite[(65), (70), \S4.1]{MaldacenaOoguri}. The degree operator $\cO_{-1}$, which is $\rhocont(\modT)$ on the half-axis of the label (Proposition~\ref{prop:mcgrep}), has the value $e^{2\pi i(h_j-\cfr/24)}$ at $x$. The spins and the modules are as follows.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{lll}\toprule
label & spin & modules\\\midrule
$x>0$ & $j=\frac12-is$, $s=\khat x/2$ & principal continuous series $C^a_j$, $a\in[0,1)$\\
$x=i\transl$, $\transl>0$ & $j=\frac12+\khat\transl/2$ & lowest- and highest-weight modules $\hat D^\pm_j$\\
$x=0$ & $j=\frac12$ & ---\\
vacuum $|0\rangle$, $\khat<0$ & $j=0$ & $\hat D^\pm_0$\\\bottomrule
\end{tabular}
\end{center}
The $C^a_j$ are principal continuous series representations of $\Gcov$, and $a$ is the class modulo $1$ of the eigenvalues of the zero mode $J^3_0$ of the Cartan current. The label $x$ does not determine $a$. The $D^\pm_j$ are the lowest- and the highest-weight Verma module of $\sltwo$ with an extremal vector of weight $J^3_0=\pm j$, and the $\hat D^\pm_j$ are the modules of the current algebra that they freely generate (Proposition~\ref{prop:characters}). For $j>0$ the $D^\pm_j$ are unitary, and for $j>\frac12$ they are discrete series of the universal cover, square-integrable modulo its centre. The vacuum is that of Proposition~\ref{prop:vacuum}, with the label $x=i\transl$ at $\transl=-1/\khat$.
\item At the compact levels $\khat=-K$ and $x=in/K$, $1\le n\le K-1$, (1) gives the weights $h_j=(n^2-1)/4K$ with $j=(1-n)/2$ and the central charge $3\ksu/K$ of $\mathrm{SU}(2)$ at level $\ksu$, and the kernel of $\rhocont(\modS)$ relative to the density $-\khat\,d\transl$, at $\transl=n/K$ and $\transl'=n'/K$ with $1\le n'\le K-1$, is the matrix entry $\rho_{\ksu}(\modS)_{nn'}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) The operator $\rhocont(\modT)$ acts on the state at $x$ by the degree operator $\cO_{-1}(x)=e^{i\pi\khat x^2/2}e^{-i\pi/4}=e^{2\pi i(\hat\casimir-1/8)}$ (Propositions~\ref{prop:degreeop} and~\ref{prop:mcgrep}), and $\cfr/24=\frac18+\frac1{4\khat}$. Since $j(j-1)=(j-\frac12)^2-\frac14=-\frac14-(\khat x/2)^2$ and $\kbare-2=\khat$, $-j(j-1)/(\kbare-2)=\frac1{4\khat}+\frac{\khat x^2}4=h_j$, and $3\kbare/(\kbare-2)=\cfr$. The weight, the central charge and the series are those of \cite[(65), (70), \S4.1]{MaldacenaOoguri}. At the vacuum $\transl_0=-1/\khat$, $j=\frac12+\khat\transl_0/2=0$.

(2) At $\khat=-K$ and $x=in/K$, $\hat\casimir=n^2/4K$, so $h_j=(n^2-1)/4K$, and $\kbare=2-K=-\ksu$ gives $\cfr=3\ksu/K$; also $j=\frac12-n/2$. The kernel of $\rhocont(\modS)$ is $(2K)^{1/2}\sin(\pi K\transl\transl')$, and relative to $K\,d\transl$ it is $(2/K)^{1/2}\sin(\pi nn'/K)=\rho_{\ksu}(\modS)_{nn'}$ (Definition~\ref{def:ksu}).
\end{proof}

Proposition~\ref{prop:statescharacters}(1) compares the states with the modules through $\rhocont(\modT)$ only. The comparison through $\rhocont(\modS)$ needs the characters of the modules and not only their weights. The eigenspaces of $L_0$ in $\hat D^\pm_j$ are infinite-dimensional, so the characters have a second variable $z$, which grades them by the zero mode $J^3_0$ of the Cartan current. The kernel of $\rhocont(\modS)$ in Proposition~\ref{prop:mcgrep} is odd in the label, so a family of characters on which $\modS$ acts by this kernel is odd in the label. The sum of the characters of the lowest- and the highest-weight module is odd in $\transl$, and neither of the two is odd by itself.

\begin{proposition}[Characters]\label{prop:characters}
For $\transl\in\C$ put $j=\frac12+\khat\transl/2$, and for $\operatorname{Im}\sigma>0$ and $z\in\C$ let
\[
\Xi_\transl(\sigma,z)=\operatorname{ch}\hat D^+_j+\operatorname{ch}\hat D^-_j=-2\,\frac{e^{-i\pi\khat\transl^2\sigma/2}\sin(\pi\khat\transl z)}{\theta_1(\sigma,z)},
\]
the sum, as meromorphic functions, of the characters $\operatorname{tr}e^{2\pi i\sigma(L_0-\cfr/24)}e^{2\pi izJ^3_0}$ of the modules $\hat D^\pm_j$ at level $\kbare$. Here $\hat D^\pm_j$ is, for every $j$, the module freely generated by the modes $J^3_{-n}$, $J^+_{-n}$ and $J^-_{-n}$, $n\ge1$, of the three currents from the Verma module $D^\pm_j$ of the zero modes whose extremal vector has $J^3_0=\pm j$, and $\theta_1(\sigma,z)=2e^{i\pi\sigma/4}\sin\pi z\prod_{n\ge1}(1-e^{2\pi in\sigma})(1-e^{2\pi i(z+n\sigma)})(1-e^{2\pi i(n\sigma-z)})$.
\begin{enumerate}
\item $\Xi_\transl(\sigma+1,z)=e^{-i\pi\khat\transl^2/2}e^{-i\pi/4}\,\Xi_\transl(\sigma,z)$.
\item If $\khat<0$, then $\Xi_\transl(-1/\sigma,z/\sigma)=e^{-i\pi\kbare z^2/2\sigma}(-2\khat)^{1/2}\int_0^\infty\sin(-\pi\khat\transl\transl')\,\Xi_{\transl'}(\sigma,z)\,d\transl'$.
\item At the compact levels $\khat=-K$, for $n\in\{1,\dots,K-1\}$, $\sum_{l\in\Z}\Xi_{n/K+2l}$ is the character of the integrable module of the affine algebra of $\mathrm{SU}(2)$ at level $\ksu$ of spin $(n-1)/2$.
\item If $\khat>0$ and $\transl\neq0$, the integral in (2) diverges, and with the principal branch of $(-2\khat)^{1/2}$,
\[
\Xi_\transl(-1/\sigma,z/\sigma)=e^{-i\pi\kbare z^2/2\sigma}(-2\khat)^{1/2}\int_0^\infty\sinh(\pi\khat\transl x')\,\Xi_{-ix'}(\sigma,z)\,dx'.
\]
For $x>0$ and $\transl=-ix$, the right side without the factor $e^{-i\pi\kbare z^2/2\sigma}$ is the value at $x$ of $\rhocont(\modS)$ applied to the function $x'\mapsto\Xi_{-ix'}(\sigma,z)$. Moreover
\[
\Xi_{-ix}(\sigma+1,z)=e^{i\pi\khat x^2/2}e^{-i\pi/4}\,\Xi_{-ix}(\sigma,z),
\]
and this factor is the one by which $\rhocont(\modT)$ multiplies the value at $x$.
\end{enumerate}
\end{proposition}
\begin{proof}
Put $m=j-\frac12$. Since $L_0=-j(j-1)/(\kbare-2)$ on $D^+_j$,
\[
\operatorname{ch}\hat D^+_j(\sigma,z)=\frac{i\,e^{-2\pi i\sigma m^2/\khat}e^{2\pi imz}}{\theta_1(\sigma,z)},\qquad\operatorname{ch}\hat D^-_j(\sigma,z)=\operatorname{ch}\hat D^+_j(\sigma,-z).
\]
With $m=\khat\transl/2$ the sum is the stated quotient. The denominator transforms as
\[
\theta_1(\sigma+1,z)=e^{i\pi/4}\theta_1(\sigma,z),\qquad\theta_1(-1/\sigma,z/\sigma)=-i(-i\sigma)^{1/2}e^{i\pi z^2/\sigma}\theta_1(\sigma,z).
\]
(1) The numerator $N_\transl(\sigma,z)=e^{-i\pi\khat\transl^2\sigma/2}\sin(\pi\khat\transl z)$ is multiplied by $e^{-i\pi\khat\transl^2/2}$ under $\sigma\mapsto\sigma+1$.

(2) For $\khat<0$ the integrand below is even in $\transl'$ and decays like a Gaussian, and the Gaussian integral over $\R$ gives
\[
\int_0^\infty\sin(-\pi\khat\transl\transl')\,N_{\transl'}(\sigma,z)\,d\transl'=\tfrac i2\Big(\frac2{i\khat\sigma}\Big)^{1/2}e^{i\pi\khat z^2/2\sigma}\,N_\transl(-1/\sigma,z/\sigma),
\]
with the principal branch. Dividing by $\theta_1$, and using $\khat-\kbare=-2$, gives (2).

(3) Put $\Theta_{n,K}(\sigma,z)=\sum_{r\in\Z+n/2K}e^{2\pi iK(r^2\sigma+rz)}$. At $\khat=-K$ and $\transl=n/K+2l$, $r=\transl/2$ runs over $\Z+n/2K$, and $N_\transl=-e^{2\pi iKr^2\sigma}\sin(2\pi Krz)$. So $\sum_lN_{n/K+2l}=-(\Theta_{n,K}-\Theta_{-n,K})/2i$, and $\sum_l\Xi_{n/K+2l}=(\Theta_{n,K}-\Theta_{-n,K})/(\Theta_{1,2}-\Theta_{-1,2})$, since $\Theta_{1,2}-\Theta_{-1,2}=i\theta_1$. This is the Weyl--Kac formula for the character of spin $(n-1)/2$ \cite{KacPeterson}.

(4) For $\khat>0$ the Gaussian factor of $N_{\transl'}$ grows on $\transl'>0$, so the integral in (2) diverges. On the ray $\transl'=-ix'$, $x'>0$, $N_{-ix'}(\sigma,z)=-i\,e^{i\pi\khat x'^2\sigma/2}\sinh(\pi\khat x'z)$ decays, and the Gaussian integral over $\R$ of the even integrand gives
\[
\int_0^\infty\sinh(\pi\khat\transl x')\,N_{-ix'}(\sigma,z)\,dx'=\tfrac12\Big(\frac2{-i\khat\sigma}\Big)^{1/2}e^{i\pi\khat z^2/2\sigma}\,N_\transl(-1/\sigma,z/\sigma),
\]
with the principal branch. Dividing by $\theta_1$ gives the formula, with $(-2\khat)^{1/2}=i(2\khat)^{1/2}$, since $i(2\khat)^{1/2}(2/(-i\khat\sigma))^{1/2}=2i(-i\sigma)^{-1/2}$. The last formula is (1) at $\transl=-ix$.
\end{proof}

For $\khat<0$, that is, for $\charge<12$, (1) and~(2) extend the comparison of Proposition~\ref{prop:statescharacters} to the whole mapping class group. The transformations $\sigma\mapsto\sigma+1$ and $\sigma\mapsto-1/\sigma$ act on the functions $\Xi_\transl$ by the phase of $\rhocont(\modT)$ and the kernel of $\rhocont(\modS)$ in Proposition~\ref{prop:mcgrep}, and the remaining factor $e^{-i\pi\kbare z^2/2\sigma}$ is $1$ at $z=0$. The sum over $l$ in (3) is the sum over the translations $\transl\mapsto\transl+2$ in the Cartan lattice of Remark~\ref{rem:threelattices}(3). The theory does not impose this lattice. At the compact levels there is therefore one function $\Xi_\transl$ for every label $\transl>0$, and not only the finitely many characters of $\mathrm{SU}(2)$.

\begin{remark}[The level]\label{rem:level}
The mapping class group does not fix the level. For a level $k'$ with $(k'-2)\khat>0$, put $j'-\frac12=\khat\,((k'-2)/\khat)^{1/2}\transl/2$. In the numerator of $\Xi_\transl$ this replaces $z$ by $((k'-2)/\khat)^{1/2}z$. The characters $\operatorname{ch}\hat D^+_{j'}+\operatorname{ch}\hat D^-_{j'}$ at level $k'$ then satisfy Proposition~\ref{prop:characters}(1) with the same factor. For $\khat<0$ they also satisfy Proposition~\ref{prop:characters}(2) with the same kernel, and with $e^{-i\pi k'z^2/2\sigma}$ in place of $e^{-i\pi\kbare z^2/2\sigma}$. For $\khat<0$ the condition that the vacuum has weight zero fixes the level, since at the label $\transl_0=-1/\khat$ of the vacuum (Proposition~\ref{prop:vacuum}) the lowest weight that belongs to $j'$ is $\frac14\big(\frac1{k'-2}-\frac1\khat\big)$, which vanishes only at $k'=\kbare$.
\end{remark}

\begin{remark}[Representations and conjugacy classes]\label{rem:orbitmethod}
Each point of $\partial\quadI$ is a conjugacy class of $\Gcov$, that of the lifted monodromy of the fibre projective structure \PI{3.1(1), 3.18(2)}, and for $x\neq0$ Proposition~\ref{prop:statescharacters} gives representations for it. For $x>0$ the class is hyperbolic with $\operatorname{tr}\monod=2\cosh\pi x$, and the representations are those of the principal series with $j=\frac12-is$. For $x=0$ the class is parabolic and $j=\frac12$. For $x=i\transl$ with $\transl>0$ the class is the rotation by $\pi\transl=2\pi(j-\frac12)/(\kbare-2)$, and the modules are $D^\pm_j$, which for $j>0$ are unitary and for $j>\frac12$ are discrete series of the universal cover, square-integrable modulo its centre.

In the orbit method for loop groups one expects the representation to be the quantization of the class. We do not prove this for $\Gcov$. For $\kbare\neq0$ the coadjoint orbits at level $\kbare$ of the central extension of the loop group of $\Gcov$ correspond to the conjugacy classes of $\Gcov$. An element of the regular dual at this level is a connection on the trivial $\Gcov$-bundle over the circle, a loop in $\Gcov$ maps one connection to another exactly when their holonomies are conjugate, and every element of $\Gcov$ is a holonomy, since $\Gcov$ is connected. For compact and for complex groups this is a theorem of Frenkel \cite[Thm.~3.2.10]{FrenkelOrbital}. The shifts $j\mapsto j-\frac12$ and $\kbare\mapsto\kbare-2$ are the analogues for $\Gcov$ of those in Kirillov's character formula \cite{KirillovOrbit} and in its affine form \cite[Thm.~7.2.9]{FrenkelOrbital}. The two exponentials in the numerator of $\Xi_\transl$ belong to the classes of rotation angle $\pi\transl$ and $-\pi\transl$, and $\theta_1$ is the Weyl--Kac denominator.

At the compact levels the sum over the translations $\transl\mapsto\transl+2$ of the affine Weyl group gives the $\mathrm{SU}(2)$ characters (Proposition~\ref{prop:characters}(3)). In $\Gcov$ the classes of $\transl$ and $\transl+2$ are distinct. The theory imposes only the Gauss law of the identity component (Remark~\ref{rem:fixedfibration}), and it has one class and one function $\Xi$ for each state. For $x>0$ this function is $\Xi_{-ix}$, the continuation of $\Xi_\transl$. It is not the character of the principal continuous series over the class, whose sum over the weights $a+n$, $n\in\Z$, of the zero modes converges for no $z$. Over one class there are two kinds of modules. The first are the current-algebra modules, whose Sugawara Virasoro algebra, of central charge $\cfr$, is that of Propositions~\ref{prop:statescharacters} and~\ref{prop:characters}. The second is the Virasoro module that one expects from the quantization of the corresponding $\Diff$-orbit \PI{3.1(1), (2)}, the setting of Perret's character states (Remark~\ref{rem:perretstates}). For $\charge>1$ and a label $\ell$ of $\hilb$ this is not the module that corresponds to $\ell$ in Theorem~\ref{thm:torusvirasoro}, except for $1<\charge<12$ and $\ell^2=\frac1{12}$. The lowest weight given by the classical relation of Remark~\ref{rem:orbitsweights} minus the one of the theorem is $\frac{\ell^2}2+\frac1{24}$ for $\charge>12$ and $-\frac{\ell^2}2+\frac1{24}$ for $1<\charge<12$.
\end{remark}

\begin{remark}[The first interval of the imaginary half-axis]\label{rem:mo}
With $\khat>0$, the interval $0<\transl<1$ of the imaginary half-axis is the range $\frac12<j<\frac{\kbare-1}2$ of the discrete series in the $\SL$ WZW model of Maldacena and Ooguri \cite[\S4.3]{MaldacenaOoguri}. Its endpoints are $x=0$, $j=\frac12$, and the vacuum orbit $\projN1$ at $\transl=1$, $j=\frac{\kbare-1}2$. The spectral flow by $w=\mp1$ \cite[(68)]{MaldacenaOoguri} maps $\hat D^\pm_j$ to $\hat D^\mp_{\kbare/2-j}$, which on the imaginary half-axis is $\transl\mapsto1-\transl$. For every $w\in\Z$, the image of the lowest-weight state of $\hat D^+_j$ under the spectral flow by $w$ is an eigenvector of $e^{2\pi i(L_0-\cfr/24)}$, and its eigenvalue is the factor by which $\Xi_{\transl+w}$ is multiplied under $\sigma\mapsto\sigma+1$ (Proposition~\ref{prop:characters}(1)). On a fixed fibration with $\eulernumber(\seif)\neq0$ only finitely many of the $\HN_N$-strata are nonempty \PI{5.17(1), (2)}, while spectral flow is indexed by all integers. How the $\HN_N$-strata are related to the spectral-flow sectors of the WZW model is open.
\end{remark}

\subsection{The pair of pants}\label{sec:pants}

Let $P$ be a pair of pants. The three boundary tori of $P\times S^1$ have the same fibre. In the label of the fibre monodromy the trilinear form of $P$ is therefore an integral over one label, and its kernel is supported where the three labels are equal. The transformation $\modS$ exchanges the fibre class and the class of a boundary circle of $P$. After $\rhocont(\modS)$ is applied in each of the three labels, the kernel is a function of three variables for $\khat>0$ and a distribution for $\khat<0$ (Proposition~\ref{prop:pants}).

\begin{proposition}[The pair of pants]\label{prop:pants}
Let $P$ be a pair of pants, with vector $\psi_P=(2|\khat|)^{1/2}w^{-1}$ (Definition~\ref{def:piecevector}), and let $F_P(\phi_1,\phi_2,\phi_3)=|\khat|\,\fp\int_0^\infty\phi_1(\ell)\phi_2(\ell)\phi_3(\ell)\psi_P(\ell)\,d\ell$ be its trilinear form on the labels of Definition~\ref{def:hilbertspace}, defined for those $\phi_1,\phi_2,\phi_3$ for which the finite part exists. Here $\psi_P(\ell)$ is the value of $\psi_P$ at $x=\ell$ for $\khat>0$ and at $x=i\ell$ for $\khat<0$. For $\ell>0$ let $\delta_\ell$ be the Dirac mass at $\ell$ for the density $|\khat|\,d\ell$, and $\hat f(\ell_1,\ell_2,\ell_3)=F_P\big(\rhocont(\modS)\delta_{\ell_1},\rhocont(\modS)\delta_{\ell_2},\rhocont(\modS)\delta_{\ell_3}\big)$. For $\khat<0$, $\hat f$ is a distribution in the three labels.
\begin{enumerate}
\item If $\khat>0$, then on the real half-axis, with $t(s)=\tanh(\pi\khat s/2)$,
\[
\hat f(x_1,x_2,x_3)=\tfrac14\big(t(x_1+x_2-x_3)+t(x_1-x_2+x_3)+t(-x_1+x_2+x_3)-t(x_1+x_2+x_3)\big).
\]
\item If $\khat<0$, then on the imaginary half-axis, as a distribution and with $\delta$ the Dirac distribution on $\R$ for Lebesgue measure,
\[
\hat f(\transl_1,\transl_2,\transl_3)=\frac1{-2\khat}\sum_{\epsilon\in\{\pm1\}^3}\epsilon_1\epsilon_2\epsilon_3\sum_{n\ge0}\delta\Big(\epsilon_1\transl_1+\epsilon_2\transl_2-\epsilon_3\transl_3-\frac{2n+1}{-\khat}\Big).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:mcgrep}, the kernel of $\rhocont(\modS)$ relative to $|\khat|\,d\ell$ is $(2/|\khat|)^{1/2}\sin(\pi|\khat|\ell\ell')$, and $\rhocont(\modS)$ extends to tempered distributions for either sign of $\khat$, by the first step of the proof of Proposition~\ref{prop:vacuum}. So $\rhocont(\modS)\delta_{\ell_i}=(2/|\khat|)^{1/2}\sin(\pi|\khat|\ell_i\,\cdot\,)$ and
\[
\hat f(\ell_1,\ell_2,\ell_3)=|\khat|\Big(\frac2{|\khat|}\Big)^{3/2}\fp\!\int_0^\infty\prod_{i=1}^3\sin(\pi|\khat|\ell_i\ell)\;\psi_P(\ell)\,d\ell.
\]
The product of the three sines is $\frac14$ times the sum of $\sin(\pi|\khat|(\ell_1+\ell_2-\ell_3)\ell)$, its two cyclic permutations, and $-\sin(\pi|\khat|(\ell_1+\ell_2+\ell_3)\ell)$.

(1) Here $\psi_P(x)=(2\khat)^{1/2}/2\sinh\pi x$, and $\int_0^\infty\sin(ax)\,dx/\sinh\pi x=\frac12\tanh\frac a2$. The constants combine to $\khat(2/\khat)^{3/2}\cdot\frac14\cdot(2\khat)^{1/2}\cdot\frac14=\frac14$.

(2) Here $\psi_P(i\transl)=(-2\khat)^{1/2}/2\sin\pi\transl$. The finite part is the average of the boundary values from $\transl\pm i0$, and $1/\sin\pi(\transl\pm i0)=\mp2i\sum_{n\ge0}e^{\pm i\pi(2n+1)\transl}$, so $\fp(1/\sin\pi\transl)=2\sum_{n\ge0}\sin(2n+1)\pi\transl$ as a distribution. The integrand $\sin(\lambda\transl)/\sin\pi\transl$ is even, so its integral over $[0,\infty)$ is half that over $\R$, and with $\int_0^\infty\sin a\transl\,\sin b\transl\,d\transl=\frac\pi2\big(\delta(a-b)-\delta(a+b)\big)$,
\[
\fp\!\int_0^\infty\frac{\sin\lambda\transl}{\sin\pi\transl}\,d\transl=\pi\sum_{n\ge0}\big(\delta(\lambda-(2n+1)\pi)-\delta(\lambda+(2n+1)\pi)\big)
\]
as distributions in $\lambda$. The constants combine to $\pi/2$, and $\delta(\pi|\khat|\mu-(2n+1)\pi)=\delta(\mu-(2n+1)/|\khat|)/\pi|\khat|$. The four sines, each with its two deltas, give the eight terms of (2), with the signs $\epsilon_1\epsilon_2\epsilon_3$.
\end{proof}

For $\khat<0$ the distribution of (2), extended to $\transl_i\in\R$ as an odd function of each label, contains the tensor product rule of $\sltwo$. Put $j_i=\frac12+\khat\transl_i/2$, as in Proposition~\ref{prop:statescharacters}. The term $\epsilon=(1,1,1)$ is supported on $j_3=j_1+j_2+n$, $n\ge0$. These are the lowest weights in the decomposition $D^+_{j_1}\otimes D^+_{j_2}=\bigoplus_{n\ge0}D^+_{j_1+j_2+n}$ of the tensor product of two lowest-weight modules with generic $j_1$ and $j_2$. The other terms are the images of this one under the reflections $\transl_i\mapsto-\transl_i$, that is, $j_i\mapsto1-j_i$, with their signs.

When the numbers $|\khat|\transl_i$ are positive integers the terms combine to the Clebsch--Gordan rule of $\mathrm{SU}(2)$. Fix $\transl_1$ and $\transl_2$ with $|\khat|\transl_i=2s_i+1$ and $s_i\in\frac12\Z_{\ge0}$. As a distribution in $\transl_3>0$, $\hat f$ is a sum of Dirac masses $\delta_{\transl_3}$ at labels with $|\khat|\transl_3=2s_3+1$, $s_3\in\frac12\Z_{\ge0}$. With $a_i=2s_i+1$, the coefficient at $s_3$ is half the sum of $\epsilon_1\epsilon_2\epsilon_3$ over the $\epsilon$ for which $\epsilon_1a_1+\epsilon_2a_2-\epsilon_3a_3$ is odd and positive. This is $1$ if $a_1+a_2+a_3$ is odd and $|a_1-a_2|<a_3<a_1+a_2$, and $0$ otherwise. So the masses are at the $s_3$ with
\[
|s_1-s_2|\le s_3\le s_1+s_2,\qquad s_1+s_2+s_3\in\Z,
\]
each with coefficient $1$. At $\khat=-K$ the fusion rule of $\mathrm{SU}(2)$ at level $\ksu$ has the further condition $s_1+s_2+s_3\le\ksu$. It does not occur here, since the theory does not impose the Cartan lattice (Remark~\ref{rem:threelattices}(3)).

Two pairs of pants can be composed through states on the tori between them. For the density $|\khat|\,d\ell$ and away from the poles of $\psi_P$, the kernel of $F_P$ is $\psi_P(\ell_1)\,\delta_{\ell_1}(\ell_2)\,\delta_{\ell_2}(\ell_3)$. Composition along one torus gives the kernel $\psi_P(\ell_1)^2\,\delta_{\ell_1}(\ell_2)\,\delta_{\ell_2}(\ell_3)\,\delta_{\ell_3}(\ell_4)$, and $\psi_P^2=2|\khat|w^{-2}$ is the vector of the piece over the sphere with four holes. Composition along two tori gives $\psi_P(\ell_1)^2\,\delta_{\ell_1}(\ell_2)$ times $\delta_\ell(\ell)$, which is not defined. The base is then a torus with two holes, and the vector of the piece over it is again $\psi_P^2$. Theorem~\ref{thm:gluing} uses this vector, without the factor $\delta_\ell(\ell)$.

\subsection{The Virasoro algebra of the gerbe}\label{sec:gerbevirasoro}

Classically, a projective structure on the circle is an orbit of a nilpotent gauge group on the $\SL$-connections of the circle with one component fixed, by Drinfeld--Sokolov reduction \PI{3.13(1)}. The quantum reduction of the current algebra has a Virasoro algebra of its own, which is not the Sugawara algebra. Its central charge differs from $\charge$ by $1+6/\khat$.

\begin{proposition}[Drinfeld--Sokolov reduction; Bershadsky--Ooguri \cite{BershadskyOoguri}, Kac--Roan--Wakimoto \cite{KacRoanWakimoto}]\label{prop:dsreduction}
Let $\transl\in\R$, $j=\frac12+\khat\transl/2$ and $h_j=-j(j-1)/\khat$, and let $\hat D^+_j$ be the lowest-weight module of the $\SL$ current algebra at level $\kbare$ of Proposition~\ref{prop:characters}. The quantum Drinfeld--Sokolov reduction of this algebra with the constraint $J^-=1$, where $J^-$ is the current that lowers $J^3_0$ by one, has a Virasoro algebra of central charge $\charge_{\mathrm{DS}}$. If the class of the extremal vector in the reduction of $\hat D^+_j$ is not zero, its weight is $h_{\mathrm{DS}}$, where
\[
\charge_{\mathrm{DS}}=13+6\khat+\frac6\khat=\charge+1+\frac6\khat,\qquad h_{\mathrm{DS}}=h_j+j.
\]
For every $\transl\in\R$, $h_{\mathrm{DS}}-(\charge_{\mathrm{DS}}-1)/24$ is the value of $\hat\casimir$ at $x=i(\transl-1)$. At $j=0$ the formula gives $h_{\mathrm{DS}}=0$. Assign to a weight $h$ the label $\transl'\ge0$ for which $\hat\casimir=h-(\charge_{\mathrm{DS}}-1)/24$ at $x=i\transl'$, when there is one. The state with the label $\transl$, with the weight $h_{\mathrm{DS}}$, then has $\transl'=|\transl-1|$, and for $\khat<-1$ the vacuum $\transl_0=-1/\khat$ has $\transl'=1+1/\khat$.
\end{proposition}
\begin{proof}
This is the quantum Hamiltonian reduction of Bershadsky and Ooguri \cite[\S3.2]{BershadskyOoguri} in the notation of this paper. Their level is $-\kbare$, so their $k+2$ is $\kappa=2-\kbare=-\khat$. The reduction imposes $J^-=1$ by the BRST charge $\oint(J^--1)\,\mathsf c$, with $\mathsf c$ a ghost field. The stress tensor of the reduction is the sum of $T-\partial J^3$, with $T$ the Sugawara stress tensor, and of the stress tensor of the ghosts, which has central charge $-2$ \cite[(37), (40), (41)]{BershadskyOoguri}. With respect to $T-\partial J^3$ the current $J^-$ has weight zero. The reduced Virasoro algebra has central charge $13-6\kappa-6/\kappa=\charge_{\mathrm{DS}}$ \cite[(40)]{BershadskyOoguri}. The extremal vector of $\hat D^+_j$ has $J^3_0=j$ and is annihilated by $J^-_0$, so its Sugawara weight is $j(j-1)/\kappa=-j(j-1)/\khat=h_j$, the term $-\partial J^3$ of the stress tensor adds $J^3_0=j$ to $L_0$, and the ghost vacuum has weight zero. So the weight of its class, when this is nonzero, is $h_j+j$. For every noncritical level, Kac, Roan and Wakimoto give the central charge of the reduction and, when the image of the highest-weight vector in the reduced module is nonzero, its weight \cite[Thm.~2.2, (2.6), and Rem.~2.3, (2.19)]{KacRoanWakimoto}. For $\mathfrak{sl}_2$ and a highest-weight module of spin $l$ these are $13-6\kappa-6/\kappa$ and $l(l+1)/\kappa-l$, the same values at $l=-j$. With $j=\frac12+\khat\transl/2$ and $\hat\casimir=-\khat\transl^2/4$ at $x=i\transl$, $h_j+j-(\charge_{\mathrm{DS}}-1)/24=-\khat(\transl-1)^2/4$, the value of $\hat\casimir$ at $x=i(\transl-1)$. At $j=0$, that is at $\transl=\transl_0$, $h_j+j=0$. Since $\hat\casimir$ is even in $x$, $\transl'=|\transl-1|$. For $\khat<-1$, $0<\transl_0<1$, and the vacuum has $\transl'=1-\transl_0=1+1/\khat$.
\end{proof}

\begin{remark}[The Virasoro algebra of the gerbe]\label{rem:gerbevirasoro}
The Virasoro algebra of Propositions~\ref{prop:statescharacters} and~\ref{prop:characters} is the Sugawara algebra, of central charge $\cfr=3+6/\khat$, which tends to $3$ as $\charge\to\infty$. The Virasoro algebra of the gerbe has central charge $\charge$ in the correspondence of Remark~\ref{rem:orbitsweights}, which puts the vacuum at $\projN1$, $\transl=1$. The assignment $h_{\mathrm{DS}}-(\charge_{\mathrm{DS}}-1)/24=\hat\casimir$ of Proposition~\ref{prop:dsreduction} has that correspondence as its classical limit, and for $\khat<-1$ it puts the vacuum at $1+1/\khat$. With this assignment the reduction replaces the label $\transl>0$ by $|\transl-1|$ (Proposition~\ref{prop:dsreduction}). On $\hat\casimir$ this is the spectral flow $\transl\mapsto1-\transl$ of Remark~\ref{rem:mo}. The classical reduction of \PI{3.13} keeps the conjugacy class of the lifted holonomy \PI{3.1(2)}. The quantum reduction imposes its constraint in the coordinate $e^{i\theta}$ of the plane. In the angle $\theta$ this constraint is obtained from that of \PI{3.13} by the transformation $\exp(i\theta\slH/2)$ and a constant diagonal matrix, with $\slH=\diag(1,-1)$. The function $\exp(i\theta\slH/2)$ is complex and changes its sign around the circle. It is therefore not a gauge transformation with values in $\SL$, and the class need not be preserved. At $z=0$, $\Xi_\transl(\sigma,0)=-(2j-1)e^{2\pi i\sigma\hat\casimir}/\eta(\sigma)^3$. Let $\khat<0$ and $\transl,\transl'>0$, and let $\hat\casimir$ and $\hat\casimir'$ be the values at $x=i\transl$ and $x=i\transl'$. The factor $2j-1=-2(-\khat)^{1/2}\hat\casimir^{1/2}$ is odd in $\hat\casimir^{1/2}$, and the kernel of $\rhocont(\modS)$ with respect to $d(\hat\casimir'^{1/2})$ is $2\sqrt2\sin(4\pi\hat\casimir^{1/2}\hat\casimir'^{1/2})$. By a Gaussian integral, the characters $e^{2\pi i\sigma\hat\casimir}/\eta(\sigma)$ of the Virasoro Verma modules of central charge $\charge_{\mathrm V}$ and lowest weight $\hat\casimir+(\charge_{\mathrm V}-1)/24$ transform under $\sigma\mapsto-1/\sigma$ by the cosine kernel $2\sqrt2\cos(4\pi\hat\casimir^{1/2}\hat\casimir'^{1/2})$ with respect to $d(\hat\casimir'^{1/2})$ (compare Proposition~\ref{prop:evenspace}).
\end{remark}

\begin{remark}[The character states]\label{rem:perretstates}
The character states $\chi_h(\Theta)$ of Remark~\ref{rem:perretquant}(2) are formally states on a circle, labelled by Virasoro modules. Since $\Theta$ is conjugate to $\casimir$, a character state is formally, in the variable $\casimir$, a sum of point masses at the numbers $h+n-\charge/24$, $n\ge0$, with the dimensions of the levels of its module as coefficients, and not a single point mass. For modules with the character of a Verma module, the point masses at one label, which are the states of Proposition~\ref{prop:statescharacters}, are recovered from these sums, with $\hat\casimir$ in place of $\casimir$ and $\Theta=2\pi\sigma$, by inverting $\prod_{n\ge1}(1-e^{2\pi in\sigma})^{-1}$, with Euler's pentagonal coefficients. For $\charge>1$ and $\charge\neq12$ the characters and the labels are related by a unitary isomorphism, in which the inverting factor is $\eta(\sigma)=e^{2\pi i\sigma/24}\prod_{n\ge1}(1-e^{2\pi in\sigma})$ in place of the product alone. For $\charge>1$ and $h>0$, multiplication of $\chi_h$ by $\eta(\sigma)$ gives the exponential $e^{2\pi i\sigma(h-(\charge-1)/24)}$, and the point mass is at $h-(\charge-1)/24$ and not at $h-\charge/24$. For $h=0$ it gives the difference of two exponentials (Section~\ref{sec:torusvirasoro}). In the space $\hilbvir$ of superpositions of characters (Definition~\ref{def:hilbvir}) the module of lowest weight $h>(\charge-1)/24$ corresponds to the one label at which $\hat\casimir=h-(\charge-1)/24$ (Theorem~\ref{thm:torusvirasoro}). An irreducible unitary module of lowest weight $h$ and central charge $\charge>1$ is a module of the gerbe, and defines a D-brane (Definition~\ref{def:gerbemodule}), if and only if $h-\charge/24\in\Z$ (Proposition~\ref{prop:unitarymodules}).
\end{remark}

\subsection{Torus knots and minimal models}\label{sec:minimalmodels}

The coefficients of Virasoro characters also occur in the vectors of pieces. Without its constant and its Gaussian, the vector of the exterior of the $(s,t)$ torus knot is, for $x>0$, a series in $e^{-\pi x/st}$. The coefficient of $e^{-\pi mx/st}$ is the coefficient of $q^{m^2/4st}$ in $\eta$ times a character of a minimal model (Proposition~\ref{prop:minimal}). The modules of the minimal model are not those of Proposition~\ref{prop:statescharacters}.

\begin{proposition}[Torus knots and minimal models]\label{prop:minimal}
Let $s,t\ge2$ be coprime, and let $\varepsilon_{s,t}$ be the function of period $2st$ equal to $1$ on $m\equiv st\pm(s+t)$, to $-1$ on $m\equiv st\pm(s-t)$, and to $0$ otherwise. Then for $x>0$, and for $|q|<1$,
\[
\frac{2\sinh\frac{\pi x}s\,2\sinh\frac{\pi x}t}{2\sinh\pi x}=\sum_{m\ge1}\varepsilon_{s,t}(m)e^{-\pi mx/st},\qquad\sum_{m\ge1}\varepsilon_{s,t}(m)q^{m^2/4st}=\eta(q)\,\chi^{(s,t)}_{1,t-1}(q),
\]
where $\eta(q)=q^{1/24}\prod_{n\ge1}(1-q^n)$ and, for $1\le r\le s-1$ and $1\le r'\le t-1$, $\chi^{(s,t)}_{r,r'}$ is the character of the irreducible module of lowest weight $h_{r,r'}=((tr-sr')^2-(t-s)^2)/4st$ of the minimal model $M(s,t)$, of central charge $1-6(s-t)^2/st$. For $s=2$, $\chi^{(2,t)}_{1,t-1}$ is the vacuum character.
\end{proposition}
\begin{proof}
Expanding $(2\sinh\pi x)^{-1}=\sum_{l\ge0}e^{-(2l+1)\pi x}$, the product is the sum of the terms $e^{-\pi mx/st}$ with $m=st(2l+1)\mp(s+t)$, with coefficient $1$, and $m=st(2l+1)\mp(s-t)$, with coefficient $-1$. By Rocha-Caridi's formula \cite{RochaCaridi}, $\eta\chi^{(s,t)}_{r,r'}=\sum_{n\in\Z}\big(q^{(2stn+tr-sr')^2/4st}-q^{(2stn+tr+sr')^2/4st}\big)$. At $(r,r')=(s-1,1)$, which labels the same module as $(1,t-1)$, the two residues $tr\mp sr'$ are $st-t-s$ and $st-t+s$, and the terms with $n<0$ give their negatives, which are $st+s+t$ and $st-s+t$ modulo $2st$. For $s=2$, $(1,t-1)$ and $(1,1)$ label the same module.
\end{proof}

\begin{remark}[Hikami--Kirillov]\label{rem:hikamikirillov}
Hikami and Kirillov \cite[\S3, (22)--(23)]{HikamiKirillov} showed that the Kashaev invariant of the $(s,t)$ torus knot is a phase times a limiting value of the Eichler integral of a character of $M(s,t)$. By Proposition~\ref{prop:minimal}, the vector of the knot exterior $Y=\piece{D^2}{(s,\seifb_s),(t,\seifb_t)}$, a piece of a Seifert fibration of $S^3$, with completions $U_s$ and $U_t$ of its two pairs, is, for $x>0$,
\[
\psi_Y(x)=(2|\khat|)^{-1/2}\fibconst{U_s}\fibconst{U_t}\,e^{i\pi\khat(\seifb_s/s+\seifb_t/t)x^2/2}\sum_{m\ge1}\varepsilon_{s,t}(m)e^{-\pi mx/st},
\]
the exponential series with the coefficients of $\eta\,\chi^{(s,t)}_{1,t-1}$. The minimal model is fixed by the orders of the fibres, and $\charge$ enters only through the constant factor and the Gaussian. These modules are not those of Proposition~\ref{prop:statescharacters}. With three fibres the coefficients of the vector grow linearly (Example~\ref{ex:punctured237}(4)). The periodic function $\chi$ of Lawrence and Zagier \cite{LZ} for $\brieskorn(2,3,5)$ (Example~\ref{ex:threefibres}(2)) belongs to the density of the closed manifold. For $x>0$,
\[
\densX{\brieskorn(2,3,5)}(x)=2\cosh\frac{\pi x}{30}-\sum_{n\ge1}\chi(n)\,e^{-\pi nx/30}.
\]
\end{remark}

\subsection{Boundary conditions and the states on a circle}\label{sec:dbranes}

Over a closed base the action of a field is the integral of the $2$-form of a lift of the frame bundle, with its connection, to $\Vir$ \PI{2.7(3)}. If a real $1$-form $\varepsilon$ is added to the central part of the lifted connection, the $2$-form changes by $d\varepsilon$ and the integral does not change. Over a base with boundary the integral changes by the integral of $\varepsilon$ over the boundary, and therefore depends on the lift. A boundary condition gives a factor for each boundary circle, and the product of the factors cancels this change. This subsection has two boundary conditions.

In the first the factor is, formally, the trace of the parallel transport of the lifted connection in a unitary representation of $\Vir$. For the lifting gerbe of a loop group this is the D-brane of a representation of the centrally extended loop group \cite[Def.~5.3, Prop.~5.5]{Mickler2018}, and we use the same name. Definition~\ref{def:gerbemodule} defines the factor as a function of a complex variable. For $\charge>1$ the irreducible unitary Virasoro modules of lowest weight $h$ with $h-\charge/24\in\Z$ have D-branes (Proposition~\ref{prop:unitarymodules}). In the second the projective structure over the boundary has values in the orbit of a constant $\projconst$ that is not one of the $\projN{N}$, and the factor is the exponential of an integral over the boundary. It depends on a homotopy class of frames over the boundary, except for $\projconst\in\Z$ (Proposition~\ref{prop:orbitbranes}).

Formally, both factors are functions of the rotation angle of the connection over a boundary circle, and they are states on this circle. Proposition~\ref{prop:circlestates} describes the Hilbert space of these states. The proposition is proved. The canonical quantization that leads to this Hilbert space and the replacement of the Casimir by the one-loop Casimir are formal.

Let $Y=\piece{\base'}{(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc)}$ be a Seifert piece over a compact connected oriented surface $\base'$ with nonempty boundary \PI{A.55(1)}, and let $\frameQ$ be its frame bundle \PI{4.1, 4.6}. Sections~4.1 to~4.4 of Paper~I use that the base is closed only in integrals over the base \PI{\S4.5}. Its Section~2 has lifts over any manifold, and the proof of \PI{4.6(2)} extends them over cone points. The statements of Paper~I on frames, lifts, connections and reductions therefore hold over $\base'$. A field is a pair $(\conn,\proj)$ of a connection on $\frameQ$ and a fibrewise projective structure. A lift $(\liftQ,\liftconn)$ of $(\frameQ,\conn)$ to $\Vir$ and the projective structure $\proj$ determine a $2$-form $\trivform_{\liftconn}$ on $\base'$, whose integral over a closed surface is the action \PI{2.6(3), 2.7(3)}. The boundary $\partial\base'$ has the boundary orientation.

\begin{definition}[Modules of the gerbe and their D-branes; Mickler \cite{Mickler2018}]\label{def:gerbemodule}
A \emph{module of the gerbe} is a strongly continuous unitary representation $V\neq0$ of $\Vir$ on a Hilbert space in which $t\in\R$ acts by $e^{it}$. The rotations $(\rot_u,0)$ form a one-parameter group in $\Vir$ \PI{3.5(2)}, and by Stone's theorem they act on $V$ by $e^{iu(L_0-\charge/24)}$ with a self-adjoint operator $L_0$. Suppose that $e^{i\Theta(L_0-\charge/24)}$ is of trace class for $\operatorname{Im}\Theta>0$, and let $\chi_V(\Theta)$ be its trace, the character of $V$. Let $(\conn,\proj)$ be a field for which the parallel transport $\hat\diffeo_\gamma\in\Vir$ of $\liftconn$ around each circle $\gamma$ of $\partial\base'$ is conjugate to an element $(\rot_{\Theta_\gamma},t_\gamma)$. The \emph{D-brane} of $V$ assigns to such a field the function
\[
\exp\Big(i\int_{\base'}\trivform_{\liftconn}\Big)\prod_\gamma e^{it_\gamma}\chi_V(z_\gamma),\qquad\operatorname{Im}z_\gamma>0,
\]
of one complex variable $z_\gamma$ for each circle $\gamma$, where the integral and the numbers $t_\gamma$ are those of the field. Formally, the weight of the field is the value at $z_\gamma=\Theta_\gamma$.
\end{definition}

The function does not depend on the lift. Two lifts of $\frameQ$ are isomorphic \PI{2.6(5)}, and an isomorphism replaces $\hat\diffeo_\gamma$ by a conjugate. If a real $1$-form $\varepsilon$ is added to the central part of $\liftconn$, then $\trivform_{\liftconn}$ changes by $d\varepsilon$ and $t_\gamma$ by $-\oint_\gamma\varepsilon$, and the two changes cancel, as in \cite[Prop.~5.5]{Mickler2018}. The number $t_\gamma$ is determined by the conjugacy class of $\hat\diffeo_\gamma$. For $\diffeo\in\Diff$ that commutes with $\rot_\Theta$, conjugation by $(\diffeo,t)$ changes the central part by $\Bc(\diffeo^{-1},\rot_\Theta)+\Bc(\diffeo^{-1}\circ\rot_\Theta,\diffeo)$, and both terms are zero by \PI{3.4}, since $\diffeo^{-1}\circ\rot_\Theta\circ\diffeo=\rot_\Theta$ and $\rot_\Theta'=1$.

The angle $\Theta_\gamma$ of the field is real. It is determined modulo $2\pi$, since the rotation number is invariant under conjugation, and $\chi_V$ has the period $2\pi$, since $\rot_{2\pi}$ is the identity. When $V$ has infinite dimension, the value at $z_\gamma=\Theta_\gamma$ is only formal, because a unitary operator on a Hilbert space of infinite dimension is not of trace class. A field whose parallel transport around a boundary circle is not conjugate to an element $(\rot_\Theta,t)$ has no weight.

The quotient of $\Vir$ by $2\pi\Z\subset\R$ is a central extension of $\Diff$ by $\mathrm U(1)=\R/2\pi\Z$. A module of the gerbe is a representation of this extension in which the class of $t\in\R$ acts by $e^{it}$. Such a representation gives a bundle gerbe module of the lifting gerbe of this extension \cite[(5.53)]{Mickler2018}.

\begin{proposition}[Unitary modules; Goodman--Wallach \cite{GoodmanWallach}, Toledano Laredo \cite{ToledanoLaredo}]\label{prop:unitarymodules}
Let $\charge>1$ and $h\ge0$, and let $L_{\charge,h}$ be the irreducible Virasoro module of central charge $\charge$ and lowest weight $h$, which is unitary \cite[\S6.1]{ToledanoLaredo}. The Hilbert space completion of $L_{\charge,h}$ is a module of the gerbe on which $e^{in\theta}\partial_\theta$ acts by $i\big(L_n-\frac\charge{24}\delta_{n,0}\big)$ if and only if $h-\frac\charge{24}\in\Z$.
\end{proposition}
\begin{proof}
By the bracket of \PI{3.5(1)} these operators are a representation of $\vir$ in which $\cgen$ acts by $i$. Let $\widetilde{\mathrm{Diff}}$ be the universal cover of $\Diff$ and $\widetilde{\mathrm{Vir}}_\charge$ the pullback of $\Vir$ to it. The representation integrates to a unitary representation of a smooth central extension of $\widetilde{\mathrm{Diff}}$ by $\mathrm U(1)$ whose Lie algebra cocycle is that of the module \cite[Thms.~5.2.1 and~6.1.1, Prop.~5.3.1]{ToledanoLaredo}. For every unitary lowest-weight module, the integration to a projective unitary representation of $\Diff$ is due to Goodman and Wallach \cite{GoodmanWallach}, as stated in \cite[\S6.1]{ToledanoLaredo}. Since $\widetilde{\mathrm{Diff}}$ is simply connected, a central extension is determined by its cocycle \cite[Cor.~7.15(i)]{Neeb}. This extension is therefore the quotient of $\widetilde{\mathrm{Vir}}_\charge$ by $2\pi\Z\subset\R$, and $\widetilde{\mathrm{Vir}}_\charge$ acts on the completion of $L_{\charge,h}$, with $t\in\R$ acting by $e^{it}$. The Lie algebra of vector fields on the circle is perfect, so this identification is unique and the derived representation of $\widetilde{\mathrm{Vir}}_\charge$ is the given one. The rotations $(\rot_u,0)$ form a one-parameter group in $\Vir$ \PI{3.5(2)}. The end point at $u=2\pi$ of its lift to $\widetilde{\mathrm{Vir}}_\charge$ generates the kernel of $\widetilde{\mathrm{Vir}}_\charge\to\Vir$, and it acts by $e^{2\pi i(h-\charge/24)}$. The representation descends to $\Vir$ if and only if this number is $1$.
\end{proof}

When $h-\frac\charge{24}\in\Z$, we also call $L_{\charge,h}$ a module of the gerbe. The eigenspace of $L_0$ in $L_{\charge,h}$ with the eigenvalue $h+n$ has at most as many dimensions as there are partitions of $n$. The operator $e^{i\Theta(L_0-\charge/24)}$ is therefore of trace class for $\operatorname{Im}\Theta>0$, and $L_{\charge,h}$ has a D-brane when $h-\charge/24\in\Z$. At $\charge=24$ these are the modules with integer $h\ge0$, and at $\charge=26$ those with $h=\frac1{12}+n$, $n\ge0$. The bracket of $\vir$ fixes the central charge, and a Virasoro module of another central charge is not a module of the gerbe. When $h-\frac\charge{24}$ is not an integer, $L_{\charge,h}$ is a representation of the pullback of $\Vir$ to the universal cover of $\Diff$, in which the rotation by $2\pi$ is not the identity.

\begin{proposition}[Orbits as boundary conditions]\label{prop:orbitbranes}
Let $\projconst$ be a constant projective structure that is not one of the $\projN{N}$, $N\ge1$, and consider the fields $(\conn,\proj)$ on $\frameQ$ for which $\proj$ has values in the orbit of $\projconst$ over $\partial\base'$. Let $r$ be a section of $\frameQ$ over $\partial\base'$ in whose frames $\proj$ is $\projconst$, let $\hat r$ be a section of a lift $\liftQ$ over $r$, and put
\[
W_{\projconst}(\conn,\proj)=\exp i\Big(\int_{\base'}\trivform_{\liftconn}-\oint_{\partial\base'}\big\langle(\projconst,1),\hat r^*\liftconn\big\rangle\Big).
\]
The pairing is that with the linear functional $\vfX+t\cgen\mapsto t+\pair{\projconst}{\vfX}$ on $\vir$ \PI{3.7(1)}. The \emph{boundary condition} of the orbit of $\projconst$ and of a homotopy class of $r$ restricts the fields to these and gives them the weight $W_{\projconst}$.
\begin{enumerate}
\item $W_{\projconst}$ does not depend on the lift $(\liftQ,\liftconn)$ and on $\hat r$, and it depends on $r$ only through the homotopy class of $r$ as a section of $\frameQ$ over $\partial\base'$. For a fixed class of $r$ it is invariant under $\Aut(\frameQ)$. It does not depend on $r$ if and only if $\projconst\in\Z$.
\item Among these fields, the stationary points of $W_{\projconst}$, for a fixed class of $r$, are the fields with $\curv_{\conn}=0$ and $\covd\proj=0$.
\item Let $\base'_0$ be the complement in $\base'$ of the interiors of disjoint closed discs $\seifD_j$ about the points of the pairs $(\seifa_j,\seifb_j)$, so that $Y$ is $\base'_0\times S^1$ over $\base'_0$ \PI{A.55(1)}. Let $r$ be homotopic to the section of $\frameQ$ given by the product frames of $\base'_0\times S^1$ over $\partial\base'$. At a stationary point
\[
W_{\projconst}=\exp\Big(2\pi i\,\projconst\sum_{j=1}^\nexc\frac{\seifb_j}{\seifa_j}\Big).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
Over each point of $\partial\base'$ the vertical vector fields that stabilize $\proj$ form a line, spanned by a field without zeros \PI{3.22(4)}. The line corresponds to the centralizer in $\sltwo$ of the holonomy of the oper of $\proj$ \PI{3.12(2)}. This holonomy depends smoothly on the point and is not $\pm I$ \PI{3.16(2), 3.22(2)}. The positive field in this line whose flow has period $2\pi$ therefore depends smoothly on the point. The frames in which this field is $\partial_\theta$ are a reduction of $\frameQ$ over $\partial\base'$ to the rotation group \PI{4.7, 4.8(1)}. In a frame of this reduction $\proj$ is invariant under rotations and therefore constant, and it is $\projconst$, since distinct constants lie in distinct orbits \PI{3.2(1)}. Conversely, in a frame in which $\proj$ is $\projconst$ the positive field is $\partial_\theta$. The sections $r$ are therefore the sections of this reduction.

(1) Two lifts of $\frameQ$ are isomorphic \PI{2.6(5)}. An isomorphism, or another choice of $\hat r$, changes the boundary integral by the integral of $dv$ for a function $v:\partial\base'\to\R$, which is zero. Two lifts of $\conn$ differ in the central part by a real $1$-form $\varepsilon$ on $\base'$, and $\int_{\base'}d\varepsilon-\oint_{\partial\base'}\varepsilon=0$. Every other section is $r\circ\rot_u$ with $u:\partial\base'\to\R/2\pi\Z$, and $\hat r\cdot(\rot_u,0)$ lies over it. Since the rotations fix $\projconst$, the boundary integral changes by $\projconst\oint_{\partial\base'}du\in2\pi\projconst\,\Z$ \PI{3.5(2), 4.9(3)}. The inclusion of the rotation group into $\Diff$ is a homotopy equivalence \PI{4.10(1)}, so $\oint du$ is zero on each circle when $r$ and $r\circ\rot_u$ are homotopic as sections of $\frameQ$. For $u$ with winding number $1$ on one circle and $0$ on the others, $W_{\projconst}$ is multiplied by $e^{-2\pi i\projconst}$. This proves the first and the third sentence of (1). For the second, the fibre length forms are a convex set \PI{4.8(2)}, so the reduction over $\partial\base'$ extends to a reduction of $\frameQ$ to the rotation group over $\base'$, and $r$ is a section of it over $\partial\base'$. An automorphism $\gauge$ of $\frameQ$ lifts to $\liftQ$, by the proof of \PI{2.8(2)}. The value of $W_{\projconst}$ at the field transformed by $\gauge$, with the section $\gauge\circ r$, is its value at the original field with $r$. By \PI{4.10(2)}, $\gauge$ is homotopic to a rotation $\rot_u$ of this reduction with $u:\base'\to\R/2\pi\Z$, so $\gauge\circ r$ is homotopic to $r\circ\rot_u$. Since $u$ is defined on all of $\base'$, $\oint_{\partial\base'}du=0$ by Stokes' theorem, and the value for the class of $r$ does not change.

(2) A variation of $\proj$ along the orbit over $\partial\base'$ is there an infinitesimal automorphism. It extends to $\base'$, and $W_{\projconst}$ is invariant under automorphisms by (1). It remains to vary $\conn$, and to vary $\proj$ with $\delta\proj=0$ over $\partial\base'$. By the computation of \PI{5.2(1)} in the reduction of the proof of (1), and by Stokes' theorem, the variation of $\int_{\base'}\trivform_{\liftconn}$ is
\[
\int_{\base'}\big(\pair{\delta\proj}{\curv_{\conn}}-\langle\covd\proj\wedge\delta\conn\rangle\big)+\oint_{\partial\base'}\pair{\projconst}{r^*\delta\conn},
\]
and the last term cancels against the variation of the boundary integral.

(3) At a stationary point $\proj$ is parallel, and $\base'$ is connected, so $\proj$ has values in the orbit of $\projconst$ over all of $\base'$. As over $\partial\base'$, the frames in which $\proj$ is $\projconst$ are a reduction $\rotP$ of $\frameQ$ to the rotation group. In these frames $\conn=\rotpart\,\partial_\theta$ with a real $1$-form $\rotpart$, since $\covd\proj=0$ and $\ker\coad_{\projconst}=\R\cdot1$ \PI{3.22(4)}. By \PI{4.10(2)} and the proof of \PI{4.10(3)}, an automorphism homotopic to the identity maps $\rotP$ to the standard reduction of $Y$, whose frames over $\base'_0$ are the product frames \PI{4.7(4)}. By (1) we may assume that $\rotP$ is the standard reduction and that $r$ is the section given by the product frames. Since $\curv_{\conn}=0$, $d\rotpart=0$. With the canonical lift of $\rotP$ this gives $\trivform_{\liftconn}=\projconst\,d\rotpart=0$ \PI{4.14(2)}, and $W_{\projconst}=\exp\big(-i\projconst\oint_{\partial\base'}\rotpart\big)$. By the proof of \PI{A.21} with $d\rotpart=0$, $\oint_{\partial\seifD_j}\rotpart=-2\pi\seifb_j/\seifa_j$ for the form $\rotpart$ of the product frames. By Stokes' theorem on $\base'_0$, $\oint_{\partial\base'}\rotpart=\sum_j\oint_{\partial\seifD_j}\rotpart$.
\end{proof}

The boundary integral in $W_{\projconst}$ is that of a Wilson line in the path integral over a coadjoint orbit. For a compact connected group, a loop in the stabilizer changes the action of the Wilson line by $2\pi$ times the pairing of the label of the orbit with the winding numbers of the loop, by Alekseev, Chekeres and Mnev \cite[(3.7)--(3.9)]{AlekseevChekeresMnev}. For the loop group of a compact, simply connected, simple group, Carey and Wang \cite[Thm.~3.5, Cor.~3.1]{CareyWang} obtain D-branes of the gerbe of a given level on the group from the Hamiltonian spaces of the loop group at this level that are prequantizable and have a proper moment map, in particular from the orbits of the dominant weights of this level.

Propositions~\ref{prop:unitarymodules} and~\ref{prop:orbitbranes} have the same integrality condition when $h>0$ and $\projconst=h-\charge/24$, the classical relation of Remark~\ref{rem:orbitsweights}. By the orbit method one expects, as in Remark~\ref{rem:orbitmethod}, that the D-brane of $L_{\charge,h}$ is a quantization of the boundary condition of this orbit. We do not prove this. For $h=0$ the constant is $\projN{1}$, which Proposition~\ref{prop:orbitbranes} excludes.

For example, let $\charge=24$ and $h=2$, so that $\projconst=1$, and let $Y$ be the piece over a disc with the one pair $(2,1)$. For the flat connections and the frames of Proposition~\ref{prop:orbitbranes}(3) the connection over $\partial\base'$ is $\rotpart\,\partial_\theta$ with a real $1$-form $\rotpart$ such that $\oint_{\partial\base'}\rotpart=-\pi$, by the proof of that proposition. The parallel transport is the rotation by $\Theta=\pi$ (Proposition~\ref{prop:reducedphase}(2)), and $W_1=e^{i\pi}=-1$. For the canonical lift the integral of the $2$-form and the number $t_\gamma$ are zero, and the D-brane of $L_{24,2}$ assigns to such a field the character
\[
\chi_2(z)=q\prod_{n\ge1}(1-q^n)^{-1},\qquad q=e^{iz},\quad\operatorname{Im}z>0.
\]
Its first term $q$ is $-1$ at $z=\Theta=\pi$, the value of $W_1$. The product does not converge there.

The vector $\psi_Y$ of the piece (Definition~\ref{def:piecevector}) has the Gaussian factor $\exp\big(2\pi i\,\hat\casimir\sum_j\seifb_j/\seifa_j\big)$ at the label $x$, with $\hat\casimir=\khat x^2/4$ the one-loop Casimir. The weight in Proposition~\ref{prop:orbitbranes}(3) is this factor with the constant $\projconst=\kbare x^2/4$ in place of $\hat\casimir$. The replacement of $\kbare$ by $\khat$ is the one-loop rule of Remark~\ref{rem:oneloop}, which is formal. In the example $\kbare=4$ and $\khat=2$. The orbit of $\projconst=1$ has the label $x=1$, where $\hat\casimir=\frac12$ and the Gaussian factor is $e^{i\pi/2}=i$.

\emph{The states on a circle.} Let $\charge\neq0$, and let $\gamma$ be a circle of $\partial\base'$ with the boundary orientation. On the cover $\Theta\in\R$ the symplectic form of the rotation stratum is $d\Theta\wedge d\casimir$ (Proposition~\ref{prop:reducedphase}(2)). Formally, its canonical quantization is the space $L^2(\R,d\Theta/2\pi)$, in which $\Theta$ acts by multiplication, $\casimir$ by $-i\frac d{d\Theta}$, and the winding $\Theta\mapsto\Theta+2\pi n$ by $f(\Theta)\mapsto f(\Theta+2\pi n)$, in agreement with Remark~\ref{rem:fixedfibration}. The sign of $-i\frac d{d\Theta}$ is chosen so that the function $e^{i\Theta\projconst}$ has the eigenvalue $\projconst$. The other choice replaces $\Theta$ by $-\Theta$. The orbits of the $\projN{N}$ and the orbits without a constant are left out.

The factors of $\gamma$ in the two boundary conditions are functions of $\Theta$. Let the connection over $\gamma$ be, in the frames of $r$, the representative $-\frac\Theta{\ell_\gamma}\partial_\theta\,ds$ of Proposition~\ref{prop:reducedphase}(2), with $s\in\R/\ell_\gamma\Z$ the coordinate of $\gamma$, and let the central part of the lift be zero. The factor in $W_{\projconst}$ is $e^{i\Theta\projconst}$, a generalized eigenfunction of $\casimir$ with the eigenvalue $\projconst$. For $\charge>1$ and $h-\frac\charge{24}\in\Z$ the factor in the D-brane of $L_{\charge,h}$ is the character $\chi_h(\Theta)$ of Remark~\ref{rem:perretquant}(2). It is defined for $\operatorname{Im}\Theta>0$, and it is a series of the generalized eigenfunctions $e^{i\Theta(h-\charge/24+n)}$, $n\ge0$, with the dimensions of the levels of $L_{\charge,h}$ as coefficients. Neither function gives an element of $L^2(\R,d\Theta/2\pi)$, since $|e^{i\Theta\projconst}|=1$ at real $\Theta$ and $|\chi_h|$ has the period $2\pi$ on horizontal lines. For loop groups the characters, as functions of the holonomy, give states on the boundary circle in the same way \cite[(5.11)]{Mickler2018}.

The conditions $\projconst\in\Z$ and $h-\frac\charge{24}\in\Z$ say that these are functions of the angle $\Theta$ modulo $2\pi$. A module $L_{\charge,h}$ of the gerbe exists only under this condition. In Proposition~\ref{prop:orbitbranes} the homotopy class of $r$ is the choice of a real number $\Theta$ for the given rotation, and under the condition the choice does not matter. The theory on a fixed fibration has $\Theta\in\R$ (Remark~\ref{rem:fixedfibration}), and there $e^{i\Theta\projconst}$ and $\chi_h(\Theta)$ are formally states without this condition.

The one-loop rule of Remark~\ref{rem:oneloop} replaces $\casimir$ by $\hat\casimir=\khat x^2/4$. The state of the orbit with the label $x$ is then $e^{i\Theta\khat x^2/4}$, in place of $e^{i\Theta\kbare x^2/4}$. For $0<\charge<12$ and $x\neq0$ the two eigenvalues have opposite signs.

\begin{proposition}[States on a circle]\label{prop:circlestates}
Let $\charge\neq12$, and let $\hilbcirc$ be the Hilbert space of the square-integrable functions on $\partial\quadI$ for the measure $|\khat|\,|dx|$. Then
\[
(\isoV\psi)(\Theta)=|\khat|\int_{\partial\quadI}\psi(x)\Big(\frac{|x|}2\Big)^{1/2}e^{i\Theta\khat x^2/4}\,|dx|
\]
defines a unitary isomorphism $\isoV:\hilbcirc\to L^2(\R,d\Theta/2\pi)$, where the integral is the limit in $L^2$ of the integrals over $|x|\le R$ as $R\to\infty$.
\begin{enumerate}
\item $\isoV$ maps the multiplication by $\hat\casimir$ to $-i\frac d{d\Theta}$ and the multiplication by the degree operator $\cO_{-1}$ to $e^{-i\pi/4}$ times the translation $f(\Theta)\mapsto f(\Theta+2\pi)$.
\item The Hilbert space $\hilb$ of the torus is the subspace of the functions that are zero on the half-axis $\hat\casimir\le0$, and $\isoV$ maps it onto the spectral subspace of $-i\frac d{d\Theta}$ for the interval $(0,\infty)$.
\end{enumerate}
\end{proposition}
\begin{proof}
The function $\hat\casimir(x)=\khat x^2/4$ maps $\partial\quadI$ bijectively onto $\R$, with $|d\hat\casimir|=|\khat|\frac{|x|}2|dx|$ on both half-axes. With $g(\hat\casimir)=(2/|x|)^{1/2}\psi(x)$ this gives $\int_\R|g|^2d\hat\casimir=|\khat|\int_{\partial\quadI}|\psi|^2|dx|$ and $(\isoV\psi)(\Theta)=\int_\R g(\hat\casimir)e^{i\Theta\hat\casimir}d\hat\casimir$. Plancherel's theorem gives the first statement. (1) follows from $\cO_{-1}=e^{2\pi i\hat\casimir}e^{-i\pi/4}$ (Proposition~\ref{prop:degreeop}(1)), and (2) from Definition~\ref{def:hilbertspace}.
\end{proof}

The measure $|\khat|\,|dx|$ is that of the spectral trace. The vertical torus $\vtorus_\gamma$ over $\gamma$ is a boundary torus of $Y$, and $\hilb$ is its Hilbert space. The spaces $\hilbcirc$ and $\hilb$ are different. The first comes from the phase space of the circle $\gamma$ and contains functions on both half-axes. The second is its part on the half-axis with $\hat\casimir>0$, on which $\rhocont(\modS)$ is defined. By (1) the operator $\rhocont(\modT)$ is, on $\hilb$, $e^{-i\pi/4}$ times the winding of the circle.

The sign of $\Theta$ in $\isoV$ is that of the factors of the boundary conditions. Let $\partial\base'$ be the one circle $\gamma$, and let $\proj$ be the constant $\projconst$ in the frames of a reduction of $\frameQ$ to the rotation group that are homotopic over $\gamma$ to the product frames, as in Proposition~\ref{prop:orbitbranes}(3). In these frames let $\conn=\rotpart\,\partial_\theta+\conn^\perp$, where $\rotpart$ is a real $1$-form on $\base'$ and $\conn^\perp$ has average zero over $\theta$. Let $\conn^\perp$ be zero over $\gamma$, and let $\Theta$ be the real number with $\oint_\gamma\rotpart=-\Theta$. For the canonical lift the integral of the $2$-form is
\[
\projconst\Big(2\pi\sum_j\frac{\seifb_j}{\seifa_j}-\Theta\Big)+\frac12\int_{\base'}\Kir_{\projconst}(\conn^\perp\wedge\conn^\perp),
\]
by \PI{4.14(2), A.21} and Stokes' theorem as in the proof of Proposition~\ref{prop:orbitbranes}(3), with $\Kir_{\projconst}$ the Kirillov form \PI{3.7(3)}, which is zero when one of its arguments is $\partial_\theta$. The second term does not contain $\Theta$. The path integral over the fields with the angle $\Theta$ and the constant $\projconst$ therefore has the factor $e^{-i\Theta\projconst}$. With $\hat\casimir$ in place of $\projconst$ this is, formally, the exponential in the integral for $(\isoV\psi_Y)(-\Theta)$.

No vector $\psi_Y$ of a piece, as a function on both half-axes, lies in $\hilbcirc$, since its absolute value on the imaginary half-axis is a periodic function that is not identically zero (Definition~\ref{def:piecevector}). For $\khat>0$ the restriction of $\psi_Y$ to the real half-axis can lie in $\hilb$ (Remark~\ref{rem:hilbertvectors}). The spectral trace of the gluing law (Theorem~\ref{thm:gluing}) is not the inner product of $\hilbcirc$. It pairs the vectors without a complex conjugation, and its integrals are finite parts and limits.

\subsection{The Hilbert space of the torus and Virasoro modules}\label{sec:torusvirasoro}

For $\charge>1$ and $\charge\neq12$ the Hilbert space $\hilb$ of the torus is unitarily isomorphic to a space of superpositions of characters of unitary Virasoro modules, and the isomorphism maps $\rhocont(\modT)$ to a constant of modulus $1$ times the translation of the characters (Theorem~\ref{thm:torusvirasoro}). The inner product on the superpositions contains the Dedekind function $\eta$ as a factor. This factor is a choice, and it decides which module corresponds to a label. No nonzero bounded operator from $\hilb$ to this space intertwines $\rhocont(\modT)$ and $\rhocont(\modS)$ with the substitutions $\sigma\mapsto\sigma+1$ and $\sigma\mapsto-1/\sigma$, even after multiplication by constants of modulus $1$ (Theorem~\ref{thm:nointertwiner}). The same holds for a second space of superpositions, on which $\sigma\mapsto-1/\sigma$ is defined (Proposition~\ref{prop:evenspace}).

Let $\operatorname{Im}\sigma>0$, and let $\chi_h(\sigma)=\operatorname{tr}e^{2\pi i\sigma(L_0-\charge/24)}$ be the character of $L_{\charge,h}$, the function of Remark~\ref{rem:perretquant}(2) at $\Theta=2\pi\sigma$. For $\charge>1$ and $h>0$ the Verma module of lowest weight $h$ is irreducible, by the determinant formula of Kac \cite[Ch.~IV, \S\S4, 5]{WassermannNotes}. It is therefore $L_{\charge,h}$, and
\begin{equation}\label{eq:vermacharacter}
\eta(\sigma)\,\chi_h(\sigma)=e^{2\pi i\sigma(h-(\charge-1)/24)}.
\end{equation}

\begin{definition}[Superpositions of characters]\label{def:hilbvir}
Let $\hilbvir$ be the Hilbert space of the functions
\[
\Psi(\sigma)=\eta(\sigma)^{-1}\int_0^\infty g(E)\,e^{2\pi i\sigma E}\,dE,\qquad g\in L^2\big((0,\infty),dE\big),
\]
on the upper half-plane, with the inner product of the functions $g$.
\end{definition}

The function $\Psi$ determines $g$ by Fourier inversion. By Plancherel's theorem in $\operatorname{Re}\sigma$,
\begin{equation}\label{eq:hardynorm}
\lVert\Psi\rVert^2=\sup_{\sigma_2>0}\int_\R|\eta\,\Psi|^2(\sigma_1+i\sigma_2)\,d\sigma_1,
\end{equation}
and by the theorem of Paley and Wiener $\hilbvir$ consists of all holomorphic functions $\Psi$ on the upper half-plane for which the right side is finite. For $\charge>1$, by~\eqref{eq:vermacharacter} with $E=h-(\charge-1)/24$, the elements of $\hilbvir$ are the superpositions $\int g\,\chi_h\,dh$ over $h>(\charge-1)/24$ with $\int|g|^2dh$ finite. In this sense the characters are orthogonal, with $\langle\chi_h,\chi_{h'}\rangle=\delta(h-h')$. The space $\hilbvir$ does not depend on $\charge$. The central charge enters in the relation between $E$ and $h$.

\begin{theorem}[The Hilbert space of the torus and Virasoro modules]\label{thm:torusvirasoro}
Let $\charge>1$ and $\charge\neq12$. For $\ell>0$ let
\[
h_\ell=\frac{|\khat|\,\ell^2}4+\frac{\charge-1}{24},
\]
where $\ell$ is the label of $\hilb$ (Definition~\ref{def:hilbertspace}) and $|\khat|\ell^2/4$ is the value of the one-loop Casimir $\hat\casimir$ at $\ell$. The Virasoro Verma module of central charge $\charge$ and lowest weight $h_\ell$ is irreducible and unitary, and
\[
(\isoU\psi)(\sigma)=|\khat|\int_0^\infty\psi(\ell)\Big(\frac\ell2\Big)^{1/2}\chi_{h_\ell}(\sigma)\,d\ell
\]
defines a unitary isomorphism $\isoU:\hilb\to\hilbvir$. For $\psi\in\hilb$,
\[
\big(\isoU\rhocont(\modT)\psi\big)(\sigma)=e^{-i\pi/6}\,(\isoU\psi)(\sigma+1).
\]
\end{theorem}
\begin{proof}
Since $\charge>1$ and $h_\ell>0$, the Verma module is $L_{\charge,h_\ell}$. Put $E=|\khat|\ell^2/4$ and $g(E)=(2/\ell)^{1/2}\psi(\ell)$. Then $dE=|\khat|\frac\ell2\,d\ell$, so $|g|^2dE=|\khat|\,|\psi|^2d\ell$ and $g\,dE=|\khat|\,\psi\,(\ell/2)^{1/2}d\ell$. By~\eqref{eq:vermacharacter}, $\isoU\psi=\eta^{-1}\int_0^\infty g(E)e^{2\pi i\sigma E}dE$, and $\psi\mapsto g$ is a unitary map from $\hilb$ onto $L^2\big((0,\infty),dE\big)$. This is the first statement. The translation $\sigma\mapsto\sigma+1$ multiplies $\chi_{h_\ell}$ by $e^{2\pi i(h_\ell-\charge/24)}=e^{2\pi i(E-1/24)}$, and $\rhocont(\modT)$ is the multiplication by $e^{2\pi i(E-1/8)}$ (Proposition~\ref{prop:mcgrep}).
\end{proof}

We say that the module $L_{\charge,h_\ell}$ corresponds to the label $\ell$. The kernel of $\isoU$ at $\ell$, for the measure $|\khat|\,d\ell$ of $\hilb$, is $(\ell/2)^{1/2}$ times the character of this module. The character is not itself in $\hilbvir$, since $|\eta\chi_{h_\ell}|^2$ is not integrable over horizontal lines.

For example, let $\charge=24$, so that $\khat=2$ and $h_\ell=\frac{23}{24}+\frac{\ell^2}2$. The modules $L_{24,h}$ of the gerbe are those with integer $h\ge0$. For $h\ge1$ the module corresponds to the label $\ell=(2h-\frac{23}{12})^{1/2}$, and the vacuum module, with $h=0$, corresponds to no label of $\hilb$. For $h=2$ the label is $\ell=(\frac{25}{12})^{1/2}$, while the orbit of $\projconst=h-\frac\charge{24}=1$ has the label $x=1$.

For $\charge>12$ the module of Theorem~\ref{thm:torusvirasoro} and the one that the classical relation of Remark~\ref{rem:orbitsweights} assigns to the orbit with the label $\ell$ are different at every label. The orbit is then the hyperbolic orbit of $\projconst=\kbare\ell^2/4$, and the classical relation gives $h=h_\ell+\frac{\ell^2}2+\frac1{24}$. For $1<\charge<12$ and $\ell$ not an integer, the orbit with the label $\ell$ is the elliptic orbit of $\projconst=-\kbare\ell^2/4$, and the classical relation gives $h=h_\ell-\frac{\ell^2}2+\frac1{24}$, which is $h_\ell$ only for $\ell^2=\frac1{12}$. The classical lowest weight is then $h=\frac\charge{24}(1-\ell^2)$. For $\ell>1$ it is negative, and there is no unitary module of this lowest weight. For $\charge<0$ there is no unitary lowest-weight module of central charge $\charge$ \cite[(6.1.4)]{ToledanoLaredo}.

For $\charge>1$ this section has three relations between a lowest weight of the Virasoro algebra of central charge $\charge$ and a constant. In the first the state $e^{i\Theta\projconst}$ of the orbit is the first term of the series $\chi_h$ (Section~\ref{sec:dbranes}). In the second the substitution $\Theta\mapsto\Theta+2\pi$ multiplies $\chi_h$ and the state $e^{i\Theta\hat\casimir}$ by the same number.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{lll}
relation & state of $L_{\charge,h}$ & status\\\hline
$h-\charge/24=\projconst$ & $\chi_h$, a series of exponentials & classical (Remark~\ref{rem:orbitsweights})\\
$h-\charge/24\in\hat\casimir+\Z$ & $\chi_h$, with $\hat\casimir$ in place of $\casimir$ & formal (Remark~\ref{rem:perretquant}(2))\\
$h-(\charge-1)/24=\hat\casimir$ & $\eta\chi_h$, one exponential for $h>0$ & Theorem~\ref{thm:torusvirasoro}, with the choice of $\eta$
\end{tabular}
\end{center}

\emph{The choice of $\eta$.} The factor $\eta$ in Definition~\ref{def:hilbvir} is a choice. The inner product of $\hilbvir$ is that of the states on a circle. Let $\Theta=2\pi\sigma$. For $\psi\in\hilb$, extended by zero to the other half-axis, the function $\eta\cdot\isoU\psi$ has the boundary value $\isoV\psi$, as a limit in $L^2(\R,d\Theta/2\pi)$ for $\operatorname{Im}\sigma\downarrow0$. In this comparison a character $\chi_h$ has the state $\eta\chi_h$, and not the state $\chi_h$ that the D-brane of $L_{\charge,h}$ gives.

The choice decides which module corresponds to a label. Let $\charge>1$ and $a\ge0$, use the lowest weight $\hat\casimir+a$ in place of $h_\ell$, and replace $\eta$ by $e^{2\pi i\sigma((\charge-1)/24-a)}\eta$ in Definition~\ref{def:hilbvir}. The formula for $\isoU$ again defines a unitary map onto the new space, and it maps $\rhocont(\modT)$ to $e^{2\pi i(\charge/24-1/8-a)}$ times the translation $\sigma\mapsto\sigma+1$. The comparison with the states on a circle holds for every $a$, with the new factor in place of $\eta$, and it does not determine $a$. Theorem~\ref{thm:torusvirasoro} has $a=(\charge-1)/24$. For this value the factor is $\eta$, which does not depend on $\charge$ and has a known transformation under $\sigma\mapsto\sigma+1$ and $\sigma\mapsto-1/\sigma$. We do not derive it from the path integral (Section~\ref{sec:open}, item 11).

\emph{The labels of the modules of the gerbe.} By~\eqref{eq:vermacharacter}, $\eta\chi_h$ is for $\charge>1$ and $h>0$ the exponential $e^{i\Theta\hat\casimir}$ with $\Theta=2\pi\sigma$ and $\hat\casimir=h-(\charge-1)/24$. Its label is on the half-axis of $\hilb$ for $h>(\charge-1)/24$, on the other half-axis for $h<(\charge-1)/24$, and it is $x=0$ for $h=(\charge-1)/24$. For $\charge>1$ the determinant formula of Kac \cite[Ch.~IV, \S\S4, 5]{WassermannNotes} shows that the vacuum module $L_{\charge,0}$ is the quotient of the Verma module of lowest weight $0$ by that of lowest weight $1$. Therefore $\eta\chi_0$ is the difference of two exponentials, with $\hat\casimir=-(\charge-1)/24$ and $\hat\casimir=1-(\charge-1)/24$. If $L_{\charge,h}$ with $h>0$ is a module of the gerbe, the degree operator $\cO_{-1}$ has the value $e^{-i\pi/6}$ at the label of $\eta\chi_h$. This label is on the other half-axis exactly for $\charge>24$ and $h\le\frac\charge{24}-1$, and otherwise it is on the half-axis of $\hilb$. The label of $\eta\chi_h$ can be an exceptional point, on the half-axis of $\hilb$ or on the other one. For $h=\frac{11}{24}$ it is $x=i$ both at $\charge=35$, where $\hilb$ consists of functions on the real half-axis, and at $\charge=11$, where $\hilb$ consists of functions on the imaginary half-axis. For $1<\charge<12$ the vacuum $|0\rangle$ of Proposition~\ref{prop:vacuum} has the label $-1/\khat$. By Theorem~\ref{thm:torusvirasoro} this label corresponds to the module of lowest weight $\frac1{4|\khat|}+\frac{\charge-1}{24}$, and not to the vacuum module.

\emph{The substitution $\sigma\mapsto-1/\sigma$.} On $\hilbvir$ the substitution $\sigma\mapsto\sigma+1$ defines a unitary operator. The substitution $\sigma\mapsto-1/\sigma$ does not map $\hilbvir$ to itself. For $\eta(\sigma)\Psi(\sigma)=(\sigma+i)^{-1}$, which has $g(E)=-2\pi i\,e^{-2\pi E}$, the absolute value of $\eta(\sigma)\Psi(-1/\sigma)=(-i\sigma)^{-1/2}(i-1/\sigma)^{-1}$ is asymptotic to $|\sigma|^{-1/2}$ for large $\sigma$, and its square is not integrable over horizontal lines.

\begin{theorem}[No operator intertwines both $\modT$ and $\modS$]\label{thm:nointertwiner}
Let $\charge\neq12$, and let $A:\hilb\to\hilbvir$ be a bounded operator with
\[
(A\,\rhocont(\modT)\psi)(\sigma)=\zeta_1\,(A\psi)(\sigma+1),\qquad(A\,\rhocont(\modS)\psi)(\sigma)=\zeta_2\,(A\psi)(-1/\sigma)
\]
for all $\psi\in\hilb$, with complex numbers $\zeta_1,\zeta_2$ of modulus $1$. Then $A=0$.
\end{theorem}
\begin{proof}
We identify $\hilb$ with the odd functions of $y$ in $L^2(\R)$, where $y=\ell(|\khat|/2)^{1/2}$ for $\ell>0$ (Proposition~\ref{prop:mcgrep}). This multiplies the norm by a constant, and $\lVert A\rVert$ is the norm of $A$ for the norm of $L^2(\R)$ on the odd functions and the norm of $\hilbvir$. For $\sigma=\sigma_1+i\sigma_2$ in the upper half-plane $\mathbb H$ let $o_\sigma(y)=\sigma_2^{3/4}\,y\,e^{i\pi\sigma y^2}$. By the Gaussian integral, $\rhocont(\modT)o_\sigma$ and $\rhocont(\modS)o_\sigma$ are $o_{\sigma+1}$ and $o_{-1/\sigma}$ times numbers of modulus $1$. Let $d\mu=d\sigma_1\,d\sigma_2/\sigma_2^2$. In the variable $s=y^2$, Plancherel's theorem in $\sigma_1$ gives for every odd $f\in L^2(\R)$
\begin{equation}\label{eq:oddcoherent}
\int_{\mathbb H}|\langle o_\sigma,f\rangle|^2d\mu(\sigma)=2\int_0^\infty|f(\sqrt s)|^2\int_0^\infty \sigma_2^{-1/2}e^{-2\pi\sigma_2s}\,d\sigma_2\,ds=\sqrt2\,\lVert f\rVert^2.
\end{equation}

For $\sigma,\sigma'\in\mathbb H$ let
\[
G(\sigma',\sigma)=(\operatorname{Im}\sigma')^{1/4}\,\big|\eta\cdot A\,o_\sigma\big|(-\bar\sigma').
\]
The function $(\operatorname{Im}\sigma)^{1/4}|\eta(\sigma)|$ is invariant under $\mathrm{PSL}(2,\Z)$, and the reflection $\sigma'\mapsto-\bar\sigma'$ exchanges $\sigma'\mapsto\sigma'+1$ with its inverse and commutes with $\sigma'\mapsto-1/\sigma'$. With the transformation of $o_\sigma$ and the two conditions on $A$ this gives $G(U\sigma',U\sigma)=G(\sigma',\sigma)$ for $U=\modT$ and $U=\modS$, and hence for every $U\in\mathrm{PSL}(2,\Z)$. Let $\mathcal D$ be the standard fundamental domain, on which $\operatorname{Im}\sigma\ge\frac{\sqrt3}2$ and whose area is $\mu(\mathcal D)=\frac\pi3$. The function $G$ is nonnegative. It is continuous, since $\sigma\mapsto o_\sigma$ is continuous into $L^2(\R)$ and $\sigma'\mapsto e^{2\pi i\sigma'E}$ into $L^2\big((0,\infty),dE\big)$. By Tonelli's theorem and the invariance,
\begin{equation}\label{eq:unfold}
\int_{\sigma'\in\mathcal D}\int_{\sigma\in\mathbb H}G^2\,d\mu(\sigma)\,d\mu(\sigma')=\int_{\sigma\in\mathcal D}\int_{\sigma'\in\mathbb H}G^2\,d\mu(\sigma')\,d\mu(\sigma).
\end{equation}

The left side is finite. For $\Psi=\eta^{-1}\int_0^\infty g(E)e^{2\pi i\sigma E}dE$ in $\hilbvir$ the inequality of Cauchy and Schwarz gives $|\eta\Psi|^2(\sigma')\le\lVert\Psi\rVert^2/(4\pi\operatorname{Im}\sigma')$. For fixed $\sigma'$ the map $\psi\mapsto(\eta\cdot A\psi)(-\bar\sigma')$ is therefore a bounded linear functional on $\hilb$, with the square of its norm at most $\lVert A\rVert^2/(4\pi\operatorname{Im}\sigma')$. By~\eqref{eq:oddcoherent} the inner integral is at most $\sqrt2\,\lVert A\rVert^2/\big(4\pi(\operatorname{Im}\sigma')^{1/2}\big)$, which is bounded on $\mathcal D$.

The inner integral on the right is $0$ or infinite. For fixed $\sigma$ write $A\,o_\sigma=\eta^{-1}\int_0^\infty g(E)e^{2\pi i\sigma'E}dE$. By Plancherel's theorem in $\operatorname{Re}\sigma'$,
\[
\int_{\mathbb H}G^2\,d\mu(\sigma')=\int_0^\infty|g(E)|^2\int_0^\infty\sigma_2'^{-3/2}e^{-4\pi\sigma_2'E}\,d\sigma_2'\,dE,\qquad\sigma_2'=\operatorname{Im}\sigma',
\]
and the integral over $\sigma_2'$ diverges at $0$ for every $E$. Since the right side of~\eqref{eq:unfold} is finite, $A\,o_\sigma=0$ for almost every $\sigma\in\mathcal D$. By the invariance of $G$ this holds for almost every $\sigma\in\mathbb H$, and by continuity for every $\sigma\in\mathbb H$. The functions $o_\sigma$ span a dense subspace of the odd functions (proof of Proposition~\ref{prop:mcgrep}), and $A=0$.
\end{proof}

The substitution $\sigma\mapsto-1/\sigma$ is defined on another space of superpositions. Yu \cite[Thm.~5.1]{YuRigidity} identified the operators of $\modT$ and $\modS$ on the Virasoro characters, after multiplication by constants of modulus $1$, with those of the Weil representation on the even functions, and deduced from a theorem of Cowling and Steger \cite[Prop.~2.5(ii)]{CowlingSteger} that every bounded operator that commutes with both is a scalar.

\begin{proposition}[The space on which $\modS$ acts]\label{prop:evenspace}
Let $\charge\neq12$, and let $\hilbeven$ be the Hilbert space of the functions $\eta(\sigma)^{-1}\int_0^\infty f(y)e^{i\pi\sigma y^2}dy$ with $f\in L^2\big((0,\infty),dy\big)$, with the norm of $f$.
\begin{enumerate}
\item The substitutions $\sigma\mapsto\sigma+1$ and $\sigma\mapsto-1/\sigma$ define unitary operators on $\hilbeven$. They generate the representation $v_\eta^{-1}\otimes\omega_{\mathrm{even}}$, where $\omega_{\mathrm{even}}$ is the restriction of the Weil representation $\omega$ of Proposition~\ref{prop:mcgrep} to the even functions.
\item Let $A:\hilb\to\hilbeven$ be a bounded operator that satisfies the two conditions of Theorem~\ref{thm:nointertwiner}. Then $A=0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Extend $f$ to an even function on $\R$. By the Gaussian integral and $\eta(-1/\sigma)=(-i\sigma)^{1/2}\eta(\sigma)$, the substitution $\sigma\mapsto-1/\sigma$ replaces $f$ by its Fourier transform, and $\sigma\mapsto\sigma+1$ multiplies $f$ by $e^{i\pi y^2-i\pi/12}$. With the values of $v_\eta$ in the proof of Proposition~\ref{prop:mcgrep} these are the operators of the lifts $\tilde\modT$ and $\tilde\modS$ of that proof in the representation $v_\eta^{-1}\otimes\omega_{\mathrm{even}}$.

(2) We identify $\hilb$ with the odd functions in $L^2(\R)$ as in the proof of Theorem~\ref{thm:nointertwiner}, and $\hilbeven$ with the even functions in $L^2(\R)$ by the extension of $f$ to an even function. These identifications multiply the norms by constants. Let $\lVert A\rVert$ be the norm of $A$ as an operator between these subspaces of $L^2(\R)$. For $\sigma=\sigma_1+i\sigma_2$ in $\mathbb H$ let $e_\sigma(y)=\sigma_2^{1/4}e^{i\pi\sigma y^2}$, so that $\lVert e_\sigma\rVert^2=1/\sqrt2$. The two operators of (1) are the multiplication by $e^{i\pi y^2-i\pi/12}$ and the Fourier transform. They map $e_\sigma$ to $e_{\sigma+1}$ and $e_{-1/\sigma}$ times numbers of modulus $1$. With $o_\sigma$, $\mu$ and $\mathcal D$ as in the proof of Theorem~\ref{thm:nointertwiner}, let
\[
G(\sigma',\sigma)=\big|\langle e_{\sigma'},A\,o_\sigma\rangle\big|,\qquad\sigma,\sigma'\in\mathbb H.
\]
This function is continuous, and the two conditions on $A$ give $G(U\sigma',U\sigma)=G(\sigma',\sigma)$ for every $U\in\mathrm{PSL}(2,\Z)$. By Tonelli's theorem and this invariance, equation~\eqref{eq:unfold} holds for this function $G$.

Let $A^*$ be the adjoint of $A$. By~\eqref{eq:oddcoherent} the inner integral on the left side is $\sqrt2\,\lVert A^*e_{\sigma'}\rVert^2\le\lVert A\rVert^2$, and the left side is at most $\frac\pi3\lVert A\rVert^2$. For the right side fix $\sigma$, and let $f=A\,o_\sigma$ and $\sigma_2'=\operatorname{Im}\sigma'$. For fixed $\sigma_2'$ the function $s^{-1/2}f(\sqrt s)\,e^{-\pi\sigma_2's}$ of $s=y^2$ is integrable on $(0,\infty)$. Plancherel's theorem in $\operatorname{Re}\sigma'$ holds for integrable functions, with both sides finite or both infinite, and it gives
\[
\int_{\mathbb H}G^2\,d\mu(\sigma')=2\int_0^\infty\frac{|f(\sqrt s)|^2}s\int_0^\infty\sigma_2'^{-3/2}e^{-2\pi\sigma_2's}\,d\sigma_2'\,ds,
\]
and the integral over $\sigma_2'$ diverges at $0$ for every $s>0$. The inner integral on the right side of~\eqref{eq:unfold} is therefore infinite unless $A\,o_\sigma=0$. Hence $A\,o_\sigma=0$ for almost every $\sigma\in\mathcal D$, and by the two conditions on $A$ for almost every $\sigma\in\mathbb H$. By continuity this holds for every $\sigma\in\mathbb H$. The functions $o_\sigma$ span a dense subspace of the odd functions (proof of Proposition~\ref{prop:mcgrep}), and $A=0$.
\end{proof}

For $\charge>1$ the functions in $\hilbeven$ are superpositions of the characters $\chi_h$ with $h=\frac{y^2}2+\frac{\charge-1}{24}$.

%% file: paper2/s7_elliptic.tex
\section{The elliptic sector and SU(2)}\label{sec:elliptic}

At $\charge=12-6K$ and at $\charge=12+6K$ the elliptic part of $\Zcan$ of a Seifert fibred homology sphere $\seif$, oriented as a link, is $\sqrt2$ times the $\mathrm{SU}(2)$ invariant at level $K-2$, of $-\seif$ and of $\seif$ respectively. At every rational $\charge\neq12$ it is $\Zcan(S^3)$ times the normalized invariant of $-\seif$ at $e^{-2\pi i/\khat}$. For other fibrations with pairwise coprime orders the comparison can have more terms.

Let the orders $\seifa_j$ be pairwise coprime and let $\eulernumber(\seif)\neq0$. At $\charge=12-6K$ the $\mathrm{SU}(2)$ invariant of $-\seif$ and a wall term that $\Zcan$ does not contain add to a sum over $m$ modulo $\eulernumber(\seif)\seifL$ of multiples of shifted elliptic sectors, in which the term $m=0$ is, at an admissible level, a multiple of the elliptic sector of $\Zcan$ (Proposition~\ref{prop:compactseifert}). For Seifert homology spheres the sum has one term and the wall term is zero, and the comparison with the elliptic part of $\Zcan(\seif)$ holds at every rational $\charge\neq12$, by the results of Lawrence and Zagier and of Andersen, Han, Li, Mistegård, Sauzin and Sun. Rational homology spheres with pairwise coprime orders reduce to homology spheres at a rescaled level. Section~\ref{sec:exceptional} treats the exceptional part of $\Zcan(\seif)$.

\subsection{The compact levels}\label{sec:normalization}

In this section $\seif$ is a closed Seifert fibration over an orientable base of genus $\genus$, with the pairs $(\seifa_j,\seifb_j)$, with $\eulernumber(\seif)\neq0$ and $\seifL=\prod_j\seifa_j$, as in Section~\ref{sec:Z}. The letter $\nexc$ is the number of pairs in $d_\seif=\nexc+2\genus-2$ and in $d_\seif-1$, in powers of $2$ and of $-1$, in $\{\pm1\}^\nexc$, in the condition $\nexc\ge3$, in lists of orders and in Proposition~\ref{prop:wallgenus}. Elsewhere in this section $n$ is a weight or a summation index. The compact level of an integer $K\ge3$ is the central charge $\charge=12-6K$ (Definition~\ref{def:ksu}).

At the compact levels the bare and the one-loop level are minus those of $\mathrm{SU}(2)$ Chern--Simons theory at level $\ksu$ (Definition~\ref{def:ksu}). The labels of the $\mathrm{SU}(2)$ theory are the finitely many weights $n=1,\dots,K-1$. The label $\transl$ of the elliptic half-axis is continuous, and the weight $n$ is the point $\transl=n/K$, at which the local operators have the values in the last column of Table~\ref{tab:ops}. Two numbers can be compared: the $\mathrm{SU}(2)$ invariant, a finite sum over $n$, and the elliptic sector, an integral over $\transl$.

\begin{definition}[The $\mathrm{SU}(2)$ invariant]\label{def:compactlevels}
For an oriented closed $3$-manifold $M$ and $K\ge3$, $\WRT{\ksu}(M)$ is the Witten--Reshetikhin--Turaev invariant of $M$ for $\mathrm{SU}(2)$ at level $\ksu$ in the canonical framing, in the conventions of Reshetikhin--Turaev and Kirby--Melvin \cite[(1.5)--(1.7)]{KirbyMelvin} at $q=e^{2\pi i/K}$, normalized so that $\WRT{\ksu}(S^3)$ is the entry $\rho_{\ksu}(\modS)_{11}$. For integral homology spheres the values at $K=1$ and $K=2$ are $\WRT{-1}=0$ and $\WRT{0}=1$ by convention. Then $\WRT{\ksu}(-M)=\overline{\WRT{\ksu}(M)}$.
\end{definition}

\begin{remark}[Why the comparisons are with $-\seif$]\label{rem:compactconventions}
At the compact levels the weight of the theory is Witten's weight at level $-\ksu$ on $\seif$, that is at level $\ksu$ on $-\seif$. In the basis $(-\seiffib,\seifsec)$, which is positive for the boundary orientation of the solid torus \PI{A.58(2)}, the meridian $\seifa\seifsec+\seifb\seiffib$ of the fibre $(\seifa,\seifb)$ \PI{A.13} is the column $(-\seifb,\seifa)$. So for a completion $U$ of $(\seifa,\seifb)$ the numbers $\rho_{\ksu}(U)_{n1}$ are the components of the $\mathrm{SU}(2)$ vector of the solid torus of the fibre $(\seifa,-\seifb)$ \cite[Thm.~8.4]{Hansen}. At the compact levels the formulas of this section therefore give invariants of $-\seif$, and in the canonical framing they give $\WRT{\ksu}(-\seif)$ (Theorem~\ref{prop:canop}(2)). For the Seifert fibred homology spheres $\seif$ of Proposition~\ref{prop:ellipticmore}, the elliptic part of $\Zcan(\seif)$ at $\charge=12+6K$ is $\sqrt2$ times the invariant $\WRT{\ksu}(\seif)$ of $\seif$ itself.
\end{remark}

\begin{lemma}[The colored fibre operator]\label{lem:coloredjeffrey}
Let $K\ge2$ and let $U=\begin{pmatrix}\seifb&u\\\seifa&d\end{pmatrix}\in\SLZ$ with $\seifa\ge1$. For each $n\in\{1,\dots,K-1\}$, extend $\ell\mapsto\rho_{\ksu}(U)_{n\ell}$ from $\{1,\dots,K-1\}$ to the odd function on $\Z$ of period $2K$, which vanishes on $K\Z$. For $\ell\in\Z$, at $\khat=-K$, put
\[
c_0^\ell(U)=\seifa^{-1/2}e^{-i\pi\PhiR(U)/4}e^{-i\pi d\ell^2/2\khat\seifa},\qquad\cO^\ell_U(x)=c_0^\ell(U)\,\frac{\sinh(\pi\ell x/\seifa)}{\sinh\pi x}\,e^{i\pi\seifb\khat x^2/2\seifa},
\]
the constant and the operator of Definition~\ref{def:fibreop} with $\sinh(\pi x/\seifa)$ replaced by $\sinh(\pi\ell x/\seifa)$ and the factor $e^{-i\pi d/2\khat\seifa}$ of the constant by $e^{-i\pi d\ell^2/2\khat\seifa}$. Then
\[
\frac{\rho_{\ksu}(U)_{n\ell}}{\rho_{\ksu}(\modS)_{1n}}=\sum_{t\bmod\seifa}\cO^\ell_U\big(i(n/K-2t)\big)\qquad(n=1,\dots,K-1,\ \ell\in\Z).
\]
\end{lemma}
\begin{proof}
Jeffrey's formula \cite[Props.~2.7, 2.8]{Jeffrey}, in the form of \cite[(2.25)]{Rozansky95} with Rozansky's summation index $n$ replaced by $\epsilon s$, states that for $1\le n,\ell\le K-1$
\[
\rho_{\ksu}(U)_{n\ell}=\frac{i\,e^{-i\pi\PhiR(U)/4}}{\sqrt{2K\seifa}}\sum_{s\bmod\seifa}\ \sum_{\epsilon=\pm1}\epsilon\,\exp\Big(\frac{i\pi}{2K\seifa}\big[\seifb n^2-2n(\epsilon\ell+2Ks)+d(\epsilon\ell+2Ks)^2\big]\Big).
\]
Replacing $s$ by $s+\seifa$ changes the exponent by an element of $2\pi i\Z$. The right side is odd in $\ell$, by $\epsilon\mapsto-\epsilon$, and has period $2K$ in $\ell$, by $s\mapsto s+\epsilon$, so it equals the extension for every $\ell\in\Z$. Since $\gcd(\seifa,\seifb)=1$, $s=\seifb t$ runs over $\Z/\seifa$ when $t$ does. With $\seifb d=1+u\seifa$, the bracket at $s=\seifb t$ equals $d\ell^2+\seifb(n-2Kt)^2-2\epsilon\ell(n-2Kt)+4K\seifa u(\epsilon\ell t+K\seifb t^2)$, and the last term does not change the exponential. The sum over $\epsilon$ gives $-2i\sin(\pi\ell(n-2Kt)/K\seifa)$, hence
\[
\rho_{\ksu}(U)_{n\ell}=\frac{2\,e^{-i\pi\PhiR(U)/4}\,e^{i\pi d\ell^2/2K\seifa}}{\sqrt{2K\seifa}}\sum_{t\bmod\seifa}\sin\frac{\pi\ell(n-2Kt)}{K\seifa}\,e^{i\pi\seifb(n-2Kt)^2/2K\seifa}.
\]
Divide by $\rho_{\ksu}(\modS)_{1n}=(2/K)^{1/2}\sin(\pi(n-2Kt)/K)$. At $\khat=-K$ and $x=i(n/K-2t)$, $e^{i\pi d\ell^2/2K\seifa}=e^{-i\pi d\ell^2/2\khat\seifa}$, $\sinh(\pi\ell x/\seifa)/\sinh\pi x=\sin(\pi\ell(n-2Kt)/K\seifa)/\sin(\pi(n-2Kt)/K)$ and $e^{i\pi\seifb\khat x^2/2\seifa}=e^{i\pi\seifb(n-2Kt)^2/2K\seifa}$.
\end{proof}

\begin{remark}[One operator]\label{rem:onekernel}
By Theorem~\ref{prop:canop}(3) and~(4), the vector $\rhocont(U)|0\rangle$ and the term $t=0$ of Jeffrey's formula at the compact levels are given by the same operator $\cO_U$. Lemma~\ref{lem:coloredjeffrey} is the form of Jeffrey's formula with the Weyl factor of dimension $\ell$. The independent source of $\cO_U$ is the spectral computation of Proposition~\ref{prop:spectral}.
\end{remark}

The $\mathrm{SU}(2)$ invariant, a sum over $n$, and the elliptic sector, an integral over $\transl$, are related in two steps. By Lemma~\ref{lem:coloredjeffrey}, the factor of an exceptional fibre in the $\mathrm{SU}(2)$ sum is a sum of values of $\cO_U$, at the labels $\transl=n/K-2t$ with $t$ modulo $\seifa$. For pairwise coprime orders the sums over $n$ and over the $t$ of all the fibres combine to half a sum over the labels $\transl=v/K$, with $v$ modulo $2K\seifL$ and $K\nmid v$. The labels with $K\mid v$ are integers $\transl$, where the summand can have poles. At these labels the value of the Gaussian times the finite part of the product of the other factors is added, and these terms form the wall term. The finite parts are regularized Fourier sums (Lemma~\ref{lem:fpzeta}). The reciprocity of quadratic Gauss sums (Lemma~\ref{lem:gaussreciprocity}), applied to each Fourier mode, then replaces the complete sum by a sum of $|\eulernumber(\seif)\seifL|$ shifted elliptic sectors with phases as coefficients.

\begin{definition}[Shifted elliptic sectors and $\zeta$-sums over $\Z$]\label{def:shiftedell}
For $m\in\Z$, let $\cZ^{\mathrm{ell},[m]}_\seif$ be the elliptic sector of Definition~\ref{def:sectors} with $\densE\seif(\transl)$ replaced by $\frac12\big(\densE\seif(\transl-2m/\eulernumber(\seif))+\densE\seif(\transl+2m/\eulernumber(\seif))\big)$, so that $\cZ^{\mathrm{ell},[0]}_\seif=\cE_\seif$. Let $\phi$ be a function on $\Z$ such that, for $n\ge1$, $\phi(n)+\phi(-n)$ differs at finitely many $n$ from a finite sum $\sum_qa_qn^q\chi_q(n)$ with each $\chi_q$ periodic. Put $\sum^\zeta_{n\in\Z}\phi(n)=\phi(0)+\sum^\zeta_{n\ge1}\big(\phi(n)+\phi(-n)\big)$, with the finite sum regularized by Definition~\ref{def:zeta} and the finitely many differences added as they stand. The limit of $\cZ^{\mathrm{ell},[m]}_\seif(\coup+i\eta)$ as $\eta\downarrow0$ need not exist at rational $\coup$, and there $\cZ^{\mathrm{ell},[m]}_\seif(\coup)$ is defined by
\[
\cZ^{\mathrm{ell},[m]}_\seif(\coup)=\tfrac12(\coup/i)^{1/2}\sum^\zeta_{n\in\Z}w_\seif(n)\cos\Big(\frac{2\pi nm}{\eulernumber(\seif)\seifL}\Big)e^{i\pi\coup n^2/4\seifL^2},
\]
with $w_\seif(n)$ the Fourier coefficients of $\densE\seif$ (Proposition~\ref{prop:fourier}). By Lemma~\ref{lem:abel} this is the limit of $\cZ^{\mathrm{ell},[m]}_\seif(\coup+i\eta)$ whenever that limit exists, and for $m=0$ at an admissible coupling it is $\cE_\seif$.
\end{definition}

\begin{proposition}[Compact form for circle bundles]\label{prop:compact}
Let $\genus\ge0$ and $p\neq0$ be integers. At the compact level of $K\ge3$, let $V(\Mgp{\genus}{p};\modT^{-p}\modS)=\sum_{n=1}^{K-1}\rho_{\ksu}(\modS)_{1n}^{2-2\genus}T_n^{-p}$, the $\mathrm{SU}(2)$ invariant at level $\ksu$ of $\Mgp{\genus}{-p}=-\Mgp{\genus}{p}$ in the fibration framing \cite{Rozansky95}, \cite[(7.13)]{BlauThompson}, \cite[(3.123)]{GPPV}, and let $[\transl^0]\densE{\Mgp{\genus}{p}}$ be the constant term of the Laurent expansion of $\densE{\Mgp{\genus}{p}}(\transl)=(2\sin\pi\transl)^{2-2\genus}$ at $\transl=0$. Then
\begin{multline*}
V(\Mgp{\genus}{p};\modT^{-p}\modS)+2^{\genus-2}K^{\genus-1}\,[\transl^0]\densE{\Mgp{\genus}{p}}\,\big(T_0^{-p}+T_K^{-p}\big)\\
=2^{\genus-1}K^\genus\,e^{i\pi p/4}\sum_{m\bmod p}e^{2\pi iKm^2/p}\,\cZ^{\mathrm{ell},[m]}_{\Mgp{\genus}{p}}(\coup_{\Mgp{\genus}{p},\charge}).
\end{multline*}
For $\genus\ge1$ the second term on the left, the wall term, vanishes if and only if $e^{-i\pi pK/2}=-1$. For $\genus\ge2$ this holds if and only if $\charge$ is admissible for $\Mgp{\genus}{p}$ (Example~\ref{ex:admissible}(3)). For $\genus=1$ every rational $\charge\neq12$ is admissible.
\end{proposition}

\begin{proposition}[Compact form for Seifert fibrations]\label{prop:compactseifert}
Let the $\seifa_j$ be pairwise coprime and let $\eulernumber(\seif)\neq0$. The torsion subgroup of $H_1(\seif;\Z)$ has order $|\eulernumber(\seif)\seifL|$, and it is all of $H_1(\seif;\Z)$ when $\genus=0$ \PI{A.30}. Let $K\ge1$ be an integer, let $\charge=12-6K$, let $U=(\cmpl{j})_j$ be completions of the pairs of $\seif$, and let
\[
V(\seif;U)=\sum_{n=1}^{K-1}\rho_{\ksu}(\modS)_{1n}^{2-2\genus}\prod_j\frac{\rho_{\ksu}(\cmpl{j})_{n1}}{\rho_{\ksu}(\modS)_{1n}}.
\]
For $K=1$ the sum is empty. For $K\ge3$ it is the $\mathrm{SU}(2)$ invariant of $-\seif$ at level $\ksu$ in the framing given by $U$ (Remark~\ref{rem:compactconventions}). For $l\in\Z$ let $\fp\densE\seif(l)$ be the constant term of the Laurent expansion of $\densE\seif$ at $\transl=l$. The \emph{wall term} is
\[
\Vwall(\seif;U)=\frac{\cNorm_\seif(U)}{2K}\sum_{l\bmod2\seifL}\fp\densE\seif(l)\,e^{-i\pi\eulernumber(\seif)Kl^2/2},
\]
with the constant $\cNorm_\seif(U)$ of Definition~\ref{def:Zframed}. Then
\[
V(\seif;U)+\Vwall(\seif;U)=\cNorm_\seif(U)\sum_{m\bmod\eulernumber(\seif)\seifL}e^{2\pi iKm^2/\eulernumber(\seif)}\,\cZ^{\mathrm{ell},[m]}_\seif(\coup_{\seif,\charge}).
\]
\end{proposition}

\begin{lemma}[Finite parts as $\zeta$-regularized Fourier sums]\label{lem:fpzeta}
For every rational $\transl_0$, $\fp\densE\seif(\transl_0)=\sum^\zeta_{n\in\Z}w_\seif(n)e^{i\pi n\transl_0/\seifL}$, where $\fp\densE\seif(\transl_0)$ is the constant term of the Laurent expansion of $\densE\seif$ at $\transl_0$, the value $\densE\seif(\transl_0)$ when $\transl_0\notin\Z$.
\end{lemma}
\begin{proof}
In the variable $u=e^{i\pi\transl/\seifL}$, $\densE\seif$ is the rational function $(-1)^{\genus-1}R(u)$ of the proof of Proposition~\ref{prop:fourier}, with poles only at $0$, at $\infty$ and at the $2\seifL$-th roots of unity. Let $w_+(n)$ and $w_-(n)$ be the coefficients of its Laurent expansions on $|u|<1$ and on $|u|>1$. They are the Fourier coefficients of the boundary values $\densE\seif(\transl+i0)$ and $\densE\seif(\transl-i0)$, so $w_\seif=\frac12(w_++w_-)$. If $d_\seif\le0$, $\densE\seif$ is a Laurent polynomial in $u$ and there is nothing to prove. If $d_\seif\ge1$, then by the proof of Proposition~\ref{prop:fourier}, $w_+(n)$ vanishes for $n$ below a bound and agrees with a quasi-polynomial in $n$ for all but finitely many $n\ge1$, and the same holds for $w_-(-n)$. Let $u_0=e^{i\pi\transl_0/\seifL}$, a root of unity, and let $\varepsilon>0$. Then
\[
\sum_{n\in\Z}w_+(n)\,u_0^n\,e^{-\varepsilon n}=\densE\seif\big(\transl_0+i\varepsilon\seifL/\pi\big),
\]
a meromorphic function of $\varepsilon$ at $\varepsilon=0$ whose constant term is $\fp\densE\seif(\transl_0)$. For $\chi$ periodic of period $P$ and $q\ge0$,
\[
\sum_{n\ge1}n^q\chi(n)\,e^{-\varepsilon n}=\Big(-\frac d{d\varepsilon}\Big)^q\sum_{m=1}^P\chi(m)\,\frac{e^{-\varepsilon m}}{1-e^{-\varepsilon P}},
\]
and the expansion $te^{xt}/(e^t-1)=\sum_jB_j(x)\,t^j/j!$ at $t=\varepsilon P$ and $x=1-m/P$ shows that this is meromorphic at $\varepsilon=0$, with polar part $q!\,\bar\chi\,\varepsilon^{-q-1}$ and constant term $\zeta_q[\chi]$. The constant term of $\sum_{n\in\Z}w_+(n)u_0^ne^{-\varepsilon n}$ at $\varepsilon=0$ is therefore the $\zeta$-regularized sum of $w_+(n)u_0^n$ over $n\in\Z$. In the same way, the constant term of $\sum_nw_-(n)u_0^ne^{\varepsilon n}=\densE\seif(\transl_0-i\varepsilon\seifL/\pi)$ is both $\fp\densE\seif(\transl_0)$ and the $\zeta$-regularized sum of $w_-(n)u_0^n$. Averaging the two gives the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:compactseifert}]
Put $\coup=\coup_{\seif,\charge}=2/\eulernumber(\seif)K$. By Definition~\ref{def:fibreop}, at $\khat=-K$ and for real $\transl$,
\[
\cO_{\cmpl{j}}(i\transl)=\fibconst{\cmpl{j}}\,\frac{\sin(\pi\transl/\seifa_j)}{\sin\pi\transl}\,e^{i\pi\seifb_jK\transl^2/2\seifa_j}.
\]
For an integer $v$ let $S_1(v)=(2/K)^{1/2}\sin(\pi v/K)$, so that $S_1(n)=\rho_{\ksu}(\modS)_{1n}$ for $1\le n\le K-1$.

\emph{Unfolding.} For $K=1$ the sum $V(\seif;U)$ is empty, and so is the sum over the $v$ with $K\nmid v$ below. For $K\ge2$, by Lemma~\ref{lem:coloredjeffrey} with $\ell=1$, $\rho_{\ksu}(\cmpl{j})_{n1}/\rho_{\ksu}(\modS)_{1n}=\sum_{t\bmod\seifa_j}\cO_{\cmpl{j}}\big(i(n/K-2t)\big)$. For an integer $n$ the term depends on $t$ only modulo $\seifa_j$: the shift $t\mapsto t+\seifa_j$ changes the arguments of the sines by multiples of $2\pi$, and the exponent of the Gaussian by $2\pi i\seifb_j(K\seifa_j-n+2Kt)$. Since the $\seifa_j$ are pairwise coprime, reduction modulo the $\seifa_j$ is a bijection from $\Z/\seifL$ to $\prod_j\Z/\seifa_j$, and so
\[
\prod_j\frac{\rho_{\ksu}(\cmpl{j})_{n1}}{\rho_{\ksu}(\modS)_{1n}}=\sum_{t\bmod\seifL}\,\prod_j\cO_{\cmpl{j}}\Big(\frac{i(n-2Kt)}K\Big).
\]
Let $F(v)=S_1(v)^{2-2\genus}\prod_j\cO_{\cmpl{j}}(iv/K)$. It is even, it has period $2K\seifL$, and $S_1(n-2Kt)=S_1(n)$. As $(n,t)$ runs over $\{1,\dots,K-1\}\times\Z/\seifL$, $v=n-2Kt$ runs once over the classes modulo $2K\seifL$ that are congruent modulo $2K$ to one of $1,\dots,K-1$, and their negatives are the classes congruent to one of $K+1,\dots,2K-1$. Hence $V(\seif;U)=\frac12\sum_{v\bmod2K\seifL,\ K\nmid v}F(v)$.

\emph{The walls.} Since $\sum_j\seifb_j/\seifa_j=-\eulernumber(\seif)$, the Gaussians multiply to $e^{-i\pi\eulernumber(\seif)v^2/2K}$. The product of the other factors of $F(v)$ is
\begin{align*}
\Big(\frac2K\Big)^{1-\genus}\Big(\sin\frac{\pi v}K\Big)^{2-2\genus}\prod_j\fibconst{\cmpl{j}}\,\frac{\sin(\pi v/K\seifa_j)}{\sin(\pi v/K)}
&=2^{\genus-1}K^{\genus-1}\Big(\prod_j\fibconst{\cmpl{j}}\Big)\densE\seif\Big(\frac vK\Big)\\
&=\frac1K\,\cNorm_\seif(U)\,\densE\seif\Big(\frac vK\Big).
\end{align*}
The wall term adds the classes $v=lK$ with the finite parts of $\densE\seif$, so
\[
V(\seif;U)+\Vwall(\seif;U)=\cNorm_\seif(U)\,\frac1{2K}\sum_{v\bmod2K\seifL}\fp\densE\seif(v/K)\,e^{-i\pi\eulernumber(\seif)v^2/2K}.
\]

\emph{Fourier modes.} By Lemma~\ref{lem:fpzeta} with $\transl_0=v/K$, and since the $\zeta$-regularized sum is linear, the right side is $\cNorm_\seif(U)\sum^\zeta_{n\in\Z}w_\seif(n)\,\gamma(n)$, where
\[
\gamma(n)=\frac1{2K}\sum_{v\bmod2K\seifL}\exp\Big(\frac{i\pi(2nv-\eulernumber(\seif)\seifL v^2)}{2K\seifL}\Big).
\]

\emph{Reciprocity.} Apply Lemma~\ref{lem:gaussreciprocity} with $a=-\eulernumber(\seif)\seifL$, $b=2n$ and $c=2K\seifL$, where the $c$ of the lemma is an integer and not the central charge, and replace $m$ by $-m$. With the principal branch, $\frac1{2K}|c/a|^{1/2}e^{i\pi|ac|/4ac}=\frac12|\coup|^{1/2}e^{-i\pi\sgn(\coup)/4}=\frac12(\coup/i)^{1/2}$, and $-b^2/4ac=n^2/2\eulernumber(\seif)\seifL K\seifL$ gives $e^{i\pi\coup n^2/4\seifL^2}$. Hence
\[
\gamma(n)=\tfrac12(\coup/i)^{1/2}\,e^{i\pi\coup n^2/4\seifL^2}\sum_{m\bmod\eulernumber(\seif)\seifL}\exp\Big(\frac{2\pi i(K\seifL m^2-nm)}{\eulernumber(\seif)\seifL}\Big).
\]
Exchange the finite sum over $m$ with the $\zeta$-regularized sum over $n$, and use $K\seifL/\eulernumber(\seif)\seifL=K/\eulernumber(\seif)$. Hence $V(\seif;U)+\Vwall(\seif;U)$ is
\[
\cNorm_\seif(U)\sum_me^{2\pi iKm^2/\eulernumber(\seif)}\,\tfrac12(\coup/i)^{1/2}\sum^\zeta_{n\in\Z}w_\seif(n)\,e^{-2\pi inm/\eulernumber(\seif)\seifL}\,e^{i\pi\coup n^2/4\seifL^2}.
\]
Since $w_\seif$ is even, $e^{-2\pi inm/\eulernumber(\seif)\seifL}$ may be replaced by the cosine, and what follows $e^{2\pi iKm^2/\eulernumber(\seif)}$ in the term $m$ is $\cZ^{\mathrm{ell},[m]}_\seif(\coup)$ (Definition~\ref{def:shiftedell}).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:compact}]
Apply Proposition~\ref{prop:compactseifert} to $\Mgp{\genus}{p}=\seif(\genus;(1,-p))$ with the completion $\modT^{-p}\modS=\big(\begin{smallmatrix}-p&-1\\1&0\end{smallmatrix}\big)$. Here $\seifL=1$ and $\eulernumber=p$, and $\fibconst{\modT^{-p}\modS}=e^{i\pi p/4}=T_0^{-p}$ (proof of Proposition~\ref{prop:degreeop}), so $\cNorm_{\Mgp{\genus}{p}}(\modT^{-p}\modS)=2^{\genus-1}K^\genus e^{i\pi p/4}$. Since $\rho_{\ksu}(\modT^{-p}\modS)_{n1}=T_n^{-p}\rho_{\ksu}(\modS)_{n1}$, the sum $V(\Mgp{\genus}{p};\modT^{-p}\modS)$ of Proposition~\ref{prop:compactseifert} is that of the statement. The function $\densE{\Mgp{\genus}{p}}$ has period $1$, so its finite parts at $\transl=0$ and $\transl=1$ are both $[\transl^0]\densE{\Mgp{\genus}{p}}$. Hence $\Vwall(\Mgp{\genus}{p};\modT^{-p}\modS)=2^{\genus-2}K^{\genus-1}\,[\transl^0]\densE{\Mgp{\genus}{p}}\,e^{i\pi p/4}(1+e^{-i\pi pK/2})$, and $e^{i\pi p/4}e^{-i\pi pK/2}=T_K^{-p}$. This is the wall term of the statement, and the identity follows. For $\genus\ge1$, $[\transl^0]\densE{\Mgp{\genus}{p}}=2^{2-2\genus}[s^{2\genus-2}](s/\sin s)^{2\genus-2}>0$, since the Taylor coefficients of $s/\sin s$ are positive. The wall term therefore vanishes exactly when $e^{-i\pi pK/2}=-1$, that is, when $pK\equiv2\pmod4$. For $\genus\ge2$ this holds exactly when $\coup=2/(pK)$, in lowest terms, has odd numerator and denominator, which is admissibility by Proposition~\ref{prop:adm}.
\end{proof}

The $\mathrm{SU}(2)$ sum is over the weights $n=1,\dots,K-1$ and has no term at an integer $\transl=l$. The wall term is $\cNorm_\seif(U)/2K$ times the sum over these labels, with $l$ modulo $2\seifL$, of the finite part of $\densE\seif$ times the value of the Gaussian. For pairwise coprime orders each $\seifa_j$ gives an involution of the residues $l$, which changes the sign of $l$ modulo $2\seifa_j$ and fixes $l$ modulo $2\seifL/\seifa_j$. It preserves the Gaussian. The average of the finite parts over the group generated by these involutions is the product of a sign, a product of cosines and a real constant that does not depend on $l$. This real constant is zero in genus $0$ and positive in genus $\genus\ge1$.

\begin{lemma}[The wall term in genus zero]\label{lem:wallzero}
Let $\genus=0$, let the $\seifa_j$ be pairwise coprime, and let $\eulernumber(\seif)\neq0$. Then $\Vwall(\seif;U)=0$ for every integer $K\ge1$ and all completions $U$.
\end{lemma}
\begin{proof}
For $\genus=0$, $d_\seif=\nexc-2$. Since $\sin(\pi l+t)=(-1)^l\sin t$,
\[
\densE\seif\Big(l+\frac t\pi\Big)=4\,(-1)^{ld_\seif}\,\frac{\prod_j\sin\big((\pi l+t)/\seifa_j\big)}{\sin^{d_\seif}t}.
\]
Hence $\fp\densE\seif(l)=4f(l)$, where $f(l)$ is $(-1)^{ld_\seif}$ times the constant term $[t^0]$ of the Laurent expansion of $\prod_j\sin((\pi l+t)/\seifa_j)/\sin^{d_\seif}t$ at $t=0$. The function $f$ has period $2\seifL$.

For each $j$ let $\iota_j$ be the involution of $\Z/2\seifL$ with $\iota_j(l)\equiv-l\pmod{2\seifa_j}$ and $\iota_j(l)\equiv l\pmod{2\seifL/\seifa_j}$. It exists by the Chinese remainder theorem, since $\gcd(2\seifa_j,2\seifL/\seifa_j)=2$ and $-l\equiv l\pmod2$. Then $\iota_j(l)^2-l^2=(\iota_j(l)-l)(\iota_j(l)+l)$ is divisible by $4\seifa_j$ and by $4\seifL/\seifa_j$, hence by $4\seifL$, so $\iota_j$ preserves the Gaussian $e^{-i\pi\eulernumber(\seif)Kl^2/2}$ of $\Vwall(\seif;U)$, in which $\eulernumber(\seif)\seifL$ is an integer. Since $2$ and the $2\seifa_i$ with $i\neq j$ divide $2\seifL/\seifa_j$, $\iota_j$ changes only the $j$-th factor of $f$, which becomes $-\sin((\pi l-t)/\seifa_j)$. For a set $J$ of fibres let $\iota_J$ be the composite of the $\iota_j$ with $j\in J$. Then
\[
\sum_Jf(\iota_J(l))=(-1)^{ld_\seif}\,[t^0]\,\frac{\prod_j\big(\sin\frac{\pi l+t}{\seifa_j}-\sin\frac{\pi l-t}{\seifa_j}\big)}{\sin^{d_\seif}t}=(-1)^{ld_\seif}\prod_j2\cos\frac{\pi l}{\seifa_j}\cdot[t^0]\,\frac{\prod_j\sin(t/\seifa_j)}{\sin^{d_\seif}t},
\]
and the last factor is $0$, since $\prod_j\sin(t/\seifa_j)/\sin^{d_\seif}t=t^2/\seifL+O(t^4)$. Each $\iota_J$ is a bijection of $\Z/2\seifL$ that preserves the Gaussian, so $\Vwall(\seif;U)=\frac2K\cNorm_\seif(U)\sum_{l\bmod2\seifL}f(l)\,e^{-i\pi\eulernumber(\seif)Kl^2/2}$ equals the average over the $2^\nexc$ sets $J$ of the same sum with $f(\iota_J(l))$ in place of $f(l)$, which is $0$.
\end{proof}

\begin{proposition}[The wall term in genus $\genus\ge1$]\label{prop:wallgenus}
Let $\genus\ge1$, let the $\seifa_j$ be pairwise coprime, let $\eulernumber(\seif)\neq0$, and let $U$ and $\Vwall(\seif;U)$ be as in Proposition~\ref{prop:compactseifert}. Put $d_\seif=2\genus-2+\nexc$, with $\nexc$ the number of pairs of $\seif$, and $n_0=d_\seif\seifL-\sum_j\seifL/\seifa_j$, and let $[\transl^0]\densE\seif$ be the constant term of the Laurent expansion of $\densE\seif$ at $\transl=0$. For an integer $K\ge1$ let
\[
G_\seif(K)=\sum_{l\bmod2\seifL}e^{-i\pi(\eulernumber(\seif)\seifL Kl^2-2n_0l)/2\seifL}.
\]
\begin{enumerate}
\item At the compact level of $K\ge3$, $\Vwall(\seif;U)=\frac1{2K}\cNorm_\seif(U)\,[\transl^0]\densE\seif\,G_\seif(K)$.
\item $[\transl^0]\densE\seif>0$. It is $1/\seifL$ for $\genus=1$ and $\big(\nexc+2-\sum_j\seifa_j^{-2}\big)/24\seifL$ for $\genus=2$.
\item Let $\coup=2/(\eulernumber(\seif)K)$, the coupling at $\charge=12-6K$. With the principal branch of the square root, $G_\seif(K)=(\coup/i)^{1/2}\sum_{r\bmod|\eulernumber(\seif)\seifL|K}e^{i\pi\coup(n_0+2\seifL r)^2/4\seifL^2}$.
\item $G_\seif(K)=0$ if and only if $\gcd(K,\seifL)>1$ or $\eulernumber(\seif)\seifL K\equiv2\pmod4$. Otherwise $|G_\seif(K)|=\seifL^{1/2}|1+i^{\eulernumber(\seif)\seifL K}|$.
\end{enumerate}
In particular, at the compact level of $K\ge3$, $\Vwall(\seif;U)=0$ if and only if $\gcd(K,\seifL)>1$ or $\eulernumber(\seif)\seifL K\equiv2\pmod4$, and otherwise $|\Vwall(\seif;U)|=2^{\genus-2}K^{\genus-1}[\transl^0]\densE\seif\,|1+i^{\eulernumber(\seif)\seifL K}|$.
\end{proposition}
\begin{proof}
(1) With $t=\pi\transl$, $\densE\seif(\transl)=2^{2-2\genus}\prod_j\sin(t/\seifa_j)/\sin^{d_\seif}t$, so $[t^0]\prod_j\sin(t/\seifa_j)/\sin^{d_\seif}t=2^{2\genus-2}[\transl^0]\densE\seif$. As in the proof of Lemma~\ref{lem:wallzero},
\[
\densE\seif\Big(l+\frac t\pi\Big)=2^{2-2\genus}(-1)^{ld_\seif}\,\frac{\prod_j\sin\big((\pi l+t)/\seifa_j\big)}{\sin^{d_\seif}t}.
\]
The involutions $\iota_j$ of that proof and the Gaussian do not depend on $\genus$, and the same averaging over the $\iota_J$ gives
\[
\Vwall(\seif;U)=\frac{2^{-\nexc}}{2K}\,\cNorm_\seif(U)\,[\transl^0]\densE\seif\sum_{l\bmod2\seifL}(-1)^{ld_\seif}\prod_j2\cos\frac{\pi l}{\seifa_j}\;e^{-i\pi\eulernumber(\seif)Kl^2/2}.
\]
For $\epsilon\in\{\pm1\}^\nexc$ put $n_\epsilon=d_\seif\seifL+\sum_j\epsilon_j\seifL/\seifa_j$. Then $n_0=n_{(-1,\dots,-1)}$ and $(-1)^{ld_\seif}\prod_j2\cos(\pi l/\seifa_j)=\sum_\epsilon e^{i\pi n_\epsilon l/\seifL}$. The involution $\iota_j$ is the multiplication by the unit $u_j=\iota_j(1)$ of $\Z/2\seifL$. Let $\epsilon'$ be $\epsilon$ with the sign $\epsilon_j$ reversed. Since $n_\epsilon\equiv\epsilon_j\seifL/\seifa_j\pmod{\seifa_j}$, both $u_jn_\epsilon$ and $n_{\epsilon'}=n_\epsilon-2\epsilon_j\seifL/\seifa_j$ are $\equiv-n_\epsilon\pmod{2\seifa_j}$ and $\equiv n_\epsilon\pmod{2\seifL/\seifa_j}$, so $u_jn_\epsilon\equiv n_{\epsilon'}\pmod{2\seifL}$. The substitution $l\mapsto u_jl$ preserves the Gaussian, and it turns the term $\epsilon$ of the sum into the term $\epsilon'$. All $2^\nexc$ terms are therefore equal to the term $\epsilon=(-1,\dots,-1)$, which is $G_\seif(K)$.

(2) Write
\[
\densE\seif\Big(\frac t\pi\Big)=\frac{2^{2-2\genus}\,t^{2-2\genus}}\seifL\,\prod_j\frac{\sin(t/\seifa_j)/(t/\seifa_j)}{\sin t/t}\,\Big(\frac t{\sin t}\Big)^{2\genus-2}.
\]
By the product formula $\sin(\pi y)/\pi y=\prod_{m\ge1}(1-y^2/m^2)$, the $j$-th factor of the product is $\prod_{m\ge1}(1-y_m/\seifa_j^2)/(1-y_m)$ with $y_m=t^2/\pi^2m^2$. It is a power series in $t^2$ with constant term $1$ and nonnegative coefficients. The series $t/\sin t$ has positive coefficients. Hence $[\transl^0]\densE\seif$, which is $2^{2-2\genus}/\seifL$ times the coefficient of $t^{2\genus-2}$ in the product of these series, is positive. The values for $\genus=1,2$ follow from $\sin t/t=1-t^2/6+O(t^4)$.

(3) Apply Lemma~\ref{lem:gaussreciprocity} with $a=-\eulernumber(\seif)\seifL K$, $b=2n_0$ and $c=2\seifL$, where the $c$ of the lemma is an integer and not the central charge. For these values $|c/a|^{1/2}e^{i\pi|ac|/4ac}=(2/|\eulernumber(\seif)|K)^{1/2}e^{-i\pi\sgn(\eulernumber(\seif))/4}=(\coup/i)^{1/2}$, and the remaining exponents sum to $i\pi\coup(n_0+2\seifL r)^2/4\seifL^2$.

(4) The summand of $G_\seif(K)$ has period $2\seifL$ in $l$, and $\eulernumber(\seif)\seifL K$ is an integer. Substituting $l=l'+\delta$ gives
\[
|G_\seif(K)|^2=\sum_{\delta\bmod2\seifL}e^{-i\pi(\eulernumber(\seif)\seifL K\delta^2-2n_0\delta)/2\seifL}\sum_{l'\bmod2\seifL}e^{-i\pi\eulernumber(\seif)Kl'\delta}.
\]
The inner sum is $2\seifL$ if $2\seifL$ divides $\eulernumber(\seif)\seifL K\delta$ and $0$ otherwise. With $D=\gcd(\eulernumber(\seif)\seifL K,2\seifL)$ these $\delta$ are $\delta=2\seifL s/D$ with $s\bmod D$, and $\eulernumber(\seif)\seifL K\delta^2/2\seifL\equiv(\eulernumber(\seif)\seifL K/D)(2\seifL/D)s\pmod2$. Hence
\[
|G_\seif(K)|^2=2\seifL\sum_{s\bmod D}e^{2\pi is(n_0+\eulernumber(\seif)\seifL K\seifL/D)/D},
\]
which is $2\seifL D$ if $D$ divides $n_0+\eulernumber(\seif)\seifL K\seifL/D$ and $0$ otherwise. For every $j$, $\eulernumber(\seif)\seifL\equiv-\seifb_j\seifL/\seifa_j$ and $n_0\equiv-\seifL/\seifa_j\pmod{\seifa_j}$ are prime to $\seifa_j$. If an odd prime divides $\gcd(K,\seifL)$, then it divides $D$ and $\eulernumber(\seif)\seifL K\seifL/D$ but not $n_0$, and $G_\seif(K)=0$. If $2$ divides $\gcd(K,\seifL)$, then exactly one $\seifa_j$ is even, $\eulernumber(\seif)\seifL$ and $n_0$ are odd, $\eulernumber(\seif)\seifL K\seifL/D$ is even and $2\mid D$, and again $G_\seif(K)=0$. If $\gcd(K,\seifL)=1$, then $D=\gcd(\eulernumber(\seif)\seifL K,2)$. For $\eulernumber(\seif)\seifL K$ odd, $D=1$ and $|G_\seif(K)|^2=2\seifL$. For $\eulernumber(\seif)\seifL K$ even, $\seifL$ is odd, since for even $\seifL$ both $\eulernumber(\seif)\seifL$ and $K$ are odd. Then $n_0\equiv d_\seif-\nexc\equiv0\pmod2$ and $D=2$, and $|G_\seif(K)|^2$ is $4\seifL$ if $4\mid\eulernumber(\seif)\seifL K$ and $0$ if $\eulernumber(\seif)\seifL K\equiv2\pmod4$. In every case with $\gcd(K,\seifL)=1$, $|G_\seif(K)|^2=\seifL|1+i^{\eulernumber(\seif)\seifL K}|^2$.

The last statement follows from (1), (2) and (4), since $|\cNorm_\seif(U)|=2^{\genus-1}K^\genus\seifL^{-1/2}$ at the compact levels.
\end{proof}

For the circle bundle $\Mgp{\genus}{p}=\seif(\genus;(1,-p))$ with the completion $\modT^{-p}\modS$ one has $\seifL=1$, $n_0=2\genus-2$, $\cNorm_\seif(\modT^{-p}\modS)=2^{\genus-1}K^\genus e^{i\pi p/4}$ and $G_\seif(K)=1+e^{-i\pi pK/2}$, and (1) is the wall term of Proposition~\ref{prop:compact}. For $\Mgp21$, $[\transl^0]\densE\seif=\frac1{12}$ and
\[
\Vwall(\Mgp21;\modT^{-1}\modS)=\frac K{12}\,e^{i\pi/4}\big(1+e^{-i\pi K/2}\big).
\]
This vanishes for $K\equiv2\pmod4$, that is, at $\charge=-24,-48,-72,\dots$, and at no other compact level.

\begin{corollary}[Admissibility at integer $\khat$]\label{cor:compactadmissible}
Let $\genus\ge1$, let the $\seifa_j$ be pairwise coprime, let $\eulernumber(\seif)\neq0$, and let $\charge=12\mp6K$, so that $\khat=\mp K$. If $\genus=1$, then $\charge$ is admissible for $\seif$. If $\genus\ge2$, then $\charge$ is admissible for $\seif$ if and only if $\gcd(K,\seifL)>1$ or $\eulernumber(\seif)\seifL K\equiv2\pmod4$. For $K\ge3$ this is the condition for the wall term $\Vwall(\seif;U)$ at the compact level of $K$ to vanish, for any completions $U$.
\end{corollary}
\begin{proof}
At $\khat=\mp K$ the coupling is $\coup=\pm2/\eulernumber(\seif)K$. By Proposition~\ref{prop:fourier}(4), $\charge$ is admissible for $\seif$ if and only if, for every $q$, the mean of $\wper{\seif}{q}(\mu)e^{i\pi\coup\mu^2/4\seifL^2}$ over a period in $\mu$ vanishes; a period is $2\seifL|\eulernumber(\seif)\seifL|K$. For large $\mu>0$ only the expansion of $(-1)^{\genus-1}R(u)$ at $u=0$ contributes to $w_\seif(\mu)$ (proof of Proposition~\ref{prop:fourier}), and expanding $\prod_j(u^{\seifL/\seifa_j}-u^{-\seifL/\seifa_j})$ and $(u^\seifL-u^{-\seifL})^{-d_\seif}$ gives
\[
w_\seif(\mu)=\tfrac12(-1)^{\genus-1+\nexc}\sum\Big(\prod_j\epsilon_j\Big)\binom{m+d_\seif-1}{d_\seif-1},
\]
summed over the $\epsilon\in\{\pm1\}^\nexc$ and $m\ge0$ with $\mu=n_\epsilon+2\seifL m$, with $n_\epsilon$ as in the proof of Proposition~\ref{prop:wallgenus}. Each $\wper{\seif}{q}$ therefore vanishes off the classes of the $n_\epsilon$ modulo $2\seifL$. Let $B(y)=\binom{y+d_\seif-1}{d_\seif-1}$, a polynomial of degree $d_\seif-1=2\genus-3+\nexc$. Then $\sum_{\mu\bmod2\seifL}\wper{\seif}{q}(\mu)$ is $\frac12(-1)^{\genus-1+\nexc}$ times the coefficient of $\mu^q$ in $\sum_\epsilon(\prod_j\epsilon_j)B((\mu-n_\epsilon)/2\seifL)$. This sum is $\prod_j(e^{-\partial/2\seifa_j}-e^{\partial/2\seifa_j})B$, with $\partial=d/dy$, evaluated at $y=(\mu-d_\seif\seifL)/2\seifL$. Each factor lowers the degree of a nonconstant polynomial by exactly one, multiplying the leading coefficient of $y^m$ by $-m/\seifa_j$, and it annihilates constants. The result is therefore $0$ for $\genus=1$, and for $\genus\ge2$ it has degree $2\genus-3$ and
\[
\sum_{\mu\bmod2\seifL}\wper{\seif}{2\genus-3}(\mu)=\frac{(-1)^{\genus-1}}{(2\genus-3)!\,(2\seifL)^{2\genus-2}}\neq0.
\]
Define $G_\seif(-K)$ by the same sum as $G_\seif(K)$; then $G_\seif(-K)=\overline{G_\seif(K)}$. The proofs of items (1) and (3) of Proposition~\ref{prop:wallgenus} apply without change to $\pm K$ and to $n_\epsilon$ in place of $n_0$. For every $\epsilon$, the sum of $e^{i\pi\coup\mu^2/4\seifL^2}$ over the $\mu\equiv n_\epsilon\pmod{2\seifL}$ in one period is therefore $(i/\coup)^{1/2}G_\seif(\pm K)$. The mean of $\wper{\seif}{q}(\mu)e^{i\pi\coup\mu^2/4\seifL^2}$ is then $(i/\coup)^{1/2}G_\seif(\pm K)\sum_{\mu\bmod2\seifL}\wper{\seif}{q}(\mu)/2\seifL|\eulernumber(\seif)\seifL|K$. For $\genus=1$ it vanishes for every $q$. For $\genus\ge2$ it vanishes for every $q$ if and only if $G_\seif(K)=0$, which is the condition of Proposition~\ref{prop:wallgenus}(4), and for $K\ge3$ the condition for $\Vwall(\seif;U)=0$.
\end{proof}

\begin{remark}[The wall term and the elliptic part in genus $\genus\ge1$]\label{rem:wallgenus}
Let the orders $\seifa_j$ be pairwise coprime and let $\eulernumber(\seif)\neq0$. The partition function $\Zcan(\seif)$ contains no wall term: the wall term enters only the comparison of $\cE_\seif$ with $V(\seif;U)$ in Proposition~\ref{prop:compactseifert}. At $\genus=0$ it vanishes (Lemma~\ref{lem:wallzero}). For $\genus\ge2$ it is nonzero exactly at the compact levels that are not admissible (Corollary~\ref{cor:compactadmissible}), where $\Zcan(\seif)$ is not defined and Proposition~\ref{prop:compactseifert} holds with the sectors of Definition~\ref{def:shiftedell}. Let $|\eulernumber(\seif)\seifL|=1$, as for $\Mgp{\genus}{\pm1}$. Then Proposition~\ref{prop:compactseifert} has the single term $m=0$, and with the identity $\cNorm_\seif=e^{-2\pi i\fr(\seif;U)\cfr/24}\cNorm_\seif(U)$ in the proof of Theorem~\ref{prop:canop}(2), which holds at every $\charge\neq12$, and Remark~\ref{rem:compactconventions}, at the compact level of $K\ge3$,
\[
\cNorm_\seif\,\cZ^{\mathrm{ell},[0]}_\seif(\coup_{\seif,\charge})=\WRT{\ksu}(-\seif)+\frac{[\transl^0]\densE\seif}{2K}\,\cNorm_\seif\,G_\seif(K),
\]
with $G_\seif(K)$ as in Proposition~\ref{prop:wallgenus}. At an admissible level $\cZ^{\mathrm{ell},[0]}_\seif(\coup_{\seif,\charge})=\cE_\seif(\coup_{\seif,\charge})$ (Definition~\ref{def:shiftedell}). At all these levels $\sgn\coup_{\seif,\charge}=\sgn\eulernumber(\seif)$. For $|\eulernumber(\seif)\seifL|=1$ and $\genus\ge2$, at every compact level at which $\Zcan(\seif)$ is defined, the elliptic part of $\Zcan(\seif)$ is therefore
\[
\sqrt2\,\WRT{\ksu}(-\seif)\quad(\genus\text{ even}),\qquad\sqrt2\,i\sgn(\eulernumber(\seif))\,\WRT{\ksu}(-\seif)\quad(\genus\text{ odd}).
\]
For $\genus=1$ every compact level is admissible. When moreover $|\eulernumber(\seif)\seifL|=1$, $\gcd(K,\seifL)=1$ and $\eulernumber(\seif)\seifL K\not\equiv2\pmod4$, the elliptic part of $\Zcan(\seif)$ is $\sqrt2\,i\sgn(\eulernumber(\seif))\,\WRT{\ksu}(-\seif)$ plus a term of modulus $|1+i^{\eulernumber(\seif)\seifL K}|/(\sqrt2\seifL)$, which is $1/\seifL$ for $\eulernumber(\seif)\seifL K$ odd and $\sqrt2/\seifL$ for $4\mid\eulernumber(\seif)\seifL K$. The extra term is the finite-part contribution of the walls $n\in K\Z$ of the Weyl alcove, which the sum $V(\seif;U)$ over $n=1,\dots,K-1$ omits: for $\Mgp{1}{p}$ with $p\neq0$, $V(\Mgp{1}{p};\modT^{-p}\modS)+\Vwall(\Mgp{1}{p};\modT^{-p}\modS)=\frac12\sum_{n\bmod2K}T_n^{-p}$ is half the complete Gauss sum. When $|\eulernumber(\seif)\seifL|>1$, the terms $m\neq0$ of Proposition~\ref{prop:compactseifert}, which this theory does not have, also enter the comparison.
\end{remark}

\begin{remark}[How the compact levels fix the normalization]\label{rem:normalization}
The integrand of Section~\ref{sec:reduction} does not fix the normalization: a term $A\eulerchar(\base_\genus)+B\eulernumber(\seif)$, a sum of contributions of the pieces of $\seif$, can be added to its logarithm. At the compact levels the modulus $2^{\genus-1}|\khat|^\genus\prod_j\seifa_j^{-1/2}$ of $\cNorm_\seif$ is the one for which Propositions~\ref{prop:compact} and~\ref{prop:compactseifert} have the $\mathrm{SU}(2)$ invariant on the left with coefficient $1$. At the other levels the same power of $|\khat|$ is a choice. If $\cNorm_\seif$ is multiplied by $e^{A(\khat)\eulerchar(\base_\genus)}$, with $A$ a real even function that vanishes at the nonzero integers, the comparison with the $\mathrm{SU}(2)$ invariants at the compact levels and the relation $Z_{24-\charge}(\seif)=\overline{\Zcan(\seif)}$ of Proposition~\ref{prop:orientation} do not change. The phase $e^{i\pi\sgn(\eulernumber(\seif))\cfr/4}\prod_je^{(i\pi/2\khat)(\seifb_j/\seifa_j-12\dedekind{\seifb_j}{\seifa_j})}$ is the phase of $\prod_j\fibconst{\cmpl{j}}$ times the factor of the passage to the canonical framing, for any completions $\cmpl{j}$ (Theorem~\ref{prop:canop}(1), (2)). Of the phase $e^{i\pi\sgn(\eulernumber(\seif))/4}$ of Definition~\ref{def:Z}, fibration independence fixes the ratio $i$ of the values at the two signs, and the rest is the choice described in Remark~\ref{rem:continuations}.
\end{remark}

\begin{definition}[The Dedekind phase]\label{def:phiX}
Put $\dphase\seif=-3\sgn\eulernumber(\seif)-\sum_j\big(\seifb_j/\seifa_j-12\dedekind{\seifb_j}{\seifa_j}\big)$. Since $\cfr=3+6/\khat$,
\[
\cNorm_\seif=e^{3i\pi\sgn(\eulernumber(\seif))/4}\,2^{\genus-1}|\khat|^\genus\,\seifL^{-1/2}e^{-i\pi\dphase\seif/2\khat}.
\]
For the Brieskorn sphere $\brieskorn(\seifa_1,\seifa_2,\seifa_3)$ oriented as a link, $\dphase\seif=3-1/\seifL+12\sum_j\dedekind{\seifL/\seifa_j}{\seifa_j}$, the expression of Lawrence and Rozansky \cite[\S4]{LawrenceRozansky}.
\end{definition}
\begin{proof}[Proof of the two formulas]
By Definition~\ref{def:Z}, $e^{i\pi\sgn(\eulernumber)\cfr/4}=e^{3i\pi\sgn(\eulernumber)/4}e^{3i\pi\sgn(\eulernumber)/2\khat}$, and the phases of order $1/\khat$ combine to $e^{-i\pi\dphase\seif/2\khat}$. For $\brieskorn(\seifa_1,\seifa_2,\seifa_3)$ oriented as a link, $\eulernumber=-1/\seifL$ \PI{A.37(2)}, and in the normal form of \PI{A.31(3)} the pair $(1,\seifb_0)$ has $\dedekind{\seifb_0}{1}=0$, $\sum\seifb_j/\seifa_j=1/\seifL$ over all pairs, and $\dedekind{\seifb_j}{\seifa_j}=\dedekind{\seifL/\seifa_j}{\seifa_j}$ for $j=1,2,3$, since $\seifb_j\seifL/\seifa_j\equiv1\pmod{\seifa_j}$ and $\dedekind{\bar h}{k}=\dedekind{h}{k}$ \PI{A.63(2)}.
\end{proof}

\subsection{Seifert homology spheres}\label{sec:homologyspheres}

For a Seifert fibred homology sphere the $\mathrm{SU}(2)$ invariant, divided by its value on $S^3$, is a function on the roots of unity. Its value at $e^{2\pi i/K}$ lies in the cyclotomic field $\Q(e^{2\pi i/K})$, and its values at the other primitive $K$-th roots of unity are the images of this number under the automorphisms of the field. The root of unity that belongs to a rational central charge $\charge\neq12$ is $q=e^{-2\pi i/\khat}$. At $\charge=12-6K$ it is $e^{2\pi i/K}$.

At $\charge=12+6K$ the one-loop level is $K$, that of the $\mathrm{SU}(2)$ theory at level $\ksu=K-2$, and the bare level is $\ksu+4$ (Definition~\ref{def:ksu}). For a Seifert fibred homology sphere $\seif=\brieskorn(\seifa_1,\dots,\seifa_\nexc)$, $\nexc\ge3$, oriented as a link, the elliptic part of $\Zcan(\seif)$ is $\sqrt2$ times the invariant of $\seif$ at level $\ksu$ at $\charge=12+6K$, and $\sqrt2$ times that of $-\seif$ at $\charge=12-6K$ (Proposition~\ref{prop:ellipticmore}).

\begin{proposition}[Brieskorn spheres at $\charge=12\mp6K$: the elliptic part]\label{prop:brieskornell}
Let $\seif=\brieskorn(\seifa_1,\seifa_2,\seifa_3)$, oriented as a link, and let $K\ge1$ be an integer. Then
\begin{align*}
\cNorm_\seif\,\cE_\seif(\coup_{\seif,\charge})&=\WRT{\ksu}(-\seif)&&(\charge=12-6K),\\
\cNorm_\seif\,\cE_\seif(\coup_{\seif,\charge})&=i\,\WRT{\ksu}(\seif)&&(\charge=12+6K).
\end{align*}
The elliptic part of $\Zcan(\seif)$ is therefore $\sqrt2\,\WRT{\ksu}(-\seif)$ at $\charge=12-6K$ and $\sqrt2\,\WRT{\ksu}(\seif)$ at $\charge=12+6K$.
\end{proposition}
\begin{proof}
Let $Y$ be $\seif$ or $-\seif$, with completions $U$ of its pairs. Both have $\genus=0$, pairwise coprime orders and $|\eulernumber(Y)\seifL|=1$ \PI{A.31(1)}, so every rational $\charge\neq12$ is admissible for $Y$ (Corollary~\ref{cor:admissiblecoprime}), and Proposition~\ref{prop:compactseifert} for $Y$ has the single term $m=0$, and $\Vwall(Y;U)=0$ by Lemma~\ref{lem:wallzero}. At $\charge=12-6K$ it reads $V(Y;U)=\cNorm_Y(U)\,\cE_Y(\coup_{Y,\charge})$. The completions of the pairs of $-Y$ in Proposition~\ref{prop:signs}(2) have the Rademacher functions $-\PhiR(\cmpl{j})$ \PI{A.63(2), (6)}, so the $2$-framing of $-Y$ that they induce exceeds the canonical one by $-\fr(Y;U)$. At this level $\cfr=3\ksu/K$ is the central charge of $\mathrm{SU}(2)$ at level $\ksu$, and the factor $e^{-2\pi i\fr(Y;U)\cfr/24}$ of Theorem~\ref{prop:canop}(2) turns $\cNorm_Y(U)$ into $\cNorm_Y$ and the framed invariant $V(Y;U)$ of $-Y$ into $\WRT{\ksu}(-Y)$, by \PI{A.65(1)}, \cite[(1.4)]{FreedGompf} and \cite[Thm.~8.4]{Hansen} (Remark~\ref{rem:compactconventions}). So $\cNorm_Y\cE_Y(\coup_{Y,\charge})=\WRT{\ksu}(-Y)$ at $\charge=12-6K$ for $K\ge3$. For $K=1$, $V(Y;U)=0=\WRT{-1}(-Y)$. For $K=2$, $\rho_0$ is the trivial one-dimensional representation, since $\rho_0(\modS)_{11}=1$ and $T_1=1$, so $V(Y;U)=1=\WRT{0}(-Y)$, and $\cfr=0$, so the framing factor is $1$. With $Y=\seif$ this is the first identity. At $\charge=12+6K$, $\coup_{\seif,\charge}=2\seifL/K=\coup_{-\seif,12-6K}$, and the two sides have the same density, so $\cE_\seif(\coup_{\seif,12+6K})=\cE_{-\seif}(\coup_{-\seif,12-6K})$. By Definition~\ref{def:phiX}, with $\dphase{-\seif}=-\dphase\seif$, the constant $\cNorm_\seif$ at $\khat=K$ is $e^{3i\pi\sgn(\eulernumber(\seif))/2}=i$ times $\cNorm_{-\seif}$ at $\khat=-K$. With $Y=-\seif$ this gives the second identity. For the elliptic part, $\genus=0$ and $\sgn\coup_{\seif,\charge}=\mp1$ at $\charge=12\mp6K$, so the coefficient $e^{-i\pi/4}(1-i\sgn\coup)$ of Definition~\ref{def:Z} is $\sqrt2$ at $\charge=12-6K$ and $-i\sqrt2$ at $\charge=12+6K$.
\end{proof}

For a rational $\charge\neq12$ write $\khat=r/s$ in lowest terms with $s\ge1$. The root of unity $e^{-2\pi i/\khat}$ then has the order $K=|r|$, and $\charge$ is one of $12\mp6K$ if and only if $s=1$.

\begin{theorem}[Brieskorn spheres at rational central charge; Lawrence--Zagier \cite{LZ}, Andersen--Han--Li--Mistegård--Sauzin--Sun \cite{AndersenHLMSS}]\label{thm:rationalc}
Let $\seif=\brieskorn(\seifa_1,\seifa_2,\seifa_3)$, oriented as a link, let $\charge\neq12$ be rational, and let $K$ be the order of the root of unity $q=e^{-2\pi i/\khat}$.
\begin{enumerate}
\item If $K\ge2$, the number $\WRT{K-2}(-\seif)/\WRT{K-2}(S^3)$ lies in $\Q(e^{2\pi i/K})$. Let $J_{-\seif}(q)$ be its image under the automorphism $e^{2\pi i/K}\mapsto q$, and let $J_{-\seif}(1)=1$.
\item The elliptic part of $\Zcan(\seif)$ is $\Zcan(S^3)\,J_{-\seif}(q)$.
\end{enumerate}
\end{theorem}
\begin{proof}
We follow the argument of \cite[\S4.4]{AndersenHLMSS}. Every rational $\charge\neq12$ is admissible (Corollary~\ref{cor:admissiblecoprime}). Write $\khat=-K/a$ with $a\in\Z\setminus\{0\}$ coprime to $K$, so that $q=e^{2\pi ia/K}$, and put $q^t=e^{2\pi iat/K}$ for rational $t$. Then $\coup=\coup_{\seif,\charge}=-2\seifL a/K$ and $\sgn\coup=\sgn\khat=-\sgn a$. For $\epsilon\in\{\pm1\}^3$ let $n_\epsilon=\seifL+\sum_j\epsilon_j\seifL/\seifa_j$, and let $n_0=n_{(-,-,-)}=\seifL(1-\sum_j1/\seifa_j)$. Since $\densE\seif$ is $-\prod_j(u^{\seifL/\seifa_j}-u^{-\seifL/\seifa_j})/(u^\seifL-u^{-\seifL})$ in $u=e^{i\pi\transl/\seifL}$, the Fourier coefficients $w_\seif(n)$ vanish unless $n\equiv n_\epsilon\pmod{2\seifL}$ for some $\epsilon$. Changing $\epsilon_j$ replaces $n_\epsilon$ by $\iota_j(n_\epsilon)$, with $\iota_j$ the involution of the proof of Lemma~\ref{lem:wallzero}, so $n^2\equiv n_0^2\pmod{4\seifL}$ wherever $w_\seif(n)\neq0$. Moreover $w_\seif(0)=0$, since $n_\epsilon\not\equiv0\pmod{\seifa_j}$. Put
\[
F(q)=\sum^\zeta_{n\ge1}w_\seif(n)\,q^{-(n^2-n_0^2)/4\seifL},
\]
taken as in Definition~\ref{def:shiftedell}, in which the exponents with $w_\seif(n)\neq0$ are integers. Then $e^{i\pi\coup n^2/4\seifL^2}=e^{-i\pi an_0^2/2\seifL K}q^{-(n^2-n_0^2)/4\seifL}$ wherever $w_\seif(n)\neq0$, and Theorem~\ref{thm:finitesum} gives
\[
\cE_\seif(\coup)=(\coup/i)^{1/2}e^{-i\pi an_0^2/2\seifL K}F(q).
\]
Here $F(q)$ contains the terms of the finitely supported part $c_\seif$ of $w_\seif$ (Proposition~\ref{prop:fourier}(1)) as they stand. The numbers $w_\seif(n)$ are rational, since they are averages of two coefficients of expansions of $-R(u)$, with $R$ as in the proof of Proposition~\ref{prop:fourier}. By Definition~\ref{def:zeta} with the period $2\seifL K$, $F(q)$ is therefore a polynomial in $q$ with rational coefficients that depend only on $\seif$ and $K$. If $K=1$, then $q=1$, and $F(1)=\frac12\sum^\zeta_{n\in\Z}w_\seif(n)=\frac12\densE\seif(0)$ by Lemma~\ref{lem:fpzeta}. This is $0$, since $\densE\seif$ is holomorphic at $0$ and has a zero there. Since $1/|\khat|=|a|$ is an integer, $\Zcan(S^3)=0$ as well, and both sides of (2) are $0$. Let $K\ge2$, and put $y_\seif=2+\dphase\seif-n_0^2/\seifL$. By Definition~\ref{def:phiX}, $\cNorm_\seif=e^{-3i\pi/4}(2\seifL^{1/2})^{-1}e^{-i\pi\dphase\seif/2\khat}$, and $(\coup/i)^{1/2}=(2\seifL|a|/K)^{1/2}e^{i\pi\sgn(a)/4}$. The elliptic part $e^{-i\pi/4}(1+i\sgn a)\cNorm_\seif\cE_\seif(\coup)$ is therefore $-i\sgn(a)(|a|/K)^{1/2}q^{(y_\seif-2)/4}F(q)$. By Corollary~\ref{cor:lens}, $\Zcan(S^3)=2(|a|/K)^{1/2}\sgn(a)\sin(\pi a/K)=-i\sgn(a)(|a|/K)^{1/2}q^{-1/2}(q-1)$, so
\[
\text{elliptic part of }\Zcan(\seif)=\Zcan(S^3)\,G(q),\qquad G(q)=q^{y_\seif/4}\,\frac{F(q)}{q-1}.
\]
By the formula for the Casson invariant $\lambda_C(\seif)$ \cite[(4.1)]{LawrenceRozansky}, \cite[Prop.~1.1, Lemma~1.5]{NeumannWahl}, $y_\seif=-24\lambda_C(\seif)-2\prod_j(\seifa_j-1)$ \cite[(4.65), (1.20)]{AndersenHLMSS}, which is divisible by $8$, since at most one $\seifa_j$ is even. So $G$ is a rational function with rational coefficients, the same for all $a$ coprime to $K$. At $a=1$, Proposition~\ref{prop:brieskornell} and Corollary~\ref{cor:lens} give $G(e^{2\pi i/K})=\WRT{\ksu}(-\seif)/\WRT{\ksu}(S^3)$, with $\WRT{0}=1$. This number therefore lies in $\Q(e^{2\pi i/K})$, which is (1), and $G(q)$ is its image $J_{-\seif}(q)$ under $e^{2\pi i/K}\mapsto q$, which gives (2).
\end{proof}

For an integral homology sphere $M$ the number $\WRT{K-2}(M)/\WRT{K-2}(S^3)$ lies in $\Q(e^{2\pi i/K})$ \cite[Thm.~1.2, Thm.~11.1]{Habiro}, and $J_M$ is defined as in Theorem~\ref{thm:rationalc}(1), with $M$ in place of $-\seif$.

\begin{proposition}[The elliptic part for any number of fibres]\label{prop:ellipticmore}
Let $\seif=\brieskorn(\seifa_1,\dots,\seifa_\nexc)$, $\nexc\ge3$, be the Seifert fibred homology sphere with pairwise coprime orders $\seifa_j\ge2$, oriented as a link, so that $\eulernumber(\seif)=-1/\seifL$. Let $\charge\neq12$ be rational. Then $\charge$ is admissible for $\seif$, and the elliptic part of $\Zcan(\seif)$ is $\Zcan(S^3)J_{-\seif}(q)$, with $q=e^{-2\pi i/\khat}$ and $J_{-\seif}$ as in Theorem~\ref{thm:rationalc}. Let $K\ge1$ be an integer. At $\charge=12\mp6K$ the elliptic part is $\sqrt2\,\WRT{\ksu}(-\seif)$ and $\sqrt2\,\WRT{\ksu}(\seif)$, respectively.
\end{proposition}
\begin{proof}
Admissibility is Corollary~\ref{cor:admissiblecoprime}. The proof of Proposition~\ref{prop:brieskornell} uses only $\genus=0$, pairwise coprime orders and $|\eulernumber(\seif)\seifL|=1$, so it gives the values at $\charge=12\mp6K$ for every number of exceptional fibres. At the other rational $\charge$, the proof of Theorem~\ref{thm:rationalc} applies with three changes. The Fourier coefficients $w_\seif$ are supported on the classes of $n_\epsilon=d_\seif\seifL+\sum_j\epsilon_j\seifL/\seifa_j$, one orbit of the involutions $\iota_j$, and $n_0=\seifL(d_\seif-\sum_j1/\seifa_j)$. The sum $F(q)$, with the summation index $\mu$ in place of $n$, now has terms with the powers $\mu^{q'}$, $q'\le d_\seif-1$ (Proposition~\ref{prop:fourier}(1)), whose $\zeta$-regularized sums are again polynomials in $q$ with rational coefficients. And by \cite[(4.65), (4.70)]{AndersenHLMSS}, in which their $m_0$ is our $n_0$, the number $y_\seif$, defined by the same formula with this $n_0$, is $4(n_*-6\lambda_C(\seif)+1)$ with $n_*$ the integer of \cite[(1.20)]{AndersenHLMSS}, so $y_\seif$ is divisible by $4$. The formula for the elliptic part is \cite[Prop.~4.10(ii), (4.60)]{AndersenHLMSS}, in the normalization of Definition~\ref{def:Z}.
\end{proof}

\subsection{Rational homology spheres}\label{sec:rationalhomology}

The sectors depend on a fibration only through the genus, the orders and the coupling (Definition~\ref{def:sectors}). Let $\seif$ and $\seif'$ be two fibrations of genus $0$ with the same orders. If $\coup_{\seif,\charge}=\coup_{\seif',\charge'}$, the sectors of $\seif$ at $\charge$ are therefore those of $\seif'$ at $\charge'$. For pairwise coprime orders and $\eulernumber(\seif)\neq0$ there is a homology sphere with the orders of $\seif$ and an Euler number of the same sign. Its coupling at the one-loop level $|H_1(\seif;\Z)|\,\khat$ is the coupling of $\seif$ at the one-loop level $\khat$.

\begin{proposition}[Level rescaling in genus zero]\label{prop:rescaling}
Let $\seif=\seif(0;(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc))$ with pairwise coprime $\seifa_j$ and $\eulernumber(\seif)\neq0$. There is exactly one Seifert fibred homology sphere $\brieskorn_\seif$ with the orders $\seifa_1,\dots,\seifa_\nexc$ whose Euler number $\pm1/\seifL$ has the sign of $\eulernumber(\seif)$. For $\charge\neq12$ let $\charge'=12+6|\eulernumber(\seif)\seifL|\khat$, the central charge with one-loop level $|\eulernumber(\seif)\seifL|\khat$. Then $\charge$ is admissible for $\seif$ if and only if $\charge'$ is admissible for $\brieskorn_\seif$, and in this case
\[
\Zcan(\seif)=e^{-i\pi(\dphase\seif-\dphase{\brieskorn_\seif}/|\eulernumber(\seif)\seifL|)/2\khat}\,Z_{\charge'}(\brieskorn_\seif).
\]
\end{proposition}
\begin{proof}
The fibration $\brieskorn_\seif$ exists and is unique by \PI{A.31(2)}, applied to the orders $\seifa_j\ge2$. By Definition~\ref{def:sectors} the sectors depend on $\seif$ only through the genus, the orders and the coupling, so the sectors of $\seif$ and of $\brieskorn_\seif$ are the same functions of $\coup$, and admissibility is a condition on the coupling alone. Since $\eulernumber(\seif)=|\eulernumber(\seif)\seifL|\,\eulernumber(\brieskorn_\seif)$, $\coup_{\seif,\charge}=-2/\eulernumber(\seif)\khat=\coup_{\brieskorn_\seif,\charge'}$. The phases $e^{i\pi\sgn(\eulernumber)/4}$ and the coefficients $1-i\sgn(\coup)$ of Definition~\ref{def:Z} at $\genus=0$ agree, since the Euler numbers have the same sign. By Definition~\ref{def:phiX} with $\genus=0$, $\cNorm_\seif=e^{3i\pi\sgn(\eulernumber(\seif))/4}(2\seifL^{1/2})^{-1}e^{-i\pi\dphase\seif/2\khat}$, and in the same way $\cNorm_{\brieskorn_\seif}=e^{3i\pi\sgn(\eulernumber(\seif))/4}(2\seifL^{1/2})^{-1}e^{-i\pi\dphase{\brieskorn_\seif}/2|\eulernumber(\seif)\seifL|\khat}$ at $\charge'$. The quotient of the two constants is the factor in the statement.
\end{proof}

At the compact levels with $K\ge3$ the $\mathrm{SU}(2)$ invariant of $-\seif$ is a sum of $|H_1(\seif;\Z)|$ terms, one for each $m$ in Proposition~\ref{prop:compactseifert}. For three exceptional fibres the elliptic part of $\Zcan(\seif)$ is $\sqrt2$ times the term $m=0$ (Corollary~\ref{cor:torsioncompact}).

\begin{definition}[The terms of the $\mathrm{SU}(2)$ invariant]\label{def:wrtm}
Let $\genus=0$, let the $\seifa_j$ be pairwise coprime, let $\eulernumber(\seif)\neq0$, and let $m\in\Z$. At $\charge=12-6K$ put
\[
\WRT{\ksu}^{[m]}(-\seif)=\cNorm_\seif\,e^{2\pi iKm^2/\eulernumber(\seif)}\cZ^{\mathrm{ell},[m]}_\seif(\coup_{\seif,\charge}).
\]
This is the term $m$ of the right side of Proposition~\ref{prop:compactseifert}, multiplied by the factor $e^{-2\pi i\fr(\seif;U)\cfr/24}$ of the canonical framing. This factor turns $\cNorm_\seif(U)$ into $\cNorm_\seif$ for every $U$ (proof of Theorem~\ref{prop:canop}(2)). As a function of $m$, $\WRT{\ksu}^{[m]}(-\seif)$ has the period $|\eulernumber(\seif)\seifL|$, and for $K\ge3$, $\WRT{\ksu}(-\seif)=\sum_{m\bmod\eulernumber(\seif)\seifL}\WRT{\ksu}^{[m]}(-\seif)$.
\end{definition}
\begin{proof}[Proof of the last two statements]
The cosines of Definition~\ref{def:shiftedell} have period $\eulernumber(\seif)\seifL$ in $m$, and $K(m+\eulernumber(\seif)\seifL)^2/\eulernumber(\seif)-Km^2/\eulernumber(\seif)=2Km\seifL+K\eulernumber(\seif)\seifL\cdot\seifL$ is an integer. The wall term is zero (Lemma~\ref{lem:wallzero}), and for $K\ge3$ the canonical-framing factor turns $V(\seif;U)$ into $\WRT{\ksu}(-\seif)$, as in the proof of Proposition~\ref{prop:brieskornell}; Proposition~\ref{prop:compactseifert} gives the sum.
\end{proof}

\begin{corollary}[Rational homology spheres at the compact levels: the elliptic part]\label{cor:torsioncompact}
Let $\seif$ be as in Proposition~\ref{prop:rescaling} with three exceptional fibres, and let $K'=|\eulernumber(\seif)\seifL|K$. At $\charge=12-6K$ the elliptic part of $\Zcan(\seif)$ is
\[
\sqrt2\,e^{i\pi(\dphase\seif-\dphase{\brieskorn_\seif}/|\eulernumber(\seif)\seifL|)/2K}\,\WRT{K'-2}(-\brieskorn_\seif)=\sqrt2\,\WRT{\ksu}^{[0]}(-\seif).
\]
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:rescaling} at $\khat=-K$, with $\charge'=12-6K'$,
\[
\Zcan(\seif)=e^{i\pi(\dphase\seif-\dphase{\brieskorn_\seif}/|\eulernumber(\seif)\seifL|)/2K}Z_{\charge'}(\brieskorn_\seif),
\]
and the elliptic parts correspond, since the coupling, the sectors and the coefficients agree. If $\eulernumber(\seif)<0$, $\brieskorn_\seif$ is oriented as a link, and Proposition~\ref{prop:brieskornell} at $\charge'$ gives the elliptic part $\sqrt2\,\WRT{K'-2}(-\brieskorn_\seif)$ of $Z_{\charge'}(\brieskorn_\seif)$. If $\eulernumber(\seif)>0$, $-\brieskorn_\seif$ is oriented as a link. By the proof of Proposition~\ref{prop:orientation}, the elliptic part of $Z_{\charge'}(\brieskorn_\seif)$ is the complex conjugate of that of $Z_{\charge'}(-\brieskorn_\seif)$, which is $\sqrt2\,\WRT{K'-2}(\brieskorn_\seif)$. Its conjugate is $\sqrt2\,\WRT{K'-2}(-\brieskorn_\seif)$. This is the first expression. For the second, $\charge$ is admissible for $\seif$ (Corollary~\ref{cor:admissiblecoprime}), so $\cZ^{\mathrm{ell},[0]}_\seif=\cE_\seif$ at $\coup_{\seif,\charge}$ (Definition~\ref{def:shiftedell}), and by Theorem~\ref{prop:canop}(2) and Definition~\ref{def:wrtm}, $\cNorm_\seif\cE_\seif(\coup_{\seif,\charge})=\WRT{\ksu}^{[0]}(-\seif)$. At the compact levels $\sgn\coup_{\seif,\charge}=\sgn\eulernumber(\seif)$, and $e^{i\pi\sgn(\eulernumber)/4}(1-i\sgn(\eulernumber))=\sqrt2$, so the elliptic part of $\Zcan(\seif)$ is $\sqrt2\,\WRT{\ksu}^{[0]}(-\seif)$.
\end{proof}

%% file: paper2/s8_exceptional.tex
\section{The exceptional sector and the classical solutions}\label{sec:exceptional}

For Seifert fibred homology spheres with three exceptional fibres the residues of the density fall into groups, one for each irreducible flat $\SLC$-connection modulo gauge transformations. At nonzero integer $\khat$ the groups of the Drinfeld--Sokolov images of the classical solutions contribute zero, and each irreducible flat $\mathrm{SU}(2)$-connection contributes a term whose modulus is determined by its torsion (Theorem~\ref{thm:decoupling}, Corollary~\ref{cor:torsion}). With Section~\ref{sec:elliptic} this gives $\Zcan$ of a Brieskorn sphere at $\charge=12\mp6K$ (Theorem~\ref{thm:brieskornfinite}). At rational $\charge$ the exceptional part contains values of functions at the root of unity $e^{2\pi i\khat}$, and the elliptic part contains the value of a function at $e^{-2\pi i/\khat}$.

\subsection{Residue groups and classical solutions}\label{sec:decoupling}

On a Brieskorn sphere with three exceptional fibres, oriented as a link, and at a nonzero integer $\khat$, the residues that belong to a classical solution have regularized sum zero, and those that belong to an irreducible flat $\mathrm{SU}(2)$-connection do not (Theorem~\ref{thm:decoupling}). This subsection defines the groups of residues and proves the statement.

By Proposition~\ref{prop:residues}, the value of the Gaussian $e^{i\pi x^2/\coup}$ at $x=iN$ is the exponential of $i$ times the number given by the formula for the action of an $\HN_N$-solution, with $\khat$ in place of $\kbare$. On a Brieskorn sphere with three exceptional fibres of orders $\seifa_1,\seifa_2,\seifa_3$, oriented as a link, the $\PSL$-holonomy of an $\HN_N$-solution has a unique lift to $\Gcov$, and the lift maps the fibre to a central element, the translation by $N\pi$ \PI{8.7(2)}. The holonomy of the Drinfeld--Sokolov image of the solution along the fibre is only the image $(-1)^NI$ of this element, and its holonomy along the $j$-th exceptional fibre has the eigenvalues $e^{\pm i\pi N/\seifa_j}$ \PI{8.7(3)}. These data depend only on the class of $N$ modulo $2\seifL$, with $\seifL=\seifa_1\seifa_2\seifa_3$. A Brieskorn sphere with three exceptional fibres has finitely many irreducible flat $\SLC$-connections modulo gauge transformations, and infinitely many residues belong to each of them (Proposition~\ref{prop:residueflat}(3)).

\begin{definition}[Residue groups]\label{def:residuegroup}
Let $\seif=\brieskorn(\seifa_1,\seifa_2,\seifa_3)$, with pairwise coprime $\seifa_j\ge2$, oriented as a link, $\bseifa=(\seifa_1,\seifa_2,\seifa_3)$ and $\seifL=\seifa_1\seifa_2\seifa_3$. Let $\seifb_j\in(0,\seifa_j)$ be the inverse of $\seifL/\seifa_j$ modulo $\seifa_j$ and $\seifb_0=(1-\sum_j\seifb_j\seifL/\seifa_j)/\seifL$, so that $\seif=\seif(0;(1,\seifb_0),(\seifa_1,\seifb_1),(\seifa_2,\seifb_2),(\seifa_3,\seifb_3))$ \PI{A.31(3)}, $\eulernumber(\seif)=-1/\seifL$ and $\coup_{\seif,\charge}=2\seifL/\khat$. For $N\ge1$ divisible by no $\seifa_j$, the residue of $\densX\seif(x)e^{i\pi x^2/\coup_{\seif,\charge}}$ at $x=iN$ is $r(N)e^{-i\pi N^2\khat/2\seifL}$ with
\[
r(N)=-\frac{4i}\pi(-1)^N\prod_{j=1}^3\sin\frac{\pi N}{\seifa_j}.
\]
The same formula defines $r(N)$ for every integer $N$. The \emph{residue group} of an integer $N$ divisible by no $\seifa_j$ is
\[
\Aflat{N}=\{N'\bmod2\seifL:\ N'\equiv\pm N\pmod{2\seifa_j}\text{ for }j=1,2,3\},
\]
with the three signs chosen independently. Its \emph{weight} $W(N)$ is the $\zeta$-regularized sum (Definition~\ref{def:zeta}) of $r$ over the $N'\ge1$ in $\Aflat{N}$. The weight depends only on the group. A sum $\sum_{\Aflat{N}}$ runs over the residue groups, with $N$ any element of each.
\end{definition}
\begin{proof}[Proof of the residue formula]
With the pair $(1,\seifb_0)$ counted, $\nexc=4$ and $d_\seif=2$, so $\densX\seif(x)=\prod_{j=1}^32\sinh(\pi x/\seifa_j)/2\sinh\pi x$. If no $\seifa_j$ divides $N$, the pole at $iN$ is simple, with residue $\prod_j2i\sin(\pi N/\seifa_j)/2\pi(-1)^N=r(N)$, and $e^{i\pi(iN)^2/\coup}=e^{-i\pi N^2\khat/2\seifL}$ since $\coup=2\seifL/\khat$.
\end{proof}

\begin{lemma}[Residue groups]\label{lem:crtgroup}
Let $\seif$, $\seifa_j$, $\seifb_j$, $\seifb_0$ and $\seifL$ be as in Definition~\ref{def:residuegroup}, let $N$ be an integer divisible by no $\seifa_j$, and let $\epsilon_j\in\{1,-1\}$ for $j=1,2,3$.
\begin{enumerate}
\item $\Aflat{N}$ has eight elements. On it $N'^2\equiv N^2\pmod{4\seifL}$, and $r(N')=\epsilon_1\epsilon_2\epsilon_3\,r(N)$ if $N'\equiv\epsilon_jN\pmod{2\seifa_j}$. There are $\frac14(\seifa_1-1)(\seifa_2-1)(\seifa_3-1)$ residue groups.
\item The element of $\Aflat{N}$ with signs $\epsilon_j$ is $m_\epsilon\equiv N\big(1-2\sum_{j:\epsilon_j=-1}\seifb_j\seifL/\seifa_j\big)\pmod{2\seifL}$. Equivalently, $m_\epsilon/2\seifL\equiv N\seifb_0/2+\sum_j\epsilon_jN\seifb_j/2\seifa_j\pmod1$.
\end{enumerate}
The class of an integer $N'$ modulo $2\seifL$ is in $\Aflat{N}$ if and only if, for $j=1,2,3$, the pairs $\{e^{i\pi N'/\seifa_j},e^{-i\pi N'/\seifa_j}\}$ and $\{e^{i\pi N/\seifa_j},e^{-i\pi N/\seifa_j}\}$ are equal. In this case $(-1)^{N'}=(-1)^N$.
\end{lemma}
\begin{proof}
(1) The residues modulo the $2\seifa_j$ have the parity of $N$, so the Chinese remainder theorem gives one $N'$ modulo $2\seifL$ for each choice of signs, and the eight are distinct since $\seifa_j\nmid N$. For each $j$ one of $N'\pm N$ is divisible by $2\seifa_j$ and the other is even, so $4\seifa_j\mid N'^2-N^2$, and hence $4\seifL\mid N'^2-N^2$. Moreover $\sin(\pi N'/\seifa_j)=\epsilon_j\sin(\pi N/\seifa_j)$ and $(-1)^{N'}=(-1)^N$. For the count, the residues modulo $2\seifa_j$ other than $0$ and $\seifa_j$ number $2(\seifa_j-1)$, split over the two parities as $\seifa_j-1$ each when $\seifa_j$ is odd, and as $\seifa_j-2$ and $\seifa_j$ when $\seifa_j$ is even; at most one $\seifa_j$ is even. By the Chinese remainder theorem the classes modulo $2\seifL$ divisible by no $\seifa_j$ number $2(\seifa_1-1)(\seifa_2-1)(\seifa_3-1)$, and they fall into groups of eight.

(2) Modulo $2\seifa_i$, the terms of $N\big(1-2\sum_{j:\epsilon_j=-1}\seifb_j\seifL/\seifa_j\big)$ with $j\neq i$ vanish, since $\seifa_i$ divides $\seifL/\seifa_j$, and $2\seifb_i\seifL/\seifa_i\equiv2$, since $\seifb_i\seifL/\seifa_i\equiv1\pmod{\seifa_i}$. So this number is $\equiv\epsilon_iN\pmod{2\seifa_i}$ for each $i$. Since $\seifb_0\seifL+\sum_j\seifb_j\seifL/\seifa_j=1$, it equals $N(\seifb_0\seifL+\sum_j\epsilon_j\seifb_j\seifL/\seifa_j)$, which gives the second form.

The last statement is Definition~\ref{def:residuegroup}, since the two pairs are equal exactly when $N'\equiv\pm N\pmod{2\seifa_j}$, and this congruence gives $N'\equiv N\pmod2$.
\end{proof}

Three conjugacy classes in $\mathrm{SU}(2)$ are given by angles $2\pi t_1,2\pi t_2,2\pi t_3$ with $t_j\in[0,\frac12]$, the $j$-th class having the eigenvalues $e^{\pm2\pi it_j}$. They contain matrices with product $I$ and without a common eigenvector if and only if $(t_1,t_2,t_3)$ lies in the open tetrahedron $\Delta$ of the next proposition \cite[Prop.~3.1, Lemma~3.5]{JeffreyWeitsman}. The point $\theta(N)$ there gives in the same way the eigenvalues of the holonomies around the three cone points, for the connection that belongs to the residue group of $N$. The first of the three holonomies is multiplied by the sign $(-1)^{N\seifb_0}$, so that their product is $I$.

\begin{proposition}[Residue groups and flat connections; Hikami \cite{HikamiBrieskorn}, Jeffrey--Weitsman \cite{JeffreyWeitsman}, Kitano--Yamaguchi \cite{KitanoYamaguchi}, Andersen--Mistegård \cite{AndersenMistegard}]\label{prop:residueflat}
Let $\seif$, $\seifa_j$, $\seifb_j$, $\seifb_0$ and $\seifL$ be as in Definition~\ref{def:residuegroup}, and let $N\ge1$ be divisible by no $\seifa_j$. Put $x_j=N\seifb_j/2\seifa_j$, let $\langle t\rangle\in[0,\frac12]$ be the distance from $t\in\R$ to $\Z$, $\theta(N)=\big(\langle x_1+N\seifb_0/2\rangle,\langle x_2\rangle,\langle x_3\rangle\big)$, and
\[
\Delta=\{(t_1,t_2,t_3):\ |t_1-t_2|<t_3<\min(t_1+t_2,\,1-t_1-t_2)\}.
\]
\begin{enumerate}
\item $W(N)=S(N)\,r(N)$ with $S(N)\in\{0,\pm2\}$, and $S(N)\neq0$ if and only if $\theta(N)\in\Delta$.
\item The irreducible flat $\SLC$-connections on $\seif$ with fibre holonomy $(-1)^NI$ and with holonomy of eigenvalues $e^{\pm i\pi N/\seifa_j}$ along the $j$-th exceptional fibre form one conjugacy class. It is conjugate into $\mathrm{SU}(2)$ if $\theta(N)\in\Delta$. Otherwise it is conjugate into $\SL$, and modulo conjugation by $\mathrm{diag}(1,-1)$ it is the Drinfeld--Sokolov image of a classical solution on $\seif$ \PI{8.7}.
\item The map that sends the residue group of $N$ to the class of (2) is a bijection from the set of residue groups onto the set of irreducible flat $\SLC$-connections on $\seif$ modulo gauge transformations.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) This is Hikami's computation, the condition (4.10) in the proof of \cite[Prop.~5]{HikamiBrieskorn}, in the normalization of this paper. By Lemma~\ref{lem:crtgroup}(1) and $\zeta(0,a)=\frac12-a$, $W(N)=r(N)S(N)$ with
\[
S(N)=-\sum_\epsilon\epsilon_1\epsilon_2\epsilon_3\,\saw{\frac{m_\epsilon}{2\seifL}},
\]
where $\saw{t}=t-\lfloor t\rfloor-\frac12$ for $t\notin\Z$ and $m_\epsilon\in(0,2\seifL)$ is the element of Lemma~\ref{lem:crtgroup}(2). By that lemma, $m_\epsilon/2\seifL\equiv\frac{N\seifb_0}2+\sum_j\epsilon_jx_j\pmod1$, and $\frac{N\seifb_0}2$ is an integer or a half-integer. Since $\saw{\frac{N\seifb_0}2-t}=-\saw{\frac{N\seifb_0}2+t}$ for $\frac{N\seifb_0}2+t\notin\Z$, the terms with signs $\epsilon$ and $-\epsilon$ are equal. The linear parts of $\saw{\cdot}$ cancel in the sum, and
\[
S(N)=2F\big(\tfrac{N\seifb_0}2+x_1,x_2,x_3\big),\qquad F(t)=\lfloor t_1+t_2+t_3\rfloor-\lfloor t_1+t_2-t_3\rfloor-\lfloor t_1-t_2+t_3\rfloor+\lfloor t_1-t_2-t_3\rfloor.
\]
At the argument of $F$ no $\pm t_1\pm t_2\pm t_3$ is an integer, since $0<m_\epsilon<2\seifL$. At such points $F$ is invariant under $t_j\mapsto t_j+1$ and changes sign under $t_j\mapsto-t_j$, so $|S(N)|=2|F(\theta(N))|$. The point $\theta(N)$ lies in $(0,\frac12)^3$, since $2x_j=N\seifb_j/\seifa_j$ is not an integer and $N\seifb_0$ is one. For $t\in(0,\frac12)^3$ for which no $\pm t_1\pm t_2\pm t_3$ is an integer, with $[\cdot]$ the indicator of a condition,
\[
F(t)=[t_1+t_2+t_3>1]+[t_3>t_1+t_2]+[t_2>t_1+t_3]-[t_2+t_3>t_1].
\]
At most one of the conditions $t_1+t_2+t_3>1$ and $t_i>t_j+t_k$ holds: $t_i>t_j+t_k$ and $t_j>t_i+t_k$ add to $t_k<0$, and $t_1+t_2+t_3>1$ with $t_i>t_j+t_k$ gives $t_i>\frac12$. On $\Delta$ none of them holds and $F=-1$; if one of them holds, $F=0$.

(2) Let $\seiffib$ be the fibre, $c_j$ the core of the solid torus over the $j$-th cone point and $\seifsec_j$ the loop around the cone point. Then $\seiffib=c_j^{\seifa_j}$ and $\seifsec_j=c_j^{-\seifb_j}$ \PI{A.29(3)}. A connection as in the statement gives the holonomies $A_j$ of the $\seifsec_j$, with the eigenvalues $e^{\mp i\pi N\seifb_j/\seifa_j}=e^{\mp2\pi ix_j}$. With $\seifsec_0=\seiffib^{-\seifb_0}$ for the pair $(1,\seifb_0)$, \PI{A.29(1)} gives $A_1A_2A_3=\delta I$, $\delta=(-1)^{N\seifb_0}$. Conversely, let $A_1,A_2,A_3$ be matrices in $\SLC$ with these eigenvalues and this product. Since $2x_j\notin\Z$, $A_j$ is diagonalizable, so $A_j^{\seifa_j}=(-1)^{N\seifb_j}I$, and with $(-1)^NI$ for $\seiffib$ the relations of \PI{A.29(1)} hold. Let $a\seifa_j+b\seifb_j=1$. Then $c_j=\seiffib^a\seifsec_j^{-b}$, whose holonomy $(-1)^{Na}A_j^{-b}$ has the eigenvalues $e^{\pm i\pi N(a\seifa_j+b\seifb_j)/\seifa_j}=e^{\pm i\pi N/\seifa_j}$. So the connections of the statement correspond to such triples without a common eigenvector.

There is one such triple modulo conjugation, and it has no common eigenvector. We may take $A_1=\diag(\mu,\mu^{-1})$ with $\mu=e^{2\pi ix_1}$, and $\mu^2\neq1$. The diagonal entries $u,v$ of $A_2$ are determined by $u+v=\operatorname{tr}A_2$ and $\mu u+\mu^{-1}v=\operatorname{tr}A_1A_2=\delta\operatorname{tr}A_3$. If $uv=1$, then $u$ is an eigenvalue of $A_2$ and $\delta\mu u$ is one of $A_3$, so some $\frac{N\seifb_0}2\pm x_1\pm x_2\pm x_3$ is an integer, which does not occur by the proof of (1). Hence $uv\neq1$. The two other entries of $A_2$ have the product $uv-1\neq0$, and conjugation by diagonal matrices maps any two choices of them to each other. Neither entry is zero, so $A_1$ and $A_2$ have no common eigenvector. With $A_3=\delta(A_1A_2)^{-1}$ this also shows that the triple exists.

Replacing $A_1$ by $\delta A_1$ makes the product $I$, and the eigenvalues of the three are then $e^{\pm2\pi i\theta_j(N)}$. Such a triple exists in $\mathrm{SU}(2)$ if and only if $\theta(N)$ lies in the closure of $\Delta$ \cite[Prop.~3.1]{JeffreyWeitsman}, whose angles are the $2\pi t_j$. The point $\theta(N)$ is not on the boundary of $\Delta$, since no $\pm\theta_1(N)\pm\theta_2(N)\pm\theta_3(N)$ is an integer. If $\theta(N)\notin\Delta$, the class is therefore not conjugate into $\mathrm{SU}(2)$, and it is conjugate into $\SL$ \cite[Thm.~1.1]{KitanoYamaguchi}. This also follows from the equations for $u$ and $v$. Their right sides are real and $|\mu|=1$, so $(\bar v,\bar u)$ is a solution with $(u,v)$, and $v=\bar u$. The two other entries of $A_2$ have the product $|u|^2-1\neq0$. If $|u|<1$, they can be chosen as $z$ and $-\bar z$, and the triple lies in $\mathrm{SU}(2)$. If $|u|>1$, they can be chosen as $z$ and $\bar z$, and the triple lies in $\mathrm{SU}(1,1)$, which is conjugate to $\SL$ in $\SLC$. Finally, \PI{8.7} identifies the class with $\theta(N)\notin\Delta$, modulo conjugation by $\diag(1,-1)$, with the Drinfeld--Sokolov image of a classical solution.

(3) This is \cite[Prop.~5]{AndersenMistegard} for three exceptional fibres, in another parametrization. In terms of $N$ the proof is as follows. By the last statement of Lemma~\ref{lem:crtgroup}, the residue group determines the fibre holonomy and the eigenvalues along the $c_j$, and it is determined by them. So the map is well defined and injective. Let a connection be irreducible and flat. Its fibre holonomy is central, hence $\pm I$, and it is the $\seifa_j$-th power of the holonomy $C_j$ along $c_j$. So $C_j$ is diagonalizable, with eigenvalues $e^{\pm i\pi n_j/\seifa_j}$, where $(-1)^{n_j}I$ is the fibre holonomy. If $\seifa_j\mid n_j$, then $C_j=\pm I$ and $A_j$ is central. Since $A_1A_2A_3$ is central, the other two commute. The $A_i$ and the fibre holonomy generate the holonomy group \PI{A.29(1)}, so the connection is reducible. Hence $\seifa_j\nmid n_j$ for each $j$. The $n_j$ have the same parity and $\gcd(2\seifa_i,2\seifa_j)=2$ for $i\neq j$, so the Chinese remainder theorem gives an $N\ge1$ with $N\equiv n_j\pmod{2\seifa_j}$ for $j=1,2,3$, and the connection is the image of $\Aflat{N}$.
\end{proof}

For $\brieskorn(2,3,7)$, $(\seifb_1,\seifb_2,\seifb_3)=(1,2,6)$ and $\seifb_0=-2$. The point $\theta(N)$ is $(\frac14,\frac13,t)$, and it lies in $\Delta$ exactly when $\frac1{12}<t<\frac5{12}$.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{cccccl}\toprule
$N$ & $t$ & in $\Delta$ & $S(N)$ & $\CS$ & connection\\\midrule
$1$ & $\frac37$ & no & $0$ & $-\frac1{168}$ & the $\SL$-connection of the Fuchsian solution\\
$5$ & $\frac17$ & yes & $2$ & $-\frac{25}{168}$ & an irreducible flat $\mathrm{SU}(2)$-connection\\
$11$ & $\frac27$ & yes & $2$ & $-\frac{121}{168}$ & an irreducible flat $\mathrm{SU}(2)$-connection\\\bottomrule
\end{tabular}
\end{center}
Here $\CS=-N^2/4\seifL$ is the Chern--Simons invariant modulo $1$. The Fuchsian solution is the classical solution given by the hyperbolic structure of the base, and on $\brieskorn(2,3,7)$ it is the only classical solution modulo gauge transformations \PI{8.10}. The elements of the three groups are listed in Example~\ref{ex:threefibres}(3).

The weight $W(N)$ is a sum of residues without the values of the Gaussian. For $N'\in\Aflat{N}$ the values of the Gaussian at $x=iN'$ and $x=iN$ differ by the factor $e^{-2\pi i\khat t}$ with $4\seifL t=N'^2-N^2$, and $t$ is an integer (Lemma~\ref{lem:crtgroup}(1)). When $\khat$ is a nonzero integer, that is, for $\charge\neq12$ in $6\Z$, the value of the Gaussian is therefore constant on each residue group, and the exceptional sector is the sum over the groups of the weight times this value.

For a classical solution $(\conn,\proj)$ at $\charge\neq0$ put $\lam=\charge/12$. At $\charge=0$ the Hill potential $-\proj/2\lam$ of Paper~I is not defined. For two nonzero central charges $\charge$ and $\charge'$, with $\lam'=\charge'/12$, the map $(\conn,\proj)\mapsto(\conn,\lam'\proj/\lam)$ preserves the Hill potential. It is a bijection of the classical solutions, since it commutes with the Schwarzian laws at the two central charges and preserves the field equations $\curv=0$ and $\covd\proj=0$. The Drinfeld--Sokolov image depends only on $\conn$ and the Hill potential, so the set of the images is the same at every $\charge\neq0$. At $\charge=0$ we call the elements of this set the Drinfeld--Sokolov images of the classical solutions.

\begin{keyresult}
\begin{theorem}[Classical solutions at integer $\khat$; Theorem~D]\label{thm:decoupling}
Let $\seif$, $r(N)$, the residue groups and their weights be as in Definition~\ref{def:residuegroup}, and let the residue group of an irreducible flat $\SLC$-connection be the one that corresponds to it by Proposition~\ref{prop:residueflat}(3). Let $\khat$ be a nonzero integer and $\charge=12+6\khat$.
\begin{enumerate}
\item The residue group of the Drinfeld--Sokolov image of a classical solution has weight zero.
\item The residue group of an irreducible flat $\mathrm{SU}(2)$-connection contributes $\pm2\,r(N)\,e^{-i\pi N^2\khat/2\seifL}$ to $\cR_\seif(\coup_{\seif,\charge})$, for any $N$ in the group.
\end{enumerate}
\end{theorem}
\end{keyresult}
\begin{proof}
At integer $\khat$ the phase $e^{-i\pi N'^2\khat/2\seifL}$ is the same for all $N'$ in a residue group, since $4\seifL\mid N'^2-N^2$ (Lemma~\ref{lem:crtgroup}(1)). The residues at the $N$ divisible by some $\seifa_j$ vanish, so $\cR_\seif(\coup_{\seif,\charge})=\sum_{\Aflat{N}}W(N)\,e^{-i\pi N^2\khat/2\seifL}$. By Proposition~\ref{prop:residueflat}, $W(N)=\pm2r(N)$ exactly for the groups whose connections are conjugate into $\mathrm{SU}(2)$, and the other groups have weight zero and connections conjugate into $\SL$, the Drinfeld--Sokolov images of classical solutions. No irreducible representation into $\SLC$ is conjugate both into $\mathrm{SU}(2)$ and into $\SL$: an invariant positive Hermitian form on $\C^2$ restricts to an invariant inner product on $\R^2$, which puts the image in $\mathrm{SO}(2)$, an abelian group. So the groups of the Drinfeld--Sokolov images of the classical solutions \PI{8.7} have weight zero, which is (1). By Proposition~\ref{prop:residueflat}(3), every irreducible flat $\mathrm{SU}(2)$-connection on $\seif$ is the connection of a residue group, and this group contributes the term in (2). Two irreducible representations into $\mathrm{SU}(2)$ that are conjugate by $g\in\SLC$ are conjugate in $\mathrm{SU}(2)$: the invariant positive Hermitian forms of an irreducible representation are the positive multiples of one form, so $g$ multiplies the standard form by a constant, which is $1$ since $\det g=1$. So irreducible flat $\mathrm{SU}(2)$-connections that are not gauge equivalent have different residue groups.
\end{proof}

At nonzero integer $\khat$ the exceptional part of $\Zcan(\seif)$ is thus a sum over the irreducible flat $\mathrm{SU}(2)$-connections alone. The factor $(2\sinh\pi x)^2$ of the integrand comes from the Haar measure of $\SL$ (Proposition~\ref{prop:haar}), and the classical solutions of the theory give flat $\SL$-connections, but the residues in each of their groups have the sum zero. The term of an irreducible flat $\mathrm{SU}(2)$-connection $\alpha$ has the modulus $\frac12\tors(\alpha)^{1/2}$ (Corollary~\ref{cor:torsion}) and the phase $e^{2\pi i\khat\,\CS(\alpha)}$, with $\CS(\alpha)$ as in Section~\ref{sec:brieskornfinite}, of the one-loop term of $\alpha$ in $\mathrm{SU}(2)$ Chern--Simons theory. It also has the sign $\epsilon_\alpha$ of Theorem~\ref{thm:brieskornfinite}, which need not be the same for all $\alpha$, and a constant phase common to all terms, which differs from that of $\mathrm{SU}(2)$ Chern--Simons theory (Section~\ref{sec:brieskornfinite}).

\begin{corollary}[The contributions of the $\mathrm{SU}(2)$-connections]\label{cor:torsion}
Let $\seif$ and $W(N)$ be as in Definition~\ref{def:residuegroup}, let $\khat$ be a nonzero integer, and let $\alpha$ be an irreducible flat $\mathrm{SU}(2)$-connection on $\seif$ with residue group $\Aflat{N}$. It contributes $e^{-i\pi/4}\cNorm_\seif\,\pi i\,W(N)\,e^{-i\pi N^2\khat/2\seifL}$ to the exceptional part of $\Zcan(\seif)$. The modulus of this contribution is $\frac12\tors(\alpha)^{1/2}$, where
\[
\tors(\alpha)=\frac1\seifL\prod_{j=1}^34\sin^2\frac{\pi N}{\seifa_j}
\]
is the Reidemeister torsion of $\seif$ with coefficients in the adjoint representation of $\alpha$.
\end{corollary}
\begin{proof}
Here $\genus=0$ and $\sgn\eulernumber(\seif)=-1$. By Definition~\ref{def:Z} the exceptional part is
\[
e^{-i\pi/4}\cNorm_\seif\,\pi i\,\cR_\seif,
\]
and Theorem~\ref{thm:decoupling} gives the contribution of $\alpha$. Since $|\cNorm_\seif|=1/2\seifL^{1/2}$ and $|W(N)|=2|r(N)|=\frac8\pi\prod_j|\sin(\pi N/\seifa_j)|$, its modulus is $4\seifL^{-1/2}\prod_j|\sin(\pi N/\seifa_j)|=\frac12\tors(\alpha)^{1/2}$. Freed's formula is $\tors(\alpha)=\seifL^{-1}\prod_j4\sin^2(\pi l_jq_j^*/\seifa_j)$ \cite[\S2]{Freed92}, for the presentation in which the loops $y_j$ around the cone points satisfy $y_j^{\seifa_j}\seiffib^{q_j}=1$ and $y_1y_2y_3=1$, with $\alpha(y_j)$ conjugate to $\mathrm{diag}(e^{i\pi l_j/\seifa_j},e^{-i\pi l_j/\seifa_j})$ and $q_jq_j^*\equiv1\pmod{\seifa_j}$. Absorbing the pair $(1,\seifb_0)$ into the first exceptional fibre gives this presentation, with $q_j\equiv\seifb_j\pmod{\seifa_j}$. By the proof of Proposition~\ref{prop:residueflat}(2), $l_j\equiv\pm Nq_j\pmod{2\seifa_j}$, so $l_jq_j^*\equiv\pm N\pmod{\seifa_j}$, and Freed's torsion is the one stated.
\end{proof}

\begin{remark}[Relation to earlier work]\label{rem:decouplinglit}
Theorem~\ref{thm:decoupling} combines three results. The criterion for a nonzero weight, Proposition~\ref{prop:residueflat}(1), is due to Hikami, the condition (4.10) in the proof of \cite[Prop.~5]{HikamiBrieskorn}, and Hikami also states that the triples of integers $(\ell_1,\ell_2,\ell_3)$ with $0<\ell_j<\seifa_j$ that label the residue groups, four for each group (text after Definition~\ref{def:labels}), and satisfy this condition correspond to the irreducible flat $\mathrm{SU}(2)$-connections \cite[the text after Thm.~6]{HikamiBrieskorn}. That the connections of the groups of weight zero are conjugate into $\SL$ follows from Kitano and Yamaguchi \cite[Thm.~1.1]{KitanoYamaguchi}, and that they are the Drinfeld--Sokolov images of the classical solutions follows from \PI{8.7}. This paper gives one proof for all orders $(\seifa_1,\seifa_2,\seifa_3)$, and it identifies the groups of weight zero with the classical solutions of Perret gravity. The residues are related to $\mathrm{SU}(2)$ data as in Remark~\ref{rem:residuechoice}, and only finitely many of the integers in a residue group are winding numbers of classical solutions on $\seif$ \PI{8.8(1)}. Theorem~\ref{thm:decoupling} is therefore a statement about the residue groups of the classical solutions, and it is not a computation over their strata. At non-integer $\khat$ the values of the Gaussian can vary within a residue group, and the groups of the classical solutions can contribute (Section~\ref{sec:checkpoint3}).

The earlier results are the following. The density $\densX\seif$ is the integrand of the formula of Lawrence and Rozansky \cite[(4.8)]{LawrenceRozansky} for the Witten--Reshetikhin--Turaev invariant of a Seifert fibred homology sphere, whose residue terms they attribute to the irreducible connections. The residue groups are the supports of the periodic functions in Hikami's Eichler integrals. For all Seifert fibred homology spheres, Andersen, Han, Li, Mistegård, Sauzin and Sun \cite[(5.45), Prop.~5.6, Cor.~B.18]{AndersenHLMSS} prove that the terms whose indices lie outside a set $R$ \cite[(5.4)]{AndersenHLMSS} vanish. This is a step of their proof of Witten's asymptotic expansion conjecture, and they identify $R$ with the set of components of the moduli space of irreducible flat $\mathrm{SU}(2)$-connections \cite[Thm.~5.1]{AndersenHLMSS}. Corollary~\ref{cor:torsion} is the one-loop factor of Rozansky \cite[(4.6)]{Rozansky95} and of Hikami \cite[Thm.~14]{HikamiBrieskorn}. For $\brieskorn(2,3,7)$, Gukov, Mari\~no and Putrov \cite[(3.63), (3.70)]{GMP} showed that the residues of the $\SL$-connection sum to zero. These are the residues of the group $\Aflat[(2,3,7)]{1}$, whose connection is the Drinfeld--Sokolov image of the Fuchsian solution. The vanishing is computed for $\brieskorn(2,5,7)$ by Chun \cite[\S5]{Chun17} and for $\brieskorn(2,3,11)$ by Wu \cite[\S4]{Wu21}, and Adams, Costin, Dunne, Gukov and \"Oner \cite[\S5, remark (4), Table~1]{AdamsCostinDunneGukovOner} observe it for $\brieskorn(2,3,p)$. For every Brieskorn sphere with three exceptional fibres, Cheng, Chun, Ferrari, Gukov and Harrison \cite[\S4.3, (4.30)--(4.33)]{CCFGH} predict that the groups of poles with regularized sum zero correspond to the irreducible flat $\SLC$-connections that are not conjugate into $\mathrm{SU}(2)$, and they state this for the sets of Chern--Simons invariants, while Hikami's criterion and Theorem~\ref{thm:decoupling} are statements on each connection. On $\brieskorn(2,3,35)$ the groups $\Aflat[(2,3,35)]{1}$ and $\Aflat[(2,3,35)]{29}$ have the same Chern--Simons invariant, since $29^2-1=840$. The first has nonzero weight, and the second has weight zero. Hikami \cite[the text before (4.11)]{HikamiBrieskorn} counts the groups of weight zero by the triples of integers $0<\ell_j<\seifa_j$ with $\sum_j\ell_j/\seifa_j<1$, and Kitano and Yamaguchi \cite[Thm.~3.1, Rem.~2.9]{KitanoYamaguchi} label the connections that are not conjugate into $\mathrm{SU}(2)$ by the same triples.
\end{remark}

\begin{proposition}[The resurgence data of $\brieskorn(2,3,7)$ from the fibre operators]\label{prop:gmp237}
Let $\seif=\brieskorn(2,3,7)=\seif(0;(2,1),(3,-1),(7,-1))$. The integrand of the sectors satisfies
\[
\Big(\prod_j\fibconst{\cmpl{j}}\Big)\,\densX\seif(x)\,e^{i\pi x^2/\coup_{\seif,\charge}}=(2\sinh\pi x)^2\prod_j\cO_{\cmpl{j}}(x),
\]
with the operators $\cO_{\cmpl{j}}$ of the three exceptional fibres, for any completions $\cmpl{j}$ of the three pairs. On the real half-axis $(2\sinh\pi x)^2$ is $2|\khat|$ times the inverse of the handle operator of Table~\ref{tab:ops}. In the variable $z=\pi x/42$:
\begin{enumerate}
\item $\densX\seif(42z/\pi)=2\sinh(6z)\sinh(14z)/\cosh(21z)$. This is the function that governs the Borel transform of the perturbative expansion of the $\mathrm{SU}(2)$ Chern--Simons partition function of $\seif$ around the trivial connection \cite[(3.64)--(3.65)]{GMP}.
\item At the pole $z=N\pi i/42$ the Gaussian is $e^{-i\pi N^2\khat/84}=e^{2\pi i\khat\,\CS(N)}$, with $\CS(N)=-N^2/168$ the instanton action of this pole. This value of the Gaussian is the factor $e^{2\pi ikS}$ of the pole in \cite[(3.66)]{GMP}, with $k=\khat$ and $S=\CS(N)$. The residue of $\densX\seif$ in $z$ is $\frac\pi{42}r(N)$, which is the residue listed after \cite[(3.65)]{GMP}, with the same sign.
\item For integers $\khat=K\ge2$, the levels of Gukov, Mari\~no and Putrov, the transseries parameters of \cite[(3.63), (3.69)]{GMP}, which are the coefficients of the terms of the irreducible flat connections, are $n_\alpha=\frac12|S(N)|$ for the connection $\alpha$ of the residue group $\Aflat{N}$, with $S(N)$ as in Proposition~\ref{prop:residueflat}(1). They are $1$ for the two irreducible $\mathrm{SU}(2)$-connections and $0$ for the $\SL$-connection, the Drinfeld--Sokolov image of the Fuchsian solution.
\end{enumerate}
\end{proposition}
\begin{proof}
The operator $\cO_{\cmpl{j}}$ contributes $\fibconst{\cmpl{j}}$, the ratio $\sinh(\pi x/\seifa_j)/\sinh\pi x$ of Weyl factors and the Gaussian $e^{i\pi\seifb_j\khat x^2/2\seifa_j}$. Since $1/\coup_{\seif,\charge}=\khat\sum_j\seifb_j/2\seifa_j$, the Gaussians multiply to $e^{i\pi x^2/\coup_{\seif,\charge}}$, and with the handle factor the Weyl factors give $\densX\seif$. (1) Since $2\sinh\pi x=4\sinh\frac{\pi x}2\cosh\frac{\pi x}2$, $\densX\seif(x)=2\sinh\frac{\pi x}3\sinh\frac{\pi x}7/\cosh\frac{\pi x}2$, which is the stated function at $x=42z/\pi$. (2) The Gaussian is that of Definition~\ref{def:residuegroup} with $\seifL=42$, and $-N^2\khat/84=2\khat\,\CS(N)$. Residues in $z$ are $\frac\pi{42}$ times residues in $x$, which are the $r(N)$. On the three residue groups $\Aflat{1}$, $\Aflat{5}$, $\Aflat{11}$ they are $\pm\frac{i\sin(\pi/7)}{7\sqrt3}$, $\mp\frac{i\sin(2\pi/7)}{7\sqrt3}$ and $\mp\frac{i\sin(3\pi/7)}{7\sqrt3}$, with the signs of Lemma~\ref{lem:crtgroup}(1). (3) For $0<a<84$ and congruences modulo $84$, the $\zeta$-regularized value of $\sum_{n\equiv a}1-\sum_{n\equiv-a}1$ over $n\ge1$ is $\zeta(0,\frac a{84})-\zeta(0,1-\frac a{84})=1-\frac a{42}$, the regularization of \cite[(3.46)--(3.47)]{GMP}. The sum of these values over the four $a$ in $\Aflat{N}$ with $r(a)=r(N)$ is $S(N)$. A term with transseries parameter $1$ has the modulus $2\pi|\cNorm_\seif\,r(N)|$ (Remark~\ref{rem:gmpcompare}), and the term of the group has the modulus $\pi|\cNorm_\seif\,S(N)\,r(N)|$. The parameter is therefore $\frac12|S(N)|$. By Proposition~\ref{prop:residueflat}, $|S(N)|=2$ for the groups $\Aflat{5}$ and $\Aflat{11}$ of the two irreducible $\mathrm{SU}(2)$-connections and $S(1)=0$ for the group of the $\SL$-connection, the Drinfeld--Sokolov image of the Fuchsian solution \PI{8.10}.
\end{proof}

\subsection{Brieskorn spheres at \texorpdfstring{$\charge=12\mp6K$}{c = 12 -/+ 6K}}\label{sec:brieskornfinite}

Let $\seif$ be a Brieskorn sphere with three exceptional fibres, oriented as a link. At a nonzero integer $\khat$ the elliptic part of $\Zcan(\seif)$ is $\sqrt2$ times an $\mathrm{SU}(2)$ invariant, that of $-\seif$ at $\charge=12-6K$ and that of $\seif$ at $\charge=12+6K$ (Proposition~\ref{prop:brieskornell}). The exceptional part is a sum over the irreducible flat $\mathrm{SU}(2)$-connections (Theorem~\ref{thm:decoupling}).

Let $\seif=\brieskorn(\seifa_1,\seifa_2,\seifa_3)$, oriented as a link, and let $\alpha$ be an irreducible flat $\mathrm{SU}(2)$-connection on $\seif$ with the residue group $\Aflat{N}$. Let $\tors(\alpha)$ be its Reidemeister torsion (Corollary~\ref{cor:torsion}), $\CS(\alpha)\equiv-N^2/4\seifL\pmod1$ its Chern--Simons invariant, which is $1/8\pi^2$ times the value in Proposition~\ref{prop:residues}, and $\epsilon_\alpha$ the sign of the real number $\pi i\,W(N)$. The Dedekind phase $\dphase\seif$ is that of Definition~\ref{def:phiX}.

\begin{keyresult}
\begin{theorem}[Brieskorn spheres at $\charge=12\mp6K$; Theorem~E]\label{thm:brieskornfinite}
Let $\seif=\brieskorn(\seifa_1,\seifa_2,\seifa_3)$, oriented as a link, and let $K$ be a positive integer. Then
\begin{align*}
\Zcan(\seif)&=\sqrt2\,\WRT{K-2}(-\seif)-e^{i\pi\dphase\seif/2K}\sum_\alpha\epsilon_\alpha\,\tfrac12\tors(\alpha)^{1/2}e^{-2\pi iK\,\CS(\alpha)}&&(\charge=12-6K),\\
\Zcan(\seif)&=\sqrt2\,\WRT{K-2}(\seif)-e^{-i\pi\dphase\seif/2K}\sum_\alpha\epsilon_\alpha\,\tfrac12\tors(\alpha)^{1/2}e^{2\pi iK\,\CS(\alpha)}&&(\charge=12+6K),
\end{align*}
where $\alpha$ runs over the irreducible flat $\mathrm{SU}(2)$-connections on $\seif$ modulo gauge transformations. The first term is the elliptic part of $\Zcan(\seif)$, and the second is the exceptional part.
\end{theorem}
\end{keyresult}
\begin{proof}
The elliptic parts are those of Proposition~\ref{prop:brieskornell}. The exceptional part is $e^{-i\pi/4}\cNorm_\seif\,\pi i\,\cR_\seif$ (Definition~\ref{def:Z}). At integer $\khat$ the proof of Theorem~\ref{thm:decoupling} gives $\cR_\seif=\sum_\alpha W(N_\alpha)e^{-i\pi N_\alpha^2\khat/2\seifL}$ over the irreducible flat $\mathrm{SU}(2)$-connections $\alpha$, with $N_\alpha$ any element of the residue group of $\alpha$. Here $\pi iW(N)=\pi iS(N)r(N)=4S(N)(-1)^N\prod_j\sin(\pi N/\seifa_j)$ is real, of sign $\epsilon_\alpha$, and by Corollary~\ref{cor:torsion}, $|\cNorm_\seif\,\pi i\,W(N)|=\frac12\tors(\alpha)^{1/2}$, so $\cNorm_\seif\,\pi iW(N)$ is $\epsilon_\alpha\frac12\tors(\alpha)^{1/2}$ times the phase of $\cNorm_\seif$. By Definition~\ref{def:phiX} with $\sgn\eulernumber(\seif)=-1$, $e^{-i\pi/4}\cNorm_\seif/|\cNorm_\seif|=e^{-i\pi/4}e^{-3i\pi/4}e^{-i\pi\dphase\seif/2\khat}=-e^{-i\pi\dphase\seif/2\khat}$. Hence at $\khat=\mp K$ the exceptional part is
\[
-e^{-i\pi\dphase\seif/2\khat}\sum_\alpha\epsilon_\alpha\,\tfrac12\tors(\alpha)^{1/2}e^{-i\pi N_\alpha^2\khat/2\seifL}.
\]

It remains to show that $-N^2/4\seifL$ is the Chern--Simons invariant of $\alpha$ modulo $1$, on $\seif$ oriented as a link \cite[(1.1)]{FreedGompf}, so that $e^{-i\pi N^2\khat/2\seifL}=e^{2\pi i\khat\,\CS(\alpha)}$. Freed and Gompf \cite[(2.22)]{FreedGompf} consider $\mathrm{SU}(2)$-matrices with the eigenvalues $e^{\pm\pi i\ell_j/\seifa_j}$ around the cone points, and their formula is $\CS(\alpha)\equiv-e^2/4\seifL$ with $e=\sum_j\ell_j\seifL/\seifa_j$. Let the pair $(1,\seifb_0)$ be included in the first pair, so that $\seifb_1$ is replaced by $\seifb_1+\seifb_0\seifa_1$. By the proof of Proposition~\ref{prop:residueflat}(2), $\ell_j\equiv\pm N\seifb_j\pmod{2\seifa_j}$. By Lemma~\ref{lem:crtgroup}(2), $e$ is then an element of $\Aflat{N}$, and by Lemma~\ref{lem:crtgroup}(1), $e^2\equiv N^2\pmod{4\seifL}$.
\end{proof}

The same residues occur in the $\mathrm{SU}(2)$ invariant, with another constant factor. At $\charge=12+6K$ the coupling is positive, and the rotation identity (Theorem~\ref{thm:rotation}) and Proposition~\ref{prop:brieskornell} give
\[
\WRT{\ksu}(\seif)=\cNorm_\seif\big(\cH_\seif-\pi i\,\cR_\seif\big),\qquad\Zcan(\seif)=\sqrt2\,\cNorm_\seif\Big(\cH_\seif-\tfrac{1+i}2\,\pi i\,\cR_\seif\Big),
\]
with the sectors at $\coup_{\seif,\charge}$. The $\zeta$-regularized sum $\cR_\seif$ is here the finite sum
\[
\cR_\seif(\coup_{\seif,\charge})=\sum_{N=1}^{2\seifL-1}\Res_{x=iN}\frac{\densX\seif(x)\,e^{i\pi x^2/\coup_{\seif,\charge}}}{1-e^{-2\pi Kx}}.
\]
Let $\rho(N)$ be the residue of $\densX\seif(x)e^{i\pi x^2/\coup_{\seif,\charge}}$ at $x=iN$, which has period $2\seifL$ in $N$. Since $(1-e^{-2\pi Kx})^{-1}=\frac1{2\pi K(x-iN)}+\frac12+O(x-iN)$ at $x=iN$, the term $N$ of the sum is $\big(\frac12-\frac N{2\seifL}\big)\rho(N)-\frac1{2\pi K}\fp\densE\seif(N)\,e^{-i\pi KN^2/2\seifL}$. The first parts have the sum $\cR_\seif$ by Definition~\ref{def:zeta}, and the second parts have the sum zero by Lemma~\ref{lem:wallzero} for $-\seif$, since $\densE\seif(0)=0$. With this sum the first formula is the decomposition of Lawrence and Rozansky \cite[\S4.5, (4.8)]{LawrenceRozansky} into an integral, which they attribute to the trivial connection, and a finite sum of residues, which they attribute to the irreducible connections. In these terms $\Zcan(\seif)$ is $\sqrt2$ times the invariant with the contribution of every irreducible flat connection multiplied by $\frac{1+i}2$.

\begin{remark}[Orientation, and what Theorem~\ref{thm:brieskornfinite} rests on]\label{rem:brieskorncontent}
At $\charge=12-6K$ both terms of Theorem~\ref{thm:brieskornfinite} are $\mathrm{SU}(2)$ data of $-\seif$ at level $\ksu$: $\WRT{\ksu}(-\seif)$, and $e^{2\pi i\khat\,\CS(\alpha)}=e^{2\pi iK\,\CS_{-\seif}(\alpha)}$ with $\CS_{-\seif}(\alpha)=-\CS(\alpha)$, Witten's phase for $-\seif$ \cite[(1.32)]{FreedGompf}. At $\charge=12+6K$ they are data of $\seif$. This is expected: the bare level at $\charge=12-6K$ is $-\ksu$, and $\mathrm{SU}(2)$ Chern--Simons theory at level $-\ksu$ on $\seif$ is the theory at level $\ksu$ on $-\seif$ (Remark~\ref{rem:compactconventions}). At integer $\khat$ every analytic input is an $\mathrm{SU}(2)$ result. For the elliptic part these are Jeffrey's formula (Lemma~\ref{lem:coloredjeffrey}), and Freed and Gompf \cite[(1.4)]{FreedGompf} and Hansen \cite[Thm.~8.4]{Hansen} for the framings. For the exceptional part they are Hikami's condition (4.10) in the proof of \cite[Prop.~5]{HikamiBrieskorn} for the vanishing weights, and Freed \cite[\S2]{Freed92} and Rozansky \cite[(4.6)]{Rozansky95} for the moduli of the others. The identities for the elliptic part were proved earlier by Hikami \cite[Thms.~9, 10]{HikamiBrieskorn}, by Lawrence and Zagier \cite[Thms.~1, 3]{LZ}, and by Andersen, Han, Li, Mistegård, Sauzin and Sun \cite[Cor.~4.1, Thm.~1.2(ii)]{AndersenHLMSS}. What is specific to this theory is the combination of the two terms with the constants of Definition~\ref{def:Z}, and the theorem that the groups of weight zero are those of the classical solutions (Theorem~\ref{thm:decoupling}).
\end{remark}

\begin{remark}[$\brieskorn(2,3,5)$ at $\charge=30$]\label{rem:sigma235c30}
Let $\seif=\brieskorn(2,3,5)$ and $\charge=30$, so that $\khat=K=3$ and $\ksu=1$. By Proposition~\ref{prop:explicit237}(3), $J_\seif(e^{2\pi i/3})=1$, so $\WRT1(\brieskorn(2,3,5))=\WRT1(S^3)=2^{-1/2}$, and the elliptic part $\sqrt2\,\WRT1(\seif)$ of $\Zcan(\seif)$ is $1$. Both signs $\epsilon_\alpha$ are $-1$, and $\frac12\tors(\alpha)^{1/2}=(2/5)^{1/2}|\sin(\pi N_\alpha/5)|$ for the two connections, with $N_\alpha=1,7$, which is $(2/5)^{1/2}\sin(\pi/5)$ and $(2/5)^{1/2}\sin(2\pi/5)$. With $\dphase\seif=\frac{181}{30}$, Theorem~\ref{thm:brieskornfinite} gives
\[
Z_{30}(\brieskorn(2,3,5))=1+\sqrt{\tfrac25}\;e^{-181\pi i/180}\Big(\sin\tfrac\pi5\,e^{-\pi i/20}+\sin\tfrac{2\pi}5\,e^{-49\pi i/20}\Big).
\]
\end{remark}

\subsection{Rational central charge}\label{sec:excrational}

Let $\seif=\brieskorn(\seifa_1,\seifa_2,\seifa_3)$, oriented as a link, with the notation of Definition~\ref{def:residuegroup}, and let $\khat\neq0$ be rational. Two roots of unity enter $\Zcan(\seif)$. The elliptic part is $\Zcan(S^3)$ times a function of the root of unity $q$ of Theorem~\ref{thm:rationalc}. The values of the Gaussian at the points of one residue group differ by powers of $\tilde q=e^{2\pi i\khat}$. At integer $\khat$, $\tilde q=1$, and the term of each group is its weight times one value of the Gaussian. At other rational $\khat$ the term of each group contains the value at $\tilde q$ of a function on the roots of unity (Proposition~\ref{prop:excrational}(1)), and the terms of the classical solutions need not vanish.

\begin{remark}[The root of unity]\label{rem:rationalc}
The root of unity of Theorem~\ref{thm:rationalc} is $q=e^{-2\pi i/\khat}=e^{12\pi i/(12-\charge)}$, so, when $1/\khat$ is not an integer, the elliptic part of $\Zcan(\seif)$ divided by $\Zcan(S^3)$ depends on $\charge$ only through $1/\khat$ modulo $1$. At $\khat=\mp K$, where $q=e^{\pm2\pi i/K}$, Theorem~\ref{thm:rationalc} is the elliptic part of Theorem~\ref{thm:brieskornfinite}. When $1/\khat$ is an integer, $\Zcan(S^3)=0$ and the elliptic part vanishes. The function $J_{-\seif}$ is Habiro's unified invariant of $-\seif$ \cite[Thm.~1.2, Thm.~11.1]{Habiro}, and $J_{-\seif}(q)=J_\seif(q^{-1})$ \cite[Prop.~12.1(2)]{Habiro}. For $\brieskorn(2,3,5)$, Theorem~\ref{thm:rationalc} at every rational $\khat$ is the identity of Lawrence and Zagier \cite[Thm.~1]{LZ} at $e^{2\pi i/\khat}$.
\end{remark}

\begin{definition}[Triples and the densities with Wilson lines]\label{def:labels}
For a triple $\ell=(\ell_1,\ell_2,\ell_3)$ of positive integers put $N_\ell=\seifL(1-\sum_j\ell_j/\seifa_j)$. If $\ell_j<\seifa_j$ for $j=1,2,3$, then $\ell$ is a \emph{triple of} the residue group $\Aflat{N_\ell}$. The \emph{minimal triple} of a residue group is its triple with the smallest value of $\sum_j\ell_j/\seifa_j$. It exists and is unique (text after this definition). For a triple $\ell$ of $\Aflat{N_\ell}$ and for $n$ in this group let $\sgn_\ell(n)=\epsilon_1\epsilon_2\epsilon_3$, where $n\equiv\epsilon_jN_\ell\pmod{2\seifa_j}$, and for the other integers $n$ let $\sgn_\ell(n)=0$. Let $\delta_\ell=-1$ if $\sum_j\ell_j/\seifa_j>1$ and $\delta_\ell=0$ otherwise.

For a triple $\ell$ of positive integers put
\[
\densE\seif^\ell(\transl)=\frac{\prod_j2\sin(\pi\ell_j\transl/\seifa_j)}{2\sin\pi\transl}.
\]
This is the density with a Wilson line of the irreducible representation of $\mathrm{SU}(2)$ of dimension $\ell_j$ along the $j$-th exceptional fibre. Let $w^\ell(n)$ be its Fourier coefficients and $\cZ^{\mathrm{ell}}_{\seif,\ell}$ its elliptic sector, defined as for $\densE\seif$ (Definition~\ref{def:sectors}, Proposition~\ref{prop:fourier}). For a triple $\ell$ of a residue group and a root of unity $\tilde q$ put
\[
B_\ell(\tilde q)=\sum^\zeta_{n\ge1}w^\ell(n)\,\tilde q^{-(n^2-N_\ell^2)/4\seifL}.
\]
On $n\ge1$ the function $w^\ell$ is the sum of a periodic function and a function with finite support. The regularized sum is applied to the periodic function, and the sum over the finite support is an ordinary sum, as in Definition~\ref{def:shiftedell}.
\end{definition}

The exponents in $B_\ell$ are integers. If $w^\ell(n)\neq0$, then $n\equiv\seifL+\sum_j\epsilon_j\ell_j\seifL/\seifa_j\pmod{2\seifL}$ for some signs $\epsilon_j$, so $n\equiv\pm N_\ell\pmod{2\seifa_j}$ for each $j$, and $4\seifL$ divides $n^2-N_\ell^2$ (Lemma~\ref{lem:crtgroup}(1)). No $\seifa_j$ divides $N_\ell$, since $N_\ell\equiv-\ell_j\seifL/\seifa_j\pmod{\seifa_j}$, so the residue group of $N_\ell$ is defined. There are $\prod_j(\seifa_j-1)$ triples with $0<\ell_j<\seifa_j$ and $\frac14\prod_j(\seifa_j-1)$ residue groups. Every residue group has a triple, and replacing two entries $\ell_i,\ell_j$ of a triple by $\seifa_i-\ell_i,\seifa_j-\ell_j$ gives a triple of the same group (proof of Proposition~\ref{prop:excrational}(1)). The four triples obtained in this way are therefore all the triples of the group. Two of them with the same value of $\sum_j\ell_j/\seifa_j$ would give $\ell_i/\seifa_i+\ell_j/\seifa_j=1$, which is impossible for coprime $\seifa_i,\seifa_j$ and $0<\ell_i<\seifa_i$. The minimal triple is therefore unique. For $\ell=(1,1,1)$ the density is $\densE\seif$. By \PI{8.8}, the classical solutions on $\seif$ modulo gauge transformations correspond to the triples $\ell$ of residue groups with $\sum_j\ell_j/\seifa_j<1$, and $N_\ell$ is the winding number of the solution. When $\sum_j1/\seifa_j<1$, $(1,1,1)$ is the triple of the Fuchsian solution \PI{6.8(3)}.

\begin{proposition}[The exceptional part at rational central charge; after Hikami \cite{HikamiBrieskorn}, Putrov--Singh \cite{PutrovSingh}]\label{prop:excrational}
Let $\seif$, $r(N)$, $W(N)$ and the residue groups be as in Definition~\ref{def:residuegroup}, let $\charge\neq12$ be rational, and put $\tilde q=e^{2\pi i\khat}$.
\begin{enumerate}
\item Every residue group has a triple. With $\ell$ the minimal triple of each residue group,
\[
\cR_\seif(\coup_{\seif,\charge})=\sum_{\Aflat{N_\ell}}e^{-i\pi\khat N_\ell^2/2\seifL}\big(W(N_\ell)-2\,r(N_\ell)\,B_\ell(\tilde q)\big),
\]
with the function $r$ of Definition~\ref{def:residuegroup}. Moreover $W(N_\ell)=2\delta_\ell\,r(N_\ell)$ and $B_\ell(1)=0$.
\item If $\sum_j1/\seifa_j<1$, put $n_0=\seifL(1-\sum_j1/\seifa_j)$. Then the residue group of the Fuchsian solution is $\Aflat{n_0}$, its minimal triple is $(1,1,1)$, $W(n_0)=0$, and its term is
\[
-2\,r(n_0)\,e^{-i\pi\khat n_0^2/2\seifL}\,B_{(1,1,1)}(\tilde q)=-4i\,r(n_0)\sin(\pi\khat)\,e^{-i\pi\dphase\seif\khat/2}\,J_{-\seif}(\tilde q).
\]
Here $J_{-\seif}$ is the function of Theorem~\ref{thm:rationalc}(1), and $\dphase\seif$ is the Dedekind phase (Definition~\ref{def:phiX}).
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Let $N$ be divisible by no $\seifa_j$. By Lemma~\ref{lem:crtgroup}(2), $N_\ell\equiv m_\epsilon\pmod{2\seifL}$ in the following two cases. In the first, $N\seifb_0$ is odd and $\ell_j\equiv-\epsilon_jN\seifb_j\pmod{2\seifa_j}$ for every $j$. In the second, $N\seifb_0$ is even, this congruence holds for two of the $j$, and $\ell_j\equiv\seifa_j-\epsilon_jN\seifb_j\pmod{2\seifa_j}$ for the third. For each $j$ the two choices of $\epsilon_j$ give residues that are negatives of each other modulo $2\seifa_j$ and differ from $0$ and $\seifa_j$, so one of them lies in $(0,\seifa_j)$. Hence $\Aflat{N}$ has a triple. Replacing two entries $\ell_i,\ell_j$ of a triple by $\seifa_i-\ell_i,\seifa_j-\ell_j$ replaces $N_\ell$ by $\iota_i\iota_j(N_\ell)$ modulo $2\seifL$, with the involutions of the proof of Lemma~\ref{lem:wallzero}, so the result is a triple of the same group.

Let $\ell$ be the minimal triple of a residue group, which is then $\Aflat{N_\ell}$, and let $n_\epsilon=\seifL+\sum_j\epsilon_j\ell_j\seifL/\seifa_j$, so that $n_{(-,-,-)}=N_\ell$ and $\sgn_\ell(n_\epsilon)=-\epsilon_1\epsilon_2\epsilon_3$. Since $\densE\seif^\ell=-\prod_j(u^{\ell_j\seifL/\seifa_j}-u^{-\ell_j\seifL/\seifa_j})/(u^\seifL-u^{-\seifL})$ with $u=e^{i\pi\transl/\seifL}$, averaging its expansions at $u=0$ and $u=\infty$ gives $w^\ell(n)=-\frac12\sgn_\ell(n)$ for $n\ge1$, except at $n=n_\epsilon-2\seifL$ for the $\epsilon$ with $\sum_j\epsilon_j\ell_j/\seifa_j>1$, where $w^\ell(n)=\frac12\sgn_\ell(n)$. If exactly one $\epsilon_j$ is positive, this sum is less than $1$. If exactly two are positive, complementing the corresponding two entries of $\ell$ would give a triple $\ell'$ of $\Aflat{N_\ell}$ with $\sum_j\ell'_j/\seifa_j<1<\sum_j\ell_j/\seifa_j$, contrary to minimality. So the only exception is $n=-N_\ell$ when $\sum_j\ell_j/\seifa_j>1$, where $n^2=N_\ell^2$. With $S_\ell(\tilde q)=\sum^\zeta_{N'\ge1}\sgn_\ell(N')\tilde q^{-(N'^2-N_\ell^2)/4\seifL}$, the sum over the $N'$ in $\Aflat{N_\ell}$, it follows that $B_\ell(\tilde q)=-\frac12S_\ell(\tilde q)+\delta_\ell$. Since $n_\epsilon\equiv\epsilon_j\ell_j\seifL/\seifa_j\not\equiv0\pmod{\seifa_j}$, $w^\ell(0)=0$, and as in the proof of Theorem~\ref{thm:rationalc}, $2B_\ell(1)$ is the Abel sum at $\transl=0$ of the Fourier series of $\densE\seif^\ell$, which is $\densE\seif^\ell(0)=0$; the proof of Lemma~\ref{lem:fpzeta} applies to $\densE\seif^\ell$, a rational function of $e^{i\pi\transl/\seifL}$ with poles at the $2\seifL$-th roots of unity. Since $r(N')=\sgn_\ell(N')r(N_\ell)$ on $\Aflat{N_\ell}$, $W(N_\ell)=r(N_\ell)S_\ell(1)=2\delta_\ell r(N_\ell)$, and so $r(N_\ell)S_\ell(\tilde q)=W(N_\ell)-2r(N_\ell)B_\ell(\tilde q)$. The residue at $x=iN'$ is $r(N')e^{-i\pi\khat N'^2/2\seifL}$ (Definition~\ref{def:residuegroup}), which on $\Aflat{N_\ell}$ is $r(N_\ell)\sgn_\ell(N')e^{-i\pi\khat N_\ell^2/2\seifL}\tilde q^{-(N'^2-N_\ell^2)/4\seifL}$. Summing over $N'\ge1$ and over the residue groups gives (1).

(2) The triple $(1,1,1)$ has $N_{(1,1,1)}=n_0$ and the smallest $\sum_j\ell_j/\seifa_j$ of all triples, so it is the minimal triple of $\Aflat{n_0}$, and $\delta_{(1,1,1)}=0$ and $W(n_0)=0$, since $\sum_j1/\seifa_j<1$. As $\densE\seif^{(1,1,1)}=\densE\seif$, the proof of Theorem~\ref{thm:rationalc} gives $B_{(1,1,1)}(\tilde q)=F(\tilde q)=(\tilde q-1)\tilde q^{-y_\seif/4}J_{-\seif}(\tilde q)$ for $\tilde q\neq1$, with $F$ and $y_\seif$ as in that proof, and both sides vanish at $\tilde q=1$. Since $\tilde q^{-y_\seif/4}e^{-i\pi\khat n_0^2/2\seifL}=e^{-i\pi\khat}e^{-i\pi\dphase\seif\khat/2}$ and $\tilde q-1=2ie^{i\pi\khat}\sin(\pi\khat)$, this gives (2).
\end{proof}

The substitution $\khat\mapsto-1/\khat$ exchanges $q$ and $\tilde q$. The elliptic part contains the invariant $J_{-\seif}$ at $q$, and if $\sum_j1/\seifa_j<1$, the term of the Fuchsian solution contains the same function at $\tilde q$, with the factor $\sin(\pi\khat)$, which vanishes at integer $\khat$. The other classical solutions have terms with other functions $B_\ell$. An example of Chung \cite[App.~A.2, (A.20)--(A.25)]{Chung21} shows that a group of residues whose sum is zero at the integer levels can have a nonzero sum at a rational level. The example is a Seifert fibration over $\orbsphere{2,3,7}$ with $|H_1|=5$, at levels with denominator $11$.

\begin{remark}[Comparison with Putrov and Singh]\label{rem:putrovsingh}
At every rational $\khat\neq0$ the partition function $\Zcan(\seif)$ is a sum of the same terms as the decomposition of the Witten--Reshetikhin--Turaev invariant of $\seif$ by Putrov and Singh \cite[(69)--(78), Thm.~1]{PutrovSingh}, with other coefficients. They prove their decomposition as an asymptotic expansion at the rational level $r/s=\khat$, for $r\ge3$ odd and $s\equiv1\pmod4$. Put $\xi=e^{2\pi i/\khat}=q^{-1}$ and $\tilde\xi=e^{-2\pi i\khat}=\tilde q^{-1}$.
\begin{enumerate}
\item Their $\brieskorn(p_1,p_2,p_3)$, with Euler number $1/\seifL$ in their convention, is $\seif$ oriented as a link, and their invariants $\tau$ and $W$ \cite[(27), (28)]{PutrovSingh} at $\xi$ are $J_\seif(\xi)=J_{-\seif}(q)$ and $(\xi-1)J_\seif(\xi)$.
\item An irreducible flat $\SLC$-connection $A$ with rotation numbers $a$ \cite[(54)]{PutrovSingh} is the connection of $\Aflat{N_a}$, with $N_a=\seifL(1-\sum_ja_j/\seifa_j)$ as in Definition~\ref{def:labels}, and their value $\CS(A)$ \cite[(55)]{PutrovSingh} is $-N_a^2/4\seifL$ modulo $1$. Let $\ell$ be the minimal triple of this group. Their periodic function \cite[(42)]{PutrovSingh} is $\sgn_\ell$, and $r(N_\ell)=-\frac i\pi(\seifL/2)^{1/2}\mathsf S_{(1,1,1),a}$ with Hikami's $S$-matrix normalized as in \cite[(49)]{PutrovSingh}. For every lift of $\CS(A)$ to $\Q$ the term of $A$ in Proposition~\ref{prop:excrational}(1) is $2\,r(N_\ell)\,e^{2\pi i\khat\,\CS(A)}P_A(\tilde\xi)$, with their $P_A$ \cite[(70)]{PutrovSingh}, a polynomial in $\tilde\xi$ whose coefficients depend on the denominator of $\khat$ and on the lift. Put $m=-\CS(A)-N_\ell^2/4\seifL$, an integer. The polynomial value $P_A(\tilde\xi)$ is half the $\zeta$-regularized sum of $\sgn_\ell(N')\,\tilde\xi^{\CS(A)+N'^2/4\seifL}$ over $N'\ge1$. Hence $P_A(\tilde\xi)=\frac12\tilde\xi^{-m}S_\ell(\tilde q)$, with $S_\ell$ as in the proof of Proposition~\ref{prop:excrational}(1). It follows that $P_A(1)=\delta_\ell$ and $B_\ell(\tilde q)=\delta_\ell-\tilde\xi^mP_A(\tilde\xi)$. The number $\delta_\ell$ is $0$ for the Drinfeld--Sokolov images of the classical solutions and $-1$ for the $\mathrm{SU}(2)$-connections (Theorem~\ref{thm:decoupling}). In order to recover Witten's asymptotic expansion from theirs, Putrov and Singh assume that at the integer levels, where $\tilde\xi=1$, $P_A(1)=0$ for the connections that are not conjugate into $\mathrm{SU}(2)$ \cite[(6)]{PutrovSingh}. By Theorem~\ref{thm:decoupling} this holds for three exceptional fibres.
\item Their geometric connection $A_*$ has $a=(1,1,1)$. When $\sum_j1/\seifa_j<1$ it is the Drinfeld--Sokolov image of the Fuchsian solution, and for the lift $\CS(A_*)=-n_0^2/4\seifL$, with $n_0$ as in Proposition~\ref{prop:excrational}(2), that proposition is equivalent to $P_{A_*}(\tilde\xi)=\tilde\xi^{y_\seif/4-1}(\tilde\xi-1)J_\seif(\tilde\xi)$ with the number $y_\seif$ of the proof of Theorem~\ref{thm:rationalc}. At the roots of unity $e^{2\pi is/r}$ with $r$ odd and $s\equiv1\pmod4$, Putrov and Singh prove this identity with an integer exponent that they leave unspecified in place of $y_\seif/4-1$ \cite[(4), Prop.~3, Thm.~1]{PutrovSingh}. For $\brieskorn(2,3,5)$ the same computation gives \cite[(78)]{PutrovSingh}, whose constant $-1$ is $\delta_{(1,1,1)}$.
\item Summing over the connections,
\[
\Zcan(\seif)=\Zcan(S^3)J_{-\seif}(q)-2^{-1/2}e^{-i\pi\dphase\seif/2\khat}\sum_A\mathsf S_{(1,1,1),a}\,e^{2\pi i\khat\,\CS(A)}P_A(\tilde\xi),
\]
by (2) and Definition~\ref{def:Z}. Put $\xi^t=e^{2\pi it/\khat}$ for rational $t$, and let
\[
I_A=-(\khat/i)^{1/2}\,\xi^{(2-\dphase\seif)/4}\,\mathsf S_{(1,1,1),a}
\]
be the factor of \cite[(72)]{PutrovSingh}, with the principal square root. Let
\[
T_\seif=(\xi-1)J_\seif(\xi)-\sum_Ae^{2\pi i\khat\,\CS(A)}P_A(\tilde\xi)\,I_A,
\]
the sum over the irreducible connections. In their expansion this difference is the term of the trivial connection, with the asymptotic series \cite[(71)]{PutrovSingh}. By Theorem~\ref{thm:rotation}, Proposition~\ref{prop:twodefinitions} and $\xi-1=2i\,\xi^{1/2}\sin(\pi/\khat)$, it is a multiple of the hyperbolic sector: $(i\khat)^{-1/2}\xi^{-1/2}T_\seif$ is $(1+i)\cNorm_\seif\cH_\seif(\coup_{\seif,\charge})$ for $\khat>0$ and $-(1+i)\cNorm_\seif\cZlit_\seif(\coup_{\seif,\charge})$ for $\khat<0$.
\end{enumerate}
At $\tilde\xi=e^{-2\pi i/K}$ with $K\ge3$, Theorem~\ref{thm:wilson} expresses the value of every $P_A$ through invariants of $-\seif$ with Wilson lines along the exceptional fibres.
\end{remark}

\subsection{The central example: \texorpdfstring{$\brieskorn(2,3,7)$ and $\brieskorn(2,3,5)$}{Sigma(2,3,7) and Sigma(2,3,5)}}\label{sec:gmpexample}

Proposition~\ref{prop:explicit237} gives $\Zcan$ of $\brieskorn(2,3,7)$ and $\brieskorn(2,3,5)$ at every rational $\charge\neq12$ as an explicit finite sum. These are the examples of Gukov, Mari\~no and Putrov \cite[\S\S3.4, 3.5]{GMP}, and Remark~\ref{rem:gmpcompare} compares the terms with their decomposition.

\begin{proposition}[The partition functions of $\brieskorn(2,3,7)$ and $\brieskorn(2,3,5)$]\label{prop:explicit237}
Let $\charge\neq12$ be rational, and put $\khat=(\charge-12)/6$ and $\tilde q=e^{2\pi i\khat}$. Both spheres are oriented as links. For $\seif$ one of them, $J_\seif$ is the $\mathrm{SU}(2)$ invariant normalized to $1$ on $S^3$, as a function on the roots of unity (Theorem~\ref{thm:rationalc}(1) and the sentence before Proposition~\ref{prop:ellipticmore}). In (1) the functions $B_\ell$ are those of Definition~\ref{def:labels} for $\brieskorn(2,3,7)$, and in (2) those for $\brieskorn(2,3,5)$.
\begin{enumerate}
\item The partition function of $\brieskorn(2,3,7)$ is
\begin{align*}
\Zcan(\brieskorn(2,3,7))={}&\frac{2\sin(\pi/|\khat|)}{\sqrt{|\khat|}}\,J_{\brieskorn(2,3,7)}(e^{2\pi i/\khat})
-\sqrt{\tfrac27}\;e^{\frac{83\pi i}{84\khat}}\Big(\sin\tfrac\pi7\,e^{-\frac{\pi i\khat}{84}}\,B_{(1,1,1)}(\tilde q)\\
&+\sin\tfrac{2\pi}7\,e^{-\frac{25\pi i\khat}{84}}\big(1+B_{(1,1,2)}(\tilde q)\big)+\sin\tfrac{3\pi}7\,e^{-\frac{121\pi i\khat}{84}}\big(1+B_{(1,1,3)}(\tilde q)\big)\Big).
\end{align*}
\item The partition function of $\brieskorn(2,3,5)$ is
\begin{align*}
\Zcan(\brieskorn(2,3,5))={}&\frac{2\sin(\pi/|\khat|)}{\sqrt{|\khat|}}\,J_{\brieskorn(2,3,5)}(e^{2\pi i/\khat})
+\sqrt{\tfrac25}\;e^{-\frac{181\pi i}{60\khat}}\Big(\sin\tfrac\pi5\,e^{-\frac{\pi i\khat}{60}}\big(1+B_{(1,1,1)}(\tilde q)\big)\\
&+\sin\tfrac{2\pi}5\,e^{-\frac{49\pi i\khat}{60}}\big(1+B_{(1,1,2)}(\tilde q)\big)\Big).
\end{align*}
\item At a root of unity $\zeta$ the invariants $J_\seif$ are the sums
\[
J_{\brieskorn(2,3,7)}(\zeta)=\sum_{m\ge0}\zeta^{-m(m+2)}\,\frac{\prod_{j=m+1}^{2m+1}(1-\zeta^j)}{1-\zeta},\qquad
J_{\brieskorn(2,3,5)}(\zeta)=\sum_{m\ge0}\zeta^{m}\,\frac{\prod_{j=m+1}^{2m+1}(1-\zeta^j)}{1-\zeta},
\]
where the quotients are polynomials in $\zeta$. If $\zeta$ has order $K\ge2$, the terms with $2m+1\ge K$ are zero, and $J_\seif(1)=1$.
\item On $\brieskorn(2,3,7)$, $B_{(1,1,1)}(\tilde q)=(\tilde q-1)\,J_{\brieskorn(2,3,7)}(\tilde q^{-1})$. Let $s\ge1$ be the denominator of $\khat$ in lowest terms. For the triples $\ell=(1,1,2)$ and $(1,1,3)$ on $\brieskorn(2,3,7)$, where $\seifL=42$ and $N_\ell=-5$ and $-11$, and for $\ell=(1,1,1)$ and $(1,1,2)$ on $\brieskorn(2,3,5)$, where $\seifL=30$ and $N_\ell=-1$ and $-7$,
\[
1+B_\ell(\tilde q)=\frac1{4\seifL s}\sum_{n=1}^{2\seifL s}n\,\sgn_\ell(n)\,\tilde q^{\,-(n^2-N_\ell^2)/4\seifL},
\]
where the sum is over the $n$ with $\sgn_\ell(n)\neq0$, for which the exponent is an integer. Here $\sgn_\ell$ is odd and has period $2\seifL$. It is $-1$ at $5,19,23,37$ for $(1,1,2)$ and at $11,17,25,31$ for $(1,1,3)$ on $\brieskorn(2,3,7)$, and at $1,11,19,29$ for $(1,1,1)$ and $7,13,17,23$ for $(1,1,2)$ on $\brieskorn(2,3,5)$. At the other integers between $0$ and $\seifL$ it is zero.
\end{enumerate}
\end{proposition}
\begin{proof}
(1), (2) The first term is Theorem~\ref{thm:rationalc}, with $J_{-\seif}(q)=J_\seif(q^{-1})$ \cite[Prop.~12.1(2)]{Habiro}. On $\brieskorn(2,3,7)$, $\dedekind12=0$, $\dedekind23=-\frac1{18}$ and $\dedekind67=-\frac5{14}$, so $\dphase\seif=3-\frac1{42}-\frac23-\frac{30}7=-\frac{83}{42}$ (Definition~\ref{def:phiX}). On $\brieskorn(2,3,5)$, $\dedekind12=0$, $\dedekind13=\frac1{18}$ and $\dedekind15=\frac15$, so $\dphase\seif=3-\frac1{30}+\frac23+\frac{12}5=\frac{181}{30}$. By the same definition $e^{-i\pi/4}\cNorm_\seif=-\frac12\seifL^{-1/2}e^{-i\pi\dphase\seif/2\khat}$.

The triples of a residue group are obtained from one of them by replacing an even number of the $\ell_j$ by $\seifa_j-\ell_j$ (text after Definition~\ref{def:labels}). On $\brieskorn(2,3,7)$ they are $(1,1,1)$, $(1,2,1)$, $(1,1,6)$ and $(1,2,6)$ for $N=1$, $(1,1,2)$, $(1,2,2)$, $(1,1,5)$ and $(1,2,5)$ for $N=5$, and $(1,1,3)$, $(1,2,3)$, $(1,1,4)$ and $(1,2,4)$ for $N=11$. On $\brieskorn(2,3,5)$ they are $(1,1,1)$, $(1,2,1)$, $(1,1,4)$ and $(1,2,4)$ for $N=1$, and $(1,1,2)$, $(1,2,2)$, $(1,1,3)$ and $(1,2,3)$ for $N=7$. The minimal triples are therefore those in (1) and (2). By the proof of Proposition~\ref{prop:excrational}(1), the term of $\Aflat{N_\ell}$ in $\cR_\seif$ is $-2\,r(N_\ell)\,e^{-i\pi\khat N_\ell^2/2\seifL}$ times $B_\ell(\tilde q)$ if $\sum_j\ell_j/\seifa_j<1$, and times $1+B_\ell(\tilde q)$ if $\sum_j\ell_j/\seifa_j>1$. By Definition~\ref{def:residuegroup}, $\pi i\,r(N)=4(-1)^N\prod_j\sin(\pi N/\seifa_j)$. On $\brieskorn(2,3,7)$ this is $-2\sqrt3\sin\frac\pi7$, $-2\sqrt3\sin\frac{2\pi}7$ and $-2\sqrt3\sin\frac{3\pi}7$ for $N=1,-5,-11$. On $\brieskorn(2,3,5)$ it is $2\sqrt3\sin\frac\pi5$ and $2\sqrt3\sin\frac{2\pi}5$ for $N=-1,-7$. The exceptional part $e^{-i\pi/4}\cNorm_\seif\,\pi i\,\cR_\seif$ is therefore the stated sum.

(3) For $\brieskorn(2,3,5)$ this is \cite[(16.1)]{Habiro}. The sphere $\brieskorn(2,3,7)$ is the result of surgery with framing $+1$ on the figure eight knot \cite[(5.4)]{GMP}, whose coefficients in Habiro's expansion are all $1$ \cite[(9)]{HabiroKyoto}, and the sum is the surgery formula \cite[(10.3)]{Habiro} for this knot. For $m\ge1$ and $2m+1\ge K$ the product contains a factor with $K\mid j$. At $\zeta=1$ the terms with $m\ge1$ are zero.

(4) On $\brieskorn(2,3,7)$, $n_0=1$ and $-\frac12\dphase\seif+\frac1{84}=1$, so Proposition~\ref{prop:excrational}(2) reads
\[
B_{(1,1,1)}(\tilde q)=2i\sin(\pi\khat)\,e^{i\pi\khat}J_{-\seif}(\tilde q)=(\tilde q-1)\,J_\seif(\tilde q^{-1}).
\]
For the other triples $\sum_j\ell_j/\seifa_j>1$, and $1+B_\ell(\tilde q)$ is $-\frac12$ times the $\zeta$-regularized sum of $f(n)=\sgn_\ell(n)\,\tilde q^{-(n^2-N_\ell^2)/4\seifL}$ over $n\ge1$ (proof of Proposition~\ref{prop:excrational}(1)). The function $f$ is odd and has period $2\seifL s$, so this sum is $\sum_{n=1}^{2\seifL s}f(n)\big(\frac12-\frac n{2\seifL s}\big)=-\frac1{2\seifL s}\sum_{n=1}^{2\seifL s}n\,f(n)$.
\end{proof}

Each term in the large brackets of Proposition~\ref{prop:explicit237}(1), (2) belongs to one irreducible flat $\SLC$-connection. On $\brieskorn(2,3,7)$ the first belongs to the $\SL$-connection, the Drinfeld--Sokolov image of the Fuchsian solution, and the other two belong to the irreducible flat $\mathrm{SU}(2)$-connections. The exponentials are $e^{2\pi i\khat\,\CS}$ with $\CS=-\frac1{168}$, $-\frac{25}{168}$ and $-\frac{121}{168}$. On $\brieskorn(2,3,5)$ both terms belong to irreducible flat $\mathrm{SU}(2)$-connections, with $\CS=-\frac1{120}$ and $-\frac{49}{120}$. The coefficients, $B_{(1,1,1)}(\tilde q)$ in the first term on $\brieskorn(2,3,7)$ and $1+B_\ell(\tilde q)$ in the other four terms, depend only on $\khat$ modulo $1$. Table~\ref{tab:coeff237} gives them for $\khat$ in $\Z$, $\frac12+\Z$, $\frac13+\Z$ and $\frac14+\Z$. For $\khat$ in $-\frac13+\Z$ and $-\frac14+\Z$ they are the complex conjugates.

\begin{table}[htb]\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{llcccc}\toprule
 & & $\khat\in\Z$ & $\khat\in\frac12+\Z$ & $\khat\in\frac13+\Z$ & $\khat\in\frac14+\Z$\\
 & & $\charge\in6\Z$ & $\charge\in3+6\Z$ & $\charge\in2+6\Z$ & $\charge\in\frac32+6\Z$\\\midrule
$\brieskorn(2,3,7)$ & $B_{(1,1,1)}(\tilde q)$ & $0$ & $-2$ & $\frac12(-3+\sqrt3\,i)$ & $1-i$\\
 & $1+B_{(1,1,2)}(\tilde q)$ & $1$ & $1$ & $1+\sqrt3\,i$ & $1+2i$\\
 & $1+B_{(1,1,3)}(\tilde q)$ & $1$ & $-1$ & $1$ & $-i$\\\midrule
$\brieskorn(2,3,5)$ & $1+B_{(1,1,1)}(\tilde q)$ & $1$ & $-1$ & $1-\sqrt3\,i$ & $i$\\
 & $1+B_{(1,1,2)}(\tilde q)$ & $1$ & $1$ & $-\frac12(1+\sqrt3\,i)$ & $1-2i$\\\bottomrule
\end{tabular}
\caption{The coefficients of the irreducible flat connections in Proposition~\ref{prop:explicit237}. The first row is that of the Drinfeld--Sokolov image of the Fuchsian solution.}
\label{tab:coeff237}
\end{table}

At $\charge=12\pm6K$ with $K\ge1$, where $\khat=\pm K$, the partition functions are
\begin{align*}
\Zcan(\brieskorn(2,3,7))&=\frac{2\sin(\pi/K)}{\sqrt K}\,J_{\brieskorn(2,3,7)}(e^{2\pi i/\khat})
-\sqrt{\tfrac27}\;e^{\frac{83\pi i}{84\khat}}\Big(\sin\tfrac{2\pi}7\,e^{-\frac{25\pi i\khat}{84}}+\sin\tfrac{3\pi}7\,e^{-\frac{121\pi i\khat}{84}}\Big),\\
\Zcan(\brieskorn(2,3,5))&=\frac{2\sin(\pi/K)}{\sqrt K}\,J_{\brieskorn(2,3,5)}(e^{2\pi i/\khat})
+\sqrt{\tfrac25}\;e^{-\frac{181\pi i}{60\khat}}\Big(\sin\tfrac\pi5\,e^{-\frac{\pi i\khat}{60}}+\sin\tfrac{2\pi}5\,e^{-\frac{49\pi i\khat}{60}}\Big).
\end{align*}

\begin{remark}[Comparison with Gukov, Mari\~no and Putrov]\label{rem:gmpcompare}
Let $\charge>12$ be rational and $\seif=\brieskorn(2,3,7)$. Let $A_0$ be the trivial connection, let $A_1$ and $A_2$ be the irreducible flat $\mathrm{SU}(2)$-connections with $\CS=-\frac{25}{168}$ and $-\frac{121}{168}$, and let $A_3$ be the $\SL$-connection, in the order of \cite[(3.61)]{GMP}. Put
\begin{gather*}
Z^{A_0}=\cNorm_\seif\cH_\seif(\coup_{\seif,\charge})=e^{-\frac{3\pi i}4+\frac{83\pi i}{84\khat}}\,\frac{\sqrt{42}}{2\pi}\int_{e^{i\pi/4}\R}\frac{\sinh(6z)\sinh(14z)}{\cosh(21z)}\,e^{21i\khat z^2/\pi}\,dz,\\
\begin{aligned}
Z^{A_1}&=e^{\frac{\pi i}4+\frac{83\pi i}{84\khat}}\sqrt{\tfrac27}\,\sin\tfrac{2\pi}7\,e^{-\frac{25\pi i\khat}{84}}\big(1+B_{(1,1,2)}(\tilde q)\big),\\
Z^{A_2}&=e^{\frac{\pi i}4+\frac{83\pi i}{84\khat}}\sqrt{\tfrac27}\,\sin\tfrac{3\pi}7\,e^{-\frac{121\pi i\khat}{84}}\big(1+B_{(1,1,3)}(\tilde q)\big),\\
Z^{A_3}&=e^{\frac{\pi i}4+\frac{83\pi i}{84\khat}}\sqrt{\tfrac27}\,\sin\tfrac{\pi}7\,e^{-\frac{\pi i\khat}{84}}\,B_{(1,1,1)}(\tilde q).
\end{aligned}
\end{gather*}
The last three are $-\cNorm_\seif\,\pi i$ times the regularized sums of the residues in the three groups. By Theorem~\ref{thm:rotation}, Theorem~\ref{thm:rationalc}(2) with $J_{-\seif}(e^{-2\pi i/\khat})=J_\seif(e^{2\pi i/\khat})$, and Definition~\ref{def:Z},
\[
\sqrt{\tfrac2{\khat}}\,\sin\tfrac\pi{\khat}\;J_\seif(e^{2\pi i/\khat})=\sum_{j=0}^3Z^{A_j},\qquad
\Zcan(\seif)=\sqrt2\Big(Z^{A_0}+\tfrac{1+i}2\big(Z^{A_1}+Z^{A_2}+Z^{A_3}\big)\Big).
\]
Let $\khat=K\ge2$ be an integer, which is $k$ in their notation. The left side of the first identity is then $\WRT{\ksu}(\seif)$ with $\ksu=K-2$, and $Z^{A_3}=0$. The first identity is the decomposition \cite[(3.62), (3.63)]{GMP}, with the transseries parameters $1,1,1,0$ of $A_0,\dots,A_3$. In $\Zcan(\seif)$ the parameters are $1,\frac{1+i}2,\frac{1+i}2,0$, with the common factor $\sqrt2$. On $\brieskorn(2,3,5)$ all irreducible flat $\SLC$-connections are conjugate into $\mathrm{SU}(2)$. There the parameters of the $\mathrm{SU}(2)$ invariant are $1,1,1$ \cite[(3.56)]{GMP}, and those of $\Zcan$ are $1,\frac{1+i}2,\frac{1+i}2$, again with the common factor $\sqrt2$.

The exponent of $q$ in the prefactor of \cite[(3.64)]{GMP}, where $q=e^{2\pi i/k}$, has the wrong sign. With the prefactor $q^{83/168}/i\sqrt{8k}$ the formula agrees with their surgery formula \cite[(5.28)]{GMP} and with (1) and (3) of Proposition~\ref{prop:explicit237}.
\end{remark}

\subsection{Wilson lines along the exceptional fibres}\label{sec:wilson}

Let $\seif=\brieskorn(\seifa_1,\seifa_2,\seifa_3)$, oriented as a link, let $K\ge3$, and let $\ell$ be a triple of a residue group (Definition~\ref{def:labels}) with $\ell_j<K$ for $j=1,2,3$. The $\mathrm{SU}(2)$ invariant of $-\seif$ at level $K-2$ with Wilson lines of dimensions $\ell_j$ along the exceptional fibres is a constant times $B_\ell(e^{2\pi i/K})$ (Theorem~\ref{thm:wilson}(2) and~\eqref{eq:labelsector}).

Proposition~\ref{prop:excrational}(2) expresses $B_\ell$ through an invariant of $-\seif$ only for $\ell=(1,1,1)$. Let $\cmpl{j}$ be completions of the three pairs of $\seif$, in a presentation without a pair of order $1$, and let $1\le a\le K-1$. For a triple $\ell=(\ell_1,\ell_2,\ell_3)$ the entry $\rho_{\ksu}(\cmpl{j})_{a\ell_j}$ belongs to a solid torus with a Wilson line of the $\ell_j$-dimensional representation of $\mathrm{SU}(2)$ along its core. By Lemma~\ref{lem:coloredjeffrey} this replaces $\sinh(\pi x/\seifa_j)$ in the operator of the $j$-th fibre by $\sinh(\pi\ell_jx/\seifa_j)$ and changes its constant. For $\ell_j\ge K$ the entry is that of the odd extension of period $2K$ in Lemma~\ref{lem:coloredjeffrey}. It is zero for every $a$ if $K\mid\ell_j$. Otherwise it is plus or minus the entry $\rho_{\ksu}(\cmpl{j})_{a\ell'}$, where $\ell'\in\{1,\dots,K-1\}$ is congruent to $\ell_j$ or to $-\ell_j$ modulo $2K$. At $\charge=12-6K$, where $\khat=-K$ and $\coup_{\seif,\charge}=-2\seifL/K$, the elliptic sector of $\densE\seif^\ell$ is a multiple of the value of $B_\ell$ at $q=e^{2\pi i/K}$. By Proposition~\ref{prop:fourier}(4) for $\densE\seif^\ell$, and since $w^\ell(0)=0$ (proof of Proposition~\ref{prop:excrational}(1)),
\begin{equation}\label{eq:labelsector}
\cZ^{\mathrm{ell}}_{\seif,\ell}(\coup_{\seif,\charge})=\Big(\frac{\coup_{\seif,\charge}}i\Big)^{1/2}e^{-i\pi N_\ell^2/2\seifL K}\,B_\ell(e^{2\pi i/K})\qquad(K\ge1).
\end{equation}
By Theorem~\ref{thm:wilson} the $\mathrm{SU}(2)$ invariants of $-\seif$ with Wilson lines along the exceptional fibres therefore determine the values of $B_\ell$ at these roots of unity.

\begin{theorem}[Wilson lines along the exceptional fibres]\label{thm:wilson}
Let $\seif=\brieskorn(\seifa_1,\dots,\seifa_\nexc)$, $\nexc\ge3$, be the Seifert fibred homology sphere with pairwise coprime orders $\seifa_j\ge2$, oriented as a link. Let $Y$ be $\seif$ or $-\seif$, with a presentation $\seif(0;(\seifa_1,\seifb_1),\dots,(\seifa_\nexc,\seifb_\nexc))$ without a pair of order $1$, and let $U=(\cmpl{j})_j$ be completions of its pairs. Let $\ell=(\ell_1,\dots,\ell_\nexc)$ be positive integers, and let $\cZ^{\mathrm{ell}}_{\seif,\ell}$ be the elliptic sector of
\[
\densE\seif^\ell(\transl)=\frac{\prod_{j=1}^\nexc2\sin(\pi\ell_j\transl/\seifa_j)}{(2\sin\pi\transl)^{\nexc-2}},
\]
defined as in Definition~\ref{def:sectors} with this density in place of $\densE\seif$.
\begin{enumerate}
\item The limit that defines $\cZ^{\mathrm{ell}}_{\seif,\ell}(\coup)$ exists at every rational $\coup\neq0$.
\item Let $\charge=12-6K$ with $K\ge2$, so that $\khat=-K$, let the matrix entries $\rho_{\ksu}(\cmpl{j})_{a\ell_j}$ and the constants $c_0^{\ell_j}(\cmpl{j})$ be as in Lemma~\ref{lem:coloredjeffrey}, and put
\[
V^\ell(Y;U)=\sum_{a=1}^{K-1}\rho_{\ksu}(\modS)_{1a}^2\prod_{j=1}^\nexc\frac{\rho_{\ksu}(\cmpl{j})_{a\ell_j}}{\rho_{\ksu}(\modS)_{1a}}.
\]
For every $K\ge2$ and all positive integers $\ell_j$, $V^\ell(Y;U)=\frac12\prod_jc_0^{\ell_j}(\cmpl{j})\,\cZ^{\mathrm{ell}}_{\seif,\ell}(\coup_{Y,\charge})$. For $K\ge3$ and $\ell_j<K$ for every $j$, $V^\ell(Y;U)$ is the $\mathrm{SU}(2)$ invariant of $-Y$ at level $\ksu$, in the framing given by $U$, with Wilson lines of the irreducible representations of dimensions $\ell_j$ along the exceptional fibres. At $\charge=6$, where $\khat=-1$, $\cZ^{\mathrm{ell}}_{\seif,\ell}(\coup_{Y,\charge})=0$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) Let $u=e^{i\pi\transl/\seifL}$, so that $\densE\seif^\ell=-\prod_j(u^{\ell_j\seifL/\seifa_j}-u^{-\ell_j\seifL/\seifa_j})(u^\seifL-u^{-\seifL})^{2-\nexc}$, and let $w^\ell(m)$ be the average of the coefficients of $u^m$ in the expansions of $\densE\seif^\ell$ at $u=0$ and at $u=\infty$. For signs $\epsilon=(\epsilon_1,\dots,\epsilon_\nexc)$ put $M_\epsilon=(\nexc-2)\seifL+\sum_j\epsilon_j\ell_j\seifL/\seifa_j$. The expansion of $(u^\seifL-u^{-\seifL})^{2-\nexc}$ at $u=0$ gives a polynomial $Q$ of degree $\nexc-3$ such that for all sufficiently large $m$
\[
w^\ell(m)=\sum_{\epsilon:\,M_\epsilon\equiv m\,(2\seifL)}\Big(\prod_j\epsilon_j\Big)\,Q\Big(m-\sum_j\epsilon_j\frac{\ell_j\seifL}{\seifa_j}\Big).
\]
Let $\coup=r/s$ be rational and nonzero, let $\chi(m)=e^{i\pi\coup m^2/4\seifL^2}$ and $P=8\seifL^2|s|$. Then $\chi(m)$ depends only on $m^2$ modulo $P$. Let $P_j$ be the largest divisor of $P$ whose prime factors divide $\seifa_j$, and let $\iota$ be the involution of $\Z/P$ with $\iota(m)\equiv-m\pmod{P_j}$ and $\iota(m)\equiv m\pmod{P/P_j}$. It preserves $\chi$, and $\iota(m)\equiv-m\pmod{2\seifa_j}$ and $\iota(m)\equiv m\pmod{2\seifL/\seifa_j}$. Let $\epsilon'$ differ from $\epsilon$ in the sign $\epsilon_j$ only. Then $M_\epsilon+M_{\epsilon'}$ is divisible by $2\seifa_j$ and $M_\epsilon-M_{\epsilon'}$ by $2\seifL/\seifa_j$, so $\iota$ maps the class of $M_\epsilon$ modulo $2\seifL$ onto the class of $M_{\epsilon'}$. The mean of $\chi$ over the class of $M_\epsilon$ is therefore a number $\mu$ that does not depend on $\epsilon$. If $w^\ell(m)=\sum_qw^\ell_q(m)m^q$ for large $m$, with periodic $w^\ell_q$, then the means of the $w^\ell_q\chi$ satisfy
\[
\sum_q\overline{w^\ell_q\chi}\;y^q=\frac\mu{2\seifL}\sum_\epsilon\Big(\prod_j\epsilon_j\Big)\,Q\Big(y-\sum_j\epsilon_j\frac{\ell_j\seifL}{\seifa_j}\Big)=0,
\]
since each of the $\nexc$ differences on the right lowers the degree of a polynomial in $y$, and $Q$ has degree $\nexc-3$. By Lemma~\ref{lem:abel} and the proof of Proposition~\ref{prop:fourier}(4) the limit exists, and $\cZ^{\mathrm{ell}}_{\seif,\ell}(\coup)=\frac12(\coup/i)^{1/2}\sum^\zeta_{m\in\Z}w^\ell(m)\chi(m)$.

(2) Put $C^\ell=\prod_jc_0^{\ell_j}(\cmpl{j})$ and $\eulernumber=\eulernumber(Y)$, so that $\eulernumber\seifL=\pm1$ and $\coup=\coup_{Y,\charge}=2/\eulernumber K$. As in the proof of Proposition~\ref{prop:compactseifert}, with Lemma~\ref{lem:coloredjeffrey} for the $\ell_j$, for $K\ge2$
\[
V^\ell(Y;U)=\frac{C^\ell}{4K}\sum_{\substack{m\bmod2K\seifL\\K\nmid m}}\densE\seif^\ell(m/K)\,e^{-i\pi\eulernumber m^2/2K}.
\]
The omitted classes $m=lK$, with the finite parts of $\densE\seif^\ell$, have the sum zero at every $K\ge1$. The proof of Lemma~\ref{lem:wallzero} applies. In it $\iota_j$ replaces the $j$-th factor $\sin(\ell_j(\pi l+t)/\seifa_j)$ by $-\sin(\ell_j(\pi l-t)/\seifa_j)$ and does not change the other factors, and $[t^0]\prod_j\sin(\ell_jt/\seifa_j)/\sin^{\nexc-2}t=0$, since the quotient is $\big(\prod_j\ell_j/\seifL\big)t^2+O(t^4)$. Lemma~\ref{lem:fpzeta} holds for $\densE\seif^\ell$ and $w^\ell$ with the same proof. As in the steps on Fourier modes and reciprocity of the proof of Proposition~\ref{prop:compactseifert}, where the sum over $m$ modulo $\eulernumber\seifL=\pm1$ has one term,
\[
\frac1{2K}\sum_{m\bmod2K\seifL}\fp\densE\seif^\ell(m/K)\,e^{-i\pi\eulernumber m^2/2K}=\tfrac12(\coup/i)^{1/2}\sum^\zeta_{m\in\Z}w^\ell(m)\,e^{i\pi\coup m^2/4\seifL^2}=\cZ^{\mathrm{ell}}_{\seif,\ell}(\coup).
\]
For $K\ge2$ the left side is $2V^\ell(Y;U)/C^\ell$. For $K=1$ every class is of the form $lK$, and the left side is zero.
\end{proof}

For a rational $\charge\neq12$ let $K$ be the order of $\tilde q=e^{2\pi i\khat}$, and let $\seif=\brieskorn(\seifa_1,\seifa_2,\seifa_3)$. If $K=1$, then $B_\ell(\tilde q)=0$ for every triple $\ell$ of a residue group, by~\eqref{eq:labelsector} and Theorem~\ref{thm:wilson}(2) at $\khat=-1$. Let $K\ge2$, and let $\sigma$ be the automorphism of $\Q(\tilde q)$ with $\sigma(e^{2\pi i/K})=\tilde q$. For $n\ge1$ outside a finite set the terms $w^\ell(n)\tilde q^{-(n^2-N_\ell^2)/4\seifL}$ of $B_\ell(\tilde q)$ have the period $2\seifL K$ in $n$, since $\big((n+2\seifL K)^2-n^2\big)/4\seifL=K(n+\seifL K)$. The $w^\ell(n)$ are rational and the exponents are integers, so by Definition~\ref{def:zeta} $B_\ell(\tilde q)$ is a sum of powers of $\tilde q$ with rational coefficients that depend only on $\ell$ and $K$. Hence $B_\ell(\tilde q)=\sigma\big(B_\ell(e^{2\pi i/K})\big)$. By~\eqref{eq:labelsector} and Theorem~\ref{thm:wilson}(2), applied at the central charge $12-6K$, $B_\ell(e^{2\pi i/K})$ is a multiple of $V^\ell(\seif;U)$, which for $K\ge3$ is zero or, with a sign, an $\mathrm{SU}(2)$ invariant of $-\seif$ with Wilson lines along the exceptional fibres. Proposition~\ref{prop:excrational}(1) then gives the term of every irreducible flat $\SLC$-connection at every rational $\charge\neq12$.

\subsection{Four exceptional fibres}\label{sec:morefibres}

Theorem~\ref{thm:decoupling} does not extend unchanged to four exceptional fibres. One residue group can contain classical solutions together with irreducible flat $\mathrm{SU}(2)$-connections (Remark~\ref{rem:fourrational}).

Three elements of $\mathrm{SU}(2)$ with product $I$ are determined, modulo simultaneous conjugation, by their conjugacy classes. Four are not. The irreducible flat $\mathrm{SU}(2)$-connections with given conjugacy classes of the holonomies along four exceptional fibres form families of real dimension two when none of the four classes is that of $\pm I$. With four fibres, $\densX\seif$ has double poles at the $x=iN$ with $N$ divisible by no $\seifa_j$, and the derivative of the Gaussian in the residue gives a term proportional to $\khat$.

In this subsection, $\seif=\brieskorn(\seifa_1,\dots,\seifa_\nexc)$, $\nexc\ge3$, is the Seifert fibred homology sphere with pairwise coprime orders $\seifa_j\ge2$, oriented as a link, so that $\eulernumber(\seif)=-1/\seifL$ and $d_\seif=\nexc-2$. The functions $\bar B_1(t)=\{t\}-\frac12$ and $\bar B_2(t)=\{t\}^2-\{t\}+\frac16$ are the periodic Bernoulli functions.

\begin{proposition}[Four exceptional fibres at integer $\khat$]\label{prop:fourfibres}
Let $\nexc=4$ and let $\khat\neq0$ be an integer. The pole of $\densX\seif$ at $x=iN$, $N\ge1$, is double if no $\seifa_j$ divides $N$ (\emph{first kind}), simple if exactly one does (\emph{second kind}), and absent otherwise. In the first two cases let $\Aflat{N}$, with $\bseifa=(\seifa_1,\dots,\seifa_4)$, be the set of $N'\bmod2\seifL$ with $N'\equiv\pm N\pmod{2\seifa_j}$ for each $j$, and for $\epsilon\in\{\pm1\}^4$ let $m_\epsilon\in(0,2\seifL)$ be its element with $m_\epsilon\equiv\epsilon_jN\pmod{2\seifa_j}$ for each $j$. Then $\Aflat{N}$ has $16$ elements in the first case and $8$ in the second, where $m_\epsilon$ does not depend on the sign $\epsilon_j$ of the fibre with $\seifa_j\mid N$. We call $\Aflat{N}$ a residue group of the first or of the second kind. A flat $\SLC$-connection on $\seif$ \emph{belongs to} $\Aflat{N}$, and $\Aflat{N}$ \emph{contains} it, if it has the holonomy $(-1)^NI$ along the regular fibre and, for each $j$, a holonomy with the eigenvalues $e^{\pm i\pi N/\seifa_j}$ along the $j$-th exceptional fibre. A classical solution belongs to the group of its Drinfeld--Sokolov image. With $a_k(N)$ the Laurent coefficients of $\densX\seif$ at $x=iN$, as in Theorem~\ref{thm:finitesum},
\[
\cR_\seif(\coup_{\seif,\charge})=\sum_{\Aflat{N}}\big(W_0(N)+\khat\,W_1(N)\big)e^{-i\pi\khat N^2/2\seifL}.
\]
The sum is over the residue groups, with $N\ge1$ any element of each, and $W_0(N)$ and $W_1(N)$ are the numbers in (1) and (2).
\begin{enumerate}
\item For a residue group of the first kind, $a_{-2}(N)=\frac4{\pi^2}\prod_j\sin(\pi N/\seifa_j)$ and
\begin{gather*}
W_1(N)=\pi\,a_{-2}(N)\sum_\epsilon\Big(\prod_j\epsilon_j\Big)\bar B_2\Big(\frac{m_\epsilon}{2\seifL}\Big),\\
W_0(N)=i\pi\,a_{-2}(N)\sum_j\frac{\cot(\pi N/\seifa_j)}{\seifa_j}\sum_\epsilon\Big(\prod_h\epsilon_h\Big)\epsilon_j\,\bar B_1\Big(\frac{m_\epsilon}{2\seifL}\Big).
\end{gather*}
\item For a residue group of the second kind, with $\seifa_j\mid N$, $W_1(N)=0$ and
\[
W_0(N)=-a_{-1}(N)\sum_\epsilon\Big(\prod_{h\neq j}\epsilon_h\Big)\bar B_1\Big(\frac{m_\epsilon}{2\seifL}\Big),\qquad a_{-1}(N)=-\frac{4i}{\pi\seifa_j}\cos\frac{\pi N}{\seifa_j}\prod_{h\neq j}\sin\frac{\pi N}{\seifa_h},
\]
the sum over the signs $\epsilon_h$, $h\neq j$.
\item $W_0(N)=W_1(N)=0$ if and only if no irreducible flat $\mathrm{SU}(2)$-connection on $\seif$ belongs to $\Aflat{N}$.
\end{enumerate}
\end{proposition}
\begin{proof}
With $x=iN+t$, $(2\sinh\pi x)^2=4\sinh^2\pi t$, and the numerator $\prod_j2\sinh(\pi x/\seifa_j)$ vanishes at $t=0$ to the order $\#\{j:\seifa_j\mid N\}$, so the pole has order $2-\#\{j:\seifa_j\mid N\}$. Expanding at $t=0$ gives $a_{-2}(N)$ as in (1) and $a_{-1}(N)=-i\pi a_{-2}(N)\sum_j\cot(\pi N/\seifa_j)/\seifa_j$ in the first case, and $a_{-1}(N)$ as in (2) in the second. By~\eqref{eq:residueexpansion} the residue at $x=iN$ is $(a_{-1}(N)-2\pi Na_{-2}(N)/\coup)e^{-i\pi N^2/\coup}$, and $1/\coup_{\seif,\charge}=\khat/2\seifL$. As in Lemma~\ref{lem:crtgroup}(1), $\Aflat{N}$ has $2^{4-\#\{j:\seifa_j\mid N\}}$ elements, and on it $\sin(\pi N'/\seifa_j)=\epsilon_j\sin(\pi N/\seifa_j)$, $\cos(\pi N'/\seifa_j)=\cos(\pi N/\seifa_j)$ and $N'^2\equiv N^2\pmod{4\seifL}$, so the value of the Gaussian is constant on $\Aflat{N}$ at integer $\khat$. By Definition~\ref{def:zeta} with the period $2\seifL$, the $\zeta$-regularized sums over the $N'\ge1$ in $\Aflat{N}$ of a function $\chi(N')$ and of $N'\chi(N')$ are $-\sum_\epsilon\chi(m_\epsilon)\bar B_1(m_\epsilon/2\seifL)$ and $-\seifL\sum_\epsilon\chi(m_\epsilon)\bar B_2(m_\epsilon/2\seifL)$. This gives (1) and (2). Part~(3) is proved in Remark~\ref{rem:fourweights} from Proposition~\ref{prop:fourrational}(3), (4), whose proofs use only (1) and (2). For every number of fibres, Andersen, Han, Li, Mistegård, Sauzin and Sun prove the corresponding vanishing in the proof of \cite[Prop.~5.6]{AndersenHLMSS}. In their sum over the index set of \cite[(5.3)]{AndersenHLMSS}, the terms whose indices lie outside the set $R$ of \cite[(5.4)]{AndersenHLMSS} vanish \cite[(5.45)]{AndersenHLMSS}, by \cite[Cor.~B.18]{AndersenHLMSS}.
\end{proof}

\begin{lemma}[The coefficient of $\khat$ and the moment interval]\label{lem:fourvolume}
For a residue group of the first kind, let $\ell$ be its minimal quadruple (Definition~\ref{def:labelsfour}), and let $N$ be any element of the group. Let $\seifb_j$ and $\seifb_0$ be as in Definition~\ref{def:residuegroup}, for four fibres, and let $\langle\cdot\rangle$ and $\Delta$ be as in Proposition~\ref{prop:residueflat}. Put $x_j=N\seifb_j/2\seifa_j$, $\theta_1=\langle x_1+N\seifb_0/2\rangle$ and $\theta_j=\langle x_j\rangle$ for $j=2,3,4$, and let the \emph{moment interval} $I(N)$, of length $|I(N)|$, be the interval of the $\theta_{12}\in[0,\frac12]$ for which $(\theta_1,\theta_2,\theta_{12})$ and $(\theta_{12},\theta_3,\theta_4)$ both lie in the closure of $\Delta$. The $\theta_j$ and $I(N)$ do not change if $N$ is replaced by another element of the residue group. With the signs $\epsilon$ relative to $N_\ell$,
\[
\sum_\epsilon\Big(\prod_j\epsilon_j\Big)\bar B_2\Big(\frac{m_\epsilon}{2\seifL}\Big)=4\,|I(N_\ell)|,\qquad W_1(N_\ell)=\frac{16}\pi\prod_j\sin\frac{\pi N_\ell}{\seifa_j}\,|I(N_\ell)|.
\]
\end{lemma}
\begin{proof}
If $N'$ is another element of the group, then $N'\seifb_j/2\seifa_j\equiv\pm x_j\pmod1$ and $N'-N$ is even, so the $\theta_j$ do not change. In the two formulas $m_\epsilon$ is the element of the group with the signs $\epsilon_j$ relative to $N_\ell$. By Definition~\ref{def:zeta} with the period $2\seifL$, $\sum^\zeta_{n\ge1}n\chi(n)=-\seifL\sum_{m\bmod2\seifL}\chi(m)\bar B_2(m/2\seifL)$, so the number $\mathcal I_\ell(1)$ of Proposition~\ref{prop:fourrational}(2) is $\frac14\sum_\epsilon(\prod_j\epsilon_j)\bar B_2(m_\epsilon/2\seifL)$, and Proposition~\ref{prop:fourrational}(3) gives $\mathcal I_\ell(1)=|I(N_\ell)|$. The formula for $W_1(N_\ell)$ follows from Proposition~\ref{prop:fourfibres}(1). The proof of Proposition~\ref{prop:fourrational} does not use this lemma.
\end{proof}

\begin{remark}[The moment interval and the volume of the family]\label{rem:fourvolume}
Let the residue group be of the first kind, and let $N=N_\ell$ for its minimal quadruple $\ell$, as in Lemma~\ref{lem:fourvolume}. The flat $\mathrm{SU}(2)$-connections that belong to $\Aflat{N}$ form a moduli space of quadrilaterals in $S^3$ with fixed side lengths, and the length of a diagonal is $2\pi\theta_{12}$, with $\theta_{12}$ the angle of $(-1)^{N\seifb_0}$ times the holonomy around the first two exceptional fibres. Where $0<\theta_{12}<\frac12$, this length generates a circle action \cite[\S4, Thm.~6.6]{Treloar}, as the angles of a decomposition of a closed surface into trinions do on its moduli space \cite[Prop.~3.2, Thm.~5.1]{JeffreyWeitsman}. The image of $\theta_{12}$ is $I(N)$, by the inequalities for the two triangles into which the diagonal divides the quadrilateral \cite[Prop.~3.1]{JeffreyWeitsman}. If the family is empty, then $|I(N)|=0$. Otherwise it has dimension two, so by the theorem of Duistermaat and Heckman \cite[Cor.~3.3]{DuistermaatHeckman} the image of its symplectic measure has constant density, and $|I(N)|$ is proportional to the symplectic volume. With the notation of Lemma~\ref{lem:fourvolume}, $m_\epsilon/2\seifL\equiv N\seifb_0/2+\sum_j\epsilon_jx_j\pmod1$, as in Lemma~\ref{lem:crtgroup}(2). Since $\bar B_2(t)=\pi^{-2}\sum_{m\ge1}m^{-2}\cos2\pi mt$, the first identity of Lemma~\ref{lem:fourvolume} is
\[
\sum_{m\ge1}\frac1{m^2}\,\sin\Big(2\pi m\Big(x_1+\frac{N\seifb_0}2\Big)\Big)\prod_{j=2}^4\sin(2\pi mx_j)=\frac{\pi^2}4\,|I(N)|,
\]
and the left side is a constant multiple of Witten's formula for that volume \cite[\S4.7, (4.114), (4.116)]{Witten2dYM}. The coefficient $W_1(N_\ell)$ of $\khat$ is therefore a constant multiple of the symplectic volume of the family times $\prod_j\sin(\pi N_\ell/\seifa_j)$.
\end{remark}

When $\khat$ is rational and not an integer, the values of the Gaussian can vary within a residue group, as for three fibres. At a double pole the residue has two parts, one from each Laurent coefficient, and the coefficient of $(x-iN)^{-1}$ contains the derivatives of the factors $\sinh(\pi x/\seifa_j)$ at $x=iN$. Let $\ell$ be the minimal quadruple of a residue group of the first kind, and let $\densE\seif^{\ell,j}$, $B_\ell$ and $B_{\ell,j}$ be as in Definition~\ref{def:labelsfour}. The term of the group is formed from $B_\ell(\tilde q)$, from the four numbers $B_{\ell,j}(\tilde q)$, whose densities $\densE\seif^{\ell,j}$ have simple poles, and from finitely many powers of $\tilde q$ (Proposition~\ref{prop:fourrational}(2)).

\begin{definition}[Quadruples for four fibres]\label{def:labelsfour}
Let $\seif=\brieskorn(\seifa_1,\dots,\seifa_4)$. For a quadruple $\ell$ of integers put $N_\ell=\seifL(2-\sum_j\ell_j/\seifa_j)$. If $0<\ell_j\le\seifa_j$ for every $j$, with equality for at most one $j$, then $\ell$ is a \emph{quadruple of} the residue group $\Aflat{N_\ell}$. The \emph{minimal quadruple} of a residue group is its quadruple with the smallest value of $\sum_j\ell_j/\seifa_j$. The minimal quadruple exists and is unique (Proposition~\ref{prop:fourrational}(1)). For a quadruple $\ell$ of a residue group, for $N'$ in this group and for each $j$ with $\seifa_j\nmid N_\ell$, let $\epsilon_j(N')=\pm1$ be the sign with $N'\equiv\epsilon_j(N')N_\ell\pmod{2\seifa_j}$, and let $\sgn_\ell(N')$ be the product of these signs. Let $\delta_\ell=-1$ if $N_\ell<0$ and $\delta_\ell=0$ otherwise.

For a quadruple $\ell$ of integers put $N_{\ell,\epsilon}=\sum_j\epsilon_j\ell_j\seifL/\seifa_j$ for $\epsilon\in\{\pm1\}^4$, and $\densE\seif^\ell(\transl)=\prod_j2\sin(\pi\ell_j\transl/\seifa_j)/(2\sin\pi\transl)^2$. For a quadruple $\ell$ of a residue group with all $\ell_j<\seifa_j$, put
\[
\densE\seif^{\ell,j}=\densE\seif^{\ell+2\seifa_je_j}-\densE\seif^{\ell-2\seifa_je_j}=2\cot(\pi\transl)\cos(\pi\ell_j\transl/\seifa_j)\prod_{i\neq j}2\sin(\pi\ell_i\transl/\seifa_i),
\]
where $\ell\pm2\seifa_je_j$ is $\ell$ with the $j$-th entry replaced by $\ell_j\pm2\seifa_j$. With $w^\ell(n)$ and $w^{\ell,j}(n)$ the Fourier coefficients of $\densE\seif^\ell$ and $\densE\seif^{\ell,j}$, and for a root of unity $\tilde q$, put
\begin{align*}
B_\ell(\tilde q)&=\sum^\zeta_{n\ge1}w^\ell(n)\,\tilde q^{-(n^2-N_\ell^2)/4\seifL}&&\text{for every quadruple $\ell$ of a residue group},\\
B_{\ell,j}(\tilde q)&=\sum^\zeta_{n\ge1}w^{\ell,j}(n)\,\tilde q^{-(n^2-N_\ell^2)/4\seifL}&&\text{when all $\ell_i<\seifa_i$}.
\end{align*}
Both coefficients vanish unless $n\equiv N_{\ell,\epsilon}\pmod{2\seifL}$ for some $\epsilon$, that is, unless $n\in\Aflat{N_\ell}$, where $4\seifL$ divides $n^2-N_\ell^2$ (proof of Proposition~\ref{prop:fourfibres}). The sums are taken as in Definition~\ref{def:shiftedell}, with the finitely many differences from a finite sum of powers of $n$ times periodic functions added as they stand.
\end{definition}

\begin{proposition}[Four exceptional fibres at rational central charge]\label{prop:fourrational}
Let $\nexc=4$, let $\charge\neq12$ be rational, and put $\tilde q=e^{2\pi i\khat}$.
\begin{enumerate}
\item A residue group of the first kind has exactly eight quadruples, and one of the second kind has exactly four. All of them are obtained from any one of them by replacing an even number of entries $\ell_j<\seifa_j$ by $\seifa_j-\ell_j$, and exactly one of them is minimal. If the group is of the first kind with minimal quadruple $\ell$, then $N_\ell>0$, $|N_{\ell,\epsilon}|<2\seifL$ for every $\epsilon$, and $N_{\ell,\epsilon}$ lies in the group, with $\epsilon_j(N_{\ell,\epsilon})=-\epsilon_j$ for every $j$.
\item Let the group be of the first kind with minimal quadruple $\ell$, and put
\begin{gather*}
\mathcal I_\ell(\tilde q)=-\frac1{4\seifL}\sum^\zeta_{N'}\sgn_\ell(N')N'\tilde q^{-(N'^2-N_\ell^2)/4\seifL},\\
\mathcal I_{\ell,j}(\tilde q)=\frac14\sum^\zeta_{N'}\sgn_\ell(N')\epsilon_j(N')\tilde q^{-(N'^2-N_\ell^2)/4\seifL},
\end{gather*}
the sums over the $N'\ge1$ in the group. The residues at these $x=iN'$ contribute
\[
4\pi\,a_{-2}(N_\ell)\,e^{-i\pi\khat N_\ell^2/2\seifL}\Big(\khat\,\mathcal I_\ell(\tilde q)-i\sum_{j=1}^4\frac{\cot(\pi N_\ell/\seifa_j)}{\seifa_j}\mathcal I_{\ell,j}(\tilde q)\Big)
\]
to $\cR_\seif(\coup_{\seif,\charge})$. Moreover $B_\ell(1)=B_{\ell,j}(1)=0$,
\[
\mathcal I_{\ell,j}(\tilde q)=-\tfrac14B_{\ell,j}(\tilde q)-\tfrac14\sum_{\epsilon:\,N_{\ell,\epsilon}>0}\Big(\prod_i\epsilon_i\Big)\epsilon_j\,\tilde q^{-(N_{\ell,\epsilon}^2-N_\ell^2)/4\seifL},\qquad\mathcal I_\ell(\tilde q)=B_\ell(\tilde q)+\sum_j\frac{\ell_j}{\seifa_j}\mathcal I_{\ell,j}(\tilde q).
\]
\item Let the group be of the first kind with minimal quadruple $\ell$, and put $t_j=\ell_j/\seifa_j$. Then $\mathcal I_\ell(1)=|I(N_\ell)|$ and $\mathcal I_{\ell,j}(1)=\partial|I(N_\ell)|/\partial t_j$, where, as a function of $t_1,\dots,t_4$,
\[
|I(N_\ell)|=\tfrac12\max\big(0,\min(t_1+t_2,t_3+t_4)-\max(|t_1-t_2|,|t_3-t_4|)\big).
\] The coefficients of Proposition~\ref{prop:fourfibres}(1) are
\[
W_1(N_\ell)=4\pi\,a_{-2}(N_\ell)\,|I(N_\ell)|,\qquad W_0(N_\ell)=-4\pi i\,a_{-2}(N_\ell)\sum_j\frac{\cot(\pi N_\ell/\seifa_j)}{\seifa_j}\frac{\partial|I(N_\ell)|}{\partial t_j}.
\]
Irreducible flat $\mathrm{SU}(2)$-connections that belong to the group exist if and only if each $t_j$ is smaller than the sum of the other three, and then $W_1(N_\ell)\neq0$. If they do not exist, then $W_0(N_\ell)=W_1(N_\ell)=0$.
\item Let the group be of the second kind, with $\seifa_j\mid N$. Its minimal quadruple $\ell$ has $\ell_j=\seifa_j$. The residues at the $x=iN'$ with $N'\ge1$ in the group contribute $2\,a_{-1}(N_\ell)\,e^{-i\pi\khat N_\ell^2/2\seifL}\big(\delta_\ell-B_\ell(\tilde q)\big)$ to $\cR_\seif(\coup_{\seif,\charge})$, where $a_{-1}(N_\ell)$ is given by the formula of Proposition~\ref{prop:fourfibres}(2) for negative $N_\ell$ as well. Moreover $B_\ell(1)=0$. Irreducible flat $\mathrm{SU}(2)$-connections that belong to the group exist if and only if $N_\ell<0$.
\item The minimal quadruple of the residue group of $n_0=\seifL(2-\sum_j1/\seifa_j)=-\eulerchar^{\mathrm{orb}}/|\eulernumber(\seif)|$ is $(1,1,1,1)$. The number $n_0$ is the winding number of the Fuchsian solutions on $\seif$ \PI{5.12(2), 5.17(2)}, and the Fuchsian group of the base lifts to a subgroup of $\HN_{n_0}$ \PI{A.38(1)}. At $\charge=0$ the Fuchsian solutions are replaced by their Drinfeld--Sokolov images, as in Section~\ref{sec:decoupling}. Moreover
\[
4\pi\,a_{-2}(n_0)\,\khat\,e^{-i\pi\khat n_0^2/2\seifL}B_{(1,1,1,1)}(\tilde q)=8\pi i\,a_{-2}(n_0)\,\khat\sin(\pi\khat)\,e^{-i\pi\dphase\seif\khat/2}J_{-\seif}(\tilde q).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Let $N$ be divisible by no $\seifa_j$, and let $r_j\in(0,\seifa_j)$ with $N\equiv-r_j\seifL/\seifa_j\pmod{\seifa_j}$. Put $r=(r_1,\dots,r_4)$. Then $N_r\equiv N\pmod{\seifa_j}$ for each $j$, so $N_r\equiv N$ or $N_r\equiv N+\seifL\pmod{2\seifL}$. In the first case $r$ is a quadruple of $\Aflat{N}$. In the second, replacing $r_1$ by $\seifa_1-r_1$ adds $-\seifL+2r_1\seifL/\seifa_1$ to $N_r$, and the result is congruent to $N$ modulo $2\seifa_j$ for $j\ge2$ and to $-N$ modulo $2\seifa_1$, since $N+r_1\seifL/\seifa_1\equiv0\pmod{\seifa_1}$. Hence $\Aflat{N}$ has a quadruple. Replacing two entries $\ell_i,\ell_j$ by $\seifa_i-\ell_i,\seifa_j-\ell_j$ adds $2\seifL(\ell_i/\seifa_i+\ell_j/\seifa_j-1)$, which is divisible by $2\seifa_k$ for $k\neq i,j$, and the old and new values of $N_\ell$ sum to $2\seifL(1-\sum_{k\neq i,j}\ell_k/\seifa_k)$, which is divisible by $2\seifa_i$ and by $2\seifa_j$; these replacements preserve the residue group. The eight quadruples obtained in this way from one quadruple are distinct, since $\ell_j=\seifa_j-\ell_j$ for at most one $j$. There are $\prod_j(\seifa_j-1)$ quadruples with $0<\ell_j<\seifa_j$ for every $j$, and $\prod_j(\seifa_j-1)/8$ residue groups of the first kind, since $2\prod_j(\seifa_j-1)$ residues modulo $2\seifL$ are divisible by no $\seifa_j$ and each group has sixteen. Hence each group of the first kind has exactly these eight quadruples. For the second kind the same argument applies with the entry $\ell_j=\seifa_j$ fixed. Replacing two entries $\ell_i,\ell_j$ changes $\sum_k\ell_k/\seifa_k$, since $\ell_i/\seifa_i+\ell_j/\seifa_j\neq1$ for coprime $\seifa_i,\seifa_j$. Replacing all four entries replaces $N_\ell$ by $-N_\ell$, and $N_\ell\neq0$ for a group of the first kind. The minimal quadruple is therefore unique, and for a group of the first kind it has $N_\ell>0$. For every quadruple of a residue group, $2\seifL+N_{\ell,\epsilon}-N_\ell=2\sum_{\epsilon_i=1}\ell_i\seifL/\seifa_i$ and $2\seifL+N_{\ell,\epsilon}+N_\ell=4\seifL-2\sum_{\epsilon_i=-1}\ell_i\seifL/\seifa_i$, so $N_{\ell,\epsilon}\equiv-\epsilon_jN_\ell\pmod{2\seifa_j}$ for each $j$. Let $\ell$ be the minimal quadruple of a group of the first kind. Then no $\seifa_j$ divides $N_{\ell,\epsilon}$, and $N_{\ell,\epsilon}\neq\pm2\seifL$. If $N_{\ell,\epsilon}>2\seifL$, at least three $\epsilon_j$ are positive, and the two largest $\ell_i/\seifa_i$ with $\epsilon_i=1$ sum to more than $1$; replacing these two entries lowers $\sum_j\ell_j/\seifa_j$, contrary to minimality. With $\epsilon\mapsto-\epsilon$ this gives $|N_{\ell,\epsilon}|<2\seifL$.

(2) By the proof of Proposition~\ref{prop:fourfibres}, the residue at $x=iN'$ is
\[
\big(a_{-1}(N')-\pi\khat N'a_{-2}(N')/\seifL\big)e^{-i\pi\khat N'^2/2\seifL},
\]
with $a_{-2}(N')=\sgn_\ell(N')\,a_{-2}(N_\ell)$ and $a_{-1}(N')=-i\pi a_{-2}(N')\sum_j\epsilon_j(N')\cot(\pi N_\ell/\seifa_j)/\seifa_j$. Since $e^{-i\pi\khat N'^2/2\seifL}=e^{-i\pi\khat N_\ell^2/2\seifL}\tilde q^{-(N'^2-N_\ell^2)/4\seifL}$, the $\zeta$-regularized sum over the $N'\ge1$ in $\Aflat{N_\ell}$ is the stated expression. With $u=e^{i\pi\transl/\seifL}$, $\densE\seif^\ell=-\sum_\epsilon(\prod_i\epsilon_i)u^{N_{\ell,\epsilon}}(u^\seifL-u^{-\seifL})^{-2}$ and $\densE\seif^{\ell,j}=-\sum_\epsilon(\prod_{i\neq j}\epsilon_i)u^{N_{\ell,\epsilon}}(u^{2\seifL}+1)/(u^{2\seifL}-1)$. The finite parts of $(u^\seifL-u^{-\seifL})^{-2}$ and of $(u^{2\seifL}+1)/(u^{2\seifL}-1)$, the averages of their expansions at $u=0$ and $u=\infty$, are $\frac12\sum_{k\ge1}k(u^{2\seifL k}+u^{-2\seifL k})$ and $\sum_{k\ge1}(u^{-2\seifL k}-u^{2\seifL k})$. Since $|N_{\ell,\epsilon}|<2\seifL$ by (1), for $n\ge1$ with $n\equiv N_{\ell,\epsilon}\pmod{2\seifL}$ this gives $w^\ell(n)=-(\prod_i\epsilon_i)(n-N_{\ell,\epsilon})/4\seifL$, and $w^{\ell,j}(n)=\prod_{i\neq j}\epsilon_i$ except that $w^{\ell,j}(N_{\ell,\epsilon})=0$ when $N_{\ell,\epsilon}>0$; all other $w^\ell(n)$ and $w^{\ell,j}(n)$ with $n\ge0$ vanish. By (1), at such $n$, $\sgn_\ell(n)=\prod_i\epsilon_i$, $\epsilon_j(n)=-\epsilon_j$ and $N_{\ell,\epsilon}=-\seifL\sum_i\epsilon_i(n)\ell_i/\seifa_i$. Hence, for $n\ge1$ in $\Aflat{N_\ell}$ and with $\epsilon$ the signs for which $n\equiv N_{\ell,\epsilon}\pmod{2\seifL}$,
\begin{gather*}
w^\ell(n)=-\frac{\sgn_\ell(n)\,n}{4\seifL}-\frac14\sum_j\frac{\ell_j}{\seifa_j}\sgn_\ell(n)\epsilon_j(n),\\
w^{\ell,j}(n)=-\sgn_\ell(n)\epsilon_j(n)-\Big(\prod_i\epsilon_i\Big)\epsilon_j\,[\,n=N_{\ell,\epsilon}\,],
\end{gather*}
with $[\,n=N_{\ell,\epsilon}\,]$ equal to $1$ if $n=N_{\ell,\epsilon}$ and $0$ otherwise. Multiplying by $\tilde q^{-(n^2-N_\ell^2)/4\seifL}$ and taking $\zeta$-regularized sums gives the two identities. As in the proof of Proposition~\ref{prop:excrational}, $2B_\ell(1)$ and $2B_{\ell,j}(1)$ are the Abel sums at $\transl=0$ of the Fourier series of $\densE\seif^\ell$ and $\densE\seif^{\ell,j}$, since the means over a period vanish ($\sum_\epsilon\prod_i\epsilon_i=\sum_\epsilon\prod_{i\neq j}\epsilon_i=0$) and $w^\ell(0)=w^{\ell,j}(0)=0$; by the proof of Lemma~\ref{lem:fpzeta}, which applies to these rational functions of $e^{i\pi\transl/\seifL}$, the Abel sums are $\densE\seif^\ell(0)=\densE\seif^{\ell,j}(0)=0$.

(3) By (2) at $\tilde q=1$, and with $\epsilon\mapsto-\epsilon$,
\[
\mathcal I_\ell(1)=-\frac18\sum_\epsilon\Big(\prod_i\epsilon_i\Big)\Big|\sum_j\epsilon_jt_j\Big|,\qquad\mathcal I_{\ell,j}(1)=-\frac14\sum_{N_{\ell,\epsilon}>0}\Big(\prod_i\epsilon_i\Big)\epsilon_j.
\]
No $\sum_j\epsilon_jt_j$ vanishes, so $\mathcal I_\ell(1)$ is smooth in $t$ near the point $(\ell_j/\seifa_j)_j$, with derivative $\mathcal I_{\ell,j}(1)$ in $t_j$. Group the $\epsilon$ by $(\epsilon_1,\epsilon_2)$ and $(\epsilon_3,\epsilon_4)$, and put $A=t_1+t_2$, $B=t_3+t_4$, $C=|t_1-t_2|$, $D=|t_3-t_4|$. Since $\sum_{\pm,\pm}|\pm a\pm b|=4\max(|a|,|b|)$,
\begin{align*}
\sum_\epsilon\Big(\prod_i\epsilon_i\Big)\Big|\sum_j\epsilon_jt_j\Big|&=4\big(\max(A,B)-\max(A,D)-\max(C,B)+\max(C,D)\big)\\
&=-4\max\big(0,\min(A,B)-\max(C,D)\big),
\end{align*}
the last step by cases, using $A>C$ and $B>D$. Hence $\mathcal I_\ell(1)=\frac12\max(0,\min(A,B)-\max(C,D))$. To identify this with $|I(N_\ell)|$: by the first paragraph of the proof of Proposition~\ref{prop:residueflat}(2), which does not use the number of fibres, the holonomy $A_j$ around the $j$-th cone point has eigenvalues $e^{\mp i\pi N_\ell\seifb_j/\seifa_j}$, and $A_1A_2A_3A_4=(-1)^{N_\ell\seifb_0}I$ \PI{A.29(1)}. Since $N_\ell\seifb_j\equiv-\ell_j\pmod{\seifa_j}$, $N_\ell\seifb_j=-\ell_j+k_j\seifa_j$ with $k_j\in\Z$, and $A'_j=(-1)^{k_j}A_j$ has eigenvalues $e^{\pm i\pi t_j}$. Since $\seifb_0+\sum_j\seifb_j/\seifa_j=1/\seifL$, $\sum_jk_j+N_\ell\seifb_0=N_\ell/\seifL+\sum_jt_j=2$, so $A'_1A'_2A'_3A'_4=I$. The angles $\theta_j$ of Lemma~\ref{lem:fourvolume} are those of four elements with product $I$ that differ from the $A'_j$ by an even number of sign changes. The closure of $\Delta$ is the set of angles of triples in $\mathrm{SU}(2)$ with product $I$ \cite[Prop.~3.1]{JeffreyWeitsman}, so changing the signs of two of the four elements maps $I(N_\ell)$ to itself or to its image under $\varphi\mapsto\frac12-\varphi$, and $|I(N_\ell)|$ is the length of the set of $\varphi$ with $(\frac{t_1}2,\frac{t_2}2,\varphi)$ and $(\varphi,\frac{t_3}2,\frac{t_4}2)$ in the closure of $\Delta$. Since $\sum_jt_j<2$, the conditions $\varphi\le1-\frac{t_1+t_2}2$ and $\varphi\le1-\frac{t_3+t_4}2$ follow from $\varphi\le\frac{t_3+t_4}2$ and $\varphi\le\frac{t_1+t_2}2$, and the length is $\frac12\max(0,\min(A,B)-\max(C,D))$. At integer $\khat$, $\tilde q=1$, and comparing (2) with Proposition~\ref{prop:fourfibres}(1) gives $W_0$ and $W_1$. The interval has positive length exactly when $\min(A,B)>\max(C,D)$, that is, when each $t_j$ is smaller than the sum of the other three; a single point would need $\min(A,B)=\max(C,D)$, which would make some $\sum_j\epsilon_jt_j$ vanish. By the construction of the $A'_j$, a flat $\mathrm{SU}(2)$-connection that belongs to the group gives $A'_1,\dots,A'_4\in\mathrm{SU}(2)$ with the eigenvalues $e^{\pm i\pi t_i}$ and the product $I$. Conversely, every such quadruple comes from a connection that belongs to the group. As in the proof of Proposition~\ref{prop:residueflat}(2), the matrices $A_i=(-1)^{k_i}A'_i$ satisfy the relations of $\pi_1(\seif)$, with $(-1)^{N_\ell}I$ for the regular fibre, and have the stated holonomies along the exceptional fibres. If the length is positive, the interior points of $I(N_\ell)$ give irreducible flat $\mathrm{SU}(2)$-connections and $W_1(N_\ell)\neq0$; otherwise $I(N_\ell)$ is empty, and $|I(N_\ell)|$ vanishes near $t$ together with its derivatives.

(4) The expansion that gives $a_{-1}(N)$ in Proposition~\ref{prop:fourfibres}(2) holds for every integer $N$ divisible by exactly one $\seifa_j$, so that formula also gives $a_{-1}(N_\ell)$ when $N_\ell<0$. The residue at $x=iN'$ is $a_{-1}(N')e^{-i\pi\khat N'^2/2\seifL}$ with $a_{-1}(N')=\sgn_\ell(N')\,a_{-1}(N_\ell)$. Since $\ell_j\seifL/\seifa_j=\seifL$, $\densE\seif^\ell=-\prod_{i\neq j}(u^{\ell_i\seifL/\seifa_i}-u^{-\ell_i\seifL/\seifa_i})/(u^\seifL-u^{-\seifL})$, and the proof of Proposition~\ref{prop:excrational}(1) applies to the three entries $\ell_i$, $i\neq j$, with $u^{\seifa_j}$, $\seifL/\seifa_j$, $\tilde q^{\seifa_j}$ and $a_{-1}$ in place of $u$, $\seifL$, $\tilde q$ and $r$. For the last statement, the argument of (3) gives $A'_j=-I$ and $\prod_{i\neq j}A'_i=-I$, with $A'_i$ of eigenvalues $e^{\pm i\pi t_i}$. Let $\{a,b,c\}=\{1,2,3,4\}\setminus\{j\}$. Replacing $A'_a$ by $-A'_a$ gives three elements with product $I$ and angles $\frac12-\frac{t_a}2$, $\frac{t_b}2$, $\frac{t_c}2$, which exist in $\mathrm{SU}(2)$, irreducibly, if and only if these angles lie in $\Delta$ \cite[Prop.~3.1, Lemma~3.5]{JeffreyWeitsman}, that is, if and only if $t_a+t_b+t_c>1$ and the sum of any two of $t_a,t_b,t_c$ is smaller than $1$ plus the third. Elements of $\mathrm{SU}(2)$ are diagonalizable, so as in the proof of Proposition~\ref{prop:residueflat}(2), for such $A'_i$ the matrices $A_i=(-1)^{k_i}A'_i$ satisfy the relations of $\pi_1(\seif)$ and have the stated holonomies along the exceptional fibres. Minimality gives $t_a+t_b<1$ for every pair, since replacing $\ell_a,\ell_b$ by $\seifa_a-\ell_a,\seifa_b-\ell_b$ changes $\sum_it_i$ by $2(1-t_a-t_b)$. The condition is therefore $t_a+t_b+t_c>1$, that is, $N_\ell<0$.

(5) The quadruple $(1,1,1,1)$ has the smallest $\sum_j\ell_j/\seifa_j$ of all quadruples of positive integers, $N_{(1,1,1,1)}=n_0$, and $\densE\seif^{(1,1,1,1)}=\densE\seif$. Hence $B_{(1,1,1,1)}(\tilde q)$ is the polynomial $F$ of the proof of Proposition~\ref{prop:ellipticmore}, evaluated at $\tilde q$, and that proposition at the central charge $12-6/\khat$, whose root of unity is $\tilde q$, gives $F(\tilde q)=(\tilde q-1)\tilde q^{-y_\seif/4}J_{-\seif}(\tilde q)$ for $\tilde q\neq1$, with the number $y_\seif$ of the same proof; both sides vanish at $\tilde q=1$. Since $\tilde q^{-y_\seif/4}e^{-i\pi\khat n_0^2/2\seifL}=e^{-i\pi\khat}e^{-i\pi\dphase\seif\khat/2}$ and $\tilde q-1=2ie^{i\pi\khat}\sin(\pi\khat)$, this gives (5). That $n_0=-\eulerchar^{\mathrm{orb}}/|\eulernumber(\seif)|$ is the winding number of the Fuchsian solutions is \PI{5.12(2), 5.17(2)}, and that the Fuchsian group of the base lifts to a subgroup of $\HN_{n_0}$ is \PI{A.38(1)}.
\end{proof}

\begin{remark}[The weights at integer $\khat$]\label{rem:fourweights}
By Definition~\ref{def:zeta}, $\mathcal I_\ell(1)=\frac14\sum_\epsilon(\prod_j\epsilon_j)\bar B_2(m_\epsilon/2\seifL)$ with the signs $\epsilon$ relative to $N_\ell$, so Proposition~\ref{prop:fourrational}(3) gives Lemma~\ref{lem:fourvolume}. Proposition~\ref{prop:fourrational}(3), (4) gives Proposition~\ref{prop:fourfibres}(3), for residue groups of the first and of the second kind. For a group of the first kind,
\[
W_0(N_\ell)+\khat\,W_1(N_\ell)=4\pi\,a_{-2}(N_\ell)\Big(\khat-i\sum_{j=1}^4\frac{\cot(\pi N_\ell/\seifa_j)}{\seifa_j}\frac\partial{\partial t_j}\Big)|I(N_\ell)|,
\]
where the $t_j$ fix the conjugacy classes of the holonomies around the cone points, of eigenvalues $\pm e^{\pm i\pi t_j}$. Hikami evaluates the sums over $\epsilon$ of this kind, denoted by $C_{\vec p}(\vec\ell)$ there, case by case \cite[proof of Prop.~8]{HikamiLattice}, and counts those that vanish by lattice points, without the volume of the family.
\end{remark}

\begin{remark}[Families of flat connections and classical solutions at rational $\charge$]\label{rem:fourrational}
At non-integer $\khat$, Proposition~\ref{prop:fourrational}(2) replaces $|I(N_\ell)|$ and its derivatives by $\mathcal I_\ell(\tilde q)$ and $\mathcal I_{\ell,j}(\tilde q)$. The differences vanish at $\tilde q=1$. They are linear combinations of $B_\ell$, $B_{\ell,j}$ and the numbers $\tilde q^{-(N_{\ell,\epsilon}^2-N_\ell^2)/4\seifL}-1$ for the eight $\epsilon$ with $N_{\ell,\epsilon}>0$. Here the power of $\tilde q$ is the quotient of the values of the Gaussian at $x=iN_{\ell,\epsilon}$ and at $x=iN_\ell$. A classical solution whose residue group is of the first kind and contains irreducible flat $\mathrm{SU}(2)$-connections has no term of its own. At integer $\khat$ the term of its group is formed from $|I(N_\ell)|$ and its derivatives, and at other rational $\khat$ from $\mathcal I_\ell(\tilde q)$ and $\mathcal I_{\ell,j}(\tilde q)$ in their place. All six residue groups of the first kind of $\brieskorn(2,3,5,7)$ contain $\mathrm{SU}(2)$-connections. The group of the Fuchsian solutions is $\Aflat{173}$, with minimal quadruple $(1,1,1,1)$, and it contains a family with $|I(173)|=\frac{37}{420}$. For $\brieskorn(2,5,7,9)$, $\frac12>\frac15+\frac17+\frac19$, so the group of the Fuchsian solutions, $\Aflat{659}$, contains no $\mathrm{SU}(2)$-connection. It also contains classical solutions at $N=29$, which form a compact $2$-sphere \PI{8.5}, and at $N=169,209,281$ \PI{6.8(1), (2)}. The term of this group is zero at nonzero integer $\khat$ (Proposition~\ref{prop:fourrational}(3)), and at non-integer $\khat$ it is given by Proposition~\ref{prop:fourrational}(2) and~(5).
\end{remark}

\subsection{Rational homology spheres}\label{sec:torsion}

The sectors depend on $\seif$ only through the genus, the orders and the coupling. Let $\seif$ be a rational homology sphere with three exceptional fibres of pairwise coprime orders, and let $\brieskorn_\seif$ be the homology sphere of Proposition~\ref{prop:rescaling}. The two have the same density and the same residue groups, and their flat connections can differ. The correspondence of Proposition~\ref{prop:residueflat}(3) between residue groups and flat connections holds for $\brieskorn_\seif$, and it is the connections on $\brieskorn_\seif$ that label the terms of the exceptional part of $\Zcan(\seif)$.

\begin{corollary}[Rational homology spheres at the compact levels: the exceptional part]\label{cor:torsionexc}
Let $\seif$ be as in Proposition~\ref{prop:rescaling} with three exceptional fibres. At $\charge=12-6K$ the exceptional part of $\Zcan(\seif)$ is
\[
e^{i\pi\sgn(\eulernumber(\seif))/4}\,\frac{\cNorm_\seif}{|\cNorm_\seif|}\sum_\alpha\epsilon_\alpha\,\tfrac12\tors(\alpha)^{1/2}e^{-i\pi K\eulernumber(\seif)N_\alpha^2/2},
\]
with $\cNorm_\seif/|\cNorm_\seif|=e^{3\pi i\sgn(\eulernumber(\seif))/4+i\pi\dphase\seif/2K}$. Here $\alpha$ runs over the irreducible flat $\mathrm{SU}(2)$-connections on $\brieskorn(\seifa_1,\seifa_2,\seifa_3)$, with residue group $\Aflat{N_\alpha}$, torsion $\tors(\alpha)$ and sign $\epsilon_\alpha$ as in Theorem~\ref{thm:brieskornfinite}.
\end{corollary}
\begin{proof}
By Definition~\ref{def:Z} with $\genus=0$, the exceptional part is $e^{i\pi\sgn(\eulernumber(\seif))/4}\cNorm_\seif\,\pi i\,\cR_\seif(\coup_{\seif,\charge})$. The exceptional sector depends only on the orders and the coupling, so its residues are those of the density of $\brieskorn(\seifa_1,\seifa_2,\seifa_3)$, with the residue groups $\Aflat{N}$, the residues $r(N)$ and the weights $W(N)$ of Definition~\ref{def:residuegroup}. At $\coup_{\seif,\charge}=2/\eulernumber(\seif)K$ the value of the Gaussian at $x=iN$ is $e^{-i\pi K\eulernumber(\seif)N^2/2}$. It is constant on each residue group, since $N'^2-N^2\in4\seifL\Z$ there and $\eulernumber(\seif)\seifL$ is an integer. Hence $\cR_\seif=\sum_{\Aflat{N}}W(N)e^{-i\pi K\eulernumber(\seif)N^2/2}$, and by Proposition~\ref{prop:residueflat} and the proof of Theorem~\ref{thm:decoupling}, which concern the density alone, the nonzero weights are those of the groups of the irreducible flat $\mathrm{SU}(2)$-connections $\alpha$ on $\brieskorn(\seifa_1,\seifa_2,\seifa_3)$. For each, $\pi iW(N_\alpha)$ is real of sign $\epsilon_\alpha$, and $|\cNorm_\seif\,\pi iW(N_\alpha)|=\frac12\tors(\alpha)^{1/2}$, as in the proof of Corollary~\ref{cor:torsion}, since $|\cNorm_\seif|=1/2\seifL^{1/2}$. The phase of $\cNorm_\seif$ is given by Definition~\ref{def:phiX} at $\khat=-K$.
\end{proof}

\begin{example}[A rational homology sphere with $|H_1|=5$]\label{ex:torsion5}
Let $\seif=\seif(0;(2,-1),(3,1),(7,2))$. Then $\seifL=42$, $\eulernumber(\seif)=-\frac5{42}$, $H_1(\seif;\Z)\cong\Z/5$, the base orbifold is $\orbsphere{2,3,7}$, and $\brieskorn_\seif=\brieskorn(2,3,7)$. The manifold $\seif$ is the boundary of the negative definite plumbing with central weight $-2$ and arms $(-2)$, $(-2,-2)$, $(-2,-2,-3)$. With the pairs $(2,1),(3,1),(7,-5)$ it is the example of Chung \cite[\S2.5]{Chung} with $|H_1|=5$. It has no classical solutions at $\charge\neq0$ \PI{5.13, 5.17(2)}.
\begin{enumerate}
\item $\dphase\seif=\frac{185}{42}$ and $\dphase{\brieskorn(2,3,7)}=-\frac{83}{42}$, so Proposition~\ref{prop:rescaling} reads $\Zcan(\seif)=e^{-12\pi i/5\khat}Z_{\charge'}(\brieskorn(2,3,7))$ with $\charge'=12+30\khat$, and every rational $\charge\neq12$ is admissible.
\item At $\charge=12-6K$ the elliptic part is $\sqrt2\,e^{12\pi i/5K}\WRT{5K-2}(-\brieskorn(2,3,7))$ (Corollary~\ref{cor:torsioncompact}). At $K=3$ it is not $\sqrt2$ times the $\mathrm{SU}(2)$ invariant of $-\seif$, by (3).
\item The terms $\WRT{\ksu}^{[m]}(-\seif)$ of Definition~\ref{def:wrtm} are labelled by $m$ modulo $5$. The term $m$ belongs to the abelian flat connection whose Chern--Simons invariant on $\seif$ is $0$ for $m=0$, $\frac25$ for $m=\pm1$ and $\frac35$ for $m=\pm2$, and its factor $e^{2\pi iKm^2/\eulernumber(\seif)}$ is Witten's phase of this connection on $-\seif$ \cite[(2.69), (2.80)]{Chung}. At $K=3$, with $\zeta=e^{2\pi i/5}$ and $\rho=e^{2\pi i/3}$,
\begin{align*}
15\sqrt2\;\WRT1^{[0]}(-\seif)&=-2+\zeta^2+\zeta^3-\rho\,(4+3\zeta+7\zeta^2+\zeta^3),\\
15\sqrt2\,\Big(\WRT1^{[1]}(-\seif)+\WRT1^{[-1]}(-\seif)\Big)&=-6+\zeta+\zeta^2-\zeta^3-\rho\,(3+\zeta+4\zeta^2+2\zeta^3),\\
15\sqrt2\,\Big(\WRT1^{[2]}(-\seif)+\WRT1^{[-2]}(-\seif)\Big)&=-7-\zeta-2\zeta^2+\rho\,(7+4\zeta+11\zeta^2+3\zeta^3).
\end{align*}
The three lines have the sum $-15$, and the total is $\WRT1(-\seif)=-2^{-1/2}$.
\item Let $\chi$ be the odd function of period $84$ of Example~\ref{ex:threefibres}(1). The sum of the homological blocks $\hat Z_b(\seif;q)$ of Gukov, Pei, Putrov and Vafa \cite{GPPV} over the five $\mathrm{Spin}^c$-structures, computed from the plumbing by \cite[(3.145)--(3.146)]{GPPV}, is $-q^{-185/168}\sum_{n\ge1}\chi(n)q^{n^2/840}$, and for every $K\ge1$ the elliptic part of $\Zcan(\seif)$ at $\charge=12-6K$ is
\[
\sqrt2\,\WRT{\ksu}^{[0]}(-\seif)=\frac i{2(5K)^{1/2}}\lim_{q\to e^{-2\pi i/K}}\sum_b\hat Z_b(\seif;q),
\]
with the radial limit, taken with $q^{1/840}\to e^{-2\pi i/840K}$. The block of the self-conjugate $\mathrm{Spin}^c$-structure is the part of the sum with $5\mid n$, since $n^2\equiv1\pmod{168}$ and the exponents of the five blocks modulo $\Z$ are $a+\frac{a'j^2}5$, $j\in\Z/5$, with $a\in\Q$, $a'\in\Z$ and $5\nmid a'$, and with $j=0$ for the self-conjugate structure. It is not proportional to the elliptic part: the quotient of its radial limit by that of the sum has the squared modulus $2/(15-\sqrt5)$ at $K=1$ and $2/(23-3\sqrt5)$ at $K=2$. The formula for the elliptic part follows from Definition~\ref{def:Z} and Proposition~\ref{prop:fourier}(4), with the coefficients $w_\seif(n)=\frac12\chi(n)$, $n\ge1$, of Example~\ref{ex:threefibres}(1). At $\coup_{\seif,\charge}=-84/5K$ the factor $e^{i\pi\coup n^2/4\seifL^2}$ is $e^{-2\pi in^2/840K}$.
\item The residue groups are those of $\brieskorn(2,3,7)$, $\Aflat[(2,3,7)]{N}$ for $N=1,5,11$, with $W(1)=0$. With the pairs of $\seif$ the angles of Proposition~\ref{prop:residueflat} are $\theta(N)=(\frac14,\frac16,t)$ with $t=\frac17,\frac27,\frac37$ for $N=1,5,11$. They lie in $\Delta$ exactly when $\frac1{12}<t<\frac5{12}$. Apart from the Drinfeld--Sokolov image, the proof of Proposition~\ref{prop:residueflat}(2) uses only that no $2x_j$ and no $\frac{N\seifb_0}2\pm x_1\pm x_2\pm x_3$ is an integer. This holds for the pairs of $\seif$, since no $\pm\frac14\pm\frac16\pm t$ is an integer. On $\seif$ the flat connection of the group of $N$ is therefore conjugate into $\mathrm{SU}(2)$ for $N=1,5$, and into $\SL$ and not into $\mathrm{SU}(2)$ for $N=11$. The group $\Aflat[(2,3,7)]{1}$ has weight zero although its connection on $\seif$ is conjugate into $\mathrm{SU}(2)$, and $\Aflat[(2,3,7)]{11}$ has nonzero weight although its connection on $\seif$ is not. The latter connection is not the Drinfeld--Sokolov image of a classical solution at $\charge\neq0$, since $\seif$ has none. The analogue of Proposition~\ref{prop:residueflat}(2) and Theorem~\ref{thm:decoupling} therefore fails for $\seif$.
\end{enumerate}
\end{example}

\begin{remark}[What the partition function computes when $|H_1|>1$]\label{rem:torsion}
At the compact levels the elliptic part of $\Zcan(\seif)$ is $\sqrt2$ times the term $\WRT{\ksu}^{[0]}(-\seif)$, which belongs to the trivial flat connection (Corollary~\ref{cor:torsioncompact}). The exceptional part has the weights of $\brieskorn(\seifa_1,\seifa_2,\seifa_3)$ (Corollary~\ref{cor:torsionexc}). The groups of weight zero are those of the classical solutions on this Brieskorn sphere, and $\seif$ need not have classical solutions (Example~\ref{ex:torsion5}(5)).

The terms $\WRT{\ksu}^{[m]}(-\seif)$ of Definition~\ref{def:wrtm} are those of the decomposition of the $\mathrm{SU}(2)$ invariant by Lawrence and Rozansky \cite{LawrenceRozansky}, which Gukov, Pei, Putrov and Vafa \cite[(2.6), (2.8)]{GPPV} and Chung \cite[(2.51), (2.80)]{Chung} write through homological blocks. The conjugacy classes of abelian flat $\mathrm{SU}(2)$-connections on $\seif$ correspond to the pairs $\{m,-m\}$ in $\Z/\eulernumber(\seif)\seifL$. The term of a class is $\WRT{\ksu}^{[m]}(-\seif)$ if $2m\equiv0$, and otherwise the sum of the terms $m$ and $-m$, which are equal. The trivial connection has $m=0$. For $|\eulernumber(\seif)\seifL|=1$ its term is all of $\WRT{\ksu}(-\seif)$ \cite{AndersenMistegard}, \cite[Cor.~4.1, Thm.~1.2(ii)]{AndersenHLMSS}. Lawrence and Rozansky attribute the residues of all the terms $m$ together to the irreducible flat $\mathrm{SU}(2)$-connections on $\seif$. In the sense of Lawrence and Rozansky, which Section~\ref{sec:brieskornfinite} follows, the contribution of the trivial connection is only the integral in the term $m=0$.

For a fibration of a lens space $\lens{p}{q}$ with coprime orders, $\brieskorn_\seif$ is a fibration of $S^3$, and at $\charge=12-6K$
\[
|\Zcan(\lens{p}{q})|=2(pK)^{-1/2}|\sin(\pi/pK)|=\sqrt2\,\WRT{pK-2}(S^3).
\]
For $\seif=\seif(0;(3,1),(5,2),(7,-5))$, the example with $|H_1|=2$ of Chung \cite[\S2.5, (2.44)--(2.51)]{Chung}, $\WRT{\ksu}^{[1]}(-\seif)=(-1)^K\WRT{\ksu}^{[0]}(-\seif)$, so $\WRT{\ksu}(-\seif)=0$ for odd $K\ge3$, while the elliptic part of $\Zcan(\seif)$ is $\sqrt2$ at $K=1$ and is not zero at $K=3,5,7,9,11$.
\end{remark}

\subsection{Examples: the terms of the residue groups}\label{sec:checkpoint3}

Let $\seif$ be a Seifert fibred homology sphere with three or four exceptional fibres, of pairwise coprime orders, oriented as a link, and let $\charge\neq12$ be rational. The partition function of $\seif$ is the sum of its elliptic part $\Zcan(S^3)\,J_\seif(e^{2\pi i/\khat})$ (Proposition~\ref{prop:ellipticmore}, Remark~\ref{rem:rationalc}) and the terms of the residue groups (Definition~\ref{def:residuegroup}, Proposition~\ref{prop:fourfibres}). The term of a residue group is $e^{-i\pi/4}\cNorm_\seif\,\pi i$ times the $\zeta$-regularized sum of the residues of $\densX\seif(x)e^{i\pi x^2/\coup_{\seif,\charge}}$ at the points $x=iN'$, $N'\ge1$, with $N'$ modulo $2\seifL$ in the group. On $\brieskorn(2,3,7)$ and $\brieskorn(2,3,5)$ the terms are the summands in the brackets of Proposition~\ref{prop:explicit237}(1) and~(2), with the prefactors there.

\begin{example}[Three exceptional fibres]\label{ex:split3}
\leavevmode
\begin{enumerate}
\item On $\brieskorn(2,3,7)$ the three residue groups and their flat connections are in the table after Proposition~\ref{prop:residueflat}. The weight of the group of the Fuchsian solution is $W(1)=0$, and the weights of the groups of the irreducible flat $\mathrm{SU}(2)$-connections are $W(5)=-\frac{4\sqrt3\,i}\pi\sin\frac{2\pi}7$ and $W(11)=-\frac{4\sqrt3\,i}\pi\sin\frac{3\pi}7$.
\item On $\brieskorn(2,3,5)$ there are two residue groups modulo $60$,
\[
\Aflat{1}=\{1,11,19,29,31,41,49,59\},\qquad\Aflat{7}=\{7,13,17,23,37,43,47,53\}.
\]
There are no classical solutions \PI{8.6(3)}, and both groups belong to irreducible flat $\mathrm{SU}(2)$-connections, with $W(1)=\frac{4\sqrt3\,i}\pi\sin\frac\pi5$ and $W(7)=\frac{4\sqrt3\,i}\pi\sin\frac{2\pi}5$.
\item Let $\charge=12\pm6K$ with $K\ge1$. The term of $\Aflat{1}$ on $\brieskorn(2,3,7)$ is zero (Theorem~\ref{thm:decoupling}). By Corollary~\ref{cor:torsion} the terms of $\Aflat{5}$ and $\Aflat{11}$ have the moduli $(2/7)^{1/2}\sin(2\pi/7)$ and $(2/7)^{1/2}\sin(3\pi/7)$ at all these central charges. The moduli for $\brieskorn(2,3,5)$ are those of Remark~\ref{rem:sigma235c30}.
\item At $\charge=22$, $\khat=\frac53$ and $\tilde q=e^{-2\pi i/3}$, and the values of the Gaussian vary within each residue group. The term of the Fuchsian solution on $\brieskorn(2,3,7)$ is a multiple of $J_{-\brieskorn(2,3,7)}(e^{-2\pi i/3})$ (Proposition~\ref{prop:excrational}(2)). For every integral homology sphere $M$, $J_M=1$ at the roots of unity of order $1$, $2$, $3$ and $6$ \cite[Prop.~12.14]{Habiro}. Hence $B_{(1,1,1)}(\tilde q)=\tilde q-1=\sqrt3\,e^{-5\pi i/6}$ by Proposition~\ref{prop:explicit237}(4), and the term is $-\sqrt{\tfrac67}\,\sin\tfrac\pi7\;e^{-82\pi i/315}$.
\end{enumerate}
\end{example}

\begin{example}[The spheres $\brieskorn(2,3,p)$]\label{ex:split23p}
Let $p\ge5$ be coprime to $6$, and let $\seif=\brieskorn(2,3,p)$, oriented as a link. By Definition~\ref{def:phiX}, the reciprocity law for Dedekind sums and the values of $\dedekind{1}{k}$ \PI{A.63(2), (3)}, $\dphase\seif=\frac p6+\frac6p-4$ if $p\equiv1\pmod6$ and $\dphase\seif=\frac p6+\frac6p+4$ if $p\equiv5\pmod6$. The four triples of a residue group are $(1,1,m)$, $(1,2,m)$, $(1,1,p-m)$ and $(1,2,p-m)$ with $1\le m\le\frac{p-1}2$, and the sum $\sum_j\ell_j/\seifa_j$ is smallest for the first. The minimal triples are therefore $\ell=(1,1,m)$ with $1\le m\le\frac{p-1}2$, and $N_\ell=p-6m$. Let $\big(\frac3p\big)$ be the Jacobi symbol, which is $1$ if $p\equiv\pm1$ and $-1$ if $p\equiv\pm5\pmod{12}$. Then $\pi i\,r(p-6m)=-2\sqrt3\,\big(\frac3p\big)(-1)^m\sin\frac{6\pi m}p$. Let $\charge\neq12$ be rational and $\tilde q=e^{2\pi i\khat}$. The number $\delta_\ell$ is $-1$ if $6m>p$ and $0$ if $6m<p$. By the proof of Proposition~\ref{prop:excrational}(1), and as in the proof of Proposition~\ref{prop:explicit237}(1),
\begin{multline}\label{eq:Z23p}
\Zcan(\brieskorn(2,3,p))=\frac{2\sin(\pi/|\khat|)}{\sqrt{|\khat|}}\,J_\seif(e^{2\pi i/\khat})\\
-\Big(\frac3p\Big)\sqrt{\frac2p}\;e^{-\frac{i\pi\dphase\seif}{2\khat}}\sum_{m=1}^{(p-1)/2}(-1)^m\sin\frac{6\pi m}p\;e^{-\frac{i\pi\khat(p-6m)^2}{12p}}\big(B_{(1,1,m)}(\tilde q)-\delta_{(1,1,m)}\big).
\end{multline}
Let $s\ge1$ be the denominator of $\khat$ in lowest terms. Then
\[
B_\ell(\tilde q)-\delta_\ell=\frac1{24ps}\sum_{n=1}^{12ps}n\,\sgn_\ell(n)\,\tilde q^{\,-(n^2-N_\ell^2)/24p},
\]
where the sum is over the $n$ with $\sgn_\ell(n)\neq0$, for which the exponent is an integer. At $\charge=12\pm6K$ with $K\ge1$, $B_\ell(\tilde q)=0$, and the sum in~\eqref{eq:Z23p} is over $\frac p6<m<\frac p2$, one term for each irreducible flat $\mathrm{SU}(2)$-connection modulo gauge transformations. For $p=5$ and $p=7$ the formula~\eqref{eq:Z23p} is that of Proposition~\ref{prop:explicit237}. For $p=11$, $\dphase\seif=\frac{421}{66}$ and $N_\ell=-1,-7,-13,-19$ for $m=2,3,4,5$, and at $\charge=12\pm6K$
\begin{multline*}
\Zcan(\brieskorn(2,3,11))=\frac{2\sin(\pi/K)}{\sqrt K}\,J_{\brieskorn(2,3,11)}(e^{2\pi i/\khat})+\sqrt{\tfrac2{11}}\;e^{-\frac{421\pi i}{132\khat}}\Big(\sin\tfrac\pi{11}\,e^{-\frac{\pi i\khat}{132}}\\
-\sin\tfrac{4\pi}{11}\,e^{-\frac{49\pi i\khat}{132}}-\sin\tfrac{2\pi}{11}\,e^{-\frac{169\pi i\khat}{132}}+\sin\tfrac{3\pi}{11}\,e^{-\frac{361\pi i\khat}{132}}\Big).
\end{multline*}
\end{example}

\begin{example}[Four exceptional fibres]\label{ex:split4}
The residue groups are those of Proposition~\ref{prop:fourfibres}, and $|I(N)|$ is the length of the moment interval of Lemma~\ref{lem:fourvolume}.
\begin{enumerate}
\item Let $\seif=\brieskorn(\seifa_1,\seifa_2,\seifa_3,\seifa_4)$, with pairwise coprime orders and oriented as a link, let $\charge\neq12$ be rational, and let $s\ge1$ be the denominator of $\khat$ in lowest terms. By Theorem~\ref{thm:finitesum}, with the period $2\seifL s$ and the Laurent coefficients $a_{-2}$ and $a_{-1}$ computed in the proof of Proposition~\ref{prop:fourfibres}, and by Proposition~\ref{prop:ellipticmore} and Remark~\ref{rem:rationalc},
\begin{multline}\label{eq:Zfour}
\Zcan(\seif)=\frac{2\sin(\pi/|\khat|)}{\sqrt{|\khat|}}\,J_\seif(e^{2\pi i/\khat})+\frac2{\sqrt\seifL}\,e^{-\frac{i\pi\dphase\seif}{2\khat}}\sum_{m=1}^{2\seifL s}e^{-\frac{i\pi\khat m^2}{2\seifL}}\\
\times\Big(B_1\big(\tfrac m{2\seifL s}\big)\sum_{j=1}^4\frac1{\seifa_j}\cos\frac{\pi m}{\seifa_j}\prod_{i\neq j}\sin\frac{\pi m}{\seifa_i}-i\khat s\,B_2\big(\tfrac m{2\seifL s}\big)\prod_{j=1}^4\sin\frac{\pi m}{\seifa_j}\Big),
\end{multline}
with the Bernoulli polynomials $B_1(x)=x-\frac12$ and $B_2(x)=x^2-x+\frac16$. Here $\dphase\seif=\frac{949}{210}$ and $\seifL=210$ on $\brieskorn(2,3,5,7)$, and $\dphase\seif=-\frac{419}{630}$ and $\seifL=630$ on $\brieskorn(2,5,7,9)$.
\item On $\brieskorn(2,3,5,7)$ there are six residue groups of the first kind. Their minimal quadruples are $(1,1,\ell_3,\ell_4)$ with $\ell_3\in\{1,2\}$ and $\ell_4\in\{1,2,3\}$, and $N_\ell=245-42\ell_3-30\ell_4$. By Remark~\ref{rem:fourweights} the term of $\Aflat{N_\ell}$ at a nonzero integer $\khat$ is
\[
\frac{4i}{\sqrt{70}}\,(-1)^{\ell_3+\ell_4}\sin\frac{2\pi\ell_3}5\,\sin\frac{2\pi\ell_4}7\,\Big(\khat\,|I(N_\ell)|-i\sum_{j=1}^4\frac{\cot(\pi N_\ell/\seifa_j)}{\seifa_j}\frac{\partial|I(N_\ell)|}{\partial t_j}\Big)e^{-\frac{949\pi i}{420\khat}-\frac{i\pi\khat N_\ell^2}{420}},
\]
where $|I(N_\ell)|$ is differentiated as the function of $t_1,\dots,t_4$ in Proposition~\ref{prop:fourrational}(3), at $t_j=\ell_j/\seifa_j$. Table~\ref{tab:Zsplit} contains the numbers. The term is not zero, since $|I(N_\ell)|\neq0$ and the sum over $j$ is real. All six groups contain families of irreducible flat $\mathrm{SU}(2)$-connections, among them the group $\Aflat{173}$ of the Fuchsian solutions (Remark~\ref{rem:fourrational}). Of the $23$ groups of the second kind, $16$ contain irreducible flat $\mathrm{SU}(2)$-connections. Their minimal quadruples have $N_\ell<0$, and the sixteen values of $N_\ell$ are
\begin{gather*}
-2,-4,-16,-22,-32,-34,-46,-64\quad(\seifa_j=2),\\
-9,-27,-39,-69\quad(\seifa_j=3),\qquad-25,-55\quad(\seifa_j=5),\qquad-7,-49\quad(\seifa_j=7),
\end{gather*}
where $\seifa_j$ is the order that divides $N_\ell$. By Proposition~\ref{prop:fourrational}(4) the term of such a group at a nonzero integer $\khat$ is
\[
\frac4{\sqrt{210}\,\seifa_j}\,\cos\frac{\pi N_\ell}{\seifa_j}\prod_{i\neq j}\sin\frac{\pi N_\ell}{\seifa_i}\;e^{-\frac{949\pi i}{420\khat}-\frac{i\pi\khat N_\ell^2}{420}},
\]
and at these $\khat$ the terms of the other seven groups of the second kind are zero.
\item On $\brieskorn(2,5,7,9)$ there are $24$ residue groups of the first kind, and $\Aflat{659}$, the group of the Fuchsian solutions, is the only one with $|I(N)|=0$. The other $23$ contain irreducible flat $\mathrm{SU}(2)$-connections, and so do $42$ of the $74$ groups of the second kind. The term of $\Aflat{659}$ is zero at every nonzero integer $\khat$ (Proposition~\ref{prop:fourrational}(3)). At $\charge=15$, where $\khat=\frac12$ and $\tilde q=-1$, the numbers of Proposition~\ref{prop:fourrational}(2) for $\ell=(1,1,1,1)$ are $\mathcal I_\ell=-1$, $\mathcal I_{\ell,1}=2$ and $\mathcal I_{\ell,2}=\mathcal I_{\ell,3}=\mathcal I_{\ell,4}=0$. Since $\cot(659\pi/2)=0$, the term is
\[
-\frac{4i}{\sqrt{630}}\,\sin\frac\pi5\,\sin\frac\pi7\,\sin\frac{2\pi}9\;e^{167\pi i/504},
\]
which is not zero.
\end{enumerate}
\end{example}

\begin{table}[htb]\centering\small
\renewcommand{\arraystretch}{1.7}
\begin{tabular}{cccl}\toprule
$(\ell_3,\ell_4)$ & $N_\ell$ & $|I(N_\ell)|$ & $-\sum_j\seifa_j^{-1}\cot(\pi N_\ell/\seifa_j)\,\partial|I(N_\ell)|/\partial t_j$\\\midrule
$(1,1)$ & $173$ & $\frac{37}{420}$ & $\frac{\sqrt3}{18}+\frac1{10}\cot\frac{2\pi}5+\frac1{14}\cot\frac{2\pi}7$\\
$(1,2)$ & $143$ & $\frac{67}{420}$ & $\frac{\sqrt3}{18}+\frac1{10}\cot\frac{2\pi}5+\frac1{14}\cot\frac{4\pi}7$\\
$(1,3)$ & $113$ & $\frac15$ & $\frac15\cot\frac{2\pi}5$\\
$(2,1)$ & $131$ & $\frac17$ & $\frac17\cot\frac{2\pi}7$\\
$(2,2)$ & $101$ & $\frac{109}{420}$ & $\frac{\sqrt3}{18}+\frac1{10}\cot\frac{4\pi}5+\frac1{14}\cot\frac{4\pi}7$\\
$(2,3)$ & $71$ & $\frac{139}{420}$ & $\frac{\sqrt3}{18}+\frac1{10}\cot\frac{4\pi}5+\frac1{14}\cot\frac{6\pi}7$\\\bottomrule
\end{tabular}
\caption{The residue groups of the first kind on $\brieskorn(2,3,5,7)$, with the minimal quadruples $\ell=(1,1,\ell_3,\ell_4)$ and $(\seifa_1,\dots,\seifa_4)=(2,3,5,7)$, and the numbers in the terms of Example~\ref{ex:split4}(2). The derivatives are those of the function in Proposition~\ref{prop:fourrational}(3) at $t_j=\ell_j/\seifa_j$. The group $\Aflat{173}$ is that of the Fuchsian solutions.}
\label{tab:Zsplit}
\end{table}

\begin{example}[The partition function of the rational homology sphere with $|H_1|=5$]\label{ex:torsionvalues}
Let $\seif=\seif(0;(2,-1),(3,1),(7,2))$, as in Example~\ref{ex:torsion5}. At every rational $\charge\neq12$, $\Zcan(\seif)$ is $e^{-12\pi i/5\khat}$ times the partition function of $\brieskorn(2,3,7)$ at the one-loop level $5\khat$ (Example~\ref{ex:torsion5}(1)), which is given by Proposition~\ref{prop:explicit237}(1). At $\charge=12\pm6K$ with $K\ge1$,
\[
\Zcan(\seif)=e^{-\frac{12\pi i}{5\khat}}\bigg(\frac{2\sin(\pi/5K)}{\sqrt{5K}}\,J_{\brieskorn(2,3,7)}(e^{2\pi i/5\khat})-\sqrt{\tfrac27}\;e^{\frac{83\pi i}{420\khat}}\Big(\sin\tfrac{2\pi}7\,e^{-\frac{125\pi i\khat}{84}}+\sin\tfrac{3\pi}7\,e^{-\frac{605\pi i\khat}{84}}\Big)\bigg).
\]
The first summand is the elliptic part, and the other two are the terms of $\Aflat[(2,3,7)]{5}$ and $\Aflat[(2,3,7)]{11}$. The term of $\Aflat[(2,3,7)]{1}$ is zero at these central charges.
\end{example}

%% file: paper2/s9_borel.tex
\section{Borel sums and modularity}\label{sec:borel}

When the density has poles, $\Zcan$ exists only at rational central charges. For a circle bundle of genus at least two and $\coup>0$ it exists exactly when the theta function $\theta_3$ of Section~\ref{sec:thetatriangle} vanishes to all orders at the cusp $\coup$ (Theorem~\ref{thm:structure}). The exceptional sector at $\coup$ is then determined by elliptic sectors at $-1/\coup$ (Corollary~\ref{cor:smatrix}). For an integer $N\ge1$, the value of the Gaussian $e^{i\pi x^2/\coup}$ at $x=iN$ is the exponential of $i$ times the number given by the formula for the action of the classical solutions with winding number $N$, with $\khat$ in place of $\kbare$ (Proposition~\ref{prop:residues}(3)).

For Seifert homology spheres with at least three exceptional fibres, the hyperbolic, the elliptic and the exceptional sector are constant multiples of a lateral sum, of the median and of the Stokes jump of one Borel transform, in this order (Section~\ref{sec:borelseifert}). The median is the average of the two lateral sums, and the Stokes jump is their difference. For circle bundles of genus at least two the sectors are integrals of $\theta_3$ against powers of $w-\coup$ along the three sides of the triangle with the vertices $\coup$, $0$ and $i\infty$. For rational $\coup>0$ the integrals along the two sides that end at $\coup$ converge exactly when $\coup$ is a cusp equivalent to $1$ under the theta group $\Gth$, which is generated by $w\mapsto w+2$ and $w\mapsto-1/w$ (Sections~\ref{sec:thetatriangle} and~\ref{sec:structure}). For admissible $\coup>0$, in the normalization of Theorem~\ref{thm:genus}(5), the generating function of the exceptional sectors over the genus, at $\coup$ and the generating variable $z$, is that of the elliptic sectors at $-1/\coup$ and $z/\coup$, times the factor of a Jacobi form of weight $\frac12$ and index $\frac12$.

For the $\mathrm{SU}(2)$ invariants a modular structure of this kind is known. Lawrence and Zagier expressed the invariants of $\brieskorn(2,3,5)$ \cite[Thm.~1]{LZ}, and of every Seifert fibred integral homology sphere with three exceptional fibres \cite[Thm.~3]{LZ}, through the limits, at the roots of unity, of the Eichler integral of a theta series of weight $\frac32$. Zagier lists the limits for $\brieskorn(2,3,5)$ among the examples of quantum modular forms \cite[Example~4]{ZagierQMF}. Hikami \cite[Thms.~9, 10]{HikamiBrieskorn} treated the Brieskorn spheres with three exceptional fibres. The theta series is a component of a vector-valued modular form in the variable $1/\khat$. Under $\khat\mapsto-1/\khat$ the limits do not transform as this vector does, and the correction is an integral of the theta series. For a Brieskorn sphere with three exceptional fibres, subtract from the elliptic and from the hyperbolic sector the parts that come from the finitely supported function $c_\seif$ of Proposition~\ref{prop:fourier}(1). What remains of the elliptic sector is an explicit multiple of such a limit (Theorem~\ref{thm:finitesum}, Lemma~\ref{lem:abel}), and what remains of the hyperbolic sector is an explicit multiple of an integral of the theta series (Theorem~\ref{thm:striangle}). The exceptional sector is a sum over the residue groups, and its coefficients contain the values at $e^{2\pi i\khat}$ of the functions $B_\ell$ of Definition~\ref{def:labels} (Proposition~\ref{prop:excrational}). Among the Brieskorn spheres with three exceptional fibres $c_\seif$ is nonzero only for $\brieskorn(2,3,5)$.

\subsection{Borel sums}\label{sec:borelseifert}

In this subsection $\seif=\brieskorn(\seifa_1,\dots,\seifa_\nexc)$ is a Seifert fibred homology sphere with $\nexc\ge3$ exceptional fibres, oriented as a link (Section~\ref{sec:morefibres}). The substitution $u=x^2$ turns the hyperbolic sector into a Laplace integral in the variable $1/\coup$. The poles of $\densX\seif$ at the exceptional points $x=iN$ become poles at $u=-N^2$. For $\operatorname{Im}\coup>0$ the function $e^{i\pi u/\coup}$ decays along the negative real axis, and an integral along this axis passes the poles on one side or on the other.

\begin{definition}[The Borel transform and the lateral sums]\label{def:borel}
Let $\seif=\brieskorn(\seifa_1,\dots,\seifa_\nexc)$ be as in Section~\ref{sec:morefibres}, so that $\coup_{\seif,\charge}=2\seifL/\khat$. The expansion of $\densX\seif$ at $x=0$ converges for $|x|<1$ and contains only the powers $x^{2m}$, $m\ge1$. Let $[x^{2m}]\densX\seif$ be the coefficient of $x^{2m}$, and put
\[
B_\seif(u)=\frac{\densX\seif(u^{1/2})}{2u^{1/2}},\qquad\cZ^{\mathrm{pert}}_\seif(\coup)=\frac12\sum_{m\ge1}[x^{2m}]\densX\seif\;\Gamma\big(m+\tfrac12\big)\Big(\frac{i\coup}\pi\Big)^{m+1/2}.
\]
The formal series $\cZ^{\mathrm{pert}}_\seif$, with the principal branch of $(i\coup)^{1/2}$ for $\operatorname{Im}\coup<0$, is the \emph{perturbative series} at the parabolic point, and $B_\seif$ is its Borel transform. For $\operatorname{Im}\coup>0$ let $\borelsum{+}{\seif}(\coup)$ and $\borelsum{-}{\seif}(\coup)$ be the Laplace integrals of $B_\seif(u)e^{i\pi u/\coup}$ from $0$ to $\infty$ along the rays $\arg u=\pi+0$ and $\arg u=\pi-0$, with $u^{1/2}$ continued from $u>0$ through the upper half-plane. The functions $\borelsum{+}{\seif}$ and $\borelsum{-}{\seif}$ are the \emph{lateral sums} of $\cZ^{\mathrm{pert}}_\seif$. Their average $\borelsum{\mathrm{med}}{\seif}=\frac12(\borelsum{+}{\seif}+\borelsum{-}{\seif})$ is the \emph{median}, and $\borelsum{-}{\seif}-\borelsum{+}{\seif}$ is the \emph{Stokes jump}.
\end{definition}

\begin{theorem}[The sectors as Borel sums]\label{thm:borelseifert}
Let $\seif$ be as in Definition~\ref{def:borel}.
\begin{enumerate}
\item For $\operatorname{Im}\coup<0$, $\cH_\seif(\coup)=\int_0^\infty B_\seif(u)e^{i\pi u/\coup}du$, and as $\coup\to0$ in every closed subsector of $-\pi<\arg\coup<0$ it has the asymptotic expansion $\cZ^{\mathrm{pert}}_\seif(\coup)$.
\item $\borelsum{+}{\seif}$ and $\borelsum{-}{\seif}$ are holomorphic on $\operatorname{Im}\coup>0$, and as $\coup\to0$ in every closed subsector of $0<\arg\coup<\pi$ both have the asymptotic expansion $\cZ^{\mathrm{pert}}_\seif(\coup)$, with $(i\coup)^{1/2}$ continued from $\operatorname{Im}\coup<0$ through $\operatorname{Re}\coup>0$. They satisfy $\borelsum{-}{\seif}-\borelsum{+}{\seif}=2\pi i\,\cR_\seif(\coup)$ and $\borelsum{\mathrm{med}}{\seif}=-i\,\cE_\seif(\coup)$. The continuation of $\cH_\seif$ from $\operatorname{Im}\coup<0$ across the positive real axis is $\borelsum{-}{\seif}$, and across the negative real axis it is $-\borelsum{+}{\seif}$.
\item Let $\charge\neq12$ be rational and $\coup=\coup_{\seif,\charge}$. As $\eta\downarrow0$, $\borelsum{\pm}{\seif}(\coup+i\eta)$ converges. The limit, denoted by $\borelsum{\pm}{\seif}(\coup)$, is $-i\,\cE_\seif(\coup)\mp\pi i\,\cR_\seif(\coup)$, and $\borelsum{\mathrm{med}}{\seif}(\coup)$ is the average of the two limits. If $\khat>0$, $\borelsum{-}{\seif}(\coup)$ is the convergent Laplace integral along $\arg u=\frac\pi2$. If $\khat<0$, $-\borelsum{+}{\seif}(\coup)$ is the boundary value of $\cH_\seif$ from $\operatorname{Im}\coup<0$, the convergent Laplace integral along $\arg u=-\frac\pi2$ with $u^{1/2}$ continued from $u>0$ through the lower half-plane. The partition function is
\begin{align*}
\Zcan(\seif)&=e^{-i\pi/4}\cNorm_\seif\big(i\,\borelsum{\mathrm{med}}{\seif}(\coup)+\borelsum{-}{\seif}(\coup)\big)&&(\khat>0),\\
\Zcan(\seif)&=e^{-i\pi/4}\cNorm_\seif\big(i\,\borelsum{\mathrm{med}}{\seif}(\coup)-\borelsum{+}{\seif}(\coup)\big)&&(\khat<0),
\end{align*}
in both cases $i$ times the median plus the convergent Laplace integral.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) The function $\densX\seif$ is even and has no pole on the strip $|\operatorname{Im}x|<1$, so the contour $\R+i\delta$ of Definition~\ref{def:sectors} can be moved to $\R$, and $\cH_\seif(\coup)=\int_0^\infty\densX\seif(x)e^{i\pi x^2/\coup}dx$. The substitution $u=x^2$ gives the integral. At distance at least $\frac14$ from $i\Z$, $|\densX\seif(x)|\le Ce^{\pi|\operatorname{Re}x|/2}$: indeed $|2\sinh(\pi x/\seifa_j)|\le2e^{\pi|\operatorname{Re}x|/\seifa_j}$, $|2\sinh\pi x|$ is bounded below there and is at least $\frac12e^{\pi|\operatorname{Re}x|}$ for $|\operatorname{Re}x|\ge1$, and $\sum_j\seifa_j^{-1}-(\nexc-2)\le2-\frac\nexc2\le\frac12$. Hence $|B_\seif(u)|\le Ce^{\pi u^{1/2}/2}$ for $u\ge1$, and Watson's lemma gives the expansion.

(2) On the lines $\operatorname{Re}x=\pm\frac14$, $\densX\seif$ is bounded, and at $x=\pm\frac14+i\transl$ the Gaussian has modulus $e^{-\pi\transl^2\operatorname{Im}\coup/|\coup|^2}$ times a factor $e^{O(\transl)}$. The integrals $\borelsum{\mp}{\seif}$, computed in $x=u^{1/2}$ along the segment from $0$ to $\pm\frac14$ and then along the vertical half-line above $\pm\frac14$, therefore converge locally uniformly on $\operatorname{Im}\coup>0$ and are holomorphic there. The difference $\borelsum{-}{\seif}-\borelsum{+}{\seif}$ is the limit as $N\to\infty$ of the integral over the positively oriented boundary of the rectangle $|\operatorname{Re}x|\le\frac14$, $0\le\operatorname{Im}x\le N+\frac12$, since the integral over its top side tends to $0$, and by the residue theorem it is $2\pi i\,\cR_\seif$; the residue sum converges, since the residues are bounded by a polynomial in $N$ times $e^{-\pi N^2\operatorname{Im}\coup/|\coup|^2}$ (Proposition~\ref{prop:residues}). The median is the average of the boundary values from the two sides of the poles, which is the finite part of Definition~\ref{def:sectors}. Since $\densX\seif(i\transl)\,d(i\transl)=-i\densE\seif(\transl)\,d\transl$ at $\genus=0$, this gives $\borelsum{\mathrm{med}}{\seif}=-i\,\cE_\seif$. For $0\le\psi<\frac\pi2$ the integral of $\densX\seif(x)e^{i\pi x^2/\coup}$ along the ray $\arg x=\psi$ converges and is holomorphic for $2\psi-\pi<\arg\coup<2\psi$, and for $\psi=0$ it is $\cH_\seif$. Two such integrals agree where both are defined, since the open first quadrant contains no pole and the Gaussian decays on the arcs between the rays, where $|\densX\seif(x)|\le Ce^{\pi|x|}$. These rays continue $\cH_\seif$ across the positive real axis to $-\pi<\arg\coup<\pi$. For $0<\arg\coup<2\psi$ the same argument, with the arcs $|x|=N+\frac12$, turns the ray to the positive imaginary axis on the right of the poles, which gives $\borelsum{-}{\seif}$. In the same way the rays $\arg x=\psi$ with $-\frac\pi2<\psi\le0$ continue $\cH_\seif$ across the negative real axis, to $-2\pi<\arg\coup<0$, and turning them to the negative imaginary axis gives the integral on the right of the poles $x=-iN$, which is $-\borelsum{+}{\seif}$ by the substitution $x\mapsto-x$, since $\densX\seif$ is even. Watson's lemma along these rays gives the expansions of $\borelsum{-}{\seif}$ and of $-\borelsum{+}{\seif}$, with $(i\coup)^{1/2}$ continued through $\operatorname{Re}\coup>0$ and through $\operatorname{Re}\coup<0$ respectively; on $\operatorname{Im}\coup>0$ these two branches differ by a sign.

(3) Every rational $\charge\neq12$ is admissible (Corollary~\ref{cor:admissiblecoprime}), and by Corollary~\ref{cor:admissibility} the limits of $\cE_\seif(\coup+i\eta)$ and $\cR_\seif(\coup+i\eta)$ exist and are the sectors at $\coup$. By (2), $\borelsum{\pm}{\seif}=-i\cE_\seif\mp\pi i\cR_\seif$ on $\operatorname{Im}\coup>0$, which gives the convergence and $\borelsum{\pm}{\seif}(\coup)$. Let $\coup>0$. By (2), $\borelsum{-}{\seif}$ is the continuation of $\cH_\seif$ across the positive real axis, and near $\coup$ it is the integral along the ray $\arg x=\frac\pi4$, that is $\arg u=\frac\pi2$, which is holomorphic at $\coup$. For $\coup<0$ the same holds with the ray $\arg x=-\frac\pi4$ and $-\borelsum{+}{\seif}$. Finally, $\genus=0$, $\sgn\eulernumber(\seif)=-1$ and $\sgn\coup=\sgn\khat$, so Definition~\ref{def:Z} gives $\Zcan(\seif)=e^{-i\pi/4}\cNorm_\seif\big((1-i\sgn\khat)\cE_\seif+\pi i\cR_\seif\big)$. Here $\cE_\seif=i\borelsum{\mathrm{med}}{\seif}$ and $\pi i\cR_\seif=\frac12(\borelsum{-}{\seif}-\borelsum{+}{\seif})$, so $(1-i)\cE_\seif+\pi i\cR_\seif=i\borelsum{\mathrm{med}}{\seif}+\borelsum{-}{\seif}$ and $(1+i)\cE_\seif+\pi i\cR_\seif=i\borelsum{\mathrm{med}}{\seif}-\borelsum{+}{\seif}$.
\end{proof}

The two terms of $\Zcan(\seif)$ in (3) come from the two half-axes of $\partial\quadI$ (Proposition~\ref{prop:twodefinitions}). The integral over the elliptic half-axis is $i$ times the median sum, and the integral over the hyperbolic half-axis is the Laplace integral that converges at the real coupling. The $\mathrm{SU}(2)$ invariants involve only the first.

\begin{corollary}[The Witten--Reshetikhin--Turaev invariant as the median sum]\label{cor:twosummations}
\leavevmode
\begin{enumerate}
\item Let $\charge\neq12$ be rational and $q=e^{-2\pi i/\khat}$. The elliptic part of $\Zcan(\seif)$ is $\sqrt2\,\cNorm_\seif \borelsum{\mathrm{med}}{\seif}(\coup_{\seif,\charge})$ for $\khat>0$ and $\sqrt2\,i\,\cNorm_\seif \borelsum{\mathrm{med}}{\seif}(\coup_{\seif,\charge})$ for $\khat<0$, and it equals $\Zcan(S^3)J_{-\seif}(q)$, with $J_{-\seif}$ the Witten--Reshetikhin--Turaev invariant of $-\seif$, normalized to $1$ on $S^3$, as a function on the roots of unity (Theorem~\ref{thm:rationalc}, Proposition~\ref{prop:ellipticmore}).
\item At $\charge=12-6K$, $\WRT{\ksu}(-\seif)=i\,\cNorm_\seif \borelsum{\mathrm{med}}{\seif}(\coup_{\seif,\charge})$ and $\Zcan(\seif)=\sqrt2\,\WRT{\ksu}(-\seif)+\frac12e^{-i\pi/4}\cNorm_\seif(\borelsum{-}{\seif}-\borelsum{+}{\seif})(\coup_{\seif,\charge})$. At $\charge=12+6K$, $\WRT{\ksu}(\seif)=\cNorm_\seif \borelsum{\mathrm{med}}{\seif}(\coup_{\seif,\charge})$ and $\Zcan(\seif)=\sqrt2\,\WRT{\ksu}(\seif)+\frac12e^{-i\pi/4}\cNorm_\seif(\borelsum{-}{\seif}-\borelsum{+}{\seif})(\coup_{\seif,\charge})$.
\item Let $K\ge3$ and $\charge=12+6K$, so that $\khat=K$. As $K\to\infty$, the part of the asymptotic expansion of $\WRT{\ksu}(\seif)$ in half-integer powers of $K$ is $\cNorm_\seif\cZ^{\mathrm{pert}}_\seif(2\seifL/K)$, the contribution of the trivial connection. It is equal to $\WRT{\ksu}(S^3)\,\Omega_\seif(2\pi i/K)$, where $\Omega_\seif$ is the formal power series
\[
\Omega_\seif(y)=\frac{e^{-\dphase\seif y/4}}{\sinh(y/2)}\sum_{m\ge1}\frac{(2m)!}{4^{m+1}m!}f_m\seifL^my^m,\qquad\sum_{m\ge1}f_my^{2m}=\frac{4\prod_j\sinh(y/\seifa_j)}{\sinh^{\nexc-2}y}.
\]
The series $\Omega_\seif(y)-1-6\lambda_C(\seif)y$ has no terms of degree less than $2$, where $\lambda_C(\seif)$ is the Casson invariant.
\end{enumerate}
\end{corollary}
\begin{proof}
(1) By Theorem~\ref{thm:borelseifert}(3), $\cE_\seif=i\borelsum{\mathrm{med}}{\seif}$ at $\coup=\coup_{\seif,\charge}$, and $\sgn\coup=\sgn\khat$, so the elliptic part $e^{-i\pi/4}(1-i\sgn\khat)\cNorm_\seif\cE_\seif$ is $e^{-i\pi/4}(1-i\sgn\khat)i\,\cNorm_\seif \borelsum{\mathrm{med}}{\seif}$, which is $\sqrt2\,\cNorm_\seif \borelsum{\mathrm{med}}{\seif}$ for $\khat>0$ and $\sqrt2\,i\,\cNorm_\seif \borelsum{\mathrm{med}}{\seif}$ for $\khat<0$. Proposition~\ref{prop:ellipticmore} gives the second statement.

(2) By Proposition~\ref{prop:ellipticmore}, the elliptic part is $\sqrt2\,\WRT{\ksu}(-\seif)$ at $\charge=12-6K$ and $\sqrt2\,\WRT{\ksu}(\seif)$ at $\charge=12+6K$. With (1) this gives the two expressions for the invariants. The exceptional part is $e^{-i\pi/4}\cNorm_\seif\,\pi i\,\cR_\seif=\frac12e^{-i\pi/4}\cNorm_\seif(\borelsum{-}{\seif}-\borelsum{+}{\seif})$.

(3) Let $K\ge3$ and $\coup=2\seifL/K$. In the notation of \cite{AndersenMistegard}, whose $P$ and $k$ are our $\seifL$ and $K$, the normalized invariant is $\tilde Z_K(\seif)=\varsigma\,e^{i\pi\dphase\seif/2K}\WRT{\ksu}(\seif)$, with $\varsigma=-\frac{\sqrt\seifL}4e^{-3\pi i/4}$ \cite[(1), (14)]{AndersenMistegard}. By the formula of Lawrence and Rozansky in the form of \cite[(15), (16)]{AndersenMistegard}, $\tilde Z_K(\seif)=Z^I(K)+Z^R(K)$, where $Z^I(K)=\frac1{2\pi i}\int F(y)e^{Kg(y)}dy$ along $(1+i)\R$, from $(-1-i)\infty$ to $(1+i)\infty$, with $F(y)=\frac14\sinh^{2-\nexc}(y/2)\prod_j\sinh(y/2\seifa_j)$ and $g(y)=iy^2/8\pi\seifL$, and $Z^R(K)$ is a finite sum of phases $e^{2\pi iK\theta}$, $\theta\in\Q/\Z$, times polynomials in $K$. The substitution $y=2\pi x$ gives $F(2\pi x)=\densX\seif(x)/16$ and $e^{Kg(2\pi x)}=e^{i\pi x^2/\coup}$, so $Z^I(K)=-\frac i8\cH_\seif(\coup)$, with $\cH_\seif(\coup)$ the integral along the ray $\arg x=\frac\pi4$. At $\khat=K$, $\cNorm_\seif=e^{-3\pi i/4-i\pi\dphase\seif/2K}/2\seifL^{1/2}$ (Definition~\ref{def:phiX}), so $\varsigma e^{i\pi\dphase\seif/2K}\cNorm_\seif=-\frac i8$ and
\[
\WRT{\ksu}(\seif)=\cNorm_\seif\cH_\seif(\coup)+\varsigma^{-1}e^{-i\pi\dphase\seif/2K}Z^R(K).
\]
Watson's lemma on the ray $\arg x=\frac\pi4$ gives the expansion $\cNorm_\seif\cZ^{\mathrm{pert}}_\seif(\coup)$ of the first term as $K\to\infty$, which contains only half-integer powers of $K$. The second term contains only integer powers of $K$, times phases. So the part in half-integer powers of $K$ is $\cNorm_\seif\cZ^{\mathrm{pert}}_\seif(\coup)$. The asymptotic expansion of $Z^I$ is the series $Z_0$ of \cite{AndersenMistegard}, a normalization of the Ohtsuki series of $\seif$ \cite[Thm.~2, (17), (18)]{AndersenMistegard}, so $\cNorm_\seif\cZ^{\mathrm{pert}}_\seif(\coup)$ is the contribution of the trivial connection in their sense. By Theorem~\ref{thm:borelseifert}(3), $\cH_\seif(\coup)=\borelsum{-}{\seif}(\coup)$, and comparison with (2) gives $\varsigma^{-1}e^{-i\pi\dphase\seif/2K}Z^R(K)=-\pi i\cNorm_\seif\cR_\seif(\coup)$, minus half the Stokes jump times $\cNorm_\seif$. For the formula for $\Omega_\seif$, put $y=2\pi i/K$, so that $i\coup/\pi=\seifL y/\pi^2$, and use $[x^{2m}]\densX\seif=\pi^{2m}f_m$, $\Gamma(m+\frac12)=\sqrt\pi\,(2m)!/4^mm!$, $\cNorm_\seif=e^{-3\pi i/4-\dphase\seif y/4}/2\seifL^{1/2}$ and $\WRT{\ksu}(S^3)=(2/K)^{1/2}\sin(\pi/K)=-i(y/\pi i)^{1/2}\sinh(y/2)$. Since $f_1=4/\seifL$ and $f_2=\frac2{3\seifL}\big(\sum_j\seifa_j^{-2}-\nexc+2\big)$, the constant term of $\Omega_\seif$ is $1$ and its coefficient of $y$ is $-\frac14\big(\dphase\seif+\seifL(\nexc-2-\sum_j\seifa_j^{-2})\big)$, which is $6\lambda_C(\seif)$ by \cite[(4.1)]{LawrenceRozansky} and \cite[Prop.~1.1, Lemma~1.5]{NeumannWahl}.
\end{proof}

\begin{remark}[Relation to the resurgence of the $\mathrm{SU}(2)$ invariants]\label{rem:borelseifert}
Theorem~\ref{thm:borelseifert} adds to the literature the identification of the three sectors of this theory. The hyperbolic sector is a lateral sum, $\borelsum{-}{\seif}$ for $\khat>0$ and $-\borelsum{+}{\seif}$ for $\khat<0$, the elliptic sector is $i$ times the median, and the exceptional sector is the Stokes jump divided by $2\pi i$.

The statement on the median is known. For $\nexc=3$ and $\operatorname{Im}\coup>0$, $\borelsum{\mathrm{med}}{\seif}=-i\cE_\seif$ is the statement of Gukov, Mari\~no and Putrov \cite[(3.31), (3.32)]{GMP} that the $q$-series of Lawrence and Zagier are the median of the two lateral Borel sums. For every $\nexc\ge3$ it is a theorem of Andersen and Mistegård \cite[Thm.~3]{AndersenMistegard} on the series $\hat Z_0$ of Gukov, Pei, Putrov and Vafa \cite[(2.6)]{GPPV}, of which $\cE_\seif$ is a multiple. The decomposition of the invariant at integer level by Andersen and Mistegård \cite[(16), Cor.~10, (41)]{AndersenMistegard} is, in the notation of this paper, $\WRT{\ksu}(\seif)=\cNorm_\seif \borelsum{-}{\seif}-\frac12\cNorm_\seif(\borelsum{-}{\seif}-\borelsum{+}{\seif})$ at $\khat=K$ (proof of Corollary~\ref{cor:twosummations}(3)). This is the median prescription of \cite[(2.40)]{GMP}.

For a Brieskorn sphere with three exceptional fibres, at nonzero integer $\khat$, the Stokes jump is $2\pi i\sum W(N)e^{-i\pi\khat N^2/2\seifL}$. The sum is over the residue groups, $W(N)$ is the weight of the group of $N$, and $W(N)=S(N)r(N)$, with $r(N)$ the residue of $\densX\seif$ at $x=iN$ and $S(N)\in\{0,\pm2\}$ (Definition~\ref{def:residuegroup}, Proposition~\ref{prop:residueflat}(1)). For $\brieskorn(2,3,7)$ the number $\frac12|S(N)|$ is the transseries parameter of \cite[\S3.5]{GMP} (Proposition~\ref{prop:gmp237}(3)), which is zero on the residue group of the classical solution.
\end{remark}

\begin{remark}[The continuation to negative coupling as a choice of lateral sum]\label{rem:borelnegative}
Let $\charge\neq12$ be rational with $\khat<0$, so that $\coup=\coup_{\seif,\charge}<0$. By Theorem~\ref{thm:borelseifert}, the hyperbolic sector on the positive real axis has two continuations to the point $\coup$. The continuation through $\operatorname{Im}\coup>0$ has the boundary value $\borelsum{-}{\seif}(\coup)$, and the continuation through $\operatorname{Im}\coup<0$ has the value $-\borelsum{+}{\seif}(\coup)$. Definition~\ref{def:sectors} uses the second, the convergent Laplace integral. With it the partition function is $e^{i\pi\sgn(\eulernumber(\seif))/4}\cNorm_\seif\,(\cE_\seif+\cZlit_\seif)$ (Proposition~\ref{prop:twodefinitions}). The sector sum $\cNorm_\seif\cZtot_\seif$, continued to negative coupling through $\operatorname{Im}\coup>0$, contains the first. The two values $\borelsum{-}{\seif}$ and $-\borelsum{+}{\seif}$ differ by $\borelsum{-}{\seif}+\borelsum{+}{\seif}=2\borelsum{\mathrm{med}}{\seif}=-2i\,\cE_\seif$, which is Proposition~\ref{prop:twodefinitions} at $\genus=0$. The two values are equal exactly when $\cE_\seif(\coup)=0$, as for $\brieskorn(2,3,7)$ at $\charge=6$.
\end{remark}

\subsection{The theta triangle}\label{sec:thetatriangle}

For $\genus\ge2$ the Fourier coefficients of the density of a circle bundle with the indices $2m$ and $-2m$, $m\ge1$, are both the value at $m$ of one odd polynomial, and the others are zero (Example~\ref{ex:fourier}(1)). Its elliptic sector is therefore a combination of the sums $\sum_{m\ge1}m^qe^{i\pi\coup m^2}$ with $q$ odd. Let $\theta_3(w)=\sum_{n\in\Z}e^{i\pi wn^2}$ on the upper half-plane, a modular form of weight $\frac12$ for the theta group $\Gth$. At an admissible coupling the regularized value of each of these sums is a multiple of the integral of $\theta_3$ against a power of $w-\coup$ along the vertical line above $\coup$ (Lemma~\ref{lem:mellincusp}). The same differential form can be integrated along the other two sides of the triangle with the vertices $\coup$, $0$ and $i\infty$.

For $s\in\frac12+\Z$ let $\gamma_s=i^{1-s}\,\Gamma(1-s)\,\pi^{s-1}$ with $i^{1-s}=e^{i\pi(1-s)/2}$, and for real $\beta$ let $\chi_\beta(n)=e^{i\pi\beta n^2}$. With $e_q$ as in Theorem~\ref{thm:closed}, which is zero unless $q$ is odd and $1\le q\le2\genus-3$, put
\[
\mathcal K^{(\genus)}_\coup(w)=\frac{(-1)^{\genus-1}}2\Big(\frac\coup i\Big)^{1/2}\sum_q\frac{e_q}{2\gamma_{(q+2)/2}}(w-\coup)^{-(q+2)/2},\qquad\omega_\genus=\theta_3(w)\,\mathcal K^{(\genus)}_\coup(w)\,dw.
\]
The powers of $w-\coup$ are taken with $\arg(w-\coup)\in(0,\pi)$ for $\operatorname{Im}w>0$ and $\coup$ real. At $\genus=2$, $\mathcal K^{(2)}_\coup=\frac{\sqrt\coup}{8\pi}(w-\coup)^{-3/2}$. In Sections~\ref{sec:thetatriangle} to~\ref{sec:checkpoint4}, $\cE_\genus$, $\cR_\genus$, $\cH_\genus$ and $\cZtot_\genus$ are the sectors of $\Mgp{\genus}{p}$ as functions of $\coup$. A real number that is called admissible without the name of a fibration is admissible for the circle bundles of genus at least two, that is, it is a ratio of two odd integers. These numbers form the orbit $\Gth\cdot1$ (Proposition~\ref{prop:adm}).

\begin{lemma}[Mellin transform at a cusp]\label{lem:mellincusp}
Let $\beta$ be admissible, of either sign, and $s\in\{\frac32,\frac52,\dots\}$. Then $\theta_3(\beta+iy)$ vanishes to all orders as $y\downarrow0$, and
\[
\int_\beta^{\beta+i\infty}\theta_3(w)(w-\beta)^{-s}dw=2\gamma_s\,\zeta_{2s-2}[\chi_\beta].
\]
\end{lemma}
\begin{proof}
The number $\beta$ is rational (proof of Theorem~\ref{thm:rotation}), so $\chi_\beta$ is periodic. Let $P$ be its period, and let $\Dirichlet{\chi_\beta}(v)$ be the Dirichlet series of the proof of Lemma~\ref{lem:abel}, so that $\Dirichlet{\chi_\beta}(-q)=\zeta_q[\chi_\beta]$. The function $\chi_\beta$ is even, with $\chi_\beta(0)=1$ and mean $0$ (proof of Proposition~\ref{prop:adm}). Pairing $m$ with $P-m$ in $\zeta_q[\chi_\beta]$, and using $B_{q+1}(1-x)=-B_{q+1}(x)$ for even $q$ and $B_{q+1}(0)=B_{q+1}(1)=0$ for even $q\ge2$, gives $\Dirichlet{\chi_\beta}(0)=-\frac12$ and $\Dirichlet{\chi_\beta}(-2j)=0$ for $j\ge1$. In the proof of Lemma~\ref{lem:abel} with $q=0$ and $\varepsilon=\pi y$ there is then no pole at $u=\frac12$, the pole at $u=0$ gives $-\frac12$, and the poles at $u=-j$ give $0$; moving the contour arbitrarily far to the left gives $\sum_{n\ge1}\chi_\beta(n)e^{-\pi yn^2}=-\frac12+O(y^M)$ for every $M$, so $\theta_3(\beta+iy)=O(y^M)$. Hence $J(v)=\int_0^\infty\theta_3(\beta+iy)y^{v-1}dy$ converges and is holomorphic on $\operatorname{Re}v<0$. For $\operatorname{Re}v>\frac12$, $\int_0^\infty(\theta_3(\beta+iy)-1)y^{v-1}dy=2\Gamma(v)\pi^{-v}\Dirichlet{\chi_\beta}(2v)$, and splitting at $y=1$ as in Riemann's proof of the functional equation continues this to the identity $J(v)=2\Gamma(v)\pi^{-v}\Dirichlet{\chi_\beta}(2v)$ on $\operatorname{Re}v<0$. With $w=\beta+iy$, the integral in the statement is $i^{1-s}J(1-s)=2\gamma_s\Dirichlet{\chi_\beta}(2-2s)=2\gamma_s\zeta_{2s-2}[\chi_\beta]$.
\end{proof}

\begin{theorem}[The theta triangle]\label{thm:triangle}
Let $\genus\ge2$ and let $\coup>0$ be admissible. Then
\[
\cE_\genus=\int_\coup^{i\infty}\omega_\genus,\qquad\pi\cR_\genus=(-1)^\genus\int_\coup^0\omega_\genus,\qquad\cH_\genus=i(-1)^{\genus-1}\int_0^{i\infty}\omega_\genus.
\]
The paths are the vertical line above $\coup$, the geodesic from $\coup$ to $0$, and the imaginary axis. The third identity holds for every $\operatorname{Re}\coup>0$, with $(w-\coup)^{-s}$ on the imaginary axis continued from $\operatorname{Im}\coup<0$, that is, with $\arg(w-\coup)\in(0,2\pi)$. The sector sum is $\cZtot_\genus=\big(1+i(-1)^{\genus-1}\big)\int_\coup^{i\infty}\omega_\genus-i(-1)^{\genus-1}\int_\coup^0\omega_\genus$.
\end{theorem}
\begin{proof}
This is Theorem~\ref{thm:striangle} for $\seif=\Mgp{\genus}{p}$, whose proof does not use the present theorem. The admissible coupling $\coup$ is rational, since the density has poles (proof of Theorem~\ref{thm:rotation}). Here $\seifL=1$. The polynomial $\binom{n+\genus-2}{2\genus-3}$ is odd in $n$, so $e_q\neq0$ only for odd $q$. Since $\eulerchar^{\mathrm{orb}}=2-2\genus<0$, $c_\seif=0$ (Proposition~\ref{prop:fourier}(3)). By Example~\ref{ex:fourier}(1), $\wper{\seif}{q}(n)$ is $(-1)^{\genus-1}2^{-q-1}e_q$ for even $n$ and $0$ for odd $n$. Hence $\varepsilon_q=0$ and $s_q=(q+2)/2$ for the $q$ that occur, $\theta_{\seif,q}=(-1)^{\genus-1}2^{-q-1}e_q\,\theta_3$, and $\omega_\seif=\omega_\genus$. The formula for $\cZtot_\genus$ is Corollary~\ref{cor:reduced}.
\end{proof}

At an admissible coupling $\coup>0$ the rotation identity (Theorem~\ref{thm:rotation}) for the circle bundles $\Mgp{\genus}{p}$ says that the integral of $\omega_\genus$ around the triangle is zero.

With exceptional fibres the Fourier coefficients for $n>0$ are the sum of a quasi-polynomial $\sum_q\wper{\seif}{q}(n)n^q$ of period $2\seifL$ and a finitely supported function. In the integrals for the contribution of the quasi-polynomial, $\theta_3$ is replaced by the theta series $\theta_{\seif,q}$ of Theorem~\ref{thm:striangle}, formed with the periodic functions $\wper{\seif}{q}$. Since $\wper{\seif}{q}$ has parity $(-1)^{q+1}$ (Proposition~\ref{prop:fourier}(2)), the theta series has weight $\frac12$ when $q$ is odd and weight $\frac32$ when $q$ is even. For Brieskorn spheres with three exceptional fibres only $q=0$ occurs, and the theta series, as functions of $w/2\seifL$, are those of Lawrence, Zagier and Hikami.

\begin{lemma}[Theta series of a Seifert fibration at a cusp]\label{lem:mellinseif}
Let $q\ge0$ and $\seifL\ge1$ be integers, put $\varepsilon=(q+1)\bmod2$ and $s=(q-\varepsilon+2)/2$, let $\psi$ be a function on $\Z$ of period $2\seifL$ and parity $(-1)^{q+1}$, and let $\theta(w)=\sum_{n\in\Z}n^\varepsilon\psi(n)e^{i\pi wn^2/4\seifL^2}$ for $\operatorname{Im}w>0$. Let $\beta$ be rational, let $P$ be a common period of $\psi$ and $\chi_{\beta/4\seifL^2}$, and let $\bar\phi$ be the mean of $\phi=\psi\chi_{\beta/4\seifL^2}$ over a period.
\begin{enumerate}
\item There is a constant $C$ such that, whenever $\operatorname{Im}(-1/(w-\beta))\ge1$,
\[
\Big|\theta(w)-(1-\varepsilon)\,2\seifL\,\bar\phi\,\Big(\frac i{w-\beta}\Big)^{1/2}\Big|\le C|w-\beta|^{-1/2-\varepsilon}e^{-4\pi\seifL^2\operatorname{Im}(-1/(w-\beta))/P^2}.
\]
If $\varepsilon=1$, then $\phi$ is odd and $\bar\phi=0$. In every case $\theta(\beta+iy)$ vanishes to all orders as $y\downarrow0$ if and only if $\bar\phi=0$.
\item If $\bar\phi=0$, then, with the principal branch of $(w-\beta)^{-s}$, $\int_\beta^{\beta+i\infty}\theta(w)(w-\beta)^{-s}dw=2\gamma_s(2\seifL)^{2-2s}\,\zeta_q[\phi]$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Since $e^{i\pi\beta n^2/4\seifL^2}=\chi_{\beta/4\seifL^2}(n)$, $\theta(w)=\sum_nn^\varepsilon\phi(n)e^{i\pi(w-\beta)n^2/4\seifL^2}$. Group the terms by their class modulo $P$ and apply Poisson summation to $h(x)=x^\varepsilon e^{i\pi(w-\beta)x^2/4\seifL^2}$, whose Fourier transform is
\[
\hat h(\xi)=\int_\R h(x)e^{-2\pi ix\xi}dx=2\seifL\Big(\frac i{w-\beta}\Big)^{1/2}\Big(\frac{4\seifL^2\xi}{w-\beta}\Big)^\varepsilon e^{-4\pi i\seifL^2\xi^2/(w-\beta)}.
\]
With $\hat\phi(j)=\sum_{m\bmod P}\phi(m)e^{2\pi ijm/P}$ this gives
\[
\theta(w)=\frac{2\seifL}P\Big(\frac i{w-\beta}\Big)^{1/2}\sum_{j\in\Z}\hat\phi(j)\Big(\frac{4\seifL^2j}{P(w-\beta)}\Big)^\varepsilon e^{-4\pi i\seifL^2j^2/(P^2(w-\beta))}.
\]
The term with $j=0$ is the term subtracted in the statement, since $\hat\phi(0)=P\bar\phi$, and the exponential has modulus $e^{-4\pi\seifL^2j^2\operatorname{Im}(-1/(w-\beta))/P^2}$, which gives the bound. Since $\chi_{\beta/4\seifL^2}$ is even, $\phi$ has parity $(-1)^\varepsilon$, so $\bar\phi=0$ if $\varepsilon=1$. At $w=\beta+iy$, $\operatorname{Im}(-1/(w-\beta))=1/y$ and $(i/(w-\beta))^{1/2}=y^{-1/2}$, which gives the last statement.

(2) As $y\to\infty$, $\theta(\beta+iy)$ tends to $\theta_0=(1-\varepsilon)\phi(0)$ exponentially fast, and by (1) it is $O(y^M)$ for every $M$ as $y\downarrow0$. So $J(v)=\int_0^\infty\theta(\beta+iy)y^{v-1}dy$ converges and is holomorphic on $\operatorname{Re}v<0$, and on $\C$ if $\varepsilon=1$. The Dirichlet series $\Dirichlet{\phi}(v)$ of the proof of Lemma~\ref{lem:abel} is an entire function, since $\bar\phi=0$, and $\Dirichlet{\phi}(-q)=\zeta_q[\phi]$. Since $n^\varepsilon\phi(n)$ is even, $\int_0^\infty(\theta(\beta+iy)-\theta_0)y^{v-1}dy=2\Gamma(v)(4\seifL^2/\pi)^v\Dirichlet{\phi}(2v-\varepsilon)$ for $\operatorname{Re}v$ large, and splitting at $y=1$ as in the proof of Lemma~\ref{lem:mellincusp} continues this to $J(v)=2\Gamma(v)(4\seifL^2/\pi)^v\Dirichlet{\phi}(2v-\varepsilon)$ wherever $J$ converges. With $w=\beta+iy$, the integral in the statement is $i^{1-s}J(1-s)$, which converges since $s\ge\frac32$ when $\varepsilon=0$. As $2-2s-\varepsilon=-q$, it equals $2i^{1-s}\Gamma(1-s)(4\seifL^2/\pi)^{1-s}\zeta_q[\phi]=2\gamma_s(2\seifL)^{2-2s}\zeta_q[\phi]$.
\end{proof}

\begin{theorem}[The theta triangle for Seifert fibrations]\label{thm:striangle}
Let $\seif$ be a Seifert fibration over an orientable base of genus $\genus$ with $\eulernumber(\seif)\neq0$, and let $\operatorname{Re}\coup>0$. For $0\le q<d_\seif$ put $\varepsilon_q=(q+1)\bmod2$ and $s_q=(q-\varepsilon_q+2)/2$, and with the periodic functions $\wper{\seif}{q}$ and the finitely supported function $c_\seif$ of Proposition~\ref{prop:fourier} let
\[
\theta_{\seif,q}(w)=\sum_{n\in\Z}n^{\varepsilon_q}\wper{\seif}{q}(n)e^{i\pi wn^2/4\seifL^2},\qquad\omega_\seif=\sum_{q=0}^{d_\seif-1}\frac{(\coup/i)^{1/2}}{2\gamma_{s_q}(2\seifL)^{2-2s_q}}\theta_{\seif,q}(w)(w-\coup)^{-s_q}dw,
\]
and let $\cE_{c_\seif}=\frac12(\coup/i)^{1/2}\sum_nc_\seif(n)e^{i\pi\coup n^2/4\seifL^2}$ and $\cH_{c_\seif}=i(-1)^{\genus-1}\cE_{c_\seif}$ be the parts of $\cE_\seif$ and $\cH_\seif$ that come from $c_\seif$. Now let $\coup$ be real and rational. Then $\coup$ is admissible for $\seif$ if and only if every $\theta_{\seif,q}(\coup+iy)$ vanishes to all orders as $y\downarrow0$, and in that case
\[
\cE_\seif-\cE_{c_\seif}=\int_\coup^{i\infty}\omega_\seif,\qquad\cH_\seif-\cH_{c_\seif}=i(-1)^{\genus-1}\int_0^{i\infty}\omega_\seif,\qquad\pi\cR_\seif=(-1)^\genus\int_\coup^0\omega_\seif,
\]
along the vertical line above $\coup$, the imaginary axis and the geodesic from $\coup$ to $0$, with $\arg(w-\coup)\in(0,\pi)$ for $\operatorname{Im}w>0$ and $\coup$ real. The second identity holds for every $\operatorname{Re}\coup>0$, with $(w-\coup)^{-s_q}$ on the imaginary axis continued from $\operatorname{Im}\coup<0$ (that is, $\arg(w-\coup)\in(0,2\pi)$ there).
\end{theorem}
\begin{proof}
Write $\chi=\chi_{\coup/4\seifL^2}$, $\theta_q=\theta_{\seif,q}$, $\varepsilon=\varepsilon_q$ and $s=s_q$, and let $\omega_{\seif,q}$ be the term of $\omega_\seif$ with index $q$.

\emph{Admissibility.} By Proposition~\ref{prop:fourier}(4), $\coup$ is admissible for $\seif$ if and only if the mean of $\wper{\seif}{q}\chi$ vanishes for every $q$. By Lemma~\ref{lem:mellinseif}(1) with $\psi=\wper{\seif}{q}$ and $\beta=\coup$, this is the condition that every $\theta_q(\coup+iy)$ vanishes to all orders as $y\downarrow0$.

\emph{Elliptic side.} Since $w_\seif(0)=c_\seif(0)$ and $c_\seif$ is even (Proposition~\ref{prop:fourier}(2)), Theorem~\ref{thm:finitesum}, at the rational central charge $\charge$ with $\coup_{\seif,\charge}=\coup$, gives $\cE_\seif-\cE_{c_\seif}=(\coup/i)^{1/2}\sum_q\zeta_q[\wper{\seif}{q}\chi]$, and Lemma~\ref{lem:mellinseif}(2) with $\beta=\coup$ gives $\int_\coup^{i\infty}\omega_{\seif,q}=(\coup/i)^{1/2}\zeta_q[\wper{\seif}{q}\chi]$.

\emph{Hyperbolic side.} Let $\operatorname{Re}\coup>0>\operatorname{Im}\coup$ first. (a) Let $R_q(u)=(u\,d/du)^q\sum_{r=1}^{2\seifL}\wper{\seif}{q}(r)u^r/(1-u^{2\seifL})$, the rational function whose expansion at $u=0$ is $\sum_{n\ge1}n^q\wper{\seif}{q}(n)u^n$. Its poles lie at the $2\seifL$-th roots of unity, and since $\sum_{r=1}^{2\seifL}\wper{\seif}{q}(r)u^r/(1-u^{2\seifL})+\wper{\seif}{q}(0)$ vanishes at $u=\infty$ and $\wper{\seif}{0}(0)=0$, $R_q$ is $O(u)$ at $0$ and $O(1/u)$ at $\infty$. In the notation of the proof of Proposition~\ref{prop:fourier}, $R-T=\sum_{\zeta,m}A_{\zeta,m}(1-u/\zeta)^{-m}$ has the expansion $\sum_{n\ge0}Q_0(n)u^n$ at $u=0$, with $Q_0(0)=0$ and $Q_0(n)=2(-1)^{\genus-1}\sum_q\wper{\seif}{q}(n)n^q$, and $T(u)=(-1)^{\genus-1}\sum_nc_\seif(n)u^n$. Hence $R=(-1)^{\genus-1}\big(\sum_nc_\seif(n)u^n+2\sum_qR_q\big)$, and since $\densX\seif(x)=R(e^{\pi x/\seifL})$,
\[
\densX\seif(x)=(-1)^{\genus-1}\Big(\sum_q\densX{\seif,q}(x)+\sum_nc_\seif(n)e^{\pi nx/\seifL}\Big),\qquad\densX{\seif,q}(x)=2R_q(e^{\pi x/\seifL}).
\]
The function $\densX{\seif,q}$ is invariant under $x\mapsto x+2i\seifL$, has its poles on $i\Z$, and is $O(e^{-\pi|\operatorname{Re}x|/\seifL})$ uniformly in $\operatorname{Im}x$.

(b) For real $\xi\neq0$ let $C_q(\xi)=\sum_{r\bmod2\seifL}\wper{\seif}{q}(r)\cot\frac{\pi(r-i\xi)}{2\seifL}$, and let $\hat{\mathcal D}_q(\xi)$ be the integral of $\densX{\seif,q}(x)e^{i\pi\xi x/\seifL}$ over $\R+i\delta$. Then
\[
\hat{\mathcal D}_q(\xi)=(i\xi)^qC_q(\xi)+i(-i\xi)^q\sum_{r\bmod2\seifL}\wper{\seif}{q}(r),
\]
where the first term is even in $\xi$, and the second is odd for odd $q$ and zero for even $q$. Indeed, by periodicity the integral over $\R+i\delta+2i\seifL$ is $e^{-2\pi\xi}\hat{\mathcal D}_q(\xi)$, and the residue theorem on the strip between the two lines gives $(1-e^{-2\pi\xi})\hat{\mathcal D}_q(\xi)=2\pi i\sum_{m=1}^{2\seifL}\Res_{x=im}\densX{\seif,q}(x)e^{i\pi\xi x/\seifL}$. Since $u\,d/du=(\seifL/\pi)\,d/dx$, $\densX{\seif,q}$ is $2(\seifL/\pi)^q$ times the $q$-th derivative of $\sum_{r=1}^{2\seifL}\wper{\seif}{q}(r)e^{\pi rx/\seifL}/(1-e^{2\pi x})$. This sum has at most a simple pole at $x=im$, with residue $-\Psi(m)/2\pi$, where $\Psi(m)=\sum_{r=1}^{2\seifL}\wper{\seif}{q}(r)e^{i\pi rm/\seifL}$. Moving the derivatives onto the exponential,
\[
\Res_{x=im}\densX{\seif,q}(x)e^{i\pi\xi x/\seifL}=-\pi^{-1}(-i\xi)^qe^{-\pi\xi m/\seifL}\Psi(m).
\]
With $u_r=e^{i\pi(r+i\xi)/\seifL}$, $\sum_{m=1}^{2\seifL}e^{-\pi\xi m/\seifL}\Psi(m)=(1-e^{-2\pi\xi})\sum_r\wper{\seif}{q}(r)u_r/(1-u_r)$, and $u_r/(1-u_r)=\frac i2\cot\frac{\pi(r+i\xi)}{2\seifL}-\frac12$. This gives $\hat{\mathcal D}_q(\xi)=(-i\xi)^q\sum_r\wper{\seif}{q}(r)\cot\frac{\pi(r+i\xi)}{2\seifL}+i(-i\xi)^q\sum_r\wper{\seif}{q}(r)$, and replacing $r$ by $-r$ turns the first sum into $(-1)^qC_q(\xi)$, by the parity of $\wper{\seif}{q}$. The same substitution gives $C_q(-\xi)=(-1)^qC_q(\xi)$, and $\sum_r\wper{\seif}{q}(r)=0$ for even $q$, since $\wper{\seif}{q}$ is then odd.

(c) Put $a=\pi\coup/4\seifL^2$, so that $\operatorname{Re}(ia)>0$ and $e^{i\pi x^2/\coup}=(ia/\pi)^{1/2}\int_\R e^{-ia\xi^2}e^{i\pi\xi x/\seifL}d\xi$ for every $x\in\C$. The function $\densX{\seif,q}(x)e^{-ia\xi^2}e^{i\pi\xi x/\seifL}$ is absolutely integrable on $(\R+i\delta)\times\R$, so Fubini's theorem and (b), with the odd part integrating to zero, give
\[
\tfrac12\int_{\R+i\delta}\densX{\seif,q}(x)e^{i\pi x^2/\coup}dx=\frac{(i\coup)^{1/2}}{2\seifL}\,i^qJ_q,\qquad J_q=\int_0^\infty\xi^qC_q(\xi)e^{-i\pi\coup\xi^2/4\seifL^2}d\xi.
\]
The integrand of $J_q$ is bounded near $\xi=0$, since $C_q$ has at most a simple pole there, from $r=0$, and $\wper{\seif}{0}(0)=0$.

(d) Put $w=iv$, $v>0$, and write $(w-\coup)^{-s}=e^{-i\pi s}\Gamma(s)^{-1}\int_0^\infty t^{s-1}e^{-t(\coup-iv)}dt$. The symmetric partial sums of $\theta_q(iv)-(1-\varepsilon)\wper{\seif}{q}(0)$ are bounded, uniformly, by $Cv^{-1/2}$ for $v\le1$ and by $Ce^{-\pi v/4\seifL^2}$ for $v\ge1$, for $\varepsilon=1$ by Abel summation, since $\wper{\seif}{q}$ then has mean zero and $ne^{-\pi vn^2/4\seifL^2}$ has total variation $O(v^{-1/2})$ in $n$. With $\int_0^\infty e^{-\pi vn^2/4\seifL^2}e^{itv}dv=(\pi n^2/4\seifL^2-it)^{-1}$, Fubini's theorem and dominated convergence express the contribution of the terms $n\neq0$ through the symmetric sum of $n^\varepsilon\wper{\seif}{q}(n)(\pi n^2/4\seifL^2-it)^{-1}$ over $n\neq0$. Its partial sums are bounded uniformly in $t>0$: for $\varepsilon=0$ the sum converges absolutely, and for $\varepsilon=1$ by Abel summation, since $n/(\pi n^2/4\seifL^2-it)$ has total variation at most $4\seifL^2/\pi$ on $n\ge1$. The term $n=0$ occurs only for $\varepsilon=0$, where $s>1$, and $\int_0^\infty(iv-\coup)^{-s}dv=e^{-i\pi s}\Gamma(s)^{-1}\int_0^\infty t^{s-1}e^{-t\coup}(i/t)\,dt$, both sides being $ie^{-i\pi s}\coup^{1-s}/(s-1)$. Summing symmetrically in $n$, the partial fractions $\sum_m(b+m)^{-1}=\pi\cot\pi b$ over each class modulo $2\seifL$ and the parity of $\wper{\seif}{q}$ give $\sum_{n\in\Z}n^\varepsilon\wper{\seif}{q}(n)(\pi n^2/4\seifL^2-it)^{-1}=2\seifL(i\varpi)^{\varepsilon-1}C_q(\varpi)$, with $\varpi^2=-4i\seifL^2t/\pi$; the right side is even in $\varpi$. Hence
\[
\int_0^{i\infty}\theta_q(w)(w-\coup)^{-s}dw=\frac{ie^{-i\pi s}}{\Gamma(s)}\int_0^\infty t^{s-1}e^{-t\coup}\,2\seifL(i\varpi)^{\varepsilon-1}C_q(\varpi)\,dt.
\]
Rotate $t=i\pi\xi^2/4\seifL^2$, $\xi>0$, which makes $\varpi=\xi$. The poles $t=-i\pi n^2/4\seifL^2$ are not crossed, $|e^{-t\coup}|$ decays exponentially on $0\le\arg t\le\frac\pi2$ since $-\frac\pi2<\arg\coup<0$, $C_q(\varpi)$ stays bounded there for large $|t|$, since $|\operatorname{Re}\varpi|\ge|\varpi|/\sqrt2$, and near $t=0$ the integrand is $O(|t|^{s-2})$ with $s\ge\frac32$ if $\varepsilon=0$ and $O(|t|^{s-1})$ if $\varepsilon=1$, since at $\varpi=0$ the function $C_q$ has at most a simple pole if $\varepsilon=0$ and is regular if $\varepsilon=1$, where $\wper{\seif}{q}(0)=0$, so the small arc at $t=0$ contributes nothing in the limit. As $2s-2+\varepsilon=q$, this gives
\[
\int_0^{i\infty}\theta_q(w)(w-\coup)^{-s}dw=\frac{e^{-i\pi s}i^\varepsilon}{\Gamma(s)}\,2\seifL\Big(\frac{i\pi}{4\seifL^2}\Big)^{s-1}\frac{i\pi}{2\seifL^2}\,J_q.
\]

(e) With $\gamma_s\Gamma(s)=i^{1-s}\pi^s/\sin\pi s$ and $e^{-i\pi s}i^{2s}=1$, (d) gives
\[
\int_0^{i\infty}\omega_{\seif,q}=\frac{(\coup/i)^{1/2}}{2\seifL}\,i^{\varepsilon-1}\sin(\pi s)\,J_q=\frac{(\coup/i)^{1/2}}{2\seifL}\,i^qJ_q,
\]
since $q-\varepsilon$ is odd and so $\sin\pi s=i^{q+1-\varepsilon}$. As $(i\coup)^{1/2}=i(\coup/i)^{1/2}$, (c) is $i\int_0^{i\infty}\omega_{\seif,q}$. Finally, $\frac12\int_{\R+i\delta}e^{\pi nx/\seifL}e^{i\pi x^2/\coup}dx=\frac12(i\coup)^{1/2}e^{i\pi\coup n^2/4\seifL^2}$, so the terms $c_\seif(n)$ of (a) contribute $i\cE_{c_\seif}$, and summing over $q$ gives $\cH_\seif=i(-1)^{\genus-1}\big(\int_0^{i\infty}\omega_\seif+\cE_{c_\seif}\big)$, which is the identity. Both sides are holomorphic on $\operatorname{Re}\coup>0$: the left side by the proof of Theorem~\ref{thm:rotation}, and the right side with $(w-\coup)^{-s}$ continued from $\operatorname{Im}\coup<0$, since for $w$ on the imaginary axis $w-\coup$ stays in the left half-plane, $\theta_q(w)=O(|w|^{-1/2})$ near $0$ by Lemma~\ref{lem:mellinseif}(1) with $\beta=0$, and as $w\to i\infty$, $\theta_q(w)$ tends to $(1-\varepsilon)\wper{\seif}{q}(0)$ exponentially fast while $s>1$ if $\varepsilon=0$. So the identity holds on $\operatorname{Re}\coup>0$, and at real $\coup>0$ the branch is the principal one.

\emph{Exceptional side.} Let $\coup$ be rational and admissible for $\seif$. On the closed triangle bounded by the three paths, $\operatorname{Re}(1/(w-\coup))\in[-1/\coup,0]$ and $\operatorname{Re}(1/w)\in[0,1/\coup]$. Hence $\operatorname{Im}(-1/(w-\coup))\ge\frac1{2|w-\coup|}$ where $|w-\coup|\le\coup/2$, and $\operatorname{Im}(-1/w)\ge\frac1{2|w|}$ where $|w|\le\coup/2$. By Lemma~\ref{lem:mellinseif}(1) with $\beta=\coup$ and $\beta=0$, every $\theta_q$ vanishes to all orders at $\coup$ on the triangle and is $O(|w|^{-1/2})$ near $0$ on it, and at $i\infty$ the integrand is $O(|w|^{-3/2})$. So Cauchy's theorem gives $\int_\coup^{i\infty}\omega_\seif=\int_\coup^0\omega_\seif+\int_0^{i\infty}\omega_\seif$. With the other two sides, Theorem~\ref{thm:rotation} at $\coup$ and $\cH_{c_\seif}=i(-1)^{\genus-1}\cE_{c_\seif}$,
\[
\pi i\,\cR_\seif=(\cH_\seif-\cH_{c_\seif})-i(-1)^{\genus-1}(\cE_\seif-\cE_{c_\seif})=-i(-1)^{\genus-1}\int_\coup^0\omega_\seif.\qedhere
\]
\end{proof}

\begin{remark}[Earlier results on integrals of theta series]\label{rem:earliertheta}
For the integral of a Gaussian against $1/\cosh$, Zwegers \cite[Thm.~1.16(2)]{Zwegers} gives a formula as an integral from $0$ to $i\infty$ of a theta series of weight $\frac32$. The formulas for the hyperbolic sector in Theorems~\ref{thm:triangle} and~\ref{thm:striangle} are formulas of this kind for the density $\densX\seif$. For Seifert fibred integral homology spheres, Matsusaka and Terashima \cite[Thm.~5.5]{MatsusakaTerashima} prove the transformation law of the homological blocks under $\sigma\mapsto-1/\sigma$ on the upper half-plane. Its correction term is a sum of integrals of theta series from $0$ to $i\infty$. For the series $\sum_{n\ge1}n^\varepsilon f(n)e^{i\pi n^2\sigma/M}$ with $f$ periodic, odd for $\varepsilon=0$ and even for $\varepsilon=1$, Han, Li, Sauzin and Sun \cite[(5.2), (5.3), (5.15), (5.16)]{HanLiSauzinSun} show that the correction term of such a law is a lateral Borel sum and that the series is a median Borel sum, if the mean of $f$ is zero. If the mean is not zero, each of the two is the sum of a Borel sum and a multiple of $\sigma^{-1}$. Let the period of $f$ be $M\ge2$, and let $n^2$ have one value modulo $2M$, not $0$, on the integers $n$ with $1\le n\le M/2$ and $f(n)\neq0$. Let also $f(0)=0$, and put $q=e^{2\pi i\sigma}$. For such $f$ Goswami and Osburn \cite[Thm.~1.1]{GoswamiOsburn} prove quantum modularity for a congruence subgroup, of weight $\frac32$ for $\sum_{n\ge1}nf(n)q^{n^2/2M}$ if $f$ is even and of weight $\frac12$ for $\sum_{n\ge1}f(n)q^{n^2/2M}$ if $f$ is odd. For even $M$ and $f(0)=0$, Han, Li, Sauzin and Sun \cite[Thm.~7]{HanLiSauzinSun} prove this without the condition on the support. For odd $f$ the quantum modular form is defined at every rational number. For even $f$ it is defined at those rational numbers $\alpha$ at which the periodic function $f(n)e^{i\pi n^2\alpha/M}$ has mean zero \cite[(3.18), (3.20)]{HanLiSauzinSun}. Theorems~\ref{thm:triangle} and~\ref{thm:striangle} are statements at the cusps, they are not restricted to genus zero, and they relate the three integrals to the three sectors of the density.
\end{remark}

\subsection{Existence}\label{sec:structure}

For rational $\coup>0$ and $\genus\ge2$, $\Zcan(\Mgp{\genus}{p})$ is defined exactly when $\theta_3$ vanishes to all orders at the cusp $\coup$. The cusps of $\Gth$ form two classes, represented by $i\infty$ and by $1$, and each class is dense in $\R$. If $\coup$ is equivalent to $i\infty$, then $\theta_3(\coup+iy)$ differs from a nonzero multiple of $y^{-1/2}$ by a function that vanishes to all orders as $y\downarrow0$ (Lemma~\ref{lem:mellinseif}(1)), and the integrals over the two sides of the triangle that end at $\coup$ diverge. The cusps equivalent to $1$ are the fractions $r/s$ with $r$ and $s$ odd, and there $\theta_3$ vanishes to all orders.

\begin{theorem}[Structure of the partition function]\label{thm:structure}
Let $\genus\ge2$, $p\neq0$ and $\charge\neq12$, and let the coupling $\coup=-2/(p\khat)$ be rational and positive. Then $\Zcan(\Mgp{\genus}{p})$ is defined if and only if $\theta_3$ vanishes to all orders at the cusp $\coup$, and then the partition function in the fibration framing (Definition~\ref{def:Zframed}) is
\[
\Zfib(\Mgp{\genus}{p})=e^{i\pi(p+\sgn p)/4}\,2^{\genus-1}|\khat|^\genus\Big[\big(1+i(-1)^{\genus-1}\big)\int_\coup^{i\infty}\omega_\genus-i(-1)^{\genus-1}\int_\coup^0\omega_\genus\Big].
\]
\end{theorem}
\begin{proof}
By the proof of Proposition~\ref{prop:adm}, $\Zcan(\Mgp{\genus}{p})$ is defined exactly when the mean $\bar\chi_\coup$ of $\chi_\coup$ vanishes. Then $\theta_3$ vanishes to all orders at $\coup$ (Lemma~\ref{lem:mellincusp}). If $\bar\chi_\coup\neq0$, Lemma~\ref{lem:abel} with $q=0$ and $\varepsilon=\pi y$ gives $\theta_3(\coup+iy)=1+2\sum_{n\ge1}\chi_\coup(n)e^{-\pi yn^2}=\bar\chi_\coup\,y^{-1/2}+O(1)$, which does not vanish to all orders as $y\downarrow0$. The formula is~\eqref{eq:Zfib} with $\sgn\coup=1$ and Theorem~\ref{thm:triangle}.
\end{proof}

\subsection{Quantum modularity and the transformation \texorpdfstring{$\coup\mapsto-1/\coup$}{nu to -1/nu} for circle bundles}\label{sec:modular}

For circle bundles the exceptional sector at the coupling $\coup$ is determined by the elliptic sectors at $-1/\coup$ (Corollary~\ref{cor:smatrix}). The map $w\mapsto-1/w$ lies in $\Gth$, and it sends the side of the triangle from $\coup$ to $0$ to the vertical line above $-1/\coup$. The residues at one level are therefore expressed by integrals over the elliptic half-axis at another. The side from $0$ to $i\infty$ is mapped to itself with the opposite orientation, and it gives the hyperbolic sector.

For admissible $\coup$, $\cE_\genus(-\coup)=\overline{\cE_\genus(\coup)}$ and $\cR_\genus(-\coup)=-\overline{\cR_\genus(\coup)}$. On functions of $\coup>0$ let $(\iota G)(\coup)=(i\coup)^{-1/2}\overline{G(1/\coup)}$, an antilinear involution: $\coup\mapsto-1/\coup$ followed by $\coup\mapsto-\coup$. On manifolds, $-1/\coup$ is the coupling of $-\Mgp{\genus}{p}$ at the level $\khat''$ with $\khat\khat''=4/p^2$.

\begin{theorem}[The transformation law at genus two]\label{thm:g2}
For admissible $\coup>0$, $\zeta_1[\chi_{\coup+2}]=\zeta_1[\chi_\coup]$ and
\[
\zeta_1[\chi_\coup]-\Big(\frac i\coup\Big)^{1/2}\coup^{-1}\zeta_1[\chi_{-1/\coup}]=-2i\Big(\frac i\coup\Big)^{1/2}\cH_2(\coup),
\]
whose right side is holomorphic on $\operatorname{Re}\coup>0$. Moreover, $\cZtot_2=-\frac12(1-i)(\coup/i)^{1/2}\zeta_1[\chi_\coup]-\frac i{2\coup}\zeta_1[\chi_{-1/\coup}]$.
\end{theorem}
\begin{proof}
Since $\chi_{\coup+2}=\chi_\coup$, $\zeta_1[\chi_{\coup+2}]=\zeta_1[\chi_\coup]$. By Theorem~\ref{thm:closed} at $\genus=2$, with $e_1=1$, $\sigma_0=1$, $m_0=1$ and $\chi'_\coup=\chi_{-1/\coup}$, $\cE_2=-\frac12(\coup/i)^{1/2}\zeta_1[\chi_\coup]$ and $\pi\cR_2=-\zeta_1[\chi_{-1/\coup}]/2\coup$. Theorem~\ref{thm:rotation} at $\genus=2$ gives $i\cH_2=\cE_2-\pi\cR_2$, and multiplying by $-2(i/\coup)^{1/2}$ gives the displayed relation. Its right side is holomorphic on $\operatorname{Re}\coup>0$ (proof of Theorem~\ref{thm:rotation}). The formula for $\cZtot_2=(1-i)\cE_2+\pi i\cR_2$ is Corollary~\ref{cor:reduced}.
\end{proof}

\begin{remark}[Quantum modularity; Rolen--Schneider \cite{RolenSchneider}, Han--Li--Sauzin--Sun \cite{HanLiSauzinSun}]\label{rem:g2qmf}
Let $f(\coup)=\zeta_1[\chi_\coup]$ for admissible $\coup$ of either sign. For $\gamma:\coup\mapsto-1/\coup$ put $(f|\gamma)(\coup)=-(i\coup)^{-3/2}f(-1/\coup)$, with the principal branch. For $\coup>0$ this is $(i/\coup)^{1/2}\coup^{-1}f(-1/\coup)$. Since $(i\coup)^{3/2}(-i/\coup)^{3/2}=1$, applying $\gamma$ twice gives $f$. The map $\gamma$ sends $|\coup|>1$ to $|\coup|<1$, and the translation by $2m$, $m\in\Z\setminus\{0\}$, sends $|\coup|<1$ to $|\coup|>1$. By the ping-pong lemma the image of $\Gth$ in $\mathrm{PSL}(2,\Z)$ is the free product of the group of order two generated by $\gamma$ and the infinite cyclic group generated by $\coup\mapsto\coup+2$, so with $(f|\gamma')(\coup)=f(\coup+2)$ for this translation $\gamma'$ there is an action of weight $\frac32$ of $\Gth$ on the functions on $\Gth\cdot1$.

Since $\chi_{\coup+2}=\chi_\coup$, $f$ is invariant under the translation. By Theorem~\ref{thm:g2}, on the admissible $\coup>0$ the function $h=f-f|\gamma$ is the restriction of $-2i(i/\coup)^{1/2}\cH_2(\coup)$, which is holomorphic on $\operatorname{Re}\coup>0$. Since $f(-\coup)=\overline{f(\coup)}$, also $h(-\coup)=\overline{h(\coup)}$, so on the admissible $\coup<0$ it is the restriction of a function holomorphic on $\operatorname{Re}\coup<0$. Hence $h$ extends to a real-analytic function on $\R\setminus\{0\}$. For $\delta_1,\delta_2\in\Gth$, $f-f|\delta_1\delta_2=(f-f|\delta_2)+(f-f|\delta_1)|\delta_2$. So for every $\delta\in\Gth$ the function $f-f|\delta$ extends to a real-analytic function on the complement of a finite subset of $\R$, and $f$ is a quantum modular form of weight $\frac32$ for $\Gth$ on $\Gth\cdot1$, with this action, in the sense of Zagier \cite[(2)]{ZagierQMF}, with the orbit $\Gth\cdot1$ in place of $\Q$.

This is known. Rolen and Schneider \cite[Thm.~1.1]{RolenSchneider} prove quantum modularity of weight $\frac32$ for a function with three components, the first of which is $-4f(2x+1)$ at $e^{2\pi ix}$ \cite[(2.2)]{RolenSchneider}. The relation of Theorem~\ref{thm:g2} is the limit, at the admissible couplings, of a relation of Han, Li, Sauzin and Sun \cite[(5.16), Thm.~4]{HanLiSauzinSun} on the upper half-plane, in the case of period $1$ and constant coefficients. In their form the right side is the sum of $i/2\pi\coup$ and a lateral Borel sum. Theorem~\ref{thm:g2} adds that the right side is a multiple of the hyperbolic sector.
\end{remark}

\begin{proposition}[The transformation $\coup\mapsto-1/\coup$ at genus two]\label{prop:g2duality}
Let $\coup>0$ be admissible.
\begin{enumerate}
\item $\pi\cR_2(\coup)=(i\coup)^{-1/2}\cE_2(-1/\coup)$ and $\cE_2(\coup)=-(i\coup)^{-1/2}\pi\cR_2(-1/\coup)$, so $\iota$ exchanges $\cE_2$ and $\pi\cR_2$.
\item For every $\coup>0$, $\iota\cH_2=\cH_2$.
\item Let $\Psi_2=\cE_2+\pi i\cR_2$. For admissible $\coup$ of either sign, $(i\coup)^{-1/2}\Psi_2(-1/\coup)=-i\sgn(\coup)\Psi_2(\coup)$.
\item $\cZtot_2(\coup)-(i\coup)^{-1/2}\cZtot_2(-1/\coup)=i\cH_2(\coup)+2\pi i\cR_2(\coup)$.
\item The $\iota$-invariant combinations of the sectors are the real combinations of $\cE_2+\pi\cR_2$ and $\cH_2$, and $\cZtot_2=\big[\frac12(\cE_2+\pi\cR_2)+\cH_2\big]+\frac i2\cH_2$, with the bracket $\iota$-invariant and $\frac i2\cH_2$ $\iota$-odd.
\end{enumerate}
\end{proposition}
\begin{proof}
Write $\psi(\coup)=\zeta_1[\chi_\coup]$, so that $\cE_2(\coup)=-\frac12(\coup/i)^{1/2}\psi(\coup)$ and $\pi\cR_2(\coup)=-\psi(-1/\coup)/2\coup$ (proof of Theorem~\ref{thm:g2}). For $\coup>0$ the product $(i\coup)^{-1/2}(i/\coup)^{1/2}$ is $1/\coup$. So
\[
(i\coup)^{-1/2}\cE_2(-1/\coup)=-\psi(-1/\coup)/2\coup=\pi\cR_2(\coup),
\] and similarly $-(i\coup)^{-1/2}\pi\cR_2(-1/\coup)=-(i\coup)^{-1/2}\coup\psi(\coup)/2=\cE_2(\coup)$. With $\cE_2(-\beta)=\overline{\cE_2(\beta)}$ and $\cR_2(-\beta)=-\overline{\cR_2(\beta)}$ at real $\beta$~\eqref{eq:mirror}, these say $\pi\cR_2=\iota\cE_2$ and $\cE_2=\iota(\pi\cR_2)$, which is (1). Since $\iota$ is antilinear and $i\cH_2=\cE_2-\pi\cR_2$, (1) gives $-i\,\iota\cH_2=\pi\cR_2-\cE_2=-i\cH_2$ at admissible $\coup$, which are dense; both sides are continuous on $\coup>0$, which gives (2). For (3) at $\coup>0$, (1) gives $(i\coup)^{-1/2}\Psi_2(-1/\coup)=\pi\cR_2(\coup)-i\cE_2(\coup)=-i\Psi_2(\coup)$; at $\coup=-\mu<0$, conjugate this relation at $\mu$ and use $\Psi_2(-\beta)=\overline{\Psi_2(\beta)}$ for real $\beta$, which follows from~\eqref{eq:mirror}. For (4), $\cZtot_2=(1-i)\cE_2+\pi i\cR_2$ at every admissible coupling (Corollary~\ref{cor:reduced}), and (1) gives $(i\coup)^{-1/2}\cZtot_2(-1/\coup)=(1-i)\pi\cR_2(\coup)-i\cE_2(\coup)$; the difference is $\cE_2-\pi\cR_2+2\pi i\cR_2=i\cH_2+2\pi i\cR_2$. For (5), by (1) and (2), $\iota(a\cE_2+b\pi\cR_2+c\cH_2)=\bar b\cE_2+\bar a\pi\cR_2+\bar c\cH_2$, and with $i\cH_2=\cE_2-\pi\cR_2$ the invariant combinations are $\operatorname{Re}(a)(\cE_2+\pi\cR_2)+(c-\operatorname{Im}a)\cH_2$ with $c$ real. This uses that $\cE_2$ and $\pi\cR_2$ are linearly independent over $\C$ as functions on the admissible $\coup>0$: by the proof of Corollary~\ref{cor:arith}, $\cE_2(1)=e^{-i\pi/4}/8$, $\pi\cR_2(1)=\frac18$, $\cE_2(\frac13)=\frac{\sqrt3}2e^{-i\pi/4}\big(\frac14+\frac16e^{i\pi/3}\big)$ and $\pi\cR_2(\frac13)=\frac38$, and $\cE_2(1)\pi\cR_2(\frac13)-\pi\cR_2(1)\cE_2(\frac13)=\frac{e^{-i\pi/4}}8\big(\frac{3-\sqrt3}8-\frac{\sqrt3}{12}e^{i\pi/3}\big)$, whose bracket has imaginary part $-\frac18\neq0$. Finally $\big(1+\frac i2\big)\cH_2=\big(\frac12-i\big)(\cE_2-\pi\cR_2)$, which gives the decomposition, and $\iota(\frac i2\cH_2)=-\frac i2\cH_2$.
\end{proof}

At genus two the form $\omega_2$ contains a single power of $w-\coup$, and the exceptional sector is a multiple of one elliptic sector at $-1/\coup$. At higher genus $\omega_\genus$ contains several powers $(w-\coup)^{-s}$, and under $w\mapsto-1/w$ each of them with $s>\frac32$ becomes a combination of several powers.

\begin{corollary}[The exceptional sector through elliptic sectors at $-1/\coup$]\label{cor:smatrix}
Let $\coup>0$ be admissible, $\beta=-1/\coup$, $s\in\{\frac32,\frac52,\dots\}$ and $m=s-\frac32$. With $\gamma_s$ as in Section~\ref{sec:thetatriangle}, the substitution $w=-1/w'$ maps the geodesic from $\coup$ to $0$ onto the vertical line from $\beta$ to $i\infty$, and
\[
\int_\coup^0\theta_3(w)(w-\coup)^{-s}dw=e^{-i\pi/4}e^{-i\pi s}\coup^{-s}\sum_{l=0}^m\binom ml\beta^{m-l}\,2\gamma_{s-l}\,\zeta_{2s-2l-2}[\chi_\beta].
\]
So $\pi\cR_\genus(\coup)$ is an explicit combination of the $\cE_{\genus'}(-1/\coup)$ with $2\le\genus'\le\genus$. At $\genus=3$,
\[
\pi\cR_3(\coup)=(i\coup)^{-1/2}\Big[-\coup^{-2}\cE_3(-1/\coup)+\Big(\frac1{6\coup^2}+\frac i{4\pi\coup}-\frac16\Big)\cE_2(-1/\coup)\Big].
\]
\end{corollary}
\begin{proof}
Put $w=-1/w'$. The side from $\coup$ to $0$ goes to the side from $\beta$ to $i\infty$, $\theta_3(-1/w')=(w'/i)^{1/2}\theta_3(w')$, $dw=w'^{-2}dw'$, and $w-\coup=-\coup(w'-\beta)/w'$. Along the path, $\arg(w-\coup)\in(\frac\pi2,\pi)$, $\arg(w'-\beta)=\frac\pi2$ and $\arg(-\coup/w')\in(0,\frac\pi2)$, so the principal powers multiply, and $(w-\coup)^{-s}=(w'-\beta)^{-s}\coup^{-2s}(-\coup w')^{s}$ with $\operatorname{Re}(-\coup w')=1$. Writing $w'=|w'|e^{i\phi}$ with $\phi\in(\frac\pi2,\pi)$, the powers of $w'$ combine to $(w'/i)^{1/2}(-\coup w')^sw'^{-2}=\coup^se^{-i\pi/4}e^{-i\pi s}\,w'^{\,s-3/2}$, with the principal power $w'^{\,m}=|w'|^me^{im\phi}$ for the integer $m=s-\frac32$. So the integral is $e^{-i\pi/4}e^{-i\pi s}\coup^{-s}\int_\beta^{i\infty}\theta_3(w')(w'-\beta)^{-s}w'^{\,m}dw'$. Expanding $w'^{\,m}=\sum_l\binom ml\beta^{m-l}(w'-\beta)^l$ and applying Lemma~\ref{lem:mellincusp} at $\beta$, admissible since $\coup$ is, with $s-l\ge\frac32$, gives the formula. Summing it against the coefficients of $\mathcal K^{(\genus)}_\coup$ and comparing with the formula for $\cE_{\genus'}(\beta)$ in Theorem~\ref{thm:closed} expresses $\pi\cR_\genus(\coup)=(-1)^\genus\int_\coup^0\omega_\genus$ through the $\cE_{\genus'}(-1/\coup)$, $\genus'\le\genus$; at $\genus=3$ the coefficients are those displayed.
\end{proof}

\begin{corollary}[Homological blocks]\label{cor:zhat}
Let $\genus\ge2$, $p>0$, and let $\hat Z(q)=\frac12\sum_{n\ge1}\binom{n+\genus-2}{2\genus-3}q^{n^2/p}$, $|q|<1$, be the sum over $\mathfrak b\in(\Z/p)/\{\pm1\}$ of the homological blocks $\hat Z_{\mathfrak b}(q)$ of Gukov, Pei, Putrov and Vafa \cite[(3.127)]{GPPV} of the circle bundle $O(-p)\to\base_\genus$, which is $\Mgp{\genus}{-p}=-\Mgp{\genus}{p}$. It is a function of $q^{1/p}$. For rational $\coup$, the limit of $\hat Z$ along $q^{1/p}=e^{i\pi\coup}e^{-\varepsilon/p}$ as $\varepsilon\downarrow0$ exists if and only if $\coup\in\Gth\cdot1$, and then its product with $(-1)^{\genus-1}(\coup/i)^{1/2}$ is $\cE_\genus(\coup)$. At $\coup=\coup_{\Mgp{\genus}{-p},\charge}$ the limit is at $q=e^{2\pi i/\khat}$, the inverse of the root of unity of Theorem~\ref{thm:rationalc}.
\end{corollary}
\begin{proof}
At $q^{1/p}=e^{i\pi\coup}e^{-\varepsilon/p}$, $\hat Z=\frac12\sum_{n\ge1}\binom{n+\genus-2}{2\genus-3}\chi_\coup(n)e^{-\varepsilon n^2/p}$, and by Lemma~\ref{lem:abel} the radial limit $\varepsilon\downarrow0$ exists if and only if the mean $\bar\chi_\coup$ of $\chi_\coup$ over a period is $0$, and it is then the $\zeta$-regularized sum. For $\coup\neq0$ the mean is $0$ exactly when $\coup\in\Gth\cdot1$ (proof of Proposition~\ref{prop:adm}). For $\coup=0$ the mean is $1$, and $0$ is not in $\Gth\cdot1$. By the series for $\cE_\genus$ in the proof of Proposition~\ref{prop:adm}, $(-1)^{\genus-1}(\coup/i)^{1/2}$ times it is $\cE_\genus(\coup)$.\end{proof}

\subsection{The sum over genus}\label{sec:allgenus}

The genus enters the sectors of a circle bundle only through the factor $(2\sinh\pi x)^{2-2\genus}$ of the density. Put $\mu=2\sin\pi z$. A sum over the genus with the weights $(-\mu^2)^{\genus-2}$, or $\mu^{2\genus-4}$ for the elliptic sector, is therefore a geometric series under the integral. For $2z\notin\Z$ its sum has, in place of the double pole of $(2\sinh\pi x)^{-2}$ at $x=iN$, two simple poles at $x=i(N\pm z)$.

\begin{definition}[Genus resolvent and the summed sectors]\label{def:resolvent}
For $z\in\C$ put $\mu=2\sin\pi z$ and $y=e^{2\pi iz}$. The \emph{genus resolvent} is
\[
G_z(x)=\sum_{h\ge0}(-\mu^2)^h(2\sinh\pi x)^{-2h}=\frac{(2\sinh\pi x)^2}{4\sinh\pi(x-iz)\sinh\pi(x+iz)}.
\]
The series converges for $|\mu|<|2\sinh\pi x|$, and for other $z$ the right side is its continuation. For admissible $\coup=r/s$ in lowest terms with $s>0$, as power series in $z^2$, put
\[
\mathfrak Z^{\mathrm{ell}}(z;\coup)=\sum_{\genus\ge2}\mu^{2\genus-4}\cE_\genus(\coup),
\] $\mathfrak Z^{\mathrm{exc}}(z;\coup)=\sum_{\genus\ge2}(-\mu^2)^{\genus-2}\pi\cR_\genus(\coup)$ and, for $\coup>0$, $\mathfrak Z^{\mathrm{hyp}}(z;\coup)=\sum_{\genus\ge2}(-\mu^2)^{\genus-2}\cH_\genus(\coup)$.
\end{definition}

\begin{lemma}\label{lem:cheb}
As power series in $t$ whose coefficients are polynomials in $n$ over $\Q$,
\[
\sum_{\genus\ge2}(-1)^\genus\binom{n+\genus-2}{2\genus-3}(2\sin t)^{2\genus-4}=\frac{\sin2nt}{\sin2t}.
\]
\end{lemma}
\begin{proof}
The coefficient of $t^{2j}$ on the left is a sum over $\genus\le j+2$, so on both sides it is a polynomial in $n$, and it is enough to prove the identity for integers $n\ge0$. Put $u=(2\sin t)^2=2-2\cos2t$ and $S_n(u)=\sum_{\genus\ge2}(-1)^\genus\binom{n+\genus-2}{2\genus-3}u^{\genus-2}$, a polynomial in $u$. Then $S_0=0$ and $S_1=1$, and Pascal's rule gives $\binom{n+k}{2k-1}+\binom{n+k-2}{2k-1}=2\binom{n+k-1}{2k-1}+\binom{n+k-2}{2k-3}$ for $k=\genus-1$, which is the statement $S_{n+1}+S_{n-1}=(2-u)S_n$. The functions $\sin(2nt)/\sin2t$ satisfy the same recursion, since $2-u=2\cos2t$, with the same initial values.
\end{proof}

\begin{theorem}[The genus generating function]\label{thm:genus}
Let $\coup=r/s>0$ be admissible, in lowest terms, let $z$, $\mu$ and $y$ be as in Definition~\ref{def:resolvent}, and let $\mathcal K^{(\genus)}_\coup$ be the kernel of Section~\ref{sec:thetatriangle}.
\begin{enumerate}
\item For $\operatorname{Im}w>0$, as power series in $z^2$, $\mathcal K_z(w):=\sum_{\genus\ge2}\mu^{2\genus-4}\mathcal K^{(\genus)}_\coup(w)=\frac{\sqrt\coup}{8\pi}\cdot\frac{2\pi z}{\sin2\pi z}\cdot(w-\coup)^{-3/2}e^{i\pi z^2/(w-\coup)}$.
\item $\int_\coup^{i\infty}\theta_3\mathcal K_z\,dw=\mathfrak Z^{\mathrm{ell}}$, $\int_\coup^0\theta_3\mathcal K_z\,dw=\mathfrak Z^{\mathrm{exc}}$ and $\int_0^{i\infty}\theta_3\mathcal K_z\,dw=i\mathfrak Z^{\mathrm{hyp}}$, as power series in $z^2$. For $|z|<\frac1{2s}$ the integrals converge, and the power series converge to them. The sums over the genus of Definition~\ref{def:resolvent} need not converge.
\item The elliptic generating function is
\[
\mathfrak Z^{\mathrm{ell}}=-\frac12\Big(\frac\coup i\Big)^{1/2}\frac1{\sin2\pi z}\cdot\frac{1+y^{2s}+2\sum_{m=1}^{2s-1}e^{i\pi\coup m^2}y^m}{2i(1-y^{2s})}.
\]
This is a rational function of $y$, and it is regular at $y=1$, because the last factor vanishes there when $\coup$ is admissible. Its last factor is $\frac1{2i}\sum_{n\in\Z}\sgn(n)e^{i\pi\coup n^2}y^n$, a false theta series (Section~\ref{sec:finitesum}). Here the sum over $n>0$ and the sum over $n<0$ stand for the rational functions to which they continue from $|y|<1$ and from $|y|>1$.
\item The power series $\mathfrak Z^{\mathrm{hyp}}$ continues to the strip $|\operatorname{Re}z+\operatorname{Im}z|<\frac12$, where it is
\[
\frac12\int_{e^{i\pi/4}\R+id}\frac{e^{i\pi x^2/\coup}}{4\sinh\pi(x-iz)\sinh\pi(x+iz)}dx,\qquad|\operatorname{Re}z+\operatorname{Im}z|<d<1-|\operatorname{Re}z+\operatorname{Im}z|.
\]
The integrand is $e^{i\pi x^2/\coup}(2\sinh\pi x)^{-2}G_z(x)$.
\item (Jacobi law.) Put $\tilde{\mathfrak Z}=\frac{\sin2\pi z}{2\pi z}\mathfrak Z$ for each of the three. Then
\[
\tilde{\mathfrak Z}^{\mathrm{exc}}(z;\coup)=(i\coup)^{-1/2}e^{-i\pi z^2/\coup}\,\tilde{\mathfrak Z}^{\mathrm{ell}}(z/\coup;-1/\coup).
\]
The factor is that of a Jacobi form of weight $\frac12$ and index $\frac12$ under $(z,\coup)\mapsto(z/\coup,-1/\coup)$. Comparing the coefficients of the powers of $z$ on the two sides gives the relations of Corollary~\ref{cor:smatrix} between the sectors.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) Both sides are power series in $z^2$ whose coefficients are finite combinations of the $(w-\coup)^{-s}$, $s\in\frac32+\Z_{\ge0}$, and we compare the coefficients of $(w-\coup)^{-m-3/2}$, which are power series in $z^2$. On the left, $\mathcal K^{(\genus)}_\coup$ contributes $\frac{(-1)^{\genus-1}}2(\coup/i)^{1/2}e^{(\genus)}_{2m+1}/2\gamma_{m+3/2}$, where $e^{(\genus)}_q$ are the coefficients of $\binom{n+\genus-2}{2\genus-3}$, and by Lemma~\ref{lem:cheb}, $\sum_\genus(-1)^\genus e^{(\genus)}_{2m+1}\mu^{2\genus-4}=[n^{2m+1}]\sin(2\pi nz)/\sin2\pi z=(-1)^m(2\pi z)^{2m+1}/(2m+1)!\sin2\pi z$. On the right the coefficient is $\frac{\sqrt\coup}{8\pi}\frac{2\pi z}{\sin2\pi z}(i\pi)^mz^{2m}/m!$. With $\gamma_{m+3/2}=i^{-1/2-m}\Gamma(-\frac12-m)\pi^{m+1/2}$, $\Gamma(-\frac12-m)=(-1)^{m+1}2^{2m+2}(m+1)!\sqrt\pi/(2m+2)!$ and $(\coup/i)^{1/2}=e^{-i\pi/4}\sqrt\coup$, the two agree.

(2) As power series in $z^2$, (1) and Theorem~\ref{thm:triangle}, applied coefficient by coefficient, give the three identities, by the definitions of the summed sectors. For convergence, Poisson summation over the classes modulo $2s$ gives, for $\operatorname{Im}w>0$,
\[
\theta_3(w)=\frac1{2s}\Big(\frac i{w-\coup}\Big)^{1/2}\sum_{k\in\Z}\hat c(k)\,e^{-i\pi k^2/(4s^2(w-\coup))},\qquad\hat c(k)=\sum_{a\bmod2s}\chi_\coup(a)e^{i\pi ka/s},
\]
and $\hat c(0)=2s\bar\chi_\coup=0$. So $|\theta_3(w)|\le C|w-\coup|^{-1/2}e^{-\pi\operatorname{Im}(-1/(w-\coup))/4s^2}$ where $\operatorname{Im}(-1/(w-\coup))\ge1$. On the vertical side and on the geodesic side near $\coup$, $\operatorname{Im}(-1/(w-\coup))\ge c/|w-\coup|$ with $c\to1$ as $w\to\coup$, while $|e^{i\pi z^2/(w-\coup)}|\le e^{\pi|z|^2/|w-\coup|}$. The power series of $\theta_3\mathcal K_z$ in $z$ is therefore dominated, near $\coup$, by $C|w-\coup|^{-2}e^{-\pi(1/4s^2-|z|^2-o(1))/|w-\coup|}$, which is integrable for $|z|<\frac1{2s}$; near $0$ and $i\infty$ the bounds of the proof of Theorem~\ref{thm:striangle} apply. Dominated convergence gives the integrals as convergent sums of the series.

(3) By Theorem~\ref{thm:closed}, the series for $\cE_\genus$ in the proof of Proposition~\ref{prop:adm} and Lemma~\ref{lem:cheb}, coefficientwise in $z$, $\mathfrak Z^{\mathrm{ell}}=-\frac12(\coup/i)^{1/2}\sum^\zeta_{n\ge1}\chi_\coup(n)\sin(2\pi nz)/\sin2\pi z$. Let $P=2s$ and $R(y)=\sum_{m=1}^P\chi_\coup(m)y^m/(1-y^P)=\sum_{n\ge1}\chi_\coup(n)y^n$ for $|y|<1$. Since $\bar\chi_\coup=0$, $R(e^t)$ is holomorphic at $t=0$, and by the proof of Lemma~\ref{lem:fpzeta} its derivatives at $0$ are the $\zeta$-regularized sums $\sum^\zeta_{n\ge1}n^q\chi_\coup(n)$. Hence, as power series in $z$, $\sum^\zeta_{n\ge1}\chi_\coup(n)\sin(2\pi nz)=(R(y)-R(1/y))/2i$, and since $\chi_\coup$ is even with $\chi_\coup(0)=1$, $R(y)-R(1/y)=(1+y^P+2\sum_{m=1}^{P-1}\chi_\coup(m)y^m)/(1-y^P)$. At $y=1$ the numerator is $2P\bar\chi_\coup=0$, so $R(y)-R(1/y)$ is regular at $y=1$. It changes sign under $y\mapsto1/y$, so it vanishes at $y=1$ and cancels the simple zero of $\sin2\pi z$ at $z=0$.

(4) For $x$ on the line $e^{i\pi/4}\R+id$ and small $z$, $|\mu^2(2\sinh\pi x)^{-2}|<1$, and
\[
\sum_{\genus\ge2}(-\mu^2)^{\genus-2}(2\sinh\pi x)^{2-2\genus}=(2\sinh\pi x)^{-2}G_z(x),
\] with $G_z(x)=1/\big(1+\mu^2(2\sinh\pi x)^{-2}\big)$, which is the stated quotient since $4\sinh\pi(x-iz)\sinh\pi(x+iz)=4\sinh^2\pi x+4\sin^2\pi z$. The series converges uniformly on the line for small $z$, so termwise integration, with the integral for $\cH_\genus$ along $e^{i\pi/4}\R+i\delta$ in the proof of Theorem~\ref{thm:rotation}, gives (4) for small $z$. On the line, $\operatorname{Im}x-\operatorname{Re}x=d$, while at the poles $\pm iz+iN$ this quantity is $N\pm(\operatorname{Re}z+\operatorname{Im}z)$; for $|\operatorname{Re}z+\operatorname{Im}z|<d<1-|\operatorname{Re}z+\operatorname{Im}z|$ the line separates $\pm iz$ from the poles with $N\ge1$, as it does for small $z$. The integral does not depend on $d$ in this range, and with $d=\frac12$ it is holomorphic in $z$ on the strip.

(5) The proof of (1) and (2) for the elliptic side holds at an admissible $\beta<0$, with $(\beta/i)^{1/2}e^{i\pi/4}=\sqrt\beta$ the principal branch, by Lemma~\ref{lem:mellincusp} and Theorem~\ref{thm:closed}; so $\tilde{\mathfrak Z}^{\mathrm{ell}}(z';\beta)=\frac{\sqrt\beta}{8\pi}\int_\beta^{i\infty}\theta_3(w')(w'-\beta)^{-3/2}e^{i\pi z'^2/(w'-\beta)}dw'$. Substitute $w=-1/w'$ in $\tilde{\mathfrak Z}^{\mathrm{exc}}(z;\coup)=\frac{\sqrt\coup}{8\pi}\int_\coup^0\theta_3(w)(w-\coup)^{-3/2}e^{i\pi z^2/(w-\coup)}dw$, with $\beta=-1/\coup$. As in the proof of Corollary~\ref{cor:smatrix} with $s=\frac32$, $m=0$, $\theta_3(w)(w-\coup)^{-3/2}dw=\coup^{-3/2}e^{i\pi/4}\theta_3(w')(w'-\beta)^{-3/2}dw'$, and
\[
e^{i\pi z^2/(w-\coup)}=e^{-i\pi z^2/\coup}e^{i\pi(z/\coup)^2/(w'-\beta)},
\]
since $w'/(w'-\beta)=1+\beta/(w'-\beta)$ and $-\beta/\coup=\coup^{-2}$. So
\[
\tilde{\mathfrak Z}^{\mathrm{exc}}(z;\coup)=e^{i\pi/4}\coup^{-1}\beta^{-1/2}e^{-i\pi z^2/\coup}\tilde{\mathfrak Z}^{\mathrm{ell}}(z/\coup;\beta),
\]
and $e^{i\pi/4}\coup^{-1}\beta^{-1/2}=e^{i\pi/4}\coup^{-1}(-i)\coup^{1/2}=(i\coup)^{-1/2}$. Expanding in $z$ and comparing coefficients gives Corollary~\ref{cor:smatrix} again.
\end{proof}
Let $\coup<0$ be admissible. Then $-\coup$ is admissible, and with the relations~\eqref{eq:mirror} the law (5) at $-\coup$ gives
\[
\tilde{\mathfrak Z}^{\mathrm{exc}}(z;\coup)=-(i\coup)^{-1/2}e^{-i\pi z^2/\coup}\,\tilde{\mathfrak Z}^{\mathrm{ell}}(z/\coup;-1/\coup),
\]
with the principal branch of $(i\coup)^{-1/2}$.

\begin{remark}[The law on the upper half-plane]\label{rem:falsetheta}
Creutzig and Milas \cite[Prop.~15]{CreutzigMilas} determine the image of a regularized false theta function under $(u,\sigma)\mapsto(u/\sigma,-1/\sigma)$. With $\varepsilon\in\C\setminus i\R$ the regularization parameter, it is the factor $(-i\sigma)^{1/2}e^{i\pi u^2/\sigma}$ times the sum of two terms. The first is $\sgn(\operatorname{Re}\varepsilon)$ times a regularized theta function, and the second is $-i$ times the integral of $e^{i\pi\sigma x^2+2\pi iux}/\sin\pi(x+i\varepsilon)$ over the real line. By Theorem~\ref{thm:genus}(5) and $\mathfrak Z^{\mathrm{ell}}-\mathfrak Z^{\mathrm{exc}}=i\mathfrak Z^{\mathrm{hyp}}$, for admissible $\coup>0$,
\[
\tilde{\mathfrak Z}^{\mathrm{ell}}(z;\coup)-(i\coup)^{-1/2}e^{-i\pi z^2/\coup}\,\tilde{\mathfrak Z}^{\mathrm{ell}}(z/\coup;-1/\coup)=i\,\tilde{\mathfrak Z}^{\mathrm{hyp}}(z;\coup).
\]
This is the corresponding law for the limits of the false theta series of Theorem~\ref{thm:genus}(3) at the admissible couplings $\coup>0$. The integral for $\mathfrak Z^{\mathrm{hyp}}$ in Theorem~\ref{thm:genus}(4) is along a rotated line. Murakami \cite[Thm.~1.5]{MurakamiFramework} derives such laws from a Poisson summation formula with signs.
\end{remark}

\begin{remark}[The generating functions as sectors with the resolvent in the density]\label{rem:resolventreading}
Coefficient by coefficient in $z^2$, the generating functions of Definition~\ref{def:resolvent} are $\cE_2$, $\pi\cR_2$ and $\cH_2$ with the additional factor $G_z$ in the density. For admissible $\coup>0$ and $0<z<\frac12$ the corresponding integral over $\R$ is not $\mathfrak Z^{\mathrm{hyp}}(z;\coup)$. The integral $\frac12\int_\R e^{i\pi x^2/\coup}(2\sinh\pi x)^{-2}G_z(x)\,dx$ is equal to
\[
\mathfrak Z^{\mathrm{hyp}}(z;\coup)+\frac{e^{-i\pi z^2/\coup}}{4\sin2\pi z},
\]
and the second term is the contribution of the pole at $x=iz$. The Fourier transform $f\mapsto\int_\R f(x)\,e^{-2\pi ix\xi}\,dx$ maps the Gaussian $e^{i\pi x^2/\coup}$ of the coupling $\coup$ to $(i\coup)^{1/2}e^{-i\pi\coup\xi^2}$, a constant times the Gaussian of the coupling $-1/\coup$. On the elliptic half-axis $x=i\transl$ the summed density is
\[
(2\sin\pi\transl)^{-2}G_z(i\transl)=\frac{\cot\pi(\transl-z)-\cot\pi(\transl+z)}{4\sin2\pi z},
\]
and the translation $\transl\mapsto\transl\pm z$ multiplies the Fourier mode $e^{2\pi in\transl}$ by $e^{\pm2\pi inz}$. The index-$\frac12$ multiplier $e^{-i\pi z^2/\coup}$ is the value at $N=z$ of the function $e^{-i\pi N^2/\coup}$, which for integers $N\ge1$ is the exponential of $i$ times the one-loop on-shell action (Proposition~\ref{prop:residues}). The operator $\rhocont(\modS)$ of Proposition~\ref{prop:mcgrep} is a rescaled form of the Fourier transform $\mathcal F$ in the proof of that proposition. If $\psi$ is extended to an odd function on $\R$, then $(\rhocont(\modS)\psi)(\ell)=i(|\khat|/2)^{1/2}(\mathcal F\psi)(|\khat|\ell/2)$.
\end{remark}

\begin{remark}[The trigonometric analogue]\label{rem:zagierverlinde}
Let
\[
V_\genus(\ksu)=(K/2)^{\genus-1}\sum_{j=1}^{K-1}\sin(\pi j/K)^{2-2\genus}
\]
be the Verlinde numbers of $\mathrm{SU}(2)$ at level $\ksu$. Zagier's sum over genus \cite[Thm.~1(ii)]{ZagierVerlinde} reads
\[
1-\sum_{h\ge1}V_{h+1}(\ksu)\Big(\frac{2\sin^2t}K\Big)^h=\frac{K\tan t}{\tan Kt}.
\]
The number $V_\genus(\ksu)$ is the $\mathrm{SU}(2)$ invariant of $\base_\genus\times S^1$, the circle bundle of degree $0$. Theorem~\ref{thm:genus} is the corresponding sum over the genus for this theory and the circle bundles of degree $p\neq0$.
\end{remark}

\subsection{Examples: the theta triangle and lateral sums}\label{sec:checkpoint4}

The examples are the triangle for $\unitT\base_2$, the false theta function of $\brieskorn(2,3,5)$, and the lateral sums of four homology spheres.

\begin{example}[The triangle for $\unitT\base_2$]\label{ex:triangleUT}
On $\unitT\base_2=\Mgp{2}{-2}$ the coupling is $1/\khat$. Table~\ref{tab:triangle} gives $\cE_2$, $\pi\cR_2$ and $\cH_2$ at $\khat=\frac13$, $1$ and $3$. By Theorem~\ref{thm:triangle} they are $\int_\coup^{i\infty}\omega_2$, $\int_\coup^0\omega_2$ and $-i\int_0^{i\infty}\omega_2$.
\begin{enumerate}
\item Since $\zeta_1[\chi_\coup]$ has period $2$ in $\coup$ (Theorem~\ref{thm:g2}), its values at $\coup=3$ and $\coup=1$ agree.
\item The rows $\coup=3$ and $\coup=\frac13$ are exchanged by $\coup\mapsto1/\coup$. By Proposition~\ref{prop:g2duality}(1), (2), $\pi\cR_2(3)=(3i)^{-1/2}\,\overline{\cE_2(\frac13)}$, $\pi\cR_2(\frac13)=(i/3)^{-1/2}\,\overline{\cE_2(3)}$ and $\cH_2(3)=(3i)^{-1/2}\,\overline{\cH_2(\frac13)}$.
\item Let $\khat>0$ be an odd integer. Then $\chi_{-\khat}=\chi_1$ and $\zeta_1[\chi_{-\khat}]=-\frac14$. By Theorem~\ref{thm:closed}, $\pi\cR_2(\coup)=-\zeta_1[\chi_{-1/\coup}]/2\coup$, and $\pi\cR_2(1/\khat)=\frac18\khat$. By~\eqref{eq:Zcircle} the exceptional part of $\Zcan(\unitT\base_2)$ at $\charge=12+6\khat$ is $-\frac i4\khat^3e^{-i\pi/2\khat}$.
\end{enumerate}
\end{example}

\begin{table}[htb]\centering\small
\renewcommand{\arraystretch}{1.6}\setlength{\tabcolsep}{3pt}
\begin{tabular}{cllllll}\toprule
$\coup$ & $\khat$ & $\charge$ & $\zeta_1[\chi_\coup]$ & $\cE_2(\coup)$ & $\pi\cR_2(\coup)$ & $\cH_2(\coup)$\\\midrule
$3$ & $\frac13$ & $14$ & $-\frac14$ & $\frac{\sqrt6}{16}(1-i)$ & $\frac16-\frac{\sqrt3}{24}i$ & $\frac1{48}\big(2\sqrt3-3\sqrt6+i(8-3\sqrt6)\big)$\\
$1$ & $1$ & $18$ & $-\frac14$ & $\frac{\sqrt2}{16}(1-i)$ & $\frac18$ & $\frac1{16}\big(-\sqrt2+i(2-\sqrt2)\big)$\\
$\frac13$ & $3$ & $30$ & $-1-\frac{\sqrt3}4i$ & $\frac1{48}\big(3\sqrt2+4\sqrt6+i(3\sqrt2-4\sqrt6)\big)$ & $\frac38$ & $\frac1{48}\big(3\sqrt2-4\sqrt6+i(18-3\sqrt2-4\sqrt6)\big)$\\\bottomrule
\end{tabular}
\caption{The sectors at genus two at three couplings, with the one-loop levels $\khat$ and the central charges $\charge$ at which they occur for $\unitT\base_2$.}
\label{tab:triangle}
\end{table}

\begin{example}[The false theta function of Lawrence and Zagier]\label{ex:LZ235}
Let $\seif=\brieskorn(2,3,5)$, let $\chi$ be the function of period $60$ of Example~\ref{ex:threefibres}(2), let $\khat\neq0$ be rational, and put $\xi=e^{2\pi i/\khat}$ and $\xi^{1/120}=e^{i\pi/60\khat}$. By Theorem~\ref{thm:finitesum} and Example~\ref{ex:threefibres}(2),
\[
\cE_\seif(\coup_{\seif,\charge})=-\Big(\frac{\coup_{\seif,\charge}}i\Big)^{1/2}\xi^{1/120}\big(1-\tfrac12A(\xi)\big),\qquad A(\xi)=\sum^\zeta_{n\ge1}\chi(n)\,\xi^{(n^2-1)/120},
\]
where $A(\xi)$ is the radial limit at $\xi$ (Lemma~\ref{lem:abel}) of the series $\sum_{n\ge1}\chi(n)q^{(n^2-1)/120}$, $|q|<1$, the false theta function of Lawrence and Zagier \cite[Thm.~1]{LZ}. The term $1$ comes from the finitely supported function $c_\seif$. For $\khat>0$ the term with $A$ is the integral of $\omega_\seif$ along the vertical line above $\coup_{\seif,\charge}$ (Theorem~\ref{thm:striangle}), and $\omega_\seif$ contains the theta series $\sum_{n\ge1}n\chi(n)e^{i\pi wn^2/3600}$ of weight $\frac32$. The integrals of the same form along the other two sides give the exceptional sector and, with the part from $c_\seif$, the hyperbolic sector.
\end{example}

\begin{example}[Lateral sums of the homology spheres]\label{ex:lateral}
Let $\seif$ be one of the spheres $\brieskorn(2,3,5)$, $\brieskorn(2,3,7)$, $\brieskorn(2,3,5,7)$ and $\brieskorn(2,5,7,9)$, oriented as links.
\begin{enumerate}
\item At $\charge=12+6K$, Theorem~\ref{thm:borelseifert}(3) and Corollary~\ref{cor:twosummations}(2) give
\[
\Zcan(\seif)=e^{i\pi/4}\,\WRT{\ksu}(\seif)+e^{-i\pi/4}\,\cNorm_\seif\cH_\seif(\coup_{\seif,\charge}),
\]
where $\cNorm_\seif\cH_\seif=\cNorm_\seif \borelsum{-}{\seif}$ is a lateral sum and $\WRT{\ksu}(\seif)=\cNorm_\seif \borelsum{\mathrm{med}}{\seif}$ is the median. The other lateral sum is $\cNorm_\seif \borelsum{+}{\seif}=2\,\WRT{\ksu}(\seif)-\cNorm_\seif \borelsum{-}{\seif}$. Since $\Zcan(\seif)$ is $\sqrt2\,\WRT{\ksu}(\seif)$ plus its exceptional part, $\cNorm_\seif \borelsum{-}{\seif}$ is $\WRT{\ksu}(\seif)$ plus $e^{i\pi/4}$ times the exceptional part, and $\WRT{\ksu}(\seif)=\sqrt{2/K}\,\sin(\pi/K)\,J_\seif(e^{2\pi i/K})$. By Proposition~\ref{prop:explicit237}, at $\charge=12+6K$,
\begin{align*}
\cNorm_\seif \borelsum{-}{\seif}&=\sqrt{\tfrac2K}\,\sin\tfrac\pi K\,J_\seif(e^{2\pi i/K})-\sqrt{\tfrac27}\;e^{\frac{\pi i}4+\frac{83\pi i}{84K}}\Big(\sin\tfrac{2\pi}7\,e^{-\frac{25\pi iK}{84}}+\sin\tfrac{3\pi}7\,e^{-\frac{121\pi iK}{84}}\Big),\\
\cNorm_\seif \borelsum{-}{\seif}&=\sqrt{\tfrac2K}\,\sin\tfrac\pi K\,J_\seif(e^{2\pi i/K})+\sqrt{\tfrac25}\;e^{\frac{\pi i}4-\frac{181\pi i}{60K}}\Big(\sin\tfrac\pi5\,e^{-\frac{\pi iK}{60}}+\sin\tfrac{2\pi}5\,e^{-\frac{49\pi iK}{60}}\Big)
\end{align*}
on $\brieskorn(2,3,7)$ and on $\brieskorn(2,3,5)$ respectively. For the spheres with four exceptional fibres the exceptional part is the second summand of~\eqref{eq:Zfour}. At $\charge=24$ and $\charge=30$, where $K=2$ and $K=3$, $\WRT{\ksu}(\seif)$ is $1$ and $2^{-1/2}$, since $J_\seif=1$ at the roots of unity of order $2$ and $3$ \cite[Prop.~12.14]{Habiro}.
\item On $\brieskorn(2,3,7)$ the theta series is $\sum_{n\ge1}n\chi(n)e^{i\pi wn^2/7056}$, with $\chi$ the function of period $84$ of Example~\ref{ex:threefibres}(1), and $c_\seif=0$. The Borel transform has poles at $u=-N^2$ for every $N\ge1$ divisible by none of $2$, $3$, $7$. At nonzero integer $\khat$ the $\zeta$-regularized sum of the residues of $B_\seif(u)\,e^{i\pi u/\coup}$, $\coup=\coup_{\seif,\charge}$, at the points $u=-N^2$ with $N\ge1$ in the group $\Aflat{1}$ of the Fuchsian solution is zero, and the Stokes jump $\borelsum{-}{\seif}-\borelsum{+}{\seif}=2\pi i\,\cR_\seif$ is $2\pi i$ times the $\zeta$-regularized sum of the residues with $N\ge1$ in the groups $\Aflat{5}$ and $\Aflat{11}$ of the two irreducible flat $\mathrm{SU}(2)$-connections, for which $S(5)=S(11)=2$ in the table of Section~\ref{sec:decoupling}. At $\charge=22$ the sum over $\Aflat{1}$ is not zero (Example~\ref{ex:split3}(4)).
\end{enumerate}
\end{example}

%% file: paper2/s10_related.tex
\section{Relation to other work and open problems}\label{sec:related}

The theory of this paper is described in Section~\ref{sec:tqftproved}. It has other fields and another gauge group than $\SL$ Chern--Simons theory (Remark~\ref{rem:quantumtheories}), and it is not Virasoro TQFT (Section~\ref{sec:threetheories}). The word gravity has the meaning of \PI{7.33}, where there is no metric. We make no statement about three-dimensional Einstein gravity.

\subsection{Three theories}\label{sec:threetheories}

\emph{The Poisson sigma model.} In rotation frames the integrand of the action is an exact form plus the Lagrangian of the Poisson sigma model \cite[(6)]{SchallerStrobl}, \cite[\S2]{CattaneoFelder01} whose target is the space $\cP\subset\vir^*$ of projective structures \PI{4.14(2), 4.18}. The symplectic leaves of the target are the Virasoro coadjoint orbits. Schaller and Strobl \cite[(17)]{SchallerStrobl} find the states of a Poisson sigma model on a circle: they are the functions on the set of pairs of a symplectic leaf with integral symplectic form and a homotopy class of loops in it. Their target is finite-dimensional, and for the target $\cP$ the comparison is formal. The orbits in $\cP$ that contain a constant have vanishing homotopy groups, since the rotation group is a deformation retract of $\Diff$ and of the stabilizers, the rotation group itself and the groups $\HN_N$. On these orbits the integrality condition, which concerns the periods of the symplectic form, is empty and there is one class of loops. Formally there is then one state for each constant $\projconst$, in agreement with the continuous spectrum of $\casimir$ in Remark~\ref{rem:fixedfibration}. The condition $\projconst\in\Z$ of Proposition~\ref{prop:orbitbranes}(1) is a different one and comes from the loops in the stabilizer. Gegenberg, Kunstatter and Strobl \cite[(12)--(20), (44)--(46)]{GegenbergKunstatterStrobl} use the boundary condition of an orbit in two-dimensional $BF$ theory with a finite-dimensional group and in the Poisson sigma models of two-dimensional dilaton gravity, and there the periods of the symplectic form of the orbit are integral. The sigma model also has states on the orbits that contain no constant. Their fundamental group is $\Z$, and there is one state for each orbit and each homotopy class of loops. In the theory of this paper with $\eulernumber(\seif)\neq0$, under the assumption of Remark~\ref{rem:typec}, these orbits enter only at the exceptional points.

Two features of the theory of this paper go beyond the Lagrangian of the sigma model. The exact form makes the integrand invariant under the gauge transformations that wind around the rotation group, while the Lagrangian of the sigma model changes by a boundary term (Proposition~\ref{prop:windings}(1), (2)). The exceptional fibres are operators at the cone points of the base (Definition~\ref{def:fibreop}).

The genus enters as in two-dimensional Yang--Mills theory. There, for a compact gauge group, a base of genus $\genus$ gives the power $2-2\genus$ of the dimension of a representation \cite{Witten2dYM}. Here it gives $(2\sinh\pi x)^{2-2\genus}$, and $(2\sinh\pi x)^2$ is the Weyl density of $\SL$ without its constant (Proposition~\ref{prop:haar}(1)).

\emph{$\SL$ Chern--Simons theory.} Under the Drinfeld--Sokolov map the exponential $e^{i\PerretAction}$ of the action of this paper agrees with that of the Chern--Simons action at level $\kbare$ \PI{7.17}. The number $\khat=\kbare-2$ is the denominator in the Sugawara construction for the $\sltwo$ current algebra at level $\kbare$ \cite[(63)]{MaldacenaOoguri}. The theories differ in the space of fields and in the gauge transformations (Remark~\ref{rem:quantumtheories}). On the elliptic half-axis Chern--Simons theory identifies the labels $\transl$ and $\transl+2$, which have the same holonomy in $\SL$ (Proposition~\ref{prop:toruscartan}(3)). In the theory of this paper they belong to different Virasoro orbits. The integral of the theory of this paper is over all $\transl>0$, and each exceptional point $\transl=N$ at which the density has a pole has its own residue.

$\mathrm{SU}(2)$ Chern--Simons theory occurs at special levels. At a compact level $\charge=12-6K$ (Definition~\ref{def:ksu}) and a label $\transl=n/K$ with $1\le n\le K-1$, the sum of the functions $\Xi_{\transl+2l}$ over $l\in\Z$ is the character of an integrable module of the affine algebra of $\mathrm{SU}(2)$ (Proposition~\ref{prop:characters}(3)). On the Seifert fibred homology spheres of Proposition~\ref{prop:ellipticmore} the elliptic part of $\Zcan(\seif)$ is $\sqrt2$ times the $\mathrm{SU}(2)$ invariant at level $\ksu=K-2$, of $-\seif$ at $\charge=12-6K$ and of $\seif$ at $\charge=12+6K$. For three exceptional fibres the exceptional part at these levels is a sum over the irreducible flat $\mathrm{SU}(2)$-connections on $\seif$ (Theorem~\ref{thm:decoupling}). These are identities between values at the given levels. For genus zero the density contains the factor $(2\sinh\pi x)^2$, and $\sqrt2\,\pi$ times this factor is the Weyl density of $\SL$ (Proposition~\ref{prop:haar}(1)). The hyperbolic sector is an integral over hyperbolic conjugacy classes, which $\mathrm{SU}(2)$ does not have. For three exceptional fibres and $\charge=12+6K$ the same integral, times $\cNorm_\seif$, is the contribution of the trivial connection to the $\mathrm{SU}(2)$ invariant in the decomposition of Lawrence and Rozansky (Section~\ref{sec:brieskornfinite}).

\emph{Virasoro TQFT and three-dimensional gravity.} The Virasoro TQFT of Collier, Eberhardt and Zhang \cite{CollierEberhardtZhang} quantizes the Teichm\"uller component of the space of flat $\PSL$-connections on a surface, and they give the partition function of three-dimensional gravity on a closed hyperbolic $3$-manifold as the squared modulus of the value of Virasoro TQFT on the manifold, divided by the order of the mapping class group of the manifold \cite[\S2.7, (2.66)]{CollierEberhardtZhang}. The central charge of Virasoro TQFT is $1+6(b_{\mathrm L}+b_{\mathrm L}^{-1})^2$, where $b_{\mathrm L}$ is the coupling of Liouville theory. Let $\khat>0$ and put $b_{\mathrm L}=\khat^{-1/2}$. The central charge $\charge_{\mathrm{DS}}$ of Proposition~\ref{prop:dsreduction} and the central charge $\charge$ of this paper are
\[
\charge_{\mathrm{DS}}=1+6\big(b_{\mathrm L}+b_{\mathrm L}^{-1}\big)^2,\qquad\charge=12+6\,b_{\mathrm L}^{-2}.
\]
The first is invariant under $b_{\mathrm L}\mapsto b_{\mathrm L}^{-1}$, that is under $\khat\mapsto1/\khat$, and the second is not. The partition function $\Zcan$ does not have this symmetry. For example $\charge=15$ and $\charge=24$, with $\khat=\frac12$ and $\khat=2$, have the same $\charge_{\mathrm{DS}}=28$. For the spin bundle $\Mgp{2}{-1}$ the central charge $24$ is admissible and $15$ is not (Example~\ref{ex:admissible}(2)). For $\unitT\base_2$, where $\coup=1/\khat$, Proposition~\ref{prop:g2duality} relates the sectors at $\khat$ to the complex conjugates of those at $1/\khat$. The relation exchanges the elliptic sector and $\pi$ times the exceptional sector, and the sector sum is not invariant under it.

The asymmetry is visible in the density. In the Liouville momentum $P$, with $P^2=\hat\casimir=\khat x^2/4$, the vacuum density of Virasoro TQFT \cite[(2.23)]{CollierEberhardtZhang} is
\[
4\sqrt2\,\sinh(2\pi b_{\mathrm L}P)\sinh(2\pi b_{\mathrm L}^{-1}P)=4\sqrt2\,\sinh(\pi x)\sinh(\pi\khat x).
\]
The two factors are exchanged by $b_{\mathrm L}\mapsto b_{\mathrm L}^{-1}$ at fixed $P$, and only the first occurs in the density of this paper. The states also differ. The states of the theory of this paper on a torus are functions of the label, extended as odd functions, and $\rhocont(\modS)$ acts on them by a sine kernel. The characters of Virasoro Verma modules are even in $P$ and transform under $\modS$ by a cosine kernel (Remark~\ref{rem:gerbevirasoro}). The representation on the states is the odd part of the Weil representation times $v_\eta^{-3}$ (Proposition~\ref{prop:mcgrep}), and the one on the characters is its even part times $v_\eta^{-1}$. No nonzero bounded operator intertwines the two (Proposition~\ref{prop:evenspace}). In Virasoro TQFT of central charge $\charge_{\mathrm{DS}}$ the Hilbert space of the torus is the space of the characters with $h>(\charge_{\mathrm{DS}}-1)/24$, with the inner product $\langle\chi_h,\chi_{h'}\rangle=\delta(P-P')$ after an infinite factor is removed \cite[(3.18), (3.19)]{CollierEberhardtZhang}, where $P^2=h-(\charge_{\mathrm{DS}}-1)/24$, which is $\hat\casimir$ in the correspondence of Proposition~\ref{prop:dsreduction}. The space $\hilbvir$ of Theorem~\ref{thm:torusvirasoro} consists of characters of central charge $\charge$, with the inner product $\delta(h-h')$. In $\SL$ Chern--Simons theory at rational level Imbimbo \cite[(23), (24), (44), (45)]{Imbimbo} finds an even and an odd quantization of the torus, both of finite dimension, and the odd one has a sine kernel.

The manifolds of this paper are Seifert fibred, none of them is hyperbolic, and $S^3$ is among them (Corollary~\ref{cor:lens}). Virasoro TQFT is expected to be finite on hyperbolic manifolds. In 2023 Collier, Eberhardt and Zhang were not aware of a manifold that is not hyperbolic and has a well-defined value \cite[\S4]{CollierEberhardtZhang}. In their paper the value on $S^3$ is not well defined, and the value on the product of a circle with a surface of negative Euler characteristic is infinite \cite[\S\S2.6, 2.7]{CollierEberhardtZhang}. Formulas for Seifert fibrations over a base of genus zero have since been obtained by Dehn filling. De Boer, Kames-King and Post \cite[\S V, (83)--(85)]{DeBoerKamesKingPost} and Yan \cite[\S2.1, (2.20)]{YanOffShell} treat manifolds with one torus boundary. Both papers state that their formulas do not take the bulk mapping class group into account, as the gravitational path integral requires. Chandra, Liska and Post \cite[(5.9), (5.32), (5.33)]{ChandraLiskaPost} treat the lens spaces and four closed manifolds with three exceptional fibres, among them the Poincar\'e homology sphere.

Like the integrand of this paper (Theorem~\ref{prop:canop}(5)), the integrand of Chandra, Liska and Post for the four manifolds \cite[(5.32)]{ChandraLiskaPost} is a product of one factor for each exceptional fibre and a power of the vacuum density. The integrand of Yan also contains the character of the boundary torus, and the formula for the lens spaces \cite[(5.9)]{ChandraLiskaPost} is a finite sum. In the papers of Chandra, Liska and Post and of Yan the vacuum density is the product of the two hyperbolic sines displayed above. In the integrand of this paper its place is taken by $2\sinh\pi x$. The values on $S^3$ are different functions of $\khat$. For $\khat>0$ and $b_{\mathrm L}=\khat^{-1/2}$, the formula of Chandra, Liska and Post for the lens spaces, evaluated at $S^3$, has the modulus $8\sqrt2\,|\sin(\pi/\khat)\sin(\pi\khat)|$, and $\Zcan(S^3)=2\khat^{-1/2}\sin(\pi/\khat)$. At every integer $\khat\ge2$ the first is zero and the second is not. We do not know a relation between the values of the two theories on the other manifolds.

\subsection{Other comparisons}\label{sec:othercomparisons}

\emph{Resurgence.} Rozansky \cite[Prop.~3.1]{Rozansky96} writes the contributions of the irreducible flat connections to the large-level asymptotics of the $\mathrm{SU}(2)$ invariants of Seifert manifolds as residues. For pairwise coprime orders, Lawrence and Rozansky \cite[\S4.5, (4.8)]{LawrenceRozansky} write the invariants at every integer level as integrals and residues, which they attribute to flat connections. Remark~\ref{rem:borelseifert} compares Theorem~\ref{thm:borelseifert} with the later formulation by Borel sums. In the analytic continuation of Chern--Simons theory in the level, Witten \cite[\S4.2.4]{WittenAnalytic} labels the critical points by a flat connection together with a lift of its Chern--Simons invariant to the real or complex numbers, and each connection has infinitely many lifts. In the theory of this paper the constant $\projN{N}$ determines the lift. On a Brieskorn sphere with three exceptional fibres the residues that belong to one flat $\SLC$-connection are those at the points $x=iN$ of its residue group (Section~\ref{sec:exceptional}), and the lift at $x=iN$ is $-N^2/4\seifL$. For a circle bundle $\Mgp{\genus}{p}$ with $\genus\ge2$ and $p\neq0$, classical solutions with fibre value $\projN{N}$ exist exactly for $N|p|\le2\genus-2$ \PI{5.17(3)}. When the base has cone points, a bound of this kind is necessary and in general not sufficient \PI{5.17(2)}. The exact criterion is \PI{6.6(4)} for negative Euler number, and the case of positive Euler number reduces to it by \PI{6.4}. The exceptional sector contains the residues at all $N\ge1$ at which the density has a pole, whether or not there are classical solutions with this $N$. Remark~\ref{rem:residuechoice} lists the cases in which the residues are expressed by $\mathrm{SU}(2)$ data.

The weights of the orbits of the $\projN{N}$ also occur in the $1/\charge$ expansion of conformal blocks. For the Virasoro vacuum block of four operators, in an approximation at small cross-ratio, Benjamin, Collier, Maloney and Meruliya \cite[\S3.2, (3.47)]{BenjaminCollierMaloneyMeruliya} find poles in the Borel plane that belong to the weights with leading term $(1-n^2)\charge/24$, $n\ge3$ odd. They associate with them conical excesses of angle $2\pi n$, singular solutions of Einstein's equations that do not lie on the contour of the Euclidean path integral \cite[(1.4)]{BenjaminCollierMaloneyMeruliya}. The leading term is the weight of the orbit of $\projN{n}$ in Remark~\ref{rem:orbitsweights}. In this paper the even $N$ occur as well.

\emph{$q$-deformed Yang--Mills theory.} Aganagic, Ooguri, Saulina and Vafa \cite{AOSV} study a $q$-deformation of two-dimensional Yang--Mills theory on $\base_\genus$, and relate it to Chern--Simons theory on the circle bundle of first Chern class $-p$ over $\base_\genus$, at a level that is not an integer \cite[\S3]{AOSV}. For the gauge group $\mathrm U(2)$ and vanishing theta angle, their partition function \cite[(3.10)]{AOSV} is a sum over pairs of distinct integers, and a term depends on the difference $n$ of the two integers through the factor $(2\sinh\frac{g_sn}2)^{2-2\genus}e^{-g_spn^2/4}$, with $g_s$ their coupling. For $g_s,p>0$ the substitution $n=2\pi x/g_s$ gives
\[
\int_{\R+i\delta}\Big(2\sinh\frac{g_sn}2\Big)^{2-2\genus}e^{-g_spn^2/4}\,dn=\frac{4\pi}{g_s}\,\cH_\genus\Big(\frac{g_s}{i\pi p}\Big),\qquad0<\delta<\frac{2\pi}{g_s}.
\]
The argument of $\cH_\genus$ is the coupling of $\Mgp{\genus}{-p}$ at $g_s=2\pi i/\khat$, so real $\khat$ corresponds to imaginary $g_s$. The hyperbolic sector is thus the continuation of this integral, in which the label is continuous. In their theory it is an integer, the terms with $n=0$ are omitted, and the residues at $x=iN$ do not occur.

\emph{Homological blocks.} The $q$-series of Gukov, Pei, Putrov and Vafa \cite{GPPV} converge for $|q|<1$, and at the levels of this paper $|q|=1$. For $\genus\ge2$ and $p>0$ the elliptic sector $\cE_\genus$ at an admissible coupling is a multiple of the radial limit of the sum of the homological blocks of $\Mgp{\genus}{-p}$ (Corollary~\ref{cor:zhat}), and Example~\ref{ex:torsion5}(4) gives such a relation at the compact levels for a Seifert fibration of genus zero with $|H_1|=5$. Pei \cite[\S1.6]{Pei26} states that for $\genus\ge2$ the refined blocks, which depend on an additional parameter $t$, have in general no radial limits, and that at $t=1$ their regularized values recover the Witten--Reshetikhin--Turaev invariant. At rational $\khat$, $\Zcan$ of a Brieskorn sphere with three exceptional fibres is a sum of the same terms, with other coefficients, as the decomposition of Putrov and Singh, which they prove as an asymptotic expansion in a range of $\khat$ (Remark~\ref{rem:putrovsingh}). Guicardi and Jagadale \cite{GuicardiJagadale} construct a decorated spin topological field theory that computes the homological blocks. Its closed manifolds include the Seifert fibrations over $S^2$ of negative Euler number \cite[Prop.~4.3]{GuicardiJagadale}, and its state space on a torus consists of formal sums of monomials with rational exponents \cite[\S3.1, (20)]{GuicardiJagadale}, where the theory of this paper has functions of a continuous label.

\emph{Spin structures.} The monodromy of $\projN{N}$ is $(-1)^NI$ \PI{3.18}, so the solutions of its Hill equation are antiperiodic on the regular fibres for odd $N$ and periodic for even $N$. These are the boundary conditions of the Neveu--Schwarz and of the Ramond sector. The inverse image in $\SLZ$ of the group $\Gth$ of Proposition~\ref{prop:adm} is the stabilizer of the spin structure on the torus that is antiperiodic on both generating circles. We do not derive this property of $\Gth$ from the monodromy of the $\projN{N}$. The problem on super-Virasoro gerbes in Section~\ref{sec:open} concerns the other spin structures of the torus.

\subsection{Open problems}\label{sec:open}

\begin{enumerate}
\item Derive Definition~\ref{def:Z} from the gerbe path integral. This includes the coefficient $1+i\sgn(\coup)(-1)^{\genus-1}$, the normalization $\cNorm_\seif$, the phase $e^{i\pi\sgn(\eulernumber(\seif))/4}$ and the Killing normalization (Definition~\ref{def:killing}). Table~\ref{tab:choices} lists the requirements that restrict them in this paper, and what these requirements leave open.
\item Define the elliptic and the exceptional sector at non-admissible rational couplings and at irrational couplings. For pairwise coprime orders and genus at least two, at the compact levels that are not admissible, the wall term of Proposition~\ref{prop:compactseifert} is nonzero (Remark~\ref{rem:wallgenus}). Is there one regularization of the elliptic sector at these levels, for all these Seifert fibrations with nonzero Euler number, defined without subtracting this term, for which the comparison with the $\mathrm{SU}(2)$ invariant has no wall term? For genus one, pairwise coprime orders and nonzero Euler number, $\Zcan$ is defined at every compact level (Corollary~\ref{cor:compactadmissible}), and Remark~\ref{rem:wallgenus} gives the comparison when $|\eulernumber(\seif)\seifL|=1$.
\item Localize the gerbe path integral directly onto the non-compact $\HN_N$-strata, including the contribution of the principal series, and relate the result to the hyperbolic sector $\cH_\genus$.
\item A Jacobi law for Seifert fibrations: a vector-valued transformation law in $(\coup_{\seif,\charge},z)$ for the correlator of $G_z$ with the fibre operators, built on the periodic functions $\wper{\seif}{q}$ of Proposition~\ref{prop:fourier}.
\item Non-Seifert manifolds: gluing along tori on which the two fibrations do not match, as for graph manifolds and for surgery on fibred knots in Seifert manifolds.
\item Seifert homology spheres with more than four exceptional fibres: the analogue of Proposition~\ref{prop:fourrational}, which for four exceptional fibres, at integer $\khat$ and for the groups of the first kind, expresses the terms through the length $|I(N)|$ of the interval of Lemma~\ref{lem:fourvolume} and its derivatives. By Remark~\ref{rem:fourvolume} this length is proportional to the volume of the family of flat $\mathrm{SU}(2)$-connections that belong to the group.
\item Seifert fibred rational homology spheres $\seif$ with $|H_1(\seif;\Z)|>1$. For three exceptional fibres of pairwise coprime orders $\seifa_1,\seifa_2,\seifa_3$, at the compact levels, the elliptic part of $\Zcan(\seif)$ is $\sqrt2$ times the term of the trivial flat connection in the $\mathrm{SU}(2)$ invariant of $-\seif$, the term $m=0$ of Definition~\ref{def:wrtm} (Corollary~\ref{cor:torsioncompact}). The exceptional part has the weights of $\brieskorn(\seifa_1,\seifa_2,\seifa_3)$ (Corollary~\ref{cor:torsionexc}, Remark~\ref{rem:torsion}). Should the theory include the contributions of the nontrivial abelian flat connections on $\seif$, and what does the exceptional part mean in terms of flat connections on $\seif$?
\item A preferred framing of a Wilson line along an exceptional fibre when $H_1(\seif;\Z)\neq0$. In an integral homology sphere the longitude of linking number zero with the fibre gives one. The second column of a completion $\cmpl{j}$ of the $j$-th Seifert pair is a framing of the $j$-th exceptional fibre \PI{A.59(2)}. At the compact level of $K\ge3$, for a Wilson line of dimension $\ell_j<K$ along this fibre and for $b\in\Z$, replacing $\cmpl{j}$ by $\cmpl{j}\modT^b$ multiplies the entries $\rho_{\ksu}(\cmpl{j})_{a\ell_j}$, $1\le a\le K-1$, by $T_{\ell_j}^b$, with $T_{\ell_j}$ as in Definition~\ref{def:ksu}.
\item A Hilbert-space meaning for $\theta_3$ and the kernel $\mathcal K^{(\genus)}_\coup$ of Section~\ref{sec:thetatriangle}, and a theorem linking the gluing law to the Hilbert space of the torus. The correlators are spectral traces, not traces in $\hilb$.
\item The relation of the $\HN_N$-strata to the spectral-flow sectors of the $\SL$ WZW model (Remark~\ref{rem:mo}).
\item Derive the factor $\eta$ in Definition~\ref{def:hilbvir} and the replacement of $\casimir$ by $\hat\casimir$ in Proposition~\ref{prop:circlestates} from the path integral. Together they give the relation $h-(\charge-1)/24=\hat\casimir$ of Theorem~\ref{thm:torusvirasoro}. Compute the path integral over a piece with the boundary condition of Proposition~\ref{prop:orbitbranes} at one loop, with its phase and its constant, and compare it with the D-brane of the module $L_{\charge,h}$. Determine whether the function of Definition~\ref{def:gerbemodule} is the holonomy of the bundle gerbe module of $V$ for a connection on it.
\item Super-Virasoro gerbes in the Neveu--Schwarz and Ramond sectors. Are the elliptic, exceptional and hyperbolic sectors of their partition functions integrals of $\theta_4(w)=\sum_{n\in\Z}(-1)^ne^{i\pi wn^2}$ and of $\theta_2(w)=\sum_{n\in\Z}e^{i\pi w(n+1/2)^2}$ along the sides of a triangle, as those of Theorem~\ref{thm:triangle} are integrals of $\theta_3$? The group $\SLZ$ permutes the three theta functions, with automorphy factors.
\item Higher rank: $W_N$ gerbes.
\item The lifting gerbe for the group $LG\rtimes\Diff$, where $LG$ is the loop group of a compact Lie group $G$. The gerbe for $LG\rtimes S^1$ gives Chern--Simons theory on circle bundles \cite{Mickler2018}, and the gerbe for $\Diff$ gives Perret gravity. The gerbe for the whole group should couple the two theories.
\end{enumerate}

%% file: paper2/app_analytic.tex
\section{Analytic lemmas}\label{app:analytic}

\begin{lemma}[Reciprocity for rational functions; Stanley \cite{Stanley}]\label{lem:popoviciu}
Let $R(u)=P(u)\prod_i(1-u/\zeta_i)^{-m_i}$ be a finite product, where $P$ is a Laurent polynomial, the $\zeta_i$ are distinct roots of unity and the $m_i\ge1$ are integers. Let $R(u)=\sum_na_nu^n$ near $u=0$ and $R(u)=\sum_na'_nu^n$ near $u=\infty$. Then there are a quasi-polynomial $Q$ and an integer $n_1\ge0$ such that $a_n=Q(n)$ for $n>n_1$ and $a'_n=-Q(n)$ for $n<-n_1$.
\end{lemma}
\begin{proof}
By partial fractions, $R(u)=T(u)+\sum_{\zeta,m}A_{\zeta,m}(1-u/\zeta)^{-m}$, with $T$ a Laurent polynomial, constants $A_{\zeta,m}$, $\zeta$ among the $\zeta_i$ and $1\le m\le m_i$. Let $b_m(n)=\binom{n+m-1}{m-1}=\frac{(n+1)\cdots(n+m-1)}{(m-1)!}$, a polynomial in $n$ that vanishes at $n=-1,\dots,1-m$ and equals $(-1)^{m-1}\binom{-n-1}{m-1}$ for $n\le-m$. The expansion of $(1-u/\zeta)^{-m}$ at $u=0$ is $\sum_{n\ge0}b_m(n)\zeta^{-n}u^n$. At $u=\infty$,
\[
(1-u/\zeta)^{-m}=(-\zeta/u)^m(1-\zeta/u)^{-m}=(-1)^m\sum_{k\ge0}\binom{k+m-1}{m-1}\zeta^{k+m}u^{-k-m}=-\sum_{n<0}b_m(n)\zeta^{-n}u^n.
\]
So $Q(n)=\sum_{\zeta,m}A_{\zeta,m}b_m(n)\zeta^{-n}$, a quasi-polynomial since the $\zeta$ are roots of unity, and $n_1$ the largest absolute value of an exponent of $T$, or $n_1=0$ if $T=0$, have the stated property. For a quasi-polynomial $Q$ this relation between the two expansions is \cite[Prop.~5.2]{Stanley}.
\end{proof}

\begin{lemma}[Reciprocity for quadratic Gauss sums; Berndt--Evans--Williams \cite{BerndtEvansWilliams}]\label{lem:gaussreciprocity}
For integers $a,b,c$ with $ac\neq0$ and $ac+b$ even,
\[
\sum_{l=0}^{|c|-1}e^{i\pi(al^2+bl)/c}=\Big|\frac ca\Big|^{1/2}e^{i\pi(|ac|-b^2)/4ac}\sum_{m=0}^{|a|-1}e^{-i\pi(cm^2+bm)/a}.
\]
\end{lemma}
\begin{proof}
This is \cite[Thm.~1.2.2]{BerndtEvansWilliams}.
\end{proof}